\documentclass[11pt]{amsart}
\newcommand{\GenN}{\mathrm{GenN}}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=28mm]{geometry}
\usepackage{amssymb,mathtools,enumitem,microtype}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Or Shalom},pdftitle={A higher order spectral theorem for multiple correlation sequences (reading copy)}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\theoremstyle{plain}
\newtheorem{mainresult}{Theorem}

\theoremstyle{definition}

\newcommand{\J}{\mathcal J_c}
\newcommand{\Js}{\mathcal J_{\mathrm{seq}}}
\newcommand{\Nil}{\mathrm{Nil}}
\newcommand{\G}{\mathcal G}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}

\newcommand{\pro}{Z_{\infty}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\tr}{\operatorname{tr}}

\newcommand{\U}{\mathrm U}

\newcommand{\Law}{\operatorname{Law}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Int}{\operatorname{Int}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\XX}{\mathrm{X}}
\newcommand{\mcs}[1]{\mcsaux#1\relax}
\def\mcsaux#1,#2\relax{m_{\mathrm{#1},\mathbf{#2}}}

\makeatletter
\renewcommand{\thepart}{\Roman{part}}
\renewcommand{\part}{\@ifstar\WT@partstar\WT@part}
\newcommand{\WT@part}[1]{%
  \clearpage
  \refstepcounter{part}%
  \addcontentsline{toc}{part}{Part~\thepart. #1}%
  \vspace*{2\baselineskip}%
  \begin{center}
    {\large\scshape Part \thepart}\\[1.4ex]
    {\LARGE\bfseries #1}
  \end{center}
  \vspace{2\baselineskip}}
\newcommand{\WT@partstar}[1]{%
  \clearpage
  \phantomsection
  \addcontentsline{toc}{part}{#1}%
  \vspace*{2\baselineskip}%
  \begin{center}{\LARGE\bfseries #1}\end{center}
  \vspace{2\baselineskip}}
\makeatother

\title[A higher order spectral theorem]{A higher order spectral theorem for multiple correlation sequences}
\author{Or Shalom}
\address{Department of Mathematics, Bar-Ilan University, Ramat Gan, Israel}
\email{Or.shalom@math.biu.ac.il}
\date{}
\subjclass[2020]{Primary 37A15; Secondary 37A05, 37A30, 11B25, 43A25}
\keywords{Multiple correlation sequences, nilsequences, generalized nilsequences, pro-nilsystems, Wiener's lemma, relative weak mixing, multiple recurrence, random differences}

\begin{document}

\begin{abstract}
For an invertible probability-preserving system and bounded measurable
functions $f_0,\dots,f_k$, we study the multiple correlation sequence
\[
 n\longmapsto\int f_0\cdot T^nf_1\cdots T^{kn}f_k\,d\mu .
\]
We show that every such sequence is an integral combination of a
uniformly bounded family of sequences of the form $F(R^nx)$, where
$R$ is a minimal inverse limit of nilsystems of step at most $k$
and $F$ is Riemann integrable, that is, bounded, Borel measurable
and continuous almost everywhere with respect to the invariant
probability measure. For $k=1$ the classical spectral theorem gives
a representation by characters. In higher orders one cannot in
general restrict the integral to generalized nilsequences arising
from ergodic nilsystems, even if their steps are allowed to be
arbitrarily large. We give a weakly mixing counterexample for $k=2$.

The proof also yields a finer decomposition. For ergodic systems,
projecting each $f_i$ onto the infinite-step pro-nilfactor introduces
an error whose absolute mean tends to zero along every \emph{Wiener
test}. A Wiener test is a sequence of finitely supported probability
measures on $\Z$ along which the averages of $|\widehat\sigma(n)|^2$
tend to zero for every finite atomless measure $\sigma$ on the circle.

Guided by the Furstenberg--Zimmer structure theorem, we first establish
the result for distal systems and then pass to their
relatively weakly mixing extensions. For the latter step we adapt the
conditional expectation and operator arguments developed by OpenAI
in its work on Rokhlin's multiple mixing problem. We deduce two
conjectures of Frantzikinakis, Lesigne and Wierdl on multiple
recurrence and random differences.
\end{abstract}

\maketitle
\clearpage
\begingroup
\small
\setlength{\baselineskip}{12pt}
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

\subsection{Multiple correlation sequences}
Let $\XX=(X,\mu,T)$ be an invertible probability-preserving system on a
standard probability space. For $k\ge1$ and a tuple
$\mathbf f=(f_0,\dots,f_k)$ of bounded measurable functions on $X$,
the associated \emph{multiple correlation sequence} is
\[
 \mcs{X,f}(n)=\int_X\prod_{i=0}^kf_i(T^{in}x)\,d\mu(x),\qquad n\in\Z .
\]
Furstenberg's correspondence principle \cite{Furstenberg,FurstenbergBook}
relates these sequences to the densities of $(k+1)$-term arithmetic
progressions with common difference $n$ in sets of positive upper
Banach density.

For ergodic systems, Host and Kra \cite{HK} and, independently, Ziegler \cite{Ziegler}
showed that the limit of the Ces\`aro averages of $\mcs{X,f}$ depends
only on the projections of the $f_i$ onto the $(k-1)$-step pro-nilfactor
$Z_{k-1}(X)$, an inverse limit of $(k-1)$-step nilsystems. In this
setting, Bergelson, Host and Kra \cite{BHKorbit} decomposed each such
correlation sequence into a uniform limit of $k$-step nilsequences
and a sequence tending to zero in uniform density. Leibman extended
this decomposition to polynomial iterates \cite{LeibPoly} and to
non-ergodic systems \cite{Leibman2}. Frantzikinakis \cite{FrCorr}
proved that multiple correlation sequences admit approximation in
uniform density by nilsequences, also for commuting transformations.
For further generalizations see \cite{MoreiraRichter,LeNull,LMR}.

Our concern is the null component of the Bergelson--Host--Kra
decomposition along sparse sequences. Since the squares have zero
upper Banach density, convergence in uniform density places no
restriction on the values there. For pair correlations, however, the
null component is the Fourier transform of an atomless measure and
its absolute mean along the squares tends to zero. This motivates the
following definition.

\subsection{Wiener tests}
For a finite complex Borel measure $\sigma$ on $\T=\R/\Z$ put
$\widehat\sigma(n)=\int e(nt)\,d\sigma(t)$, where
$e(t)=\exp(2\pi\mathrm i t)$.

\begin{definition}\label{def:wiener-test}
A \emph{Wiener test} is a sequence $(p_m)_{m\in\N}$ of finitely supported
probability measures on $\Z$ such that
\begin{equation}\label{eq:W}
 \lim_{m\to\infty}\sum_{n\in\Z}p_m(n)|\widehat\sigma(n)|^2=0
 \qquad\text{for every atomless finite measure }\sigma\text{ on }\T .
\end{equation}
The \emph{sequential Wiener ideal} is
\[
 \Js=\Bigl\{b\in\ell^\infty(\Z):\ \lim_{m\to\infty}\sum_{n\in\Z}p_m(n)|b(n)|=0
 \text{ for every Wiener test }(p_m)_{m\in\N}\Bigr\}.
\]
\end{definition}

The ideal $\Js$ is uniformly closed in $\ell^\infty(\Z)$ and contains
$c_0(\Z)$ (Lemma~\ref{lem:Js-basic}). By Wiener's lemma \cite{Katznelson},
the uniform measures on any sequence of intervals of lengths tending
to infinity form a Wiener test. Hence each element of $\Js$ is a
\emph{null sequence}, that is, its uniform absolute Ces\`aro mean tends
to zero. More generally, if $(r_n)_{n\in\N}$ is a sequence of integers
and $(r_n\xi)_{n\in\N}$ is equidistributed modulo one for every
irrational $\xi$, then the empirical measures
$p_N(m)=\frac{1}{N}\sum_{j=1}^N\delta_{r_j}(m)$ form a Wiener test
(Lemma~\ref{lem:empirical}). By Weyl's theorem \cite{Weyl}, this applies
to $r_n=p(n)$ for every nonconstant integer polynomial $p$.

\subsection{Generalized nilsequences and their integrals}\label{subsec:genint}
A nilsystem is a translation on $G/\Gamma$ with normalised Haar
measure, where $G$ is a nilpotent Lie group, possibly disconnected,
and $\Gamma$ is a discrete cocompact subgroup. Its step is at most $s$
if the lower central series $G_1=G$, $G_{j+1}=[G,G_j]$ satisfies
$G_{s+1}=1$. A pro-nilsystem is an inverse limit of nilsystems,
that is, a system generated by an increasing sequence of nilsystem
factors, possibly of unbounded step.

A bounded function is Riemann integrable if its set of discontinuities
is Haar-null. Symbols evaluated along orbits are defined pointwise,
including on null sets.

For $k\ge1$ let $\Nil_k$ denote the uniform closure of the continuous
basic nilsequences $F(R^ny)$ of step at most $k$. A \emph{basic null
generalized nilsequence} of step at most $k$ is a sequence $F(R^ny)$
where $(Y,R)$ is an ergodic nilsystem of step at most $k$, $y\in Y$,
and $F$ is bounded, Riemann integrable and zero Haar-almost everywhere.
We denote the uniform closure of this class by $\G_k$. Unique ergodicity
and Riemann integrability imply that every element of $\G_k$ tends to
zero in uniform absolute Ces\`aro mean.

By Bergelson and Leibman \cite{BergelsonLeibman}, every bounded
generalized polynomial has the form $F(R^ny)$ on an ergodic nilsystem
with a piecewise polynomial, hence Riemann integrable, symbol $F$.

Let $\GenN_k$ denote the uniform closure of all sequences $F(R^n y)$
on ergodic nilsystems $(Y,R)$ of step at most $k$, with $y\in Y$ and
$F$ bounded and Riemann integrable. Put
$\GenN=\overline{\bigcup_{k\ge1}\GenN_k}$ in the uniform norm. By
the product orbit argument in Section~\ref{sec:prelim}, finite sums
of basic generalized nilsequences are basic. In particular,
$\Nil_k+\G_k\subseteq\GenN_k$.

Write $\mathcal I^{\mathrm{gen}}_k$ for the uniformly closed linear span
of the integral combinations
\[
            n\longmapsto\int_S b_t(n)\,d\tau(t),
 \qquad b_t\in\GenN_k\ (t\in S),\qquad
            \sup_{t\in S}\|b_t\|_\infty<\infty ,
\]
where $(S,\tau)$ is a standard probability space and
$t\mapsto b_t(n)$ is measurable for each $n\in\Z$. By a standard Borel
realization, we may discard a null set of parameters and take $S$
compact metrizable with $\tau$ a Borel probability measure. Define $\mathcal I_k$
similarly using $\Nil_k$ in place of $\GenN_k$. Since
$\widehat\sigma(n)=\int e(nt)\,d\sigma(t)$, $\mathcal I_1$ contains
the Fourier--Stieltjes algebra $B(\Z)$ of transforms of finite complex
measures $\sigma$ on $\T$.

For an ergodic nilsystem the null component of the
Bergelson--Host--Kra decomposition belongs to $\G_k$, even when
the step of the system exceeds $k$.
\begin{proposition}[{\cite[Theorem~1.9]{Shalom}}]\label{prop:nil-corr}
Let $\XX=(X,\mu,T)$ be an ergodic nilsystem of any step, let $k\ge1$ and
let $f_0,\dots,f_k$ be bounded measurable functions on $X$. Then
$\mcs{X,f}\in\Nil_k+\G_k$.
\end{proposition}

Throughout, $\Nil_\infty$ denotes the
uniform closure of $\bigcup_{s\ge1}\Nil_s$.

\subsection{Main results}
For $k=1$, Herglotz's theorem gives $\mcs{X,f}=\widehat\sigma$
for a finite complex measure $\sigma$ on $\T$, whence
$\mcs{X,f}\in\mathcal I_1$. Write
$\sigma=\sigma_{\mathrm d}+\sigma_{\mathrm c}$ with $\sigma_{\mathrm d}$
purely atomic and $\sigma_{\mathrm c}$ atomless. Then
$\widehat{\sigma_{\mathrm d}}$ is almost periodic and belongs to
$\Nil_1$, while $\widehat{\sigma_{\mathrm c}}\in\Js$ by \eqref{eq:W}
and Cauchy--Schwarz.

Frantzikinakis \cite[Section~4.1]{Fran} asked whether higher order
correlations admit uniform approximation by integrals of generalized
nilsequences. We require uniformly bounded integrands and Riemann
integrability of each symbol on the orbit closure. Omitting either
condition permits an exact representation of every bounded sequence
(Remark~\ref{cx:conventions}). With both conditions, approximation
can fail for $k=2$ (Theorem~\ref{cx:thm}). We obtain a decomposition
modulo $\Js$ and, by allowing inverse limits, an exact representation.

Write $\pro(X)=\bigvee_{s\ge1}Z_s(X)$ for the infinite-step
pro-nilfactor, where $Z_s$ are the Host--Kra factors \cite{HK,Ziegler,HKbook}.

\begin{mainresult}[Spectral decomposition]\label{thm:main}\label{thm:general}\label{cor:structure}
Let $\XX$ be an invertible probability-preserving system on a standard
probability space. Fix $k\ge1$ and bounded measurable functions
$f_0,\dots,f_k$. If $\XX$ is ergodic, then
\[
 \mcs{X,f}\in\Nil_k+\G_k+\Js ,
\]
and in any such decomposition the component in $\Nil_k$ is uniquely
determined. In general, by the ergodic decomposition,
\[
 \mcs{X,f}\in\mathcal I^{\mathrm{gen}}_k+\Js .
\]
\end{mainresult}

For pair correlations the atomic and continuous parts of the spectral
measure yield the entire decomposition. For four-term correlations,
even a nilsystem can give rise to a sequence at positive distance
from $\Nil_\infty+\Js$ (Theorem~\ref{sharp:thm}). Thus the term in
$\G_k$ may be necessary on the pro-nilfactor itself.

The proof separates the correlation of the projections onto $\pro(X)$
from the error introduced by this projection.
Proposition~\ref{prop:nil-corr} and uniform approximation describe
the projected correlation. Theorem~\ref{cor:joining} controls the
error and gives an equivalent formulation in terms of joinings.

\begin{definition}\label{def:wiener-joining}
Let $\XX=(X,\mu,T)$ be a system, $k\ge1$ and $(p_m)_{m\in\N}$ a Wiener
test. For $n\in\Z$ let $\mu^{(n)}$ be the probability measure on
$X^{k+1}$ given by
\[
 \mu^{(n)}(A_0\times\cdots\times A_k)
 =\mu\bigl(A_0\cap T^{-n}A_1\cap\cdots\cap T^{-kn}A_k\bigr),
\]
that is, the law of $(x,T^nx,\dots,T^{kn}x)$ when $x$ has law $\mu$. The
\emph{sampled joinings} of $\XX$ along $(p_m)_{m\in\N}$ are the
probability measures
\[
 \lambda_m=\sum_{n\in\Z}p_m(n)\,\mu^{(n)},\qquad m\in\N,
\]
on $X^{k+1}$. Each $\mu^{(n)}$, and hence each $\lambda_m$, has all
one-dimensional marginals equal to $\mu$. A
probability measure $\lambda$ on $X^{k+1}$ is a \emph{Wiener joining} of
$\XX$ if there is a Wiener test whose sampled joinings satisfy
\[
 \lim_{m\to\infty}\int\prod_{i=0}^kf_i(x_i)\,d\lambda_m(x)
 =\int\prod_{i=0}^kf_i(x_i)\,d\lambda(x)
\]
for all bounded measurable $f_0,\dots,f_k$ on $X$.
\end{definition}

\begin{mainresult}[Characteristic factor for multiple correlations along Wiener tests]\label{cor:joining}
Let $\XX$ be ergodic and let $k\ge1$. Then $\pro(X)$ is characteristic
for multiple correlations along every Wiener test in the following sense.
For all bounded measurable $f_0,\dots,f_k$ on $X$, if
$\E(f_j\mid\pro(X))=0$ for some $j\in\{0,\dots,k\}$, then for every
Wiener test $(p_m)_{m\in\N}$,
\[
 \lim_{m\to\infty}\sum_{n\in\Z}p_m(n)
 \left|\int_X\prod_{i=0}^k T^{in}f_i\,d\mu\right|=0 .
\]

Equivalently, every Wiener joining $\lambda$ of $\XX$ on $X^{k+1}$
is relatively independent over its projection $\lambda_{\pro(X)}$ to
$\pro(X)^{k+1}$. That is, for all bounded measurable $f_0,\dots,f_k$ on
$X$,
\[
 \int_{X^{k+1}}\prod_{i=0}^k f_i(x_i)\,d\lambda(x)
 =
 \int_{\pro(X)^{k+1}}\prod_{i=0}^k \E(f_i\mid\pro(X))(z_i)\,
 d\lambda_{\pro(X)}(z).
\]
\end{mainresult}

The proof of Theorem~\ref{cor:joining} proceeds by two successive
projections. A system is \emph{measure-distal} if it is obtained
from the one-point system by a transfinite tower of compact
(isometric) extensions. Its largest measure-distal factor is called
the \emph{maximal distal factor} (Section~\ref{sec:background}).

The first projection is onto the maximal distal factor. By the
Furstenberg--Zimmer structure theorem
\cite{Furstenberg,Zimmer,FurstenbergBook}, every ergodic system is
a relatively weakly mixing extension of this factor. Recall that
an extension $Y\to U$ is relatively weakly mixing if every invariant
function on the relatively independent square over $U$ is measurable
with respect to the base.

\begin{mainresult}[Relative multiple mixing along Wiener tests]\label{thm:relative}
Let $Y\to U$ be a relatively weakly mixing extension of ergodic
systems, $J$ a nonempty finite set of distinct integers and $f_i$,
$i\in J$, bounded functions on $Y$. If at least one $f_i$ has
$\E(f_i\mid U)=0$, then for every Wiener test
\begin{equation}\label{eq:main-mixing}
 \lim_m\sum_{n\in\Z}p_m(n)b(n)=0,\qquad
 b(n)=\Bigl\|\E\Bigl(\prod_{i\in J}T^{in}f_i\Bigm| U\Bigr)\Bigr\|_2^2 .
\end{equation}
In particular, if $T$ is weakly mixing, then for arbitrary bounded inputs
\[
 \lim_m\sum_{n\in\Z}p_m(n)\Bigl|\int\prod_{i\in J}T^{in}f_i\,d\mu-\prod_{i\in J}\int f_i\,d\mu\Bigr|=0 .
\]
\end{mainresult}

The second projection is from the maximal distal factor onto the
pro-nilfactor. In this case the error belongs to the uniformly closed
ideal $\J$ of $\ell^\infty(\Z)$ generated by the sequences
$\widehat\sigma$ with $\sigma$ atomless. The Cauchy--Schwarz inequality
gives $\J\subseteq\Js$.

\begin{mainresult}[Distal systems]\label{thm:A}
Let $\XX$ be an ergodic, invertible, measure-distal system on a standard
probability space. For every $k\ge1$ and all bounded
$f_0,\dots,f_k$,
\begin{equation}\label{eq:A}
 \mcs{X,f}-m_{\pro(X),\E(\mathbf f\mid\pro(X))}\in\J .
\end{equation}
\end{mainresult}

In Section~\ref{sec:assembly} we apply these two theorems along
$X\to D\to\pro(X)$, where $D$ is the maximal distal factor.
The identification $\pro(D)=\pro(X)$ is Lemma~\ref{lem:pro-of-D}.

\subsection{An exact representation}\label{subsec:exact}
Theorem~\ref{thm:main} expresses $\mcs{X,f}$ as the sum of an
element of $\Js$ and a uniform limit of integral combinations of generalized
nilsequences of step at most $k$. Passing to inverse limits of
nilsystems yields a single integral representation of $\mcs{X,f}$
valid for every $n\in\Z$, with the same step bound.

Let $R$ be a minimal homeomorphism of a compact metrizable space $M$.
We call $(M,R)$ a \emph{pro-nil model} of step at most $k$ if it is
the inverse limit of a sequence of nilsystems of step at most $k$
under continuous equivariant maps. Each finite stage is minimal and
hence uniquely ergodic. It follows that $(M,R)$ is uniquely ergodic.

A \emph{generalized pro-nilsequence} of step at most $k$ is a sequence
$F(R^nx)$ on such a model $(M,R)$ with $x\in M$ and $F$ a bounded
Borel function continuous almost everywhere for the invariant measure.
The sequence is \emph{null} if $F$ vanishes almost everywhere.
Write $\GenN^{\mathrm{pro}}_k$ and $\G^{\mathrm{pro}}_k$ for these
classes, respectively, and $\GenN^{\mathrm{pro}}_\infty$ for the
generalized pro-nilsequences without a step bound on the finite
stages. For $k=1$ the models include minimal rotations of compact
metrizable abelian groups. By Lemma~\ref{ex:realise},
$\Nil_k+\G_k\subseteq\GenN^{\mathrm{pro}}_k$.

For a class $\mathcal A$ of bounded sequences let $\Int(\mathcal A)$ be
the set of integrals
\[
 n\longmapsto\int_S b_t(n)\,d\tau(t),\qquad b_t\in\mathcal A\ (t\in S),
\]
where $(S,\tau)$ is a standard probability space,
$\sup_t\|b_t\|_\infty<\infty$ and $t\mapsto b_t(n)$ is measurable for
each $n$, as in Section~\ref{subsec:genint}. No uniform closure is taken.

\begin{mainresult}[Higher order spectral theorem]\label{thm:exact}
Let $\XX$ be an invertible probability-preserving system on a standard
probability space. For every $k\ge1$ and all bounded measurable functions
$f_0,\dots,f_k$ we have
\[
 \mcs{X,f}\in\Int\bigl(\GenN^{\mathrm{pro}}_k\bigr).
\]
If $\XX$ is ergodic, then
\[
 \mcs{X,f}=\psi+\int_\Omega\nu_\omega\,dP(\omega),
\]
where $\psi\in\Nil_k$ is the component in Theorem~\ref{cor:structure},
$(\Omega,P)$ is a standard probability space, and $(\nu_\omega)_{\omega\in \Omega}$ is a
uniformly bounded family in $\G^{\mathrm{pro}}_k$ with
$\omega\mapsto\nu_\omega(n)$ measurable for every $n$.
\end{mainresult}

The passage to an exact formula rests on a representation of the
error by integrals over rotations. By Theorem~\ref{wn:thm}, every
$b\in\Js$ admits a representation
\[
 b(n)=\int_\Omega B_\omega(n\alpha_\omega)\,dP(\omega),\qquad n\in\Z ,
\]
where $K_\omega$ is a compact metrizable abelian group and
$\alpha_\omega$ generates a dense subgroup of $K_\omega$. Each bounded
symbol $B_\omega$ vanishes and is continuous outside a Haar-null
countable union of closed sets.

\subsection{Consequences}
Applying Theorem~\ref{cor:joining} to the empirical measures of
Lemma~\ref{lem:empirical} gives the following consequence.

\begin{corollary}[Sparse sampling]\label{cor:sparse}
Let $(r_n)_{n\in\N}$ be a sequence of integers such that $(r_n\xi)_{n\in\N}$ is
equidistributed modulo one for every irrational $\xi$. For every ergodic
system $\XX$ and all bounded $f_0,\dots,f_k$,
\[
 \lim_{N\to\infty}\frac1N\sum_{n=1}^N
 \bigl|\mcs{X,f}(r_n)-m_{\pro(X),\E(\mathbf f\mid\pro(X))}(r_n)\bigr|=0 .
\]
\end{corollary}

Under the additional hypothesis of equidistribution in connected
nilsystems of step at most $k$, Theorem~\ref{flw:profile} expresses
the sampled mean in terms of the residue classes of the sampling
times. Corollary~\ref{flw:rec} proves Conjecture~I of Frantzikinakis,
Lesigne and Wierdl \cite[Section~7.3]{FLW}. Under these hypotheses,
multiple recurrence follows if, for each positive integer, the set
of indices for which it divides the sampling time has positive upper
density.

These hypotheses hold almost surely for the following random sets.
Include each positive integer $n$ in $S$ independently with probability
$u_n$, where $(u_n)_{n\in\N}$ is non-increasing and $nu_n\to\infty$.
Almost surely the averages of
$\mu(A\cap T^{-r}A\cap\cdots\cap T^{-kr}A)$ over $r\in S$ converge
to the ordinary Ces\`aro limit, which is positive when $\mu(A)>0$
(Corollary~\ref{flw:random-rec}). This proves Conjecture~2.5 of
Frantzikinakis, Lesigne and Wierdl \cite{FLW16} on random differences
in Szemer\'edi's theorem at the conjectured scale. Their result for
$(\ell+1)$-term progressions assumed $u_nn^{1/(\ell+1)}\to\infty$.

\subsection{Sharpness}\label{intro:sharpness}
The integral in Theorem~\ref{thm:general} is essential in the
non-ergodic case. Theorem~\ref{ne:both} constructs an atomless
probability measure $\sigma$ on $\T$ for which
$a(n)=\widehat\sigma(n^2)$ is a three-term correlation on a
non-ergodic system, $a\in\mathcal I_2$, and
\[
            \dist_\infty(a,\GenN+\Js)=1 .
\]
Thus the ergodic conclusion of Theorem~\ref{cor:structure} fails on
general systems for every $k\ge2$.

Theorem~\ref{sharp:thm} gives a smooth four-term correlation $a$ on
a connected four-step nilsystem such that
\[
 a\in\G_1,\qquad
 \dist_\infty(a,\Js)=a(0)>0,\qquad
 \dist_\infty(a,\Nil_\infty+\Js)=a(0)/2.
\]
Thus the generalized term in Theorem~\ref{cor:structure} is necessary
for $k=3$, even on the pro-nilfactor. The two error terms in
Theorem~\ref{cor:structure} need not be unique, since $\G_1\cap\Js$
contains every finitely supported sequence. For example,
$1_{\{0\}}(n)=F(n\alpha)$ for an irrational rotation by $\alpha$
and the indicator $F$ of the point $0$.

The sequential term is necessary as well. Theorem~\ref{cx:thm} gives a
weakly mixing system of zero entropy and $f:X\to\{-1,0,1\}$ with
$\int f\,d\mu=0$ such that $a(n)=\int f\,T^nf\,T^{2n}f\,d\mu$ satisfies
\[
 a\in\Js,\qquad
 \dist_\infty(a,\mathcal I^{\mathrm{gen}})=\dist_\infty(a,B(\Z))>\tfrac{13}{20},
\]
with the same conclusion on $\N$. The inclusion $a\in\Js$ follows
from Theorem~\ref{thm:relative}. Here $\mathcal I^{\mathrm{gen}}$
denotes the closed span of integrals of generalized nilsequences
of arbitrary finite step and contains $\Nil_k+\G_k$ for every $k$.
The space $B(\Z)$ is the Fourier--Stieltjes algebra. Thus for
$k=2$ the $\Js$ term of Theorem~\ref{thm:general} remains necessary
on weakly mixing systems even when one allows integrals of
generalized nilsequences. Under the conventions of
Remark~\ref{cx:conventions}, this example answers the uniformly
bounded version of Frantzikinakis' Problem~1
\cite[Section~4.1]{Fran} in the negative.

The integral in Theorem~\ref{thm:exact} cannot be replaced by a
single generalized pro-nilsequence. Theorem~\ref{one:thm} gives a weakly
mixing system on which every multiple correlation sequence $a$
satisfies $\dist_\infty(a,\GenN^{\mathrm{pro}}_\infty)=\inf_{c\in\C}\|a-c\|_\infty$,
where $\GenN^{\mathrm{pro}}_\infty$ consists of the generalized
pro-nilsequences of arbitrary step. For a suitable three-term
correlation in $\Js$ this distance is at least $1/2$.

\subsection{Background and proof strategy}
In the relative mixing argument we adapt the method of conditional
expectations and the analysis of arrays and operators developed in
\cite[Sections~3--4]{OAI} in the study of Rokhlin's multiple mixing
problem \cite{Rokhlin49} for a single transformation. Classical partial
results include Kalikow's theorem for rank-one transformations
\cite{Kalikow} and Host's theorem for mixing systems with singular
spectrum \cite{Host91}. For an account of these results see
Ryzhikov's survey \cite{Ryzhikov}. For Ces\`aro averages, the weakly
mixing case of Theorem~\ref{thm:relative} is Furstenberg's theorem
\cite{Furstenberg}, extended to polynomial iterates by Bergelson
\cite{BergelsonPET}. Neither projection argument presupposes a
multiple mixing theorem.

In Part~\ref{part:assembly} we deduce
Theorems~\ref{cor:joining}, \ref{thm:main} and \ref{thm:exact} from
the two projection theorems. For the exact representation we use the
specific measurable family constructed in Section~\ref{sec:nonergproof},
since membership in the closed span alone gives only uniform
approximation.

The proofs of the two projection theorems may be read independently. In
Part~\ref{part:distal} we show that a counterexample to
Theorem~\ref{thm:A} on a compact group extension would yield a
nilsystem factor with nontrivial dependence on the group coordinate.
In Part~\ref{part:relative} we show that if Theorem~\ref{thm:relative}
failed at zero entropy, a nonconstant fibre function would either
have only finitely many translates modulo fibrewise phase in suitable
coordinates or generate positive entropy.

Appendices~\ref{sec:nilfacts} and~\ref{sec:nilproof} collect the
results on nilsystems used in the proofs. Appendix~\ref{sec:flw}
contains the applications to recurrence. The examples described in
Section~\ref{intro:sharpness} may be read independently.

\subsection*{Notation}
\begin{itemize}[leftmargin=1.5em]
\item $k\ge1$ is fixed and $I=\{0,\dots,k\}$ indexes the slots of a
correlation.
\item For a system $(X,\nu,U)$, $X^I$ is the product of the copies of $X$
indexed by $I$, with points $\mathbf p=(p_i)_{i\in I}$, and
$U^\Delta$ is the diagonal map $\mathbf p\mapsto(Up_i)_{i\in I}$.
Joinings of these copies are measures on $X^I$.
\item $e(t)=\exp(2\pi\mathrm i t)$, and $\T=\R/\Z$ is identified with the
unit circle through $e$. Thus $\theta\in\T$ acts on complex numbers and
functions by multiplication by $e(\theta)$.
\item The Kronecker factor of an ergodic system is the factor generated by
its eigenfunctions. We represent it as a rotation of a compact abelian
group.
\item A \emph{unit phase} is a measurable function of modulus one almost
everywhere.
\item For a function $G$ and a group element $v$ acting on its domain,
$\Delta_vG(p)=G(vp)\overline{G(p)}$ is the multiplicative difference.
\item $[x,y]=xyx^{-1}y^{-1}$ is the group commutator.
\item $o(1)$ denotes a quantity tending to zero along the sequence under
consideration.
\item The norm of a $d\times d$ matrix $A$ is the normalised
Hilbert--Schmidt norm $\bigl(\tr(A^*A)/d\bigr)^{1/2}$, unless stated
otherwise.
\item $L^2$ norms are taken with respect to probability measures.
\end{itemize}

\part{From characteristic factors to the spectral theorem}\label{part:assembly}

\section{Preliminaries}\label{sec:prelim}

\subsection{Factors, extensions and relative products}\label{sec:background}
We identify each factor with its completed invariant
sub-$\sigma$-algebra. For a factor map $\pi:X\to B$, write
$\mu=\int\mu_b\,d\mu_B(b)$ for the disintegration over $B$. Then
$\E(f\mid B)(b)=\int f\,d\mu_b$.
A joining is a probability measure with the prescribed marginals
that is invariant under the product transformation. The relatively
independent joining $X\times_B Y$ is obtained by integrating the
products of the conditional measures on the fibres over the same
$b$. More generally, the relatively independent lift of a joining
of the bases is the integral of the products of the conditional
measures against that joining. We use the conventions
$T^nf=f\circ T^n$ and $\ip{f}{g}=\int f\bar g$.

An extension is \emph{compact} if its conditional $L^2$ spaces are
generated by finite-rank invariant modules. Such modules are
measurable fields of finite-dimensional spaces of functions on the
fibres, carried into one another by the transformation. Restriction
to invariant sets of fixed rank gives a uniform rank bound.
An extension is \emph{relatively distal} if it is obtained by a tower
of compact extensions, taking increasing joins at limit ordinals.
For a one-point base we use the term \emph{measure-distal}. We use
the following form of the Furstenberg--Zimmer decomposition
\cite{Furstenberg,Zimmer,FurstenbergBook,Glasner,JamFZ}.

\begin{lemma}\label{foundation:tower}
An extension $X\to B$ has a largest relatively distal intermediate
factor $D$ over $B$. The extension $X\to D$ is relatively weakly
mixing, that is, every invariant function on $X\times_D X$ is
$D$-measurable. The base may be non-ergodic.
\end{lemma}

\subsection{Limits of joinings}\label{sec:marks}
For fixed marginals, the space of joinings is compact and metrizable
for convergence against products of bounded measurable functions.
Indeed, on compact metric models the measures with prescribed
marginals form a weakly compact set. Integration against such products
is continuous on this set by $L^1$ approximation in each coordinate
by continuous functions with the same uniform bounds. The products
determine the measure and test invariance, so invariance is a closed
condition. The same argument applies to projections under measurable
factor maps.

\subsection{The sequential ideal}

\begin{lemma}\label{lem:Js-basic}
The set $\Js$ is a uniformly closed ideal of $\ell^\infty(\Z)$ containing
$c_0(\Z)$ and $\J$. Every $b\in\Js$ satisfies
\begin{equation}\label{eq:uniform-null}
 \lim_{L\to\infty}\sup_{M\in\Z}\frac1L\sum_{n=M}^{M+L-1}|b(n)|=0 .
\end{equation}
If $(\Omega,\tau)$ is a probability space and $(b_t)_{t\in\Omega}$ is a
uniformly bounded family in $\Js$ such that $t\mapsto b_t(n)$ is
measurable for each $n$, then $\int b_t\,d\tau(t)\in\Js$.
\end{lemma}

\begin{proof}
For $b\in\Js$ and $c\in\ell^\infty$ we have
$\sum_{n\in\Z}p_m(n)|b(n)c(n)|\le\|c\|_\infty\sum_{n\in\Z}p_m(n)|b(n)|$.
Closure under addition and uniform limits follows from the triangle
inequality. For $n_0\in\Z$ the atomless measure $e(-n_0t)\,dt$ has
Fourier transform $1_{\{n_0\}}$. Thus $p_m(n_0)\to0$ for every
Wiener test. It follows that $\Js$ contains all finitely supported
sequences and hence their uniform closure $c_0(\Z)$. The inclusion
$\J\subseteq\Js$ follows from the Cauchy--Schwarz bound
$\sum_{n\in\Z}p_m(n)|\widehat\sigma(n)|\le(\sum_{n\in\Z}p_m(n)|\widehat\sigma(n)|^2)^{1/2}$
and the ideal property.

For \eqref{eq:uniform-null}, let $p_m$ be the uniform probability on an
interval $[M_m,M_m+L_m)$ with $L_m\to\infty$. For atomless $\sigma$,
\[
 \sum_{n\in\Z}p_m(n)|\widehat\sigma(n)|^2
 =\iint\frac1{L_m}\sum_{n=M_m}^{M_m+L_m-1}e\bigl(n(s-t)\bigr)\,d\sigma(s)\,d\overline\sigma(t),
\]
and the integrand is bounded by one and tends to zero off the
diagonal, which is $|\sigma|\otimes|\sigma|$-null. Dominated
convergence shows that $(p_m)_{m\in\N}$ is a Wiener test.
Since the starting points of the intervals were arbitrary,
\eqref{eq:uniform-null} follows from the definition of $\Js$.

For the last assertion, fix a Wiener test. For each $t$ we have
$\sum_{n\in\Z}p_m(n)|b_t(n)|\to0$. These averages are measurable in
$t$ and uniformly bounded. Hence, by dominated convergence,
$\sum_{n\in\Z}p_m(n)|\int b_t(n)\,d\tau(t)|\le\int\sum_{n\in\Z}p_m(n)|b_t(n)|\,d\tau(t)\to0$.

\end{proof}

\subsection{Correlations of pro-nilsystems}
We use the following orbit closure theorem to realise sums of basic
sequences on a common nilsystem. In Section~\ref{sec:exactproof} we
apply it to finite subfamilies of a countable family of approximations.
\begin{enumerate}[label=(N\arabic*),leftmargin=3em]
\item\label{N:orbit} \emph{Orbit closures} \cite{Lesigne91,LeibPolyPt,LeibMulti}. Orbit
closures of nilsystems are subnilmanifolds carrying Haar measure,
and the translation on each orbit closure is uniquely ergodic.
\end{enumerate}

Both $\Nil_k$ and $\G_k$ are vector spaces. Indeed, to realise a
sum of basic sequences, apply \ref{N:orbit} to the tuple of initial
points in the product system. For basic null generalized nilsequences,
unique ergodicity implies that each coordinate projection preserves
the corresponding Haar probability. The sum of the pullbacks of the
symbols therefore vanishes almost everywhere and has a null set of
discontinuities. Basic null generalized nilsequences satisfy
\eqref{eq:uniform-null} by the remark following
\cite[Definition~1.3]{Shalom}. Uniform approximation extends this
conclusion to $\G_k$.

\begin{lemma}\label{lem:sup-norm}
Let $v$ be a nilsequence, that is, an element of $\Nil_s$ for some $s$,
and let $r$ be a bounded sequence satisfying \eqref{eq:uniform-null}.
Then $\|v\|_\infty\le\|v+r\|_\infty$. In particular a nilsequence
satisfying \eqref{eq:uniform-null} is zero.
\end{lemma}

\begin{proof}
By uniform approximation it suffices to treat $v(n)=F(R^ny)$ with
$F$ continuous on a nilsystem. Restrict to the orbit closure of $y$,
a minimal subnilsystem \cite{Lesigne91,LeibMulti}. For $\epsilon>0$,
the return times $\{n:|v(n)|>\|v\|_\infty-\epsilon\}$ to a nonempty
open set are syndetic \cite{FurstenbergBook} and hence have positive
lower density. Since $\{n:|r(n)|\ge\epsilon\}$ has zero upper Banach
density by \eqref{eq:uniform-null}, some return time lies outside this
set. At that time $|v+r|\ge\|v\|_\infty-2\epsilon$. Let $\epsilon$
tend to zero.
\end{proof}

\begin{lemma}\label{lem:nil-structure}
Let $(P,U,\mu)$ be an ergodic pro-nilsystem, $k\ge1$, and
$g_0,\dots,g_k$ bounded functions on $P$. Then
$m_{\mathrm P,\mathbf g}\in\Nil_k+\G_k$.
\end{lemma}

\begin{proof}
Let $P_q$ be an increasing sequence of nilsystem factors generating $P$.
Approximate each $g_i$ in $L^1$ by $\E(g_i\mid P_q)$, which is
bounded by $\|g_i\|_\infty$. Telescoping shows that the correlations converge
uniformly in $n$. By Proposition~\ref{prop:nil-corr} each approximating
correlation, being a correlation on the ergodic nilsystem $P_q$, has the
form $v_q+r_q$ with $v_q\in\Nil_k$ and $r_q\in\G_k$. Elements of $\G_k$
satisfy \eqref{eq:uniform-null}, by unique ergodicity and Riemann
integrability. Lemma~\ref{lem:sup-norm} applied to $v_q-v_{q'}$ and
$r_q-r_{q'}$ shows that $(v_q)_{q\in\N}$ is uniformly Cauchy, and then so is
$(r_q)_{q\in\N}$. The limits lie in the closed spaces $\Nil_k$ and $\G_k$.
\end{proof}

\section{From Theorems~\ref{thm:relative} and~\ref{thm:A} to Theorems~\ref{cor:joining} and~\ref{thm:main}}\label{sec:assembly}

Throughout this section we assume Theorems~\ref{thm:relative}
and~\ref{thm:A}. The first theorem controls the error in projecting
onto the maximal distal factor. To apply the second theorem to this
factor, we first identify its pro-nilfactor.

\subsection{The characteristic factor}\label{subsec:charfactor}

\begin{lemma}\label{lem:pro-of-D}
Let $\XX$ be ergodic with maximal distal factor $D$. Then $\pro(X)$ is a
factor of $D$, and $Z_s(D)=Z_s(X)$ for every $s$, as factors of $X$. In
particular $\pro(D)=\pro(X)$.
\end{lemma}

\begin{proof}

By the structure theory of Host and Kra \cite{HK,HKbook}, $Z_0(X)$
is trivial and $Z_s(X)$ is an extension of $Z_{s-1}(X)$ by a compact
abelian group. The characters of this group give invariant modules
of rank one. Thus $Z_0(X)\subseteq Z_1(X)\subseteq\cdots$ is a tower
of compact extensions with join $\pro(X)$. In particular, $\pro(X)$
is measure-distal, so $\pro(X)\subseteq D$ by Lemma~\ref{foundation:tower}.

For each $s$, the factor $Z_s(D)$ of $X$ is an inverse limit of
nilsystems of step at most $s$. Hence $Z_s(D)\subseteq Z_s(X)$ by
the maximality property in Section~\ref{sec:joinproof}. Conversely,
$Z_s(X)$ is a factor of $D$ with the same property, whence
$Z_s(X)\subseteq Z_s(D)$. Taking the join over $s$ yields
$\pro(D)=\pro(X)$.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{cor:joining}]
Let $D$ be the maximal distal factor of $\XX$, and put
$h_i=\E(f_i\mid D)$ and $g_i=\E(f_i\mid\pro(X))$.

The extension $X\to D$ of ergodic systems is relatively weakly mixing by
Lemma~\ref{foundation:tower}. For $0\le j\le k$ put
$\mathbf u^{(j)}=(h_0,\dots,h_{j-1},f_j-h_j,f_{j+1},\dots,f_k)$, so that
$\mcs{X,f}-m_{\mathrm X,\mathbf h}=\sum_{j=0}^km_{\mathrm X,\mathbf u^{(j)}}$.
The entry $f_j-h_j$ of $\mathbf u^{(j)}$ has zero conditional
expectation on $D$, and
\[
 \bigl|m_{\mathrm X,\mathbf u^{(j)}}(n)\bigr|
 \le\Bigl\|\E\Bigl(\prod_{i=0}^kT^{in}u^{(j)}_i\Bigm|D\Bigr)\Bigr\|_2 .
\]
Applying Theorem~\ref{thm:relative} to $X\to D$ with $J=\{0,\dots,k\}$
and then the Cauchy--Schwarz inequality with respect to each $p_m$, we obtain
\[
 \mcs{X,f}-m_{\mathrm X,\mathbf h}\in\Js .
\]

Since each $h_i$ is $D$-measurable, we may compute
$m_{\mathrm X,\mathbf h}$ on the ergodic, invertible, measure-distal
system $D$. By Lemma~\ref{lem:pro-of-D}, $\pro(D)=\pro(X)$, and hence
$\E(h_i\mid\pro(X))=g_i$. Applying Theorem~\ref{thm:A} to $D$ gives
\[
 m_{\mathrm X,\mathbf h}-m_{\pro(X),\mathbf g}\in\J\subseteq\Js .
\]
If $g_j=0$ for some $j$, then $m_{\pro(X),\mathbf g}$ vanishes
identically, so $\mcs{X,f}\in\Js$. This is the first assertion, by
Definition~\ref{def:wiener-test}.

Expand the product using $f_i=g_i+(f_i-g_i)$ in each coordinate.
Every term except the product of the $g_i$ has a factor with zero
conditional expectation on $\pro(X)$. By the first assertion and the
triangle inequality, its integral against the sampled joinings tends
to zero. In the limit defining $\lambda$ only the product of the
$g_i$ contributes, giving the claimed integral against $\lambda_{\pro(X)}$.

Conversely, assume the joining identity and suppose that $g_j=0$
for some $j$. Write $a(n)=\mcs{X,f}(n)$. If the first assertion
fails, then along a subsequence of a Wiener test, relabelled as
$(p_m)$, we have $\sum_n p_m(n)|a(n)|\ge\delta$ for some $\delta>0$.
Since $|a(n)|\le |\operatorname{Re}a(n)|+|\operatorname{Im}a(n)|$,
after passing to a further subsequence we can fix
$u\in\{1,-1,\mathrm i,-\mathrm i\}$ such that, with
$A_m=\{n\in\supp p_m:\operatorname{Re}(u a(n))>0\}$,
\[
 \sum_{n\in A_m}p_m(n)\operatorname{Re}(u a(n))\ge\delta/4 .
\]
In particular $p_m(A_m)\ge\delta/(4\|a\|_\infty)$. The probabilities
$q_m=p_m(\,\cdot\,\cap A_m)/p_m(A_m)$ form a Wiener test by
\eqref{eq:W}, since they are dominated by a fixed multiple of $p_m$.
By compactness (Section~\ref{sec:marks}), a subsequence of their
sampled joinings converges to a Wiener joining. The joining identity
and $g_j=0$ force $\sum_n q_m(n)a(n)$ to tend to zero along this
subsequence, contradicting
$\operatorname{Re}(u\sum_n q_m(n)a(n))\ge\delta/4$.
\end{proof}

\subsection{The ergodic case}\label{subsec:ergodic}

Adding the two projection errors in the preceding proof yields
\begin{equation}\label{eq:main-seq}
 \mcs{X,f}-m_{\pro(X),\E(\mathbf f\mid \pro(X))}\in\Js .
\end{equation}
The ergodic case of Theorem~\ref{thm:main} thus reduces to the
decomposition of the projected correlation in \eqref{eq:main-seq}.

\begin{proof}[Proof of Theorem~\ref{thm:main} for ergodic systems]
By Lemma~\ref{lem:nil-structure},
$m_{\pro(X),\E(\mathbf f\mid \pro(X))}=v+g$ with $v\in\Nil_k$ and
$g\in\G_k$, and \eqref{eq:main-seq} gives
$\mcs{X,f}\in v+\G_k+\Js$. For uniqueness, suppose
$v+g+j=v'+g'+j'$ with $v,v'\in\Nil_k$, $g,g'\in\G_k$ and $j,j'\in\Js$.
Elements of $\G_k$ and of $\Js$ satisfy \eqref{eq:uniform-null}, by
unique ergodicity and Lemma~\ref{lem:Js-basic} respectively, and so does
$r=g-g'+j-j'$. Lemma~\ref{lem:sup-norm} applied to $v-v'$ and $r$ gives
$\|v-v'\|_\infty\le\|v-v'+r\|_\infty=0$.
\end{proof}

\begin{lemma}\label{lem:empirical}
Let $(r_n)_{n\in\N}$ be a sequence of integers such that $(r_n\xi)_{n\in\N}$ is
equidistributed modulo one for every irrational $\xi$. Then the uniform
probabilities $p_N$ on $(r_1,\dots,r_N)$, counted with multiplicity, form
a Wiener test.
\end{lemma}

\begin{proof}
For atomless $\sigma$,
\[
 \frac1N\sum_{n\le N}|\widehat\sigma(r_n)|^2
 =\iint\frac1N\sum_{n\le N}e\bigl(r_n(s-t)\bigr)\,d\sigma(s)\,d\overline\sigma(t).
\]
The integrand tends to zero whenever $s-t$ is irrational. The set where
$s-t$ is rational is a countable union of translates of the diagonal, and
is $|\sigma|\otimes|\sigma|$-null. Dominated convergence gives
\eqref{eq:W}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:sparse}]
By Lemma~\ref{lem:empirical} the empirical probabilities of $(r_n)_{n\in\N}$ form
a Wiener test, so the corollary follows from \eqref{eq:main-seq}.
\end{proof}

\subsection{Non-ergodic systems}\label{sec:nonergproof}

For the general case of Theorem~\ref{thm:general}, fix an ergodic
decomposition $\mu=\int\mu_t\,d\tau(t)$. Write $\XX_t=(X,\mu_t,T)$
and let $\E_t$ denote conditional expectation in $L^2(\mu_t)$. We prove that
\begin{equation}\label{nonerg:average}
 \mcs{X,f}-\int m_{\pro(X_t),\E_t(\mathbf f\mid \pro(X_t))}\,d\tau(t)
       \in\Js ,
\end{equation}
and that the integrand belongs to $\Nil_k+\G_k$ for $\tau$-almost
every $t$. The integral in \eqref{nonerg:average} is taken
coordinatewise. To apply Lemma~\ref{lem:Js-basic} we verify the
measurability of each coordinate.

Fix a Borel function $f$ with $|f|\le1$. On a countable generating
algebra take the simple functions $g$ with rational real and imaginary
parts and modulus at most two. This countable family contains zero
and is $L^2(\mu_t)$-dense among functions with the same bound for
every $t$.

The Host--Kra recursion \cite{HK,HKbook} gives measurability of the
seminorms as functions of the ergodic component. On each component
the first seminorm is $|\int g\,d\mu_t|$, and
\[
 \|g\|_{U^{s+1}(X_t)}^{2^{s+1}}
 =\lim_{H\to\infty}\frac1H\sum_{h=1}^H
       \|\overline g\,T^h g\|_{U^s(X_t)}^{2^s}.
\]
Each finite average is measurable in $t$ by induction for every
bounded Borel $g$. On the ball of functions bounded by two, induction
also gives continuity of the seminorms in the $L^2$ norm. Indeed,
the products in the recursion are uniformly bounded and their $L^1$
differences are bounded by a constant times the $L^1$ difference of
the inputs, uniformly in the shift. The closed sublevel sets in this
ball are convex and hence weakly closed in $L^2$.

Fix an enumeration of the family of simple functions. For each $m$
choose the first $g_m=g_m(t)$ whose $L^2(\mu_t)$ distance to $f$ is
within $1/m$ of the infimum over the family subject to
\[
             \max_{1\le s\le m}\|g_m\|_{U^{s+1}(X_t)}<1/m ,
\]
with $g_m$ itself satisfying the constraint. The choice is measurable
by countability and the measurability of the seminorms. The vector
$g_*=f-\E_t(f\mid \pro(X_t))$ belongs to the ball and all its
seminorms vanish. Approximation therefore gives
$\limsup_m\|f-g_m\|_2\le\|f-g_*\|_2$ on each component. Weak
closedness of the sublevel sets implies that every weak cluster point
of $g_m$ is orthogonal to $\pro(X_t)$. Since $g_*$ is the unique
nearest point to $f$ in this orthogonal complement, $g_m$ converges
weakly to $g_*$ and the distances to $f$ converge. The convergence
is therefore strong.

In each coordinate, $f-g_m$ approximates the projected function.
The approximants are measurable and uniformly bounded, so telescoping
gives convergence of the correlations and hence measurability at each
integer. Now \eqref{eq:main-seq} on the components and
Lemma~\ref{lem:Js-basic} yield \eqref{nonerg:average}.

For almost every $t$, the integrand in \eqref{nonerg:average} belongs
to $\Nil_k+\G_k$ by Lemma~\ref{lem:nil-structure}, and its uniform
norm is at most $\prod_i\|f_i\|_\infty$. The projected correlations
therefore form an admissible family for $\mathcal I^{\mathrm{gen}}_k$.
This proves Theorem~\ref{thm:general} without requiring a measurable
choice of the two summands on each component. We use this same family
of projected correlations in the proof of Theorem~\ref{thm:exact}.

\section{The exact representation and the proof of Theorem~\ref{thm:exact}}\label{sec:exactproof}

We first realise the uniform limits in $\Nil_k+\G_k$ on a common
pro-nil model. For the error in \eqref{nonerg:average} we use the
scalar case of Theorem~\ref{wn:thm}, proved in
Section~\ref{sec:wiener-null}. It represents each $j\in\Js$ as an
integral of null one-step pro-nilsequences bounded by $2\|j\|_\infty$.

\subsection{Realising the projected correlation}
Uniform approximation extends the continuous component from a dense
orbit to its closure. For the null component, we prescribe the values
on the orbit and extend by zero elsewhere. The following criterion
characterises when this extension is continuous almost everywhere.
\begin{lemma}\label{ex:orbit}
Let $(M,R)$ be a pro-nil model with invariant probability $\mu$, and
let $y\in M$ have an injective orbit. A bounded sequence $b$ is of the
form $F(R^ny)$ with $F$ a bounded Borel function which vanishes and is
continuous $\mu$-almost everywhere if and only if, for every $t>0$, the
closure of $\{R^ny:|b(n)|\ge t\}$ is $\mu$-null.
\end{lemma}

\begin{proof}
Suppose that $b(n)=F(R^ny)$ and that $z$ is a limit of points
$R^{n_i}y$ with $|b(n_i)|\ge t$. Then either $F$ is discontinuous at
$z$ or $|F(z)|\ge t$. Both exceptional sets are $\mu$-null.

Conversely, set $F(R^ny)=b(n)$ and $F=0$ off the orbit. Then $F$ is Borel.
The measure $\mu$ is atomless, since an atom would have
a finite orbit, contrary to minimality of the infinite system $M$.
Let $S_t$ be the closure of $\{R^ny:|b(n)|\ge t\}$, and let
$N$ be the union of the orbit of $y$ and the sets $S_t$ with rational
$t>0$. Then $N$ is $\mu$-null. At $z\notin N$ we have $F(z)=0$, and for
every rational $t>0$ the complement of $S_t$ is a neighbourhood of $z$
on which $|F|<t$.
\end{proof}

\begin{lemma}\label{ex:realise}
Let $\psi\in\Nil_k$ and $\gamma\in\G_k$. There are a pro-nil model
$(M,R)$ of step at most $k$, a point $y\in M$ with injective orbit, a
continuous $F_1$ on $M$, and a bounded Borel $F_2$ on $M$ which vanishes
and is continuous almost everywhere, such that $\psi(n)=F_1(R^ny)$ and
$\gamma(n)=F_2(R^ny)$. In particular $\Nil_k\subseteq\GenN^{\mathrm{pro}}_k$,
$\G_k\subseteq\G^{\mathrm{pro}}_k$ and
$\Nil_k+\G_k\subseteq\GenN^{\mathrm{pro}}_k$.
\end{lemma}

\begin{proof}
Write $\psi=\lim_mF'_m(R_m^ny_m)$ and $\gamma=\lim_mG_m(S_m^nz_m)$
with uniform convergence, where $F'_m$ is continuous and $G_m$ is
bounded, Riemann integrable and zero almost everywhere on the respective
ergodic nilsystems $(Y_m,R_m)$ and $(Z_m,S_m)$ of step at most $k$.
These systems are minimal and uniquely ergodic \cite{Parry69,LeibPolyPt}.
Let $M$ be the orbit closure
of $y=(0,(y_m)_m,(z_m)_m)$ under the product map $R$ on
$\T\times\prod_mY_m\times\prod_mZ_m$, where $\T$ carries the rotation
by a fixed irrational. By \ref{N:orbit}, the orbit closures in the
finite subproducts are nilsystems of step at most $k$ on which the
translation is uniquely ergodic and hence minimal. Thus $(M,R)$ is a
pro-nil model of step at most $k$. By unique ergodicity its invariant
probability $\mu$ projects to Haar measure on each $Y_m$ and $Z_m$.
The irrational rotation ensures that the orbit of $y$ is injective.

The functions $F'_m\circ\pi_m$ are continuous on $M$ and uniformly
Cauchy on the dense orbit of $y$, hence uniformly convergent on $M$.
Their limit $F_1$ satisfies $F_1(R^ny)=\psi(n)$. To apply
Lemma~\ref{ex:orbit} to $\gamma$, fix $t>0$ and choose $m$ such that
$\sup_n|\gamma(n)-G_m(S_m^nz_m)|<t/2$. Every limit of points
$w_i\in Z_m$ with $|G_m(w_i)|\ge t/2$ is either a discontinuity
point of $G_m$ or a point at which $|G_m|\ge t/2$. Thus the closure
of $\{|G_m|\ge t/2\}$ is Haar-null in $Z_m$. Its preimage in $M$
is a closed $\mu$-null set containing $\{R^ny:|\gamma(n)|\ge t\}$,
as required.
\end{proof}

\subsection{Combining the two integrals}
\begin{proof}[Proof of Theorem~\ref{thm:exact}]
Let $\mu=\int\mu_t\,d\tau(t)$ be the ergodic decomposition and write
$c_t=m_{\pro(X_t),\E_t(\mathbf f\mid\pro(X_t))}$ as in
Section~\ref{sec:nonergproof}. By \eqref{nonerg:average} and the
subsequent argument, $j=\mcs{X,f}-\int c_t\,d\tau(t)$ belongs to $\Js$.
Moreover, $\|c_t\|_\infty\le\prod_i\|f_i\|_\infty$, the map
$t\mapsto c_t(n)$ is measurable for every $n$, and $c_t\in\Nil_k+\G_k$
for almost every $t$. Redefining $c_t$ to be zero on a null set of
parameters, we may assume that $c_t\in\Nil_k+\G_k$ for every $t$.
Theorem~\ref{wn:thm} with $\eta=1/2$ gives
$j(n)=\int_\Omega B_\omega(n\alpha_\omega)\,dP(\omega)$,
where each $n\mapsto B_\omega(n\alpha_\omega)$ lies in
$\G^{\mathrm{pro}}_1$ and $\|B_\omega\|_\infty\le2\|j\|_\infty$.

By Lemma~\ref{ex:realise}, $c_t(n)=F_t(R_t^ny_t)$ on a pro-nil model
$(M_t,R_t)$ of step at most $k$, with $F_t$ bounded, Borel and
continuous almost everywhere. For $(t,\omega)$ let $M_{t,\omega}$ be
the orbit closure of $(y_t,0)$ in $M_t\times K_\omega$ under
$R_t\times(z\mapsto z+\alpha_\omega)$. By \ref{N:orbit}, the finite stages
are minimal orbit closures in products of nilsystems of step at most
$k$. Thus $M_{t,\omega}$ is a pro-nil model of step at most $k$.
By unique ergodicity its invariant probability projects to those of
$M_t$ and $K_\omega$. Hence
\[
 \psi_{t,\omega}(n)=c_t(n)+B_\omega(n\alpha_\omega)
\]
is a generalized pro-nilsequence of step at most $k$ whose symbol is
the sum of the pullbacks of $F_t$ and $B_\omega$. The family
$(\psi_{t,\omega})$ is uniformly bounded and each coordinate is
measurable on $S\times\Omega$. Fubini's theorem therefore gives
\[
 \mcs{X,f}(n)=\int_{S\times\Omega}\psi_{t,\omega}(n)\,
 d(\tau\times P)(t,\omega)\qquad(n\in\Z).
\]
This proves the first assertion.

If $\XX$ is ergodic, the decomposition is trivial and
$c=m_{\pro(X),\E(\mathbf f\mid\pro(X))}$ lies in $\Nil_k+\G_k$ by
Lemma~\ref{lem:nil-structure}. Write $c=\psi+\gamma$ with
$\psi\in\Nil_k$ and $\gamma\in\G_k$. By \eqref{eq:main-seq},
$\mcs{X,f}\in\psi+\G_k+\Js$, so $\psi$ is the component in
Theorem~\ref{cor:structure}. Lemma~\ref{ex:realise} realises $\gamma$
with a null symbol, and the joint models above show that
$\nu_\omega(n)=\gamma(n)+B_\omega(n\alpha_\omega)$ lies in
$\G^{\mathrm{pro}}_k$. Thus $\mcs{X,f}=\psi+\int\nu_\omega\,dP(\omega)$.
\end{proof}

\section{Wiener tests and closed null sets}\label{sec:wiener-null}

We construct the representation of $b\in\Js$ by first considering
a single superlevel set $E$. We seek a random rotation and a random
closed Haar-null set such that, for each fixed $n\in E$, the set
contains the $n$th orbit point with high probability. Allowing the
exceptional event to depend on $n$ permits recovery of the individual
coordinates by integration.

For a finitely supported probability $p$ on $\Z$ and a function $c$ on
$\Z$ write $\E_pc=\sum_np(n)c(n)$. For $E\subseteq\Z$ let
$\mathcal P_{\mathrm f}(E)$ be the set of finitely supported
probabilities on $E$. We say that $E$ \emph{supports a Wiener test} if
there is a Wiener test $(p_m)_{m\in\N}$ with
$p_m\in\mathcal P_{\mathrm f}(E)$ for every $m$. If $b\in\Js$ and
$t>0$, then $\{n:|b(n)|\ge t\}$ supports no Wiener test, since
$\E_p|b|\ge t$ for every probability $p$ on this set.

For $j\ge1$ let $\mathcal Q_j$ be the set of functions
\[
 Q(n)=\Bigl|\sum_{i=1}^rc_i\,e(n\theta_i)\Bigr|^2,\qquad
 1\le r\le j,\quad \sum_{i=1}^r|c_i|^2=1,\quad
 \|\theta_i-\theta_l\|_\T\ge 1/j\ \ (i\ne l),
\]
parametrised by the disjoint union over $r$ of the compact sets of
admissible $(c_1,\dots,c_r,\theta_1,\dots,\theta_r)$. Every evaluation
$Q\mapsto Q(n)$ is continuous on this compact metrizable parameter
space. By Cauchy--Schwarz, $0\le Q\le r\le j$, and the classes
$\mathcal Q_j$ increase with $j$. For nonempty $E\subseteq\Z$ put
\[
 \Delta_j(E)=\inf_{p\in\mathcal P_{\mathrm f}(E)}\
 \max_{Q\in\mathcal Q_j}\E_pQ ,
\]
and put $\Delta_j(\varnothing)=+\infty$. The sequence $\Delta_j(E)$ is
nondecreasing in $j$.

\begin{lemma}\label{wn:spectral}
If $E\subseteq\Z$ supports no Wiener test, then $\Delta_j(E)\to\infty$.
\end{lemma}

\begin{proof}
Suppose that the conclusion fails. By monotonicity there exist
$C<\infty$ and $p_j\in\mathcal P_{\mathrm f}(E)$ such that
$\E_{p_j}Q\le C$ for every $Q\in\mathcal Q_j$ and every $j$.
We shall show that $(p_j)_{j\in\N}$ is a Wiener test, contrary to
the hypothesis. Let $\sigma$ be an atomless finite complex measure
on $\T$ with $|\sigma|(\T)=1$, and write $d\sigma=u\,d|\sigma|$
with $|u|=1$. Fix $r\ge2$ and let $\theta_1,\dots,\theta_r$ be
independent with law $|\sigma|$. Since $|\sigma|$ is atomless,
the sampled points are almost surely distinct. Thus the random
function
\[
 Q_\theta(n)=\frac1r\Bigl|\sum_{i=1}^ru(\theta_i)\,e(n\theta_i)\Bigr|^2
\]
belongs to $\mathcal Q_j$ for all large $j$. Expanding the square gives
$\E_\theta Q_\theta(n)=1+(r-1)|\widehat\sigma(n)|^2$. Since
$Q_\theta\le r$, the reverse Fatou lemma gives
\[
 1+(r-1)\limsup_{j\to\infty}\E_{p_j}|\widehat\sigma|^2
 =\limsup_{j\to\infty}\E_\theta\,\E_{p_j}Q_\theta
 \le\E_\theta\limsup_{j\to\infty}\E_{p_j}Q_\theta\le C .
\]
Letting $r\to\infty$ gives $\E_{p_j}|\widehat\sigma|^2\to0$.
\end{proof}

\begin{lemma}\label{wn:mask}
Let $E\subseteq\Z$ satisfy $\Delta_j(E)\to\infty$, and let
$0<\eta<1$. There are a standard probability space $(\Omega,P)$ and,
for every $\omega\in\Omega$, a compact metrizable abelian group
$K_\omega$, an element $\alpha_\omega$ generating a dense subgroup with
$n\mapsto n\alpha_\omega$ injective, and a closed Haar-null set
$F_\omega\subseteq K_\omega$, such that for every $n\in E$ the event
$\{n\alpha_\omega\in F_\omega\}$ is measurable and has probability at
least $1-\eta$.
\end{lemma}

\begin{proof}
If $E$ is empty, take $F_\omega=\varnothing$. Otherwise fix $A>1$
and choose $j$ such that $\Delta_j(E)>2A$. We first construct a
Borel probability $\nu$ on $\mathcal Q_j$ satisfying
\begin{equation}\label{wn:minimax}
 \int Q(n)\,d\nu(Q)\ge2A\qquad(n\in E).
\end{equation}
Let $E'\subseteq E$ be finite and nonempty, and let
$H\subseteq\R^{E'}$ be the compact convex hull of the vectors
$(Q(n))_{n\in E'}$ for $Q\in\mathcal Q_j$. Suppose that $H$ is
disjoint from the closed convex set
$O=\{x:x_n\ge2A\ (n\in E')\}$. Strict separation gives
$w\in\R^{E'}$ with $\sup_{x\in H}w\cdot x<\inf_{y\in O}w\cdot y$. The
entries of $w$ are nonnegative, since $O$ is unbounded above in each
coordinate, and $w\ne0$. Normalising $w$ to a probability $p$ on $E'$
gives $\max_Q\E_pQ<2A$, contrary to $\Delta_j(E)>2A$. Thus $H$
intersects $O$, so some finitely supported probability on
$\mathcal Q_j$ satisfies \eqref{wn:minimax} for all $n\in E'$.
For each $n$ the Borel probabilities on $\mathcal Q_j$ satisfying
the inequality at $n$ form a
weak${}^*$ closed set, and the Borel probabilities on $\mathcal Q_j$
form a compact space. The finite intersection property gives $\nu$.

Let $Q_1,\dots,Q_L$ be independent with law $\nu$ and put
$H(n)=L^{-1}\sum_{\ell=1}^LQ_\ell(n)$. For $n\in E$ the mean of $H(n)$
is at least $2A$ and its variance is at most $j^2/L$, so by Chebyshev's
inequality
\[
 P\{H(n)<A\}\le\frac{j^2}{LA^2}.
\]
Repeat the construction for $A_s=2^s$, $s\ge1$, choosing $j_s$
and $L_s$ so that the right-hand side is at most $\eta2^{-s}$.
Take the samples for different $s$ to be independent. Let
$(\Omega,P)$ denote the resulting product probability space and
$H_s$ the average at scale $s$.

Fix $\omega$. List the frequencies of all the sampled functions as
$\theta_1(\omega),\theta_2(\omega),\dots$, with one entry for each
frequency of each sampled function. Let
$\alpha_\omega=(\xi,\theta_1(\omega),\theta_2(\omega),\dots)\in\T^{\N}$,
where $\xi$ is a fixed irrational, and let $K_\omega$ be the closure of
$\Z\alpha_\omega$. The irrational first coordinate ensures that
$n\mapsto n\alpha_\omega$ is injective. In each sampled function $Q$,
replace $e(n\theta_i)$ by the coordinate character of $\T^\N$ corresponding to $\theta_i$. Restriction to $K_\omega$ gives a continuous function
$Q^K\ge0$ satisfying $Q^K(n\alpha_\omega)=Q(n)$. Since the frequencies
within each sampled $Q$ are distinct modulo one, the corresponding
characters of $K_\omega$ are distinct and hence orthogonal. Thus $Q^K$ has
Haar integral $\sum_i|c_i|^2=1$. The averages $H_s^K$ of these
functions are continuous and nonnegative, have Haar integral one, and
satisfy $H_s^K(n\alpha_\omega)=H_s(n)$. Put
\[
 F_\omega=\bigcap_{s\ge1}\{z\in K_\omega:H_s^K(z)\ge A_s\}.
\]
It is closed, and by Markov's inequality its Haar measure is at most
$1/A_s$ for every $s$, hence zero. For $n\in E$ the event
$\{n\alpha_\omega\in F_\omega\}$ is the intersection of the events
$\{H_s(n)\ge A_s\}$, so its complement has probability at most
$\sum_s\eta2^{-s}=\eta$.
\end{proof}

The countable intersection is Haar-null because the functions have
Haar integral one and the thresholds tend to infinity.

The next theorem gives a common family of random rotations for a
separable family of sequences. The special case of a single scalar
sequence yields the assertion used in Section~\ref{sec:exactproof}.
\begin{theorem}\label{wn:thm}
Let $V$ be a separable Banach space and let
$\mathcal B\subseteq\ell^\infty(\Z;V)$ be separable for the uniform
norm. Suppose that $\Delta_j(\{n:\|b(n)\|\ge t\})\to\infty$ for every
$b\in\mathcal B$ and $t>0$. By Lemma~\ref{wn:spectral} this holds if
$\|b(\cdot)\|\in\Js$ for every $b\in\mathcal B$. Let $0<\eta<1$. There
are a standard probability space $(\Omega,P)$ and, for every
$\omega\in\Omega$, a compact metrizable abelian group $K_\omega$, an
element $\alpha_\omega$ generating a dense subgroup with
$n\mapsto n\alpha_\omega$ injective, a Haar-null set
$N_\omega\subseteq K_\omega$ which is a countable union of closed sets,
and for every $b\in\mathcal B$ a Borel map
$B_{\omega,b}:K_\omega\to V$, with the following properties.
\begin{enumerate}
\item For every $n\in\Z$ the map $\omega\mapsto B_{\omega,b}(n\alpha_\omega)$
is measurable and
\[
 b(n)=\int_\Omega B_{\omega,b}(n\alpha_\omega)\,dP(\omega).
\]
\item $\|B_{\omega,b}\|_\infty\le\|b\|_\infty/(1-\eta)$, and
$b\mapsto B_{\omega,b}$ extends linearly to the span of $\mathcal B$.
\item $B_{\omega,b}$ vanishes on $K_\omega\setminus N_\omega$ and is
continuous at every point of $K_\omega\setminus N_\omega$.
\end{enumerate}
In particular $\Js\subseteq\Int(\G^{\mathrm{pro}}_1)$.
\end{theorem}

\begin{proof}
Let $\mathcal B_0\subseteq\mathcal B$ be countable and dense, and
enumerate the sets $\{n:\|b(n)\|\ge t\}$ with $b\in\mathcal B_0$ and
rational $t>0$ as $E_1,E_2,\dots$. Apply Lemma~\ref{wn:mask} to $E_l$
with $\eta2^{-l}$ in place of $\eta$, independently for different $l$,
and denote the product probability space by $(\Omega,P)$. For
$\omega\in\Omega$ let $K_\omega$ be the closure of the orbit of
$(\alpha_{\omega,l})_{l\ge1}$ in $\prod_lK_{\omega,l}$, with generator
$\alpha_\omega$. The coordinate projections $K_\omega\to K_{\omega,l}$
are continuous surjective homomorphisms and therefore preserve Haar
probability. Hence the preimages of the sets $F_{\omega,l}$, still
denoted $F_{\omega,l}$, are closed and Haar-null. In particular,
$N_\omega=\bigcup_lF_{\omega,l}$ is Haar-null. Put
\[
 I_\omega(n)=1\{n\alpha_\omega\in F_{\omega,l}\text{ for every }l
 \text{ with }n\in E_l\},\qquad
 \pi(n)=\int_\Omega I_\omega(n)\,dP(\omega)\ge1-\eta .
\]
On the injective orbit define
$B_{\omega,b}(n\alpha_\omega)=I_\omega(n)b(n)/\pi(n)$, and set
$B_{\omega,b}=0$ elsewhere. Since $B_{\omega,b}$ vanishes outside a
countable set, it is Borel. Properties (1) and (2) follow directly
from the definition.

For (3) let $b\in\mathcal B$ and $t>0$. Choose $b'\in\mathcal B_0$
with $\|b-b'\|_\infty<t(1-\eta)/2$ and a rational $t'$ with
$0<t'<t(1-\eta)/2$, and let $E_l=\{n:\|b'(n)\|\ge t'\}$. If
$\|B_{\omega,b}(z)\|\ge t$, then $z=n\alpha_\omega$ with $I_\omega(n)=1$
and $\|b(n)\|\ge t\pi(n)\ge t(1-\eta)$, so $n\in E_l$ and
$z\in F_{\omega,l}$. Thus every superlevel set
$\{\|B_{\omega,b}\|\ge t\}$ with $t>0$ lies in a closed set
$F_{\omega,l}\subseteq N_\omega$. Hence $B_{\omega,b}$ vanishes off
$N_\omega$. At $z\notin N_\omega$ it is continuous, since for each
$t>0$ the complement of the corresponding $F_{\omega,l}$ is a
neighbourhood of $z$ on which $\|B_{\omega,b}\|<t$.

For the last assertion take $V=\C$ and $\mathcal B=\{b\}$. The minimal
rotation of $K_\omega$ by $\alpha_\omega$ is the inverse limit of the
one-step nilsystems on its Lie group quotients. Hence
$n\mapsto B_{\omega,b}(n\alpha_\omega)$ belongs to $\G^{\mathrm{pro}}_1$.
\end{proof}

\subsection{Two further consequences}
The argument also characterises $\Int(\G^{\mathrm{pro}}_1)$.
Theorem~\ref{thm:exact} uses only the preceding inclusion.

\begin{proposition}\label{wn:char}
A bounded sequence $b$ lies in $\Int(\G^{\mathrm{pro}}_1)$ if and only
if $\Delta_j(\{n:|b(n)|\ge t\})\to\infty$ for every $t>0$.
\end{proposition}

\begin{proof}
Sufficiency follows from Theorem~\ref{wn:thm} with $V=\C$ and
$\mathcal B=\{b\}$. A pro-nil model of step one is a minimal rotation
of a compact metrizable abelian group, since continuous equivariant
maps between minimal group rotations are affine. For the converse, suppose $b(n)=\int c_\omega(n)\,dP(\omega)$ with $c_\omega\in\G^{\mathrm{pro}}_1$
uniformly bounded. If $E=\{n:|b(n)|\ge t\}$ satisfies
$\sup_j\Delta_j(E)<\infty$ for some $t>0$, there exist
$C<\infty$ and $p_j\in\mathcal P_{\mathrm f}(E)$ with $\E_{p_j}Q\le C$
for all $Q\in\mathcal Q_j$ and all $j$.

Let $K$ be a compact metrizable abelian group with Haar probability
$m$, let $\alpha\in K$ generate a dense subgroup, let $x\in K$, and let
$\rho$ be a weak${}^*$ limit of the laws $\rho_j$ of $x+n\alpha$ under
$p_j$ along a subsequence. Let $\varphi=\sum_{i=1}^rc_i\chi_i$ with
distinct characters $\chi_i$ and $\sum_i|c_i|^2=1$, and write
$\chi_i(\alpha)=e(\theta_i)$. The $\theta_i$ are distinct modulo one,
so for all large $j$ the function
$n\mapsto|\varphi(x+n\alpha)|^2=|\sum_ic_i\chi_i(x)e(n\theta_i)|^2$
belongs to $\mathcal Q_j$. Hence
$\int|\varphi|^2\,d\rho\le C=C\int|\varphi|^2\,dm$. By homogeneity and
the uniform density of trigonometric polynomials in $C(K)$,
$\int|g|^2\,d\rho\le C\int|g|^2\,dm$ for every continuous $g$, whence
$\rho\le Cm$. Suppose $F$ is bounded, vanishes $m$-almost everywhere and is continuous $m$-almost everywhere. Then $|F|$ vanishes and is continuous
$\rho$-almost everywhere. Weak convergence therefore gives
$\E_{p_j}|F(x+n\alpha)|=\int|F|\,d\rho_j\to0$ along the subsequence.
Every subsequence admits a further subsequence with this property, so
$\E_{p_j}|c|\to0$ for every $c\in\G^{\mathrm{pro}}_1$. Dominated
convergence yields
$\E_{p_j}|b|\le\int\E_{p_j}|c_\omega|\,dP(\omega)\to0$, which
contradicts $\E_{p_j}|b|\ge t$.
\end{proof}

\begin{remark}[A common model for many correlations]\label{ex:uniform}
Theorem~\ref{wn:thm} applies to separable families. Let $X\to Y$ be a relatively weakly mixing extension
of ergodic systems and put $Pf=\E(f\mid Y)$. For distinct integers
$c_0,\dots,c_k$ and bounded $f_0,\dots,f_k$ define
\[
 b_{\mathbf f}(n)=\E\Bigl(\prod_iT^{c_in}f_i\Bigm|Y\Bigr)
 -\prod_iT^{c_in}Pf_i\in L^2(Y).
\]
Expanding $f_i=Pf_i+(f_i-Pf_i)$ leaves only terms with a factor of
zero conditional expectation on $Y$ after subtraction of the projected product. Thus Theorem~\ref{thm:relative} and Cauchy--Schwarz give
$\|b_{\mathbf f}(\cdot)\|_{L^2(Y)}\in\Js$. For inputs bounded by one,
telescoping gives
$\sup_n\|b_{\mathbf f}(n)-b_{\mathbf g}(n)\|_2\le2\sum_i\|f_i-g_i\|_2$.
Thus the family of all $b_{\mathbf f}$ is separable as the finite list
of slopes and the bounded inputs vary. Applying Theorem~\ref{wn:thm}
with $V=L^2(Y)$ and integrating over $Y$ yields common rotations
$(K_\omega,\alpha_\omega)$ and null sets $N_\omega$ such that
\[
 \int\prod_iT^{c_in}f_i\,d\mu-\int\prod_iT^{c_in}Pf_i\,d\mu
 =\int_\Omega\beta_{\omega,\mathbf f}(n\alpha_\omega)\,dP(\omega),
\]
with symbols $\beta_{\omega,\mathbf f}$ that vanish and are continuous
off $N_\omega$.
\end{remark}

\part{The distal case}\label{part:distal}

\section{The distal tower and the proof of Theorem~\ref{thm:A}}\label{sec:proof}
For $k=1$, Theorem~\ref{thm:A} follows from the spectral theorem.
Indeed, $\pro(X)$ contains the Kronecker factor, and the correlation
of the components orthogonal to this factor is the Fourier transform
of an atomless measure. We assume $k\ge2$ throughout the remainder of
this part.

\subsection{Maximality of the pro-nilfactor}
Consider an ergodic compact Lie group extension of its pro-nilfactor
$P=\pro(X)$, equipped with Haar measure on the fibres,
\[
 X=P\times_\sigma H,\qquad T(p,h)=(Up,\sigma(p)h).
\]
The following proposition shows that a failure of \eqref{eq:A} would
yield a nilsystem factor with a nonconstant dependence on the group
coordinate.

\begin{proposition}\label{prop:obstruction}
Suppose $P$ is an inverse limit of split stages $P_l$ as in
Section~\ref{sec:pronil} and \eqref{eq:A} fails on $X$. There are a
nontrivial irreducible unitary representation $\theta:H\to\U(d)$,
a stage $P_l$ and measurable unitary matrices $B(p),C(p_l)$ such that
\[
 \theta(\sigma(p))=B(Up)C(p_l)B(p)^* .
\]
Equip the image of $(p,h)\mapsto(p_l,B(p)^*\theta(h))$ with the
push-forward of the law of $X$. With respect to this measure, the
transformation $(x,v)\mapsto(Ux,C(x)v)$ is measurably isomorphic to a
nilsystem.
\end{proposition}

The preceding cocycle identity makes the
specified map a factor map. By maximality of $P$, the matrix coordinate
of this factor must be measurable with respect to $p$. Its conditional
law given $p$, however, is Haar measure on a translate of the nontrivial
group $\theta(H)$. This contradiction proves \eqref{eq:A}.

To remove the assumption on the stages, take a split cover $Q\to P$
as in \ref{N:split} and form the relatively independent product
$X\times_P Q$. By Lemma~\ref{lem:J}, this product is ergodic with
pro-nilfactor $Q$, and the conditional expectation of a function from
$X$ given $Q$ coincides with its projection onto $P$. Thus the estimate
on the cover implies the corresponding estimate on $X$.

We defer the proof of Proposition~\ref{prop:obstruction} to
Sections~\ref{sec:tensor}--\ref{sec:model}. Assuming the proposition,
we deduce Theorem~\ref{thm:A} by passing first from group extensions
to homogeneous spaces and then by induction along the distal tower.
We carry out both steps for a fixed limiting joining.

\subsection{Testing the closed Wiener ideal at a single ultrafilter}
Identify $\beta\Z$ with the compact space of ultrafilters on $\Z$ \cite{HindmanStrauss}.
For a bounded scalar sequence $b$, write $\lim_{n\to\omega} b(n)$ for
the value at $\omega$ of its unique continuous extension to $\beta\Z$.
The existence and uniqueness of this extension follow from the universal
property of the Stone--\v{C}ech compactification. For every neighbourhood
of the limit, the set of $n$ for which $b(n)$ lies in that neighbourhood
belongs to $\omega$. Define
\[
 \mathcal W=\{\omega\in\beta\Z:\ \lim_{n\to\omega}\widehat\sigma(n)=0
                \text{ for every finite atomless measure }\sigma\}.
\]
Testing against Fourier transforms supported at a single integer shows
that every element of $\mathcal W$ is nonprincipal. We obtain the
following pointwise characterisation of the closed ideal.

\begin{lemma}\label{lem:ultra}
A bounded sequence $b$ belongs to $\J$ if and only if
$\lim_{n\to\omega}b(n)=0$ for every $\omega\in\mathcal W$.
\end{lemma}

\begin{proof}
The forward implication follows by uniform closure. For the converse,
suppose $b\notin\J$
and write $S_\varepsilon(b)=\{n:|b(n)|\ge\varepsilon\}$. The ideal $\J$
is closed under multiplication by bounded sequences and
$b1_{S_\varepsilon(b)}\to b$ uniformly as $\varepsilon\to0$, so
$1_{S_\varepsilon(b)}\notin\J$ for some $\varepsilon>0$. For all
atomless $\sigma_1,\dots,\sigma_d$ it follows that
$\inf_{n\in S_\varepsilon(b)}\sum_l|\widehat\sigma_l(n)|^2=0$, since
otherwise the product of $\sum_l\overline{\widehat\sigma_l}\,\widehat\sigma_l$
with the bounded sequence equal to its reciprocal on $S_\varepsilon(b)$
and zero elsewhere would yield $1_{S_\varepsilon(b)}\in\J$. Hence the
sets $S_\varepsilon(b)\cap
\{n:|\widehat\sigma_l(n)|<\delta,\ l\le d\}$, as the finite families of
atomless $\sigma_l$ and $\delta>0$ vary, are nonempty and indeed infinite.
They have the finite intersection property and therefore belong to an
ultrafilter $\omega\in\mathcal W$ along which $|b|\ge\varepsilon$.
\end{proof}

Recall that $I=\{0,\dots,k\}$ indexes the slots. For an ergodic system
$Y=(Y,\mu_Y,T)$ and $\omega\in\beta\Z$ let $\rho^Y_\omega$ be the joining on
$Y^I$ determined by
\begin{equation}\label{eq:graphlimit}
 \int_{Y^I}\prod_{i\in I}f_i(y_i)\,d\rho^Y_\omega(\mathbf y)
 =\lim_{n\to\omega}\int_Y\prod_{i\in I}f_i(T^{in}y)\,d\mu_Y(y)
\end{equation}
for all bounded measurable $f_i$ on $Y$.

Applying Lemma~\ref{lem:ultra} to the compact Lie group extensions
considered above, we conclude that for every $\omega\in\mathcal W$
the joining $\rho^X_\omega$ is relatively independent over its projection
to $\pro(X)^I$. We fix such an $\omega$ for the remainder of the section,
so that the limiting joinings at the various stages of the tower are
compatible under projection.

\subsection{Compact extensions and their group covers}\label{sec:homogeneous-covers}

We use the characterisation of compact extensions of an ergodic base
$\pro(X)$ by finite-rank modules. By Zimmer's theorem \cite{Zimmer},
compact extensions are factors of compact group extensions (see also
\cite{FurstenbergBook,Glasner}). We give the argument in the form
required here.

In the disintegration over $p\in \pro(X)$, an invariant module of
rank $d$ corresponds to a measurable field of $d$-dimensional subspaces
of the fibre $L^2$ spaces, carried into one another by the transformation.
Its sections are linear combinations of a measurable orthonormal frame
with coefficients from the base. To construct such a frame, project a
countable dense family onto the subspaces and apply Gram--Schmidt
fibrewise. If $v$ is the column of the $d$ frame functions, then
$v(Tx)=\alpha(p)v(x)$ for a measurable unitary matrix $\alpha$.
By ergodicity, $\|v(x)\|^2$ is constant, and integration shows that
this constant is $d$. In particular, the frame functions are bounded.

An extension is compact if the sections of these modules span a dense
subspace of $L^2$. Products and conjugates of bounded frame functions
also belong to such modules, since their fibrewise spans are invariant
and have constant rank by ergodicity. Thus the factor generated by the
modules is itself compact, and the sections with bounded base coefficients
have dense linear span in its $L^2$ space.

Suppose $X/\pro(X)$ is compact. Consider first a factor $X'$ generated
over $\pro(X)$ by finitely many frames. Its pro-nilfactor is $\pro(X)$,
since any pro-nilfactor of $X'$ is also a pro-nilfactor of $X$. The joint
frame variable takes values in a product of spheres whose squared radii
are the respective ranks. This product is a homogeneous space for the
product $K$ of the corresponding unitary groups, and the product of the
frame cocycles takes values in $K$. Lift the frame law to a probability
on $\pro(X)\times K$ by assigning translated Haar probability to each
coset above a frame value. Equivariance implies that this lift is
invariant. By ergodicity of $X'$, almost every ergodic component projects
to the original frame law. The compact-group reduction in
Section~\ref{sec:tensor} therefore gives a factor map from an ergodic
group extension $Y=\pro(X)\times_\sigma H$ onto $X'$ over $\pro(X)$, where $H$ is a
closed subgroup of $K$ and hence a compact Lie group.

Put $W=\pro(Y)$. This factor contains $\pro(X)$ and is preserved by
every right translation in $H$, since these translations commute with
the transformation. Let $\kappa_{p,h}$ denote the conditional law of
the group coordinate given $W$, evaluated at $(p,h)$. For each $a\in H$,
we have $\kappa_{p,ha}=(R_a)_*\kappa_{p,h}$ almost everywhere, where
$R_a$ is right translation. By Fubini's theorem and Haar invariance,
$(R_{h^{-1}})_*\kappa_{p,h}$ depends almost surely only on $p$.
Denote this measure by $\kappa_p$. Two points sampled independently
over $W$ have the
same conditional distribution. Writing the second group coordinate as
$u h$ with $u$ of law $\kappa_p$ gives
$(R_u)_*\kappa_p=\kappa_p$ for $\kappa_p$-almost every $u$. Hence
$\kappa_p$ is Haar on its closed right stabiliser $L_p$. These subgroups
are measurable as supports of the probabilities $\kappa_p$.

Equivariance under the transformation gives
$L_{Up}=\sigma(p)L_p\sigma(p)^{-1}$. Hence $h^{-1}L_ph$ is invariant on
$Y$ and almost surely equal to a fixed subgroup $L$. For almost every
$p$ the equality holds for Haar-almost every $h$, and therefore for all
$h$ by continuity. Thus $L_p=L$ almost surely and $L$ is normal in $H$.
The conditional laws identify $W$ with the factor $(p,Lh)$, since their
conditional expectation operators coincide. A measurable section of
$H\to H/L$ gives the decomposition $h=s(hL)l$ with $l\in L$. In these
coordinates $Y$ is a compact Lie group extension of its pro-nilfactor
$W$ with Haar fibres.

The compact Lie group case gives relative independence of the limiting
joining on $Y$ over $W^I$. Applying Lemma~\ref{lem:J} to the joining of
$X'$ and $W$ on $Y$, we see that the conditional expectation of a function
from $X'$ given $W$ coincides with its conditional expectation given
$\pro(X)$. Thus the limiting joining on $X'$ is relatively independent
over $\pro(X)^I$. By separability, an increasing sequence of finite
families of frames generates $X$. Approximating each slot in $L^1$ by
bounded conditional expectations yields the same conclusion on $X$.

\subsection{The distal tower}
Let $X$ be ergodic and measure-distal, and let $D$ be the maximal
compact extension of $\pro(X)$ in $X$. Since the pro-nilfactor of $D$
is $\pro(X)$, the preceding argument gives relative independence on $D$.
For bounded $f\perp D$ we have
\begin{equation}\label{eq:perp-D}
 \lim_{L\to\infty}\frac1L\sum_{m=1}^L\|\E(\overline f\,T^mf\mid \pro(X))\|_2^2=0 .
\end{equation}
Indeed, the mean on the left converges to the squared norm of
the invariant projection of $f\otimes\overline f$ on $X\times_{\pro(X)} X$.
An invariant kernel $K$ on this relative square defines a field of
Hilbert--Schmidt operators $K_p$ on the conditional $L^2$ spaces,
intertwined by the transformation. For each positive rational $\epsilon$,
the spectral subspaces of $K_p^*K_p$ above $\epsilon$ form a measurable
invariant field of finite rank. By ergodicity of $\pro(X)$, the rank is
almost surely constant. The sections of this field lie in $D$. Since
$f\perp D$, testing against all bounded base multiples of each frame
yields fibrewise orthogonality to these subspaces. Thus $K_pf_p=0$
almost everywhere, whence $K$ is orthogonal to $f\otimes\overline f$.
This proves \eqref{eq:perp-D}.

For the induction step, suppose that $D\subseteq B\subseteq C$, that
$C/B$ is compact and that the limiting joining on $B$ is relatively
independent over $\pro(X)$. Let $\rho$ be its relatively independent
lift to $C^I$. For a product of bounded functions with some $f_i\perp D$,
conditioning first on $B^I$ and applying the induction hypothesis shows
that the squared norm of its invariant projection under $\rho$ equals
\[
 \lim_{L\to\infty}\frac1L\sum_{m=1}^L\int\prod_a\E(\overline{f_a}\,T^mf_a\mid \pro(X))(p_a)\,d\lambda_{\pro(X)} ,
\]
which vanishes by \eqref{eq:perp-D}. Hence every $\rho$-invariant function
is measurable over $D^I$.

Let $\lambda_C$ denote the limiting joining on $C^I$ and $\lambda_B$
its projection. Consider a product $F$ of bounded sections of finite-rank
invariant $B$-modules with one slot centred over $B$. By the preceding
paragraph, the diagonal averages $A_LF$ converge to zero in $L^2(\rho)$.
Write $e_{a,l}$ for the members of a relative orthonormal frame of rank
$d_a$ in slot $a$. Since the transformation acts on each frame by matrices
depending only on the base, we have
\[
 A_LF(\mathbf x)=\sum_{\mathbf l}c_{L,\mathbf l}(\mathbf b)
                       \prod_a e_{a,l_a}(x_a),\qquad
 \int\sum_{\mathbf l}|c_{L,\mathbf l}|^2\,d\lambda_B
      =\|A_LF\|_{L^2(\rho)}^2 .
\]
The norm identity follows from conditional independence under $\rho$.
The expansion also holds $\lambda_C$-almost surely, since the frame
identities hold in each slot separately. By Cauchy--Schwarz and the
identity $\sum_l|e_{a,l}|^2=d_a$ in each slot,
\[
 \left|\int F\,d\lambda_C\right|
 =\left|\int A_LF\,d\lambda_C\right|
 \le \Bigl(\prod_a d_a\Bigr)^{1/2}\|A_LF\|_{L^2(\rho)}
 \longrightarrow0 .
\]
This estimate uses only the common projection $\lambda_B$ and the
one-slot marginals. Adjoining the constants to a finite-rank module
preserves finite rank and allows us to centre its sections by subtracting
their conditional expectations over $B$. Expanding around the $B$-means
and then approximating one slot at a time by bounded sections gives
$\lambda_C=\rho$.

Adjoin $D$ to each stage of a distal tower for $X$. At successor
ordinals the extensions remain compact, since the pulled-back frames
span finite-dimensional invariant spaces over the enlarged base and
their products with the new base functions generate the enlarged
factor. At limit ordinals the assertion follows by bounded $L^1$
approximation using conditional expectations on earlier stages.
Thus $\rho_\omega$ is relatively independent over $\pro(X)^I$ for
every $\omega\in\mathcal W$. Lemma~\ref{lem:ultra} now yields
\eqref{eq:A}, proving Theorem~\ref{thm:A}. \qed

\section{Reduction to tensor equations}\label{sec:tensor}
We begin the proof of Proposition~\ref{prop:obstruction} by expanding
the functions in matrix coefficients. This reduces the study of the
obstruction to a single tensor product of representations of $H$.
The subsequent separation of phases requires averaging over a family
of limiting joinings. We therefore establish a lower bound on each
joining in the family and a Fourier bound for the average.

\subsection{Split stages and niljoinings}\label{sec:pronil}
We recall the properties of nilsystems used below.
The arguments and references for \ref{N:split}, \ref{N:join} and
\ref{N:orbit} are given in Appendix~\ref{sec:nilfacts}.
\begin{enumerate}[label=(N\arabic*),leftmargin=3em,start=2]
\item\label{N:split} \emph{Split presentation.}
Every ergodic pro-nilsystem admits an ergodic extension that is the
inverse limit of a sequence of nilsystems
$P_1\leftarrow P_2\leftarrow\cdots$ under factor maps. Each $P_j$ has
the form $(\Z/q\Z)\times N/\Gamma$ with transformation
$U(r,x)=(r+1,b\,u(x))$, where $q\in\N$, $N$ is a connected, simply
connected nilpotent Lie group, $\Gamma\le N$ is a
uniform lattice, $b\in N$, $u$ is a unipotent automorphism of $N$ with
$u(\Gamma)=\Gamma$, and the semidirect product $N\rtimes_u\Z$, in which
the generator of $\Z$ acts on $N$ by $u$, is nilpotent. We call the
systems $P_j$ the \emph{split stages}. The \emph{horizontal rotation}
of a split stage is its Kronecker factor.
\item\label{N:join} \emph{Niljoinings} \cite[Proposition~4.1]{VJ}.
Ergodic joinings of finitely many nilsystems are nilsystems. Hence
ergodic joinings of pro-nilsystems are pro-nil.
\item\label{N:RL} \emph{Riemann--Lebesgue property}
\cite[Theorem~1.8]{Shalom}. For connected nilmanifolds, this property
goes back to the spectral theory of nilflows and affine maps
\cite{Green61,AGH,Parry69}. See \cite{ARS} for the maximal spectral type.
On an ergodic nilsystem, if either $F$ or $H$ is orthogonal to the
Kronecker factor, then $\int\overline F\,U^mH\to0$ as $|m|\to\infty$.
\end{enumerate}

We return to the extension $X=\pro(X)\times_\sigma H$ in
Proposition~\ref{prop:obstruction}, with $\pro(X)$ presented as an
inverse limit of split stages. We denote a point of the base by $p$.

\subsection{Reduction to a single tensor product}
Suppose \eqref{eq:A} fails on $X$ for some bounded $f_i$, $i\in I$. Write
$\bar f_i=\E(f_i\mid\pro(X))$, viewed as functions on $X$. Since the
$\bar f_i$ are $\pro(X)$-measurable,
$\mcs{X,\bar f}=m_{\pro(X),\E(\mathbf f\mid\pro(X))}$, and telescoping gives
\[
 \mcs{X,f}-m_{\pro(X),\E(\mathbf f\mid\pro(X))}=\sum_{j=0}^k m_{X,\mathbf f^{(j)}},
 \qquad
 \mathbf f^{(j)}=(\bar f_0,\dots,\bar f_{j-1},\,f_j-\bar f_j,\,f_{j+1},\dots,f_k).
\]
Hence $m_{X,\mathbf f^{(j)}}\notin\J$ for some $j$. Replacing $\mathbf f$ by
$\mathbf f^{(j)}$, we may assume that $\E(f_j\mid\pro(X))=0$ and
$\mcs{X,f}\notin\J$.
A \emph{matrix coefficient with a bounded base multiplier} is a function
on $X$ of the form
\[
 g(p,h)=b(p)\ip{\pi(h)v}{w},
\]
where $b\in L^\infty(\pro(X))$, $\pi$ is an irreducible unitary
representation of $H$ on a finite-dimensional Hilbert space $V$ and
$v,w\in V$. If $\pi$ is trivial, then $g$ is $\pro(X)$-measurable.
Otherwise $g$ is orthogonal to $L^2(\pro(X))$ since $\int_H\pi(h)\,dh=0$.
The measure on $X$ is the product of $\mu$ and Haar measure on $H$.
By the Peter--Weyl theorem, the matrix coefficients of irreducible
representations span a uniformly dense subspace of $C(H)$. Hence finite
sums of matrix coefficients with bounded base multipliers form a dense
subspace of $L^1(X)$ consisting of bounded functions.

If $\mathbf f'$ is obtained from $\mathbf f$ by replacing $f_i$ with a
bounded $g$, then, since $T$ preserves the measure,
\[
 \|\mcs{X,f}-m_{X,\mathbf f'}\|_\infty
 \le\|f_i-g\|_{L^1}\prod_{i'\ne i}\|f_{i'}\|_\infty .
\]
In slot $j$ we subtract the fibre mean of the approximant. This removes
the contribution of the trivial representation and at most doubles the
$L^1$ error. We approximate the slots successively, choosing the sum of
the preceding error bounds to be less than the distance of $\mcs{X,f}$
from $\J$. At least one term in the resulting expansion must then lie
outside $\J$. Rescaling the factors of this term, we obtain
\[
 f_i(p,h)=b_i(p)\ip{\pi_i(h)v_i}{w_i},\qquad
 \|b_i\|_\infty,\ \|v_i\|_{V_i},\ \|w_i\|_{V_i}\le1,
\]
where each $\pi_i$, $i\in I$, is an irreducible unitary representation
of $H$ on a finite-dimensional Hilbert space $V_i$, with $v_i,w_i\in V_i$.
The representation $\pi_j$ in the centred slot $j$ is nontrivial.
For $\varepsilon>0$ let
\[
 S_\varepsilon(\mcs{X,f})=\{n\in\Z:|\mcs{X,f}(n)|\ge\varepsilon\}.
\]
Since $\J$ is closed under multiplication by bounded sequences and
$\mcs{X,f}1_{S_\varepsilon(\mcs{X,f})}\to\mcs{X,f}$ uniformly as
$\varepsilon\to0$, there is $\varepsilon>0$ with
\[
 1_{S_\varepsilon(\mcs{X,f})}\notin\J .
\]

\subsection{A distribution of times with a Fourier gap}
We seek a probability distribution on the superlevel set for which the
moduli of the character averages are uniformly bounded away from one
outside a finite set of frequencies. To obtain a single distribution
with this property, we pass to ultrafilter limits.
For $S\subseteq\Z$ let $S^*$ be the set of nonprincipal ultrafilters
$\omega\in\beta\Z$ with $S\in\omega$. Equivalently, $S^*$ is the closure
of $S$ in $\beta\Z$ with the principal ultrafilters removed. For
$\omega\in\beta\Z$ write $e_\omega(t)=\lim_{n\to\omega}e(nt)$. For fixed
$t$ this is continuous in $\omega$, and it is multiplicative in $t$.

\begin{definition}\label{def:gap}
Let $F\subset\T$ be finite and $0\le r<1$. A regular Borel probability
$\nu$ on $\beta\Z$ has a \emph{gap} $(F,r)$ if
\begin{equation}\label{eq:G0}
 \Bigl|\int e_\omega(t)\,d\nu(\omega)\Bigr|\le r\qquad(t\in\T\setminus F).
\end{equation}
\end{definition}

\begin{lemma}[Gap lemma]\label{lem:gap}
If $1_S\notin\J$, there is a regular Borel probability $\nu$ on $\beta\Z$,
supported on $S^*$, with a gap $(F,r)$ for some finite $F\subset\T$ and
some $r<1$.
\end{lemma}

\begin{proof}
Suppose that no such probability exists. For every probability $\xi$
on $S^*$ there are then distinct frequencies $t_j$ with
$|\int e_\omega(t_j)\,d\xi(\omega)|\to1$. Passing to a subsequence,
we may assume that the $t_j$ converge in $\T$ and that the integrals
converge to a point of modulus one. It follows that $e_\omega(t_j)$
converges in $L^2(\xi)$ to this constant. Taking quotients of pairs of
these functions, ordered so that the frequency difference is positive,
we find that for every $u>0$ and $\epsilon>0$ there exists $0<t<u$ with
\[
 \int\bigl(1-\operatorname{Re}e_\omega(t)\bigr)\,d\xi(\omega)<\epsilon .
\]
The corresponding open sets cover the weak-star compact space of
probabilities on $S^*$. Choose a finite subcover and apply the
finite-dimensional minimax theorem \cite{vonNeumann} to the convex hull
of the corresponding vectors of continuous functions. This yields a
finitely supported probability $\tau$ on $(0,u)$ such that
\[
 \sup_{\omega\in S^*}\int\bigl(1-\operatorname{Re}e_\omega(t)\bigr)\,d\tau(t)<\epsilon .
\]
For all $n\in S$ with $|n|$ sufficiently large, the same bound holds
with $e(nt)$ in place of $e_\omega(t)$. Otherwise the exceptional
integers would have a nonprincipal limit point at which the strict
bound fails.

Applying this construction successively with $\epsilon_j=2^{-j-4}$
gives probabilities $\tau_j$ and increasing cutoffs $N_j$ such that
the bound holds for $n\in S$ with $|n|>N_j$. Set $N_0=0$ and choose
$u_1<1/8$. At each step choose $u_{j+1}$ smaller than both $u_j/8$ and
one eighth of the minimum separation of the finite set
$\{0\}\cup\supp\tau_j$, and sufficiently small that
\[
 1-\operatorname{Re}e(nt)<\epsilon_{j+1}\qquad(|n|\le N_j,\ 0<t<u_{j+1}).
\]
Let $\sigma$ be the law modulo one of a sum of independent digits with
distributions $\tfrac34\delta_0+\tfrac14\tau_j$. The sum lies in an
interval of length less than one, and the separation and tail bounds
ensure uniqueness of the digit expansion. Since the largest atom of
each digit has mass $3/4$, the measure $\sigma$ is atomless. Similar
constructions of continuous measures whose Fourier coefficients are
bounded away from zero on a set of integers occur in the study of
rigidity sequences \cite{BdJLR,EisnerGrivaux}. For $n\in S$ there is
at most one index $j$ with $N_{j-1}<|n|\le N_j$. The corresponding
Fourier factor, if present, has modulus at least $1/2$. Every other
factor has real part at least $1-\epsilon_j/4$. Consequently,
\[
 \inf_{n\in S}|\widehat\sigma(n)|\ge\tfrac12\prod_{j\ge1}(1-\epsilon_j/4)>0,
\]
which implies $1_S\in\J$. Indeed, $1_S$ is the product of
$\overline{\widehat\sigma}\,\widehat\sigma$ and the bounded sequence
equal to $|\widehat\sigma|^{-2}$ on $S$ and to $0$ elsewhere.
This contradicts the hypothesis.
\end{proof}

\subsection{Off-diagonal limits and marks}
For a nonprincipal ultrafilter $\omega$, we call the joining
$\rho^Y_\omega$ in \eqref{eq:graphlimit} an \emph{off-diagonal limit}.
It is the limit of the laws $\rho^Y_n$ of $(T^{in}y)_{i\in I}$ along
a sequence with $|n|\to\infty$. Indeed, the space of joinings is
metrizable by Section~\ref{sec:marks}, and $\omega$ contains every
cofinite set.
\begin{definition}\label{def:mark}
For fixed $\omega\in\beta\Z$, a finite or countable list of joinings
$\rho^Y_\omega$, for various ergodic systems $Y$, is called a \emph{mark}.
\end{definition}

Given a probability $\nu$ on $\beta\Z$, we push $\nu$ forward to the
space of marks. Conditional on the mark, we sample the tuple according
to the corresponding joining. All disintegrations thus take place on
standard probability spaces, without requiring conditional probabilities
on $\beta\Z$ itself. We may adjoin further marks before taking the
push-forward.

\subsection{An invariant tensor on the marked law}

For $\mathbf x\in X^I$ we write $\mathbf x=(p_i,h_i)_{i\in I}$ and
$\mathbf p=(p_i)_{i\in I}\in\pro(X)^I$. The
diagonal map $T^\Delta$ acts by
$(p_i,h_i)_{i\in I}\mapsto(Up_i,\sigma(p_i)h_i)_{i\in I}$.

Put $S=S_\varepsilon(\mcs{X,f})$. By Lemma~\ref{lem:gap} there is a
regular Borel probability $\nu$ on $\beta\Z$, supported on $S^*$, with a
gap $(F,r)$. For $\omega\in\beta\Z$ let $\rho^X_\omega$ and
$\rho^{\pro(X)}_\omega$ be the joinings of \eqref{eq:graphlimit} on $X^I$
and $\pro(X)^I$, respectively. We use the pair
\[
 w(\omega)=\bigl(\rho^X_\omega,\rho^{\pro(X)}_\omega\bigr),
\]
as the \emph{mark} of $\omega$ in Definition~\ref{def:mark}. Let $\tau$
be the push-forward of $\nu$ under $\omega\mapsto w(\omega)$.
Define the \emph{marked law} $\lambda$ to be the distribution of a
pair $(w,\mathbf x)$ for which $w$ has law $\tau$ and the conditional
law of $\mathbf x$ given $w$ is the joining $\rho^X$ in the first
entry of $w$. As explained after Definition~\ref{def:mark}, $\lambda$
is defined on a standard probability space. All conditional expectations
below are taken with respect to $\lambda$.

If $\omega\in S^*$ then $S\in\omega$, so $|\mcs{X,f}(n)|\ge\varepsilon$ for
$n$ in a set belonging to $\omega$. By \eqref{eq:graphlimit},
\begin{equation}\label{eq:tensor-lower}
 \Bigl|\int_{X^I}\prod_{i\in I}f_i(x_i)\,d\rho^X_\omega(\mathbf x)\Bigr|
 =\lim_{n\to\omega}|\mcs{X,f}(n)|\ge\varepsilon
 \qquad(\omega\in S^*).
\end{equation}
Since $\nu(S^*)=1$, this holds at $\tau$-almost every mark. Now define the
$\bigotimes_{i\in I}V_i$-valued field
\[
 M(\mathbf p)=\E_\lambda\Bigl(\bigotimes_{i\in I}\pi_i(h_i)v_i\Bigm|w,\mathbf p\Bigr),
\]
where the dependence on the mark $w$ is suppressed. This field has
norm at most one. The joining $\rho^X_\omega$ is $T^\Delta$-invariant.
Since $T^\Delta$ multiplies the fibre coordinates by $\sigma(p_i)$
and sends $\mathbf p$ to $U^\Delta\mathbf p$, we obtain
\begin{equation}\label{eq:tensor}
 M(U^\Delta\mathbf p)=\Bigl(\bigotimes_{i\in I}\pi_i(\sigma(p_i))\Bigr)M(\mathbf p).
\end{equation}
Since $f_i(x_i)=b_i(p_i)\ip{\pi_i(h_i)v_i}{w_i}$, the integral in
\eqref{eq:tensor-lower} equals
\[
 \int_{\pro(X)^I}\prod_{i\in I}b_i(p_i)\,
 \Bigl\langle M(\mathbf p),\bigotimes_{i\in I}w_i\Bigr\rangle
 \,d\rho^{\pro(X)}_\omega(\mathbf p).
\]
Since $|b_i|\le1$, $\|\bigotimes_iw_i\|\le1$ and $\|M\|\le1$,
the conditional probability of $E=\{\|M\|>0\}$ given the mark is at
least $\varepsilon$ for $\tau$-almost every mark. By \eqref{eq:tensor}
and the unitarity of $\bigotimes_i\pi_i(\sigma(p_i))$, this event is
$U^\Delta$-invariant. We first use the gap $(F,r)$ of $\nu$ in
\eqref{eq:T1} of Section~\ref{sec:descent}.

\subsection{Mackey subgroups}
We give a direct proof of the compact-group reduction for the ergodic
lift used here, following an argument similar to
\cite[Theorem~3.5 and Corollary~3.8]{Zimmer} (see also \cite{mackey}).
Consider a skew product $(y,g)\mapsto(Sy,\alpha(y)g)$ on $Y\times L$
over an ergodic system $(Y,\nu_Y,S)$, where $L$ is a compact metrizable
group. Let $\eta$ be an ergodic invariant probability measure on
$Y\times L$ projecting to $\nu_Y$ on $Y$. Write its disintegration as
$\eta=\int_Y\delta_y\times\kappa_y\,d\nu_Y(y)$, where $\kappa_y$ is the
conditional law of $g$ given $y$ under $\eta$.

Write $L_g(y,g')=(y,gg')$ for left translation. Invariance of $\eta$
and uniqueness of disintegration imply that
$\kappa_{Sy}=(L_{\alpha(y)})_*\kappa_y$ for $\nu_Y$-almost every $y$.
Consequently the map $(y,g)\mapsto(L_{g^{-1}})_*\kappa_y$, with values
in the compact metrizable space of probability measures on $L$, is
invariant under the skew product. By ergodicity of $\eta$, it equals
a fixed probability measure $\kappa$ for $\eta$-almost every $(y,g)$.
Using a Borel section \cite{FeldmanGreenleaf} of the compact homogeneous
space of translates of $\kappa$, choose $b(y)$ measurably so that
$\kappa_y=(L_{b(y)})_*\kappa$. Thus for $\nu_Y$-almost every $y$ and
$\kappa_y$-almost every $g$,
$(L_g)_*\kappa=\kappa_y=(L_{b(y)})_*\kappa$, that is,
$(L_{b(y)^{-1}g})_*\kappa=\kappa$. If $g$ has law
$\kappa_y=(L_{b(y)})_*\kappa$ then $u=b(y)^{-1}g$ has law $\kappa$, so
$(L_u)_*\kappa=\kappa$ for $\kappa$-almost every $u$. Thus $\kappa$ is
supported on its closed left stabiliser $J$ and, by invariance, is Haar
measure on $J$. The new coordinate $u=b(y)^{-1}g$ has cocycle
$b(Sy)^{-1}\alpha(y)b(y)\in J$, and the resulting $J$-extension is ergodic.

For a unitary representation $\pi$, an equivariant field satisfying
$D(Sy)=\pi(\alpha(y))D(y)$ determines the invariant function
$\pi(g)^{-1}D(y)$. Hence $D(y)=\pi(b(y))v$ for a $J$-fixed vector $v$,
and conversely. Such an ergodic lift can always be obtained by taking
an ergodic component of the extension with Haar fibres.

We now pass from $X^I$ to the base $\pro(X)^I$ with the diagonal map
$U^\Delta$, and treat the fibre coordinates as a skew product over it.
For a fixed mark $w$, the tuple $\mathbf p$ has law
$\rho^{\pro(X)}_\omega$, which is $U^\Delta$-invariant but need not be
ergodic. Let
\[
 \rho^{\pro(X)}_\omega=\int(\rho^{\pro(X)}_\omega)_\gamma\,d\theta_w(\gamma)
\]
be its ergodic decomposition under $U^\Delta$, where $\theta_w$ is a
probability on a standard parameter space. By ergodicity of $\mu$,
each one-coordinate marginal of $(\rho^{\pro(X)}_\omega)_\gamma$
equals $\mu$ for almost every component. Thus
$(\rho^{\pro(X)}_\omega)_\gamma$ is an ergodic joining of copies of
$\pro(X)$ and hence pro-nil by \ref{N:join}. Over
$(\pro(X)^I,(\rho^{\pro(X)}_\omega)_\gamma,U^\Delta)$, the fibre
coordinates form a skew product with cocycle
$\alpha(\mathbf p)=(\sigma(p_i))_{i\in I}\in H^I$. By \eqref{eq:tensor},
the restriction of $M$ is an equivariant field for
$\bigotimes_i\pi_i\circ\alpha$. By Lemma~\ref{lem:J}, the pullback to
the component of the group extension in each individual slot is ergodic.

Applying the preceding reduction with $L=H^I$, we obtain a measurable
change of coordinates under which the joint cocycle takes values in a
closed subgroup $J\le H^I$. The reduced extension is ergodic, and
invariant fields correspond to vectors fixed by $J$. If a projection
$J_i$ were proper, the coset $J_i b_i(y)^{-1}h_i$ would define a
nonconstant invariant of the single-slot extension with Haar fibres.
Thus every projection is surjective, and on $E$ the subgroup $J$ fixes
a nonzero vector of $\bigotimes_i\pi_i$.

The same argument gives the following irreducibility property.

\begin{lemma}\label{lem:schur}
Let $A=\pi\circ\sigma$ with $\pi$ irreducible. Every measurable bounded
field with $B(Up)=A(p)B(p)A(p)^*$ is a constant scalar matrix. The same
holds after pullback to any ergodic component of a limiting joining as
above, in any slot.
\end{lemma}

\begin{proof}
The field $(p,h)\mapsto\pi(h)^*B(p)\pi(h)$ is invariant on the ergodic
extension and hence constant. Right translations show that this constant
commutes with $\pi(H)$, so Schur's lemma applies. The same conclusion
holds for a finite measurable field, since its norm is invariant and
therefore almost surely constant. On an ergodic component, the extension
pulled back in the given slot is ergodic by Lemma~\ref{lem:J}.
\end{proof}

In the next section we replace the unknown subgroup $J$ by a finite
family of simpler equations without restricting the distribution of
marks to a subset of positive measure.

\section{A fixed representation in every Mackey obstruction}\label{sec:groups}
The Mackey subgroup may vary with the ergodic component. Choosing a
representation separately on each component could force us to restrict
the distribution of marks to obtain a constant choice. Such a restriction
need not preserve the Fourier gap. We therefore fix the target
representation in advance and allow its partners to vary over a finite list.

Let $H$ be a compact Lie group, $I$ a finite ordered set with
$|I|\ge2$, and $\pi_{\ell}:H\to\U(V_{\ell})$ irreducible unitary representations,
at least one nontrivial. Call $J\le H^I$ \emph{admissible} if it is
closed, every coordinate projection is onto $H$, and
$\bigotimes_{\ell\in I}\pi_{\ell}$ has a nonzero $J$-fixed vector. Write
$G_{\ell}=\pi_{\ell}(H)$.

\begin{proposition}\label{prop:fixed-rep}
The following assertions hold.
\begin{enumerate}[label=(\alph*)]
\item\label{alt:nonnil} \textup{(}Matrix case\textup{)} Suppose that
some $G_{\ell}$ is not nilpotent. Then there are a slot $i$,
a nontrivial irreducible representation $\theta_i$ of $H$
factoring through $G_i$, and for each $j\ne i$ a finite list of
nontrivial irreducible representations of $H$ factoring through $G_j$,
with the following property. For every admissible $J$ there are
$j\ne i$, an entry $\theta_j$ of its list, and a unitary
$B:V_{\theta_j}\to V_{\theta_i}$ with
\[
 \theta_i(h_i)B=B\theta_j(h_j)\qquad\bigl((h_\ell)_{\ell\in I}\in J\bigr).
\]
\item\label{alt:nil} \textup{(}Scalar case\textup{)} Suppose that every
$G_{\ell}$ is nilpotent. Then there are a slot $i$,
a nontrivial character $\chi_i$ of $H$ factoring through $G_i$, and a
finite list of tuples $(\chi_{\ell})_{\ell\ne i}$ of characters factoring through
the $G_{\ell}$, such that for every admissible $J$ some tuple on the list
satisfies
\[
 \prod_{\ell\in I}\chi_{\ell}(h_{\ell})=1\qquad\bigl((h_\ell)_{\ell\in I}\in J\bigr).
\]
If some $G_{\ell}$ is nonabelian, the characters may be chosen to have
finite image. If all $G_{\ell}$ are abelian, one may take the original
characters, with a single tuple on the list.
\end{enumerate}
In each case the slot $i$, the representation $\theta_i$ or character
$\chi_i$, and the finite lists depend only on the representations
$(\pi_\ell)_{\ell\in I}$, independently of the admissible subgroup $J$.
\end{proposition}
Write $\bar J$ for the image of $J$ in $\prod_\ell G_\ell$.
Although the hypotheses of the two cases are mutually exclusive, the
resulting relations may hold simultaneously. In the matrix case a
commutator identity yields a common quotient of two slots. The scalar
argument in Section~\ref{sec:fr-characters} uses the last nontrivial
term of the lower central series and the fixed tensor directly.

\subsection{A commutator identity}\label{sec:fr-commutator}
Each projection $\pr_\ell:\bar J\to G_\ell$ is onto. The subgroup
of $\bar J$ supported in slot $\ell$ therefore projects to a
normal subgroup $L$ of $G_\ell$. Its fixed space in $V_\ell$ is
nonzero. Indeed, contracting the fixed tensor in all slots other
than $\ell$ gives an $L$-fixed vector, and some such contraction
is nonzero. This fixed space is $G_\ell$-invariant by normality,
so irreducibility gives $V_\ell^L=V_\ell$. Since $G_\ell$ is a
matrix group, $L$ is trivial.

Fix $i$ and, for $j\ne i$, put
\[
 N_j=\pr_i\bigl(\ker(\pr_j:\bar J\to G_j)\bigr)\trianglelefteq G_i ,
\]
which is a closed normal subgroup by compactness and surjectivity.
Enumerate the remaining slots as $I\setminus\{i\}=\{j_1,\dots,j_r\}$,
where $r=|I|-1$. For left-nested commutators of closed subgroups, we claim
that
\begin{equation}\label{eq:F1}
 [G_i,N_{j_1},\dots,N_{j_r}]=1 .
\end{equation}
Indeed, for $S\subseteq I\setminus\{i\}$ let $M_S$ be the set of $x\in G_i$
such that some $\tilde x\in\bar J$ has $\tilde x_i=x$ and $\tilde x_s=1$
for all $s\in S$. Thus $M_\emptyset=G_i$ and $M_{\{j\}}=N_j$. Each $M_S$ is
a closed normal subgroup of $G_i$. If $x\in M_S$ and $y\in M_T$ have lifts $\tilde x,\tilde y$, then
$[\tilde x,\tilde y]\in\bar J$ has $i$-th coordinate $[x,y]$ and is trivial
in the slots of $S\cup T$, so $[M_S,M_T]\subseteq M_{S\cup T}$. Iterating,
\[
 [G_i,N_{j_1},\dots,N_{j_r}]\subseteq M_{I\setminus\{i\}} .
\]
Every element of $M_{I\setminus\{i\}}$ has a lift in $\bar J$ supported
on the single slot $i$. By the preceding argument, every such lift is
the identity. This proves \eqref{eq:F1}.

\subsection{A proper quotient at a fixed slot}\label{sec:fr-quotient}
Fix a slot $i$ for which $G=G_i$ is not nilpotent. We construct a
proper closed normal subgroup $C\trianglelefteq G$, independent of
$\bar J$, such that for each admissible $J$ there is some $N_j$ contained
in $C$. The quotient $Q=G/C$ will be either finite or a compact Lie
group with nonzero semisimple Lie algebra. Since $H$ is a compact Lie
group, so is $G$.

Let $\mathfrak g=\Lie(G)$. By compactness of $G$, the Lie algebra
$\mathfrak g$ is reductive and admits a decomposition
$\mathfrak g=\mathfrak a\oplus\mathfrak s_1\oplus\dots\oplus\mathfrak s_m$,
where $\mathfrak a$ is the centre and $\mathfrak s_1,\dots,\mathfrak s_m$
are precisely the simple ideals of $\mathfrak g$
\cite[Chapters~I and~IV]{Knapp}. For every $g\in G$, the automorphism
$\Ad(g)$ of $\mathfrak g$ permutes the $\mathfrak s_k$. If $g\in G^0$,
it preserves each $\mathfrak s_k$.

\emph{Case 1. $m\ge1$, that is, $\mathfrak g$ is not abelian.}
Fix a simple ideal $\mathfrak s=\mathfrak s_k$ and let
\[
 \mathfrak r=\sum_{g\in G}\Ad(g)\mathfrak s ,
\]
the sum of the simple ideals in the $G$-orbit of $\mathfrak s$. This
sum is finite since $G^0$ acts trivially on the set of simple ideals
and $G/G^0$ is finite. Let $R\le G$ be the connected semisimple normal
subgroup corresponding to $\mathfrak r$. It is closed as the image of
the compact simply connected group with Lie algebra $\mathfrak r$. Let
$C$ be the kernel of the adjoint action of $G$ on $\mathfrak r$. If
$N\trianglelefteq G$ is closed and acts nontrivially on $\mathfrak r$,
then $[R,N]=R$. Indeed, the Lie algebra of $[R,N]$ contains
$(\Ad(n)-I)\mathfrak r$ for
$n\in N$, by differentiation. It is a nonzero $G$-invariant ideal of
$\mathfrak r$, hence equal to $\mathfrak r$ by the choice of orbit. If
no $N_j$ lay in $C$, the left side of \eqref{eq:F1} would contain $R$, a
contradiction. The Lie algebra of $Q$ is isomorphic to $\mathfrak r$.

\emph{Case 2. $G^0$ is a noncentral torus.} Choose a nontrivial
irreducible real subrepresentation $W$ of the action of $G/G^0$ on
$\Lie(G^0)$, and let $C$ be the kernel of this action on $W$. Then $Q$
is finite and nontrivial. If $N\trianglelefteq G$ is not contained in
$C$, then the span of $(\Ad(n)-I)W$, $n\in N$, is $W$ by
irreducibility. Hence for every closed normal subgroup $D$ whose Lie
algebra contains $W$, differentiation gives $W\subseteq\Lie([D,N])$.
Iterating this argument from $D=G$ contradicts \eqref{eq:F1} unless
$N_j\subseteq C$ for some $j$.

\emph{Case 3. $G^0$ is central.} Then $F=G/G^0$ is a finite nonnilpotent
group, since a central extension of a nilpotent group is
nilpotent. Choose a noncentral chief factor $R/S$ of $F$, where $S<R$ are
normal, $R/S$ is a minimal nontrivial normal subgroup of $F/S$, and
$[F,R]\not\subseteq S$. It exists because a chief series all of whose
factors are central would be a central series. Let $C$ be the preimage
of the centraliser of $R/S$. If $N\trianglelefteq G$ is not contained in
$C$, its image $\bar N$ in $F$ satisfies $[R,\bar N]S=R$ by minimality,
and iteration modulo $S$ again contradicts \eqref{eq:F1} unless some
$N_j$ is contained in $C$. Thus $Q$ is again finite and nontrivial.

\subsection{Pair representations}\label{sec:fr-pair}

Let $q:G_i\to Q$ be the quotient map. For the index $j$ obtained above,
the map $q\circ\pr_i$ on $\bar J$ factors through $\pr_j$ since
$N_j\subseteq C$. Hence there is a surjection $q_j:G_j\to Q$ with
\[
 q(g_i)=q_j(g_j)\qquad\bigl((g_{\ell})_{\ell}\in\bar J\bigr),
\]
and compactness implies continuity. If $Q$ is finite, fix a nontrivial
irreducible representation $\theta$ of $Q$. All possible $q_j$ factor
through the finite quotient $G_j/G_j^0$. If $Q$ has nonzero semisimple
Lie algebra,
let $\theta$ be a nontrivial irreducible constituent of the complexified
adjoint representation of $Q$. The differential of each $q_j$ is
surjective and intertwines the adjoint actions, so $\theta\circ q_j$ is
an irreducible constituent of the complexified adjoint representation of
$G_j$, by complete reducibility. Only finitely many classes occur.

Put $\theta_i=\theta\circ q\circ\pi_i$. For each list, choose
representatives of the preceding equivalence classes and pull them
back by $\pi_j$. Passing to the chosen equivalent representation yields
the required unitary intertwiner. This proves
Proposition~\ref{prop:fixed-rep}\ref{alt:nonnil}.

\subsection{Characters from nilpotent images}\label{sec:fr-characters}

If all $G_\ell$ are abelian, each $\pi_\ell$ is one-dimensional by Schur's
lemma. Thus $\pi_\ell=\chi_\ell$ is a character, and the existence of
a nonzero $J$-fixed vector is equivalent to
$\prod_{\ell\in I}\chi_\ell(h_\ell)=1$ on $J$. This proves \ref{alt:nil}
with the single tuple $(\pi_\ell)_{\ell\in I}$, where $i$ is any slot
with $\pi_i$ nontrivial.

Otherwise, let $d\ge2$ be the maximal nilpotency class of the $G_{\ell}$.
Each identity component is a torus since its compact nilpotent Lie algebra
is abelian. The finite component group acts on this torus by unipotent
automorphisms of finite order, hence trivially. Thus each identity
component is central. In a group of class at most $d$, expansion modulo
the $(d+1)$st term of the lower central series shows that the simple
commutator of length $d$ takes central values and is multiplicative in
each variable. Its values are scalar matrices by irreducibility. Since
$d\ge2$, multiplying any input by a central element leaves the
commutator unchanged. It therefore factors through the finite component
group in each variable.

Choose a slot $i$ of class $d$ and fix $u_2,\dots,u_d\in G_i$ such that
$g\mapsto[g,u_2,\dots,u_d]$ is nontrivial. This is possible since such
commutators generate the last nontrivial term. Composing with $\pi_i$ and
identifying the central scalar with its phase defines $\chi_i$. Given
admissible $J$, lift each $u_m$ to a tuple $\mathbf u_m\in\bar J$ by
surjectivity of the projections, and in slot $\ell$ define $\chi_{\ell}(h)$ as
the scalar of $[\pi_{\ell}(h),u_{2,\ell},\dots,u_{d,\ell}]$. The
factorisation through the component groups leaves only finitely many
possible tuples. For $(h_{\ell})_{\ell}\in J$, the tuple of scalar
matrices lies in $\bar J$ and fixes the nonzero tensor. Hence the
product of the scalars is one. \qed

\subsection{Colours on the marked law}\label{sec:colours}
The preceding proposition gives a relation for each admissible
subgroup. We now realise the finite list of relations as measurable
equations on the marked law of Section~\ref{sec:tensor}. An individual
equation may fail to occur at a given mark. We require a lower bound
on the conditional mass of the union of the corresponding events.

In the scalar case we consider a finite family of pairs consisting of
a distinguished slot and a character. For abelian images, any nontrivial
slot of the original tuple may be distinguished. For nilpotent images
of class $d\ge2$, we include every nontrivial character obtained by
the preceding construction in any slot. Every nontrivial partner then
belongs to the same finite family and may be distinguished before the
Mackey subgroup is chosen. In the matrix case the construction yields
one distinguished slot and representation with finitely many partners.

For each distinguished choice, the alternatives cover the event $E$
up to null sets. To obtain a measurable selection, use diagonal time
averages to project a countable fibrewise dense family of bounded fields
onto the invariant fields of each relevant unitary cocycle. By the mean
ergodic theorem, these projections disintegrate into the corresponding
projections on the ergodic components. On each component admitting a
nonzero invariant field, select the first nonzero projection. In the
scalar case, divide by its constant modulus. In the matrix case, both
squared moduli are scalar on the component by Lemma~\ref{lem:schur},
so a nonzero field is a scalar multiple of a unitary. Selecting the
first available alternative on each component yields, for each
distinguished choice, disjoint invariant events with union $E$ and
a normalised field on each event. We call the alternatives
\emph{colours}. They may depend on the mark. We discard colours
occurring only on a null set.

\section{Simultaneous descent of the cocycles}\label{sec:descent}
We construct the change of frame in Proposition~\ref{prop:obstruction}
that makes the cocycle depend on a single finite stage. For each fixed
time, conditional expectation gives an approximation on a sufficiently
large stage. To obtain a stage independent of time, we compare two
points over the same stage and consider the first time at which their
transports separate.

Write the pro-nilfactor $(\pro(X),U,\mu)$ of $X$ as the inverse limit
of the finite-dimensional split stages $\pro(X)_q$, with $\sigma$-fields
$\mathcal F_q$, projections $p\mapsto p_q$ and conditional expectations
$E_q$. Let $\nu$ be a probability on $\beta\Z$ supported on $S^*$ with
\begin{equation}\label{eq:T1}
 \Bigl|\int e_\omega(\xi)\,d\nu(\omega)\Bigr|\le\theta<1\qquad(\xi\in\T\setminus D),
\end{equation}
where $D$ is finite. We use the mark $w$ containing
$\rho^{\pro(X)}_\omega$ and $\rho^X_\omega$. We also write $w$ for
the base joining, so that
\[
 d\lambda(w,\mathbf p)=d\tau(w)\,dw(\mathbf p),\qquad
 \tau=(\omega\mapsto w(\omega))_*\nu .
\]

\subsection{The family of equations}
Let $A^\theta_i=\theta\circ\sigma$ denote the cocycle generators
arising from Proposition~\ref{prop:fixed-rep}. A \emph{type} consists
of a slot and its representation. The trivial type has generator one.
By Lemma~\ref{lem:schur}, the only invariant endomorphism fields for
each generator are constant scalars.

\emph{Scalar case.} There is a finite family of distinguished types.
For each target we have finitely many alternative lists of scalar types,
which we call colours. In every colour the target occupies the same
slot and has the same generator. By Section~\ref{sec:colours}, each
nontrivial type in these lists has its own family of colours. For each
target the colour events $E_c$ are disjoint, invariant and satisfy
\begin{equation}\label{eq:T2}
 \sum_cw(E_c(w))\ge b>0\qquad\text{for $\tau$-almost every }w ,
\end{equation}
and on each $E_c$ there is a unit phase satisfying
\[
 M_c(w,U^\Delta\mathbf p)=\prod_{i\in I}A^c_i(p_i)\,M_c(w,\mathbf p).
\]
\emph{Matrix case.} There is a distinguished slot $a$ with generator
$A_a$ and a finite family of partners $j_c\ne a$ with generators
$A^c_{j_c}$ of the same dimension. The corresponding events are
disjoint, invariant and satisfy \eqref{eq:T2}. On these events there
are unitary fields satisfying
\[
 M_c(w,U^\Delta\mathbf p)=A_a(p_a)M_c(w,\mathbf p)A^c_{j_c}(p_{j_c})^* .
\]
Colours of total mass zero are discarded, and fields are extended by zero
off their events.

\begin{proposition}\label{prop:descent}
There is a common finite stage $\pro(X)_q$ such that each participating
type admits a measurable unitary change of frame $B$ and a generator $C$
on this stage satisfying
\begin{equation}\label{eq:T3}
 A(p)=B(Up)\,C(p_q)\,B(p)^* .
\end{equation}
Moreover, after passing to a possibly larger common stage, the
transformed equations hold and we retain both a positive lower bound
on the conditional mass of each union of colours and a Fourier gap,
with a small loss in the constants.
\end{proposition}

\subsection{A common gap for all auxiliary systems}
\begin{lemma}\label{lem:gap-ops}
Let $\nu$ have a gap $(F,r)$.
\begin{enumerate}
\item Let $(K,\alpha)$ be a rotation of a compact abelian group and, for
$\omega\in\beta\Z$, let $\delta_\omega=\lim_{n\to\omega}n\alpha\in K$. Then
$\rho^K_\omega$ is the law of $(z+i\delta_\omega)_{i\in I}$ when $z$ has
Haar law, and for every character $\chi$ of $K$ with $\chi(\alpha)=e(t)$,
$t\notin F$,
\[
 \Bigl|\int\chi(\delta_\omega)\,d\nu(\omega)\Bigr|\le r .
\]
\item If $A\subseteq\beta\Z$ is measurable with $\nu(A)\ge1-\eta$ and
$\eta<(1-r)/2$, then $\nu(\,\cdot\mid A)$ has a gap
$\bigl(F,(r+\eta)/(1-\eta)\bigr)$.
\item If $d\nu'=h\,d\nu$ is a probability with $h\ge c>0$, then $\nu'$
has a gap $\bigl(F,1-c(1-r)\bigr)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) For bounded continuous $f_i$ on $K$, uniform continuity gives
$\int\prod_if_i(z+in\alpha)\,dz\to\int\prod_if_i(z+i\delta_\omega)\,dz$
along $\omega$. The assertion for bounded measurable $f_i$ follows by
approximation in $L^1$. Moreover,
$\chi(\delta_\omega)=\lim_{n\to\omega}\chi(\alpha)^n
=\lim_{n\to\omega}e(nt)=e_\omega(t)$, so the required bound follows
from the gap condition.

(2) Dividing the estimate $\bigl|\int_Ae_\omega(t)\,d\nu\bigr|\le r+\eta$
by $\nu(A)\ge1-\eta$ gives the stated bound, which is $<1$ since
$\eta<(1-r)/2$.

(3) Since $\nu'-c\nu$ is a positive measure of mass $1-c$, we have
$\bigl|\int e_\omega(t)\,d\nu'\bigr|\le cr+(1-c)$.
\end{proof}

Conditioning on an event of small mass need not preserve a gap.

Let $Q$ be an ergodic pro-nilsystem with a factor map to $\pro(X)$.
Push $\nu$ forward by the map with values $(w,\rho^Q_\omega)$ and
sample the tuple according to the second joining. The resulting marked
law projects to $\lambda$ on the base $\pro(X)^I$. On any Kronecker
rotation of $Q$ or of a finite stage, the increment character of
frequency $\xi$ takes the value $e_\omega(\xi)$ on the corresponding
off-diagonal limit. Indeed, at time $n$ its value is $e(n\xi)$, the
quotient of the eigenfunctions in slots one and zero. Thus the unconditioned increment law satisfies
\eqref{eq:T1} with the same constants for every auxiliary system,
independently of its eigenvalue group, by Lemma~\ref{lem:gap-ops}(1).
This suffices for \eqref{eq:V3}.

Under the normalised restriction to the union $E$ of the colours of
one target, characters are integrated against the weight
$u/\int u\,d\nu$, where $u(\omega)=w(E(w))\in[b,1]$. Subtracting the
constant weight $b$ gives the bound $1-b(1-\theta)<1$ off $D$, as in
Lemma~\ref{lem:gap-ops}(3). The argument requires no separate estimate
for an individual colour.

\subsection{Comparing two copies}
Let $\gamma_q=\mu\times_{\pro(X)_q}\mu$ be the relatively independent square
with ergodic decomposition $\int\gamma_{q,t}\,d\tau_q(t)$. Almost every
component has marginals $\mu$, lies on $\{p_q=p'_q\}$, and is pro-nil by
\ref{N:join}. For such a component $Q=(\pro(X)^2,\gamma_{q,t},U\times U)$ let
$\Lambda$ denote the marked law constructed above. We also apply this
construction to the entire square $\gamma_q$ by taking off-diagonal
limits directly on the square. In particular, this construction requires
no interchange of ergodic decomposition and ultrafilter limits. Both
tuple laws project to $\lambda$ since each sampled law depends only on
the marginal $\mu$. Moreover, the two tuples agree on the joint
$\pro(X)_q$ coordinates. If $\mathcal B_q$ denotes the $\sigma$-field
generated by the mark and these joint $\pro(X)_q$ coordinates, then
\begin{equation}\label{eq:T4}
 \|M_c(w,\mathbf p)-M_c(w,\mathbf p')\|_{L^2(\Lambda)}
 \le2\|M_c-\E_\lambda(M_c\mid\mathcal B_q)\|_2=o_q(1).
\end{equation}
Since the bound depends only on $\lambda$, it is uniform in the
component and holds simultaneously for the finite list. By invariance,
it also holds after applying $U^{-m}$ to both tuples for any $m$.
Moreover, under each one-slot law considered here,
$\|A(p')-A(p)\|_2\le2\|A-E_qA\|_2=o_q(1)$. Write
\[
 A_m(p)=A(U^{-1}p)\cdots A(U^{-m}p),\qquad A_0=I,
\]
for the transport ending at $p$. We first prove that, for all
participating types,
\begin{equation}\label{eq:T5}
 \sup_{m\ge0}\|A_m-E_qA_m\|_2=o_q(1).
\end{equation}

The proof uses two estimates. In the scalar case we must isolate the
target phase in a product of phases whose partners may vary. For this
we use Lemma~\ref{lem:isolation}, proved in Sections~\ref{sec:isolation}
and~\ref{sec:vertical}. In the matrix case we take inner products to
obtain a linear comparison and apply Lemma~\ref{lem:linear} of
Section~\ref{sec:linear}. Both estimates will also be used to lift
translations in Section~\ref{sec:lifting}.

\subsection{Scalar cocycles}
On an ergodic component $Q$, set $G_m(p,p')=A_m(p')\overline{A_m(p)}$
for each scalar type. For a fixed target, comparison of the iterated
equations at the initial and terminal points of the two tuples, together
with \eqref{eq:T4}, yields
\[
 \sup_m\sum_c\int_{E_c}\Bigl|\prod_{i\in I}G^c_{i,m}(p_i,p'_i)-1\Bigr|^2d\Lambda=o_q(1),
\]
where the events refer to the first tuple. Indeed, let $L,L'$ denote
the two products of the $m$-step cocycles and $M,M'$ the two terminal
fields. Denoting the initial fields by a subscript $-$, we have
$M=L M_-$ and $M'=L'M'_-$. These identities hold also outside the
respective events by extension by zero. On the event corresponding to
the first tuple,
$|L'-L|\le |M'-M|+|M'_--M_-|$ since $|M_-|=1$.
The successive differences of $G_m$ in $m$ have norm at most
$\|A(p')-A(p)\|_2$, and the invariance errors are bounded by twice
this quantity.

For the distinguished type it follows that
\begin{equation}\label{eq:T6}
 \sup_t\sup_m\inf_{|z|=1}\|G_m-z\|_{L^2(\gamma_{q,t})}=o_q(1),
\end{equation}
where the supremum ranges over the preceding full-measure set of
components. If the estimate failed, we could choose components violating
it and, on each, the first time at which the distance reaches a fixed
positive level below the threshold of Lemma~\ref{lem:isolation}. The
distances are initially zero and the increments tend uniformly to zero.
At these first crossings the distances would therefore converge to the
chosen level, contradicting Lemma~\ref{lem:isolation} applied to the
union of colours with the common gap. For abelian images with a single
tuple, we take the first crossing of the maximum over the slots. In
the case of several colours, all phases take values in the roots of
unity of a fixed order, so the lemma applies to the entire list.
Repeating the argument for each distinguished type proves \eqref{eq:T6}
for all scalar types.

The invariant projection of $G_m$ on the full square is its component
mean, so by \eqref{eq:T6} it is within $o_q(1)$ of $G_m$, uniformly in
$m$. Conditional expectation onto the first coordinate sends invariants
to constants, by ergodicity of $\pro(X)$, and sends $G_m$ to
$H_m(p)=(E_qA_m)(p)\overline{A_m(p)}$, by relative independence. The mean
and the squared norm of $H_m$ both equal $c_m=\|E_qA_m\|_2^2$. Hence
$c_m-c_m^2=o_q(1)$ uniformly in $m$.

\subsection{Matrix cocycles with varying partners}
Consider the marked law $\Lambda$ of the entire square. For bounded $f$
on $\pro(X)$ we have
\begin{equation}\label{eq:T7}
 \E_\Lambda\bigl(f(p'_i)\bigm| w,\mathbf p\bigr)=(E_qf)(p_i),
\end{equation}
since at each time $n$ the first tuple is determined by $p_i$ and
$(p_i,p'_i)$ has law $\gamma_q$. To obtain the identity, test against
products of the first coordinates, pass to the off-diagonal limit at
each $\omega$, multiply by bounded functions of the mark and use
density.

For each type put $D_m(p,p')=A_m(p')A_m(p)^*$ and
$H_m(p)=(E_qA_m)(p)A_m(p)^*$. The iterated equation of colour $c$ and
\eqref{eq:T4} at both end points give
$\|D_{a,m}M_c-M_cD^c_{j_c,m}\|_{L^2(\Lambda)}=o_q(1)$ uniformly in $m$.
Projecting by \eqref{eq:T7} yields
\begin{equation}\label{eq:T8}
 \sum_c\int_{E_c}\|H_{a,m}(p_a)-M_cH^c_{j_c,m}(p_{j_c})M_c^*\|^2\,d\lambda=o_q(1).
\end{equation}
These fields have operator norm at most one. For each type let
\[
 (\mathcal VH)(p)=A(U^{-1}p)H(U^{-1}p)A(U^{-1}p)^* .
\]
Expanding the transport at the initial point gives
$\|D_{m+1}-D_m\|_2\le\|A(p')-A(p)\|_2$ on $\gamma_q$, while expansion
at the terminal point gives
\[
 D_{m+1}(p,p')=A(U^{-1}p')D_m(U^{-1}p,U^{-1}p')A(U^{-1}p)^* .
\]
Replacing the first factor by $A(U^{-1}p)$ introduces an error bounded
by the same quantity. Projection onto the first coordinate $p$ now
gives $\sup_m\|\mathcal VH_m-H_m\|_2=o_q(1)$.

For arbitrary sequences $q_u\to\infty$ and $m_u$, let $H_{i,u}$ be
the corresponding fields. Their pointwise normalised inner products
$g_i=\ip{H_{i,u}}{H_{i,v}}$ are asymptotically $U$-invariant as
$u,v\to\infty$. By \eqref{eq:T8} the target inner product and the
partner inner products agree up to $o(1)$ in mean square on the colour
events, so Lemma~\ref{lem:linear} gives $\|g_a-\int g_a\|_2\to0$,
also when $u=v$. Hence the sequence of target fields is precompact in
$L^2(\mu)$. Indeed, if there were an infinite separated subsequence,
a finite union bound on the squared pointwise distances would yield
arbitrarily many uniformly separated matrices in a fixed ball at a
single point. Every limit is $\mathcal V$-invariant and hence scalar.
Thus the distance of the target fields to the constant scalar matrices
tends to zero uniformly in $m$. By \eqref{eq:T8}, the same holds for
each partner on each colour of positive mass, since its one-slot
marginal is $\mu$. The normalised trace gives the projection of $H_m$
onto the scalars as $c_mI$ with $c_m=\|E_qA_m\|_2^2$. Unitarity gives
$\|H_m\|_2^2=c_m$. Hence $c_m-c_m^2=o_q(1)$ also in the matrix case.

\subsection{Removing the scalar ambiguity and changing frames}
In both cases $c_0=1$ and $0\le c_m\le1$. Put
$d_m=\|A_m-E_qA_m\|_2=\sqrt{1-c_m}$. Since $A_{m+1}(p)=A_m(p)A(U^{-m-1}p)$,
comparison with $(E_qA_m)(p)(E_qA)(U^{-m-1}p)$ gives
\[
 d_{m+1}\le d_m+\|A-E_qA\|_2 .
\]
The estimate $c_m(1-c_m)=o_q(1)$ confines $d_m$ to shrinking
neighbourhoods of zero and one. Since $d_0=0$ and the upper bound on
the increments tends to zero, $d_m$ remains in the neighbourhood of
zero for all $m$ once $q$ is sufficiently large. This proves \eqref{eq:T5}.

To prove \eqref{eq:T3}, fix a type $A$ of dimension $d$. On the space
of matrix kernels on the relative square, consider the unitary operator
\[
 (\mathcal L K)(p,p')=A(U^{-1}p)K(U^{-1}p,U^{-1}p')A(U^{-1}p')^* .
\]
Its $m$th iterate applied to the identity kernel is $A_m(p)A_m(p')^*$,
at squared distance $2(1-c_m)$ from the identity. By \eqref{eq:T5}
and the mean ergodic theorem, the projection $K$ of the identity onto
the fixed space differs from the identity kernel by $o_q(1)$ in norm.
Since $d$ is fixed, this also holds in the unnormalised norm.

Disintegrate $\mu=\int\mu_z\,d\mu_q(z)$ over $\pro(X)_q$. Kernels on
the square act on $\mathcal H_z=L^2(\mu_z,\C^d)$, and the identity
kernel induces the rank-$d$ projection $P_z^0$ onto constant fields.
The iterates are positive self-adjoint projections on the fibres.
Convergence in integrated squared norm yields a subsequence of the
Ces\`aro averages converging in Hilbert--Schmidt norm on almost every
fibre. Thus the $K_z$ are positive self-adjoint compact operators. By
the fixed point equation, the transport $(\mathcal A_zf)(Up)=A(p)f(p)$
from $\mathcal H_z$ to $\mathcal H_{Uz}$ intertwines these operators.
For sufficiently large $q$, we have $\|K_z-P_z^0\|_{\rm op}<1/4$
on a set of positive measure. On this set the spectral projection of
$K_z$ on $(1/2,\infty)$ has rank $d$. By equivariance and ergodicity,
the rank is $d$ almost everywhere. Projecting a countable dense family
of fields and applying Gram--Schmidt gives a measurable orthonormal
frame for these subspaces. Let $B(p)$ be the
matrix with these frame vectors as columns. The action on frames gives a
measurable unitary $C$ with $A(p)B(p)=B(Up)C(p_q)$. The field $BB^*$ is
equivariant under conjugation by $A$. Its ordinary trace is invariant,
hence constant, and equals $d$ by fibrewise orthonormality. The field
is therefore bounded and Lemma~\ref{lem:schur} gives $BB^*=I_d$, so $B$ is
unitary. The choices can be made on a common stage for the finitely many
types. This proves \eqref{eq:T3}.

\subsection{Retaining the equations on a finite stage}
For each scalar field $M_c$, multiply by the conjugate of the product
of the frame changes in its slots. For each matrix field, apply the
transformation $M_c\mapsto B_a(p_a)^*M_cB^c_{j_c}(p_{j_c})$. The
resulting fields $\widetilde M_c$ satisfy the equations with generators
$C$ and are unitary on $E_c$. For $l\ge q$, the projections
$N_{c,l}=\E_\lambda(\widetilde M_c\mid\mathcal B_l)$ satisfy the same
equations, since $\mathcal B_l$ is invariant, contains the mark and
makes the new cocycles measurable. These projections converge to
$\widetilde M_c$ in $L^2$.

For each target, consider the invariant events on which the least
singular value of $N_{c,l}$ exceeds $1/2$. Make these events disjoint
by selecting the first qualifying colour, and on each resulting event
take the polar unitary (or phase) of $N_{c,l}$. Equivariance of the
polar decomposition ensures that the resulting fields satisfy the
equations. The indicators of the new events converge in measure to
the original indicators. The set of marks for which the union of the
events for some target has mass below $b/2$ therefore has probability
$\epsilon_l\to0$. Restrict $\nu$ to the complement and normalise.
For sufficiently large $l$, every original colour of positive mass
retains positive mass. The Fourier bound off $D$ is at most
$(\theta+\epsilon_l)/(1-\epsilon_l)<1$ by Lemma~\ref{lem:gap-ops}(2).
The law on
$\pro(X)_l$ given $w$ remains the projection of the off-diagonal
limit $w$.

The scalarity of invariant endomorphisms on each component is preserved
under descent. Indeed, the projections of the ergodic components are
ergodic and give the ergodic decomposition at the finite stage.
A nonscalar invariant field on a projected component would pull back,
after conjugation by the frame $B$, to a nonscalar invariant field on
the original component. This completes the proof of
Proposition~\ref{prop:descent}. \qed

\section{Simultaneous lifting through a finite nilsystem}\label{sec:lifting}
An extension defined by a measurable cocycle over a nilsystem need
not itself be a nilsystem. To construct the nilsystem factor in
Proposition~\ref{prop:obstruction}, we lift the translations of the
base to the extension and control their commutators with the time
map. The induction requires a simultaneous comparison of all the
participating cocycles.

In this section $P$ is the common finite stage of
Proposition~\ref{prop:descent}, written as
\[
 P=(\Z/q\Z)\times N/\Gamma,\qquad U(r,x)=(r+1,b\,u(x)),
\]
with Haar probability $\mu$. Here $N$ is a connected, simply connected
nilpotent Lie group, $\Gamma$ is a uniform lattice, and $u$ is a
unipotent automorphism preserving $\Gamma$ with nilpotent affine
suspension. Assume that $U$ is ergodic. Put
$\varphi(g)=b\,u(g)\,b^{-1}$, so that $Ug=\varphi(g)U$ for the action of
$N$ on $P$. We use the descending filtration by connected subgroups
with $W_1=N$ and Lie algebras given by
\[
 \mathfrak w_{j+1}=[\mathfrak n,\mathfrak w_j]+(du-I)\mathfrak w_j,
 \qquad W_{s+1}=\{1\}.
\]
Then $[N,W_j]\subseteq W_{j+1}$ and $\varphi(g)g^{-1}\in W_{j+1}$ for
$g\in W_j$.

Let $d\lambda=d\tau(w)\,d\rho_w(\mathbf p)$ be the marked law on $P^I$,
satisfying the hypotheses of Lemmas~\ref{lem:isolation}
and~\ref{lem:linear} with a common Fourier gap. Decompose the marked law
into ergodic components $\lambda_t$, including the mark in the parameter
$t$. On each component the increment is constant and each slot has law
$\mu$. For almost every $t$ let $H_t\le N^I$ be the identity component
of the stabiliser of
$\lambda_t$. It is normalised by $\varphi^\Delta$, and its projection
modulo $W_2^I$ contains the diagonal. Indeed, by \ref{N:join} the
component carries Haar measure on a compact homogeneous orbit whose
horizontal projection in each occupied cyclic class is a translate
of the diagonal horizontal torus. The tangent-space assertion follows
from Remark~\ref{split:stabiliser}.

The Lie algebras of the $H_t$ form a measurable field of subspaces.
To test membership of $X$, it suffices to test invariance under
$\exp(rX)$, $r\in\Q$, against a countable dense family of continuous
functions. These tests give a function of $(t,X)$, measurable in $t$
and continuous in $X$, whose zero set for each $t$ is the corresponding
Lie algebra.

\subsection{Families of equations}
We use a finite family of cocycle generators $A:P\to\U(d)$, each attached
to a slot. A slot may carry several generators, and we assign the
trivial cocycle to each missing slot. All occurrences of a given
generator share the same frames, lift groups and local sections. We
assume that every bounded field satisfying $B(Up)=A(p)B(p)A(p)^*$ is a
constant scalar. In the matrix case we impose the same condition after
pullback to almost every component on which the equation is used. Each
equation holds on an invariant event of positive measure consisting of
a union of components. We consider two types of families.

\begin{itemize}
\item \emph{Scalar equations.} All cocycles are scalar. Each nontrivial
cocycle in its slot has a finite list of equations in which it is
distinguished. An equation uses one cocycle per slot and
$\rho((a_i))=\prod_ia_i$. For each distinguished cocycle the union of
the events in its list has conditional probability at least $e>0$ at
almost every mark.
\item \emph{Matrix equations.} A distinguished cocycle in slot $a$ has
finitely many partners of the same dimension in slots $b\ne a$. The
action is given by $\rho((a_i))M=a_aMa_b^*$. The union of the events
has conditional
probability at least $e>0$, and every partner occurs on an event of
positive total probability.
\end{itemize}

The colours of Section~\ref{sec:colours} have this form. In the abelian
case we distinguish each nontrivial slot in turn. In the nonabelian
case we may distinguish any character obtained by fixing the last
$d-1$ inputs of a commutator of maximal class, since those inputs lift
in every admissible subgroup. To make the events in each list disjoint,
we assign each component to the first equation that holds on it.

For each equation let $M$ be a measurable field, unimodular or unitary,
with
\begin{equation}\label{eq:L1}
 M(U^\Delta\mathbf p)=\rho\bigl((A_i(p_i))_i\bigr)M(\mathbf p)
\end{equation}
on its event. We use Lemma~\ref{lem:isolation} on each distinguished list
and Lemma~\ref{lem:linear} on the matrix list. The scalar target may be
an invariant phase varying with the equation and the component, by the
reduction at the start of Section~\ref{sec:isolation}.

\begin{proposition}\label{prop:lifts}
For each participating cocycle $A_i$ there are connected Lie groups
\[
 L_{i,1}\supseteq\cdots\supseteq L_{i,s+1}=\T I_{d_i},
\]
each $L_{i,j}$ a central extension of $W_j$ by the constant scalar
circle, such that with $\widetilde U_i(p,v)=(Up,A_i(p)v)$,
\begin{equation}\label{eq:L2}
 [\widetilde U_i,L_{i,j}]\subseteq L_{i,j+1},\qquad
 [L_{i,1},L_{i,j}]\subseteq L_{i,j+1}\qquad(1\le j\le s).
\end{equation}
In particular $L_{i,1}\rtimes_{\Ad\widetilde U_i}\Z$ is a nilpotent Lie
group.
\end{proposition}

\subsection{Groups of lifts}
For each cocycle consider the Polish group of pairs $(g,B)$ with
$g\in N$ and $B\in L^0(P,\U(d_i))$, where the latter space carries the
topology of convergence in measure. The action is
$(p,v)\mapsto(gp,B(p)v)$, and the group law is
$(g,B)(h,C)=(gh,\,p\mapsto B(hp)C(p))$. Retaining the coordinate $g$
allows for a nontrivial kernel of the base action. By strong continuity
of translations, conjugation by $\widetilde U_i$ is a continuous
automorphism lifting $\varphi$. Write $\pi$ for the projection to $N$.

For a missing slot, whose generator is $1$, take at level $j$ the
lifts $(g,z)$ with $g\in W_j$ and $z$ a constant scalar, choosing
$z=1$ for the sections. The filtration identities imply \eqref{eq:L2}
for these lifts. Their contributions to \eqref{eq:L3} below are
constant, and their contributions to the orbit estimates are trivial.

We construct the groups by descending induction from $s+1$. At each
level already constructed we impose, in addition to \eqref{eq:L2}, a
compatibility condition for each equation. Define
\[
 \mathcal H_{t,j}=\Bigl\{((h_i,B_i))_i\in\prod_iL_{i,j}:(h_i)_i\in H_t\Bigr\}.
\]
For almost every $t$ in the event of the equation, every member of
$\mathcal H_{t,j}$ satisfies
\begin{equation}\label{eq:L3}
 M(\mathbf h\mathbf p)=c\,\rho\bigl((B_i(p_i))_i\bigr)M(\mathbf p)\qquad\text{in }L^2(\lambda_t)
\end{equation}
for a constant $c\in\T$ depending on the member and on $t$. At level
$j=s+1$ this follows directly from the scalar action.

We also require that the image of $\Lie(H_t)\cap\mathfrak w_j^I$
modulo $\mathfrak w_{j+1}^I$ contain the diagonal copy of
$\mathfrak w_j/\mathfrak w_{j+1}$ at every level. We established this
above for $j=1$. Bracketing a diagonal lift in degree one with a
diagonal lift in degree $j$ gives lifts of the bracket terms in degree
$j+1$. Here
$[\mathfrak w_2,\mathfrak w_j]\subseteq\mathfrak w_{j+2}$, from the lower
central series of $\mathfrak n\rtimes_{\log du}\R$, where $\log du$ is a
derivation because the automorphism identities for $(du)^r$ are
polynomial in $r$. The images of $\log du$ and $du-I$ on each stable
subspace agree, and applying $d\varphi^\Delta-I$ to the degree-$j$ lift
gives the remaining terms, since $d\varphi-I$ and $du-I$ differ in this
degree by a bracket with $\log b$.

\subsection{Correcting a diagonal displacement}
Suppose that the groups have been constructed at all levels from $j+1$
to $s+1$. Fix $g\in W_j$ near the identity and put
$a_0=g\varphi(g)^{-1}\in W_{j+1}$. For each cocycle use a local section
to choose $l_i=(a_0,C_i)\in L_{i,j+1}$ tending to the identity as
$g\to1$. Then $gU=a_0Ug$. Define
\begin{equation}\label{eq:L4}
 A'_{i,g}(p)=C_i(Ugp)\,A_i(gp),
\end{equation}
the matrix of $l_i\widetilde U_i$ at $gp$. It tends to $A_i$ in
$L^2(\mu)$. These choices do not depend on the equation, the mark or the
component.

Fix an equation and normalise the law on its event. For almost every
$t$ choose $\mathbf h_t\in H_t\cap W_j^I$ such that
$h_{t,i}=\gamma_{t,i}g$ with $\gamma_{t,i}\in W_{j+1}$ and
$\mathbf h_t\to1$ for each $t$. The minimal-norm linear lift of the
diagonal class of $\log g$ gives such a choice measurably in $t$.
Using a measurable extension of a local continuous section, choose
$R_{t,i}=(\gamma_{t,i},B_{t,i})\in L_{i,j+1}$ tending to the identity
and put
\[
 Y_{t,i}=R_{t,i}\,l_i\widetilde U_i\,R_{t,i}^{-1}\widetilde U_i^{-1}.
\]
By normalisation, $Y_{t,i}$ belongs to $L_{i,j+1}$ and projects to
$h_{t,i}\varphi(h_{t,i})^{-1}$. Thus $\mathbf Y_t\in\mathcal H_{t,j+1}$
and \eqref{eq:L3} holds for $\mathbf Y_t$ with a constant $c_t$
measurable in $t$. On the component $t$ define
\[
 M_g(\mathbf p)=\rho\bigl((B_{t,i}(gp_i))_i\bigr)^{-1}M(\mathbf h_t\mathbf p).
\]
Since $\mathbf h_t$ preserves $\lambda_t$ and translations act strongly
continuously, bounded convergence gives $M_g\to M$ in $L^2(\lambda)$
without a uniform bound on the lifts in $t$. Combining \eqref{eq:L1}
and \eqref{eq:L3} for $\mathbf Y_t$ with the identity
$R_{t,i}l_i\widetilde U_i=Y_{t,i}\widetilde U_iR_{t,i}$ at $gp_i$ gives
\begin{equation}\label{eq:L5}
 M_g(U^\Delta\mathbf p)=c_t\,\rho\bigl((A'_{i,g}(p_i))_i\bigr)M_g(\mathbf p).
\end{equation}

\subsection{A unitary orbit estimate}
On square-integrable matrix fields in each slot define the unitary
\[
 (V_{i,g}F)(Up)=A'_{i,g}(p)F(p)A_i(p)^*,\qquad D_{i,m,g}=V_{i,g}^mI .
\]
Consecutive fields differ by at most $\|A'_{i,g}-A_i\|_2=o(1)$, uniformly
in $m$, and the fields are asymptotically invariant under $V_{i,1}$.
Iteration of \eqref{eq:L1} and \eqref{eq:L5} gives
\begin{equation}\label{eq:L6}
 \sup_{m\ge0}\bigl\|\rho\bigl((D_{i,m,g}(p_i))_i\bigr)M(\mathbf p)-c_t^{-m}M(\mathbf p)\bigr\|_{L^2(\lambda)}
 \le2\|M_g-M\|_2 .
\end{equation}

\begin{lemma}\label{lem:L7}
With the maximum over all participating cocycles, including partners,
\begin{equation}\label{eq:L7}
 \max_i\sup_{m\ge0}\dist_{L^2(\mu)}\bigl(D_{i,m,g},\T I\bigr)\to0\qquad(g\to1).
\end{equation}
\end{lemma}

\begin{proof}
Suppose that the conclusion fails. Along a sequence $g_n\to1$ let
$m_n$ be the first time at which the maximum over the cocycles reaches
or exceeds a sufficiently small fixed positive $\epsilon$. By the bound on
consecutive differences, the maximum at this time tends to $\epsilon$.
In the scalar case choose $\epsilon$ below all the isolation thresholds.
The fields are asymptotically invariant, and on every event of each
distinguished list \eqref{eq:L6} gives a product relation with invariant
target. By Lemma~\ref{lem:isolation} the distances of all the fields to
the unit constants tend to zero, a contradiction.

In the matrix case write $D_{i,n}=D_{i,m_n,g_n}$. On each event,
\eqref{eq:L6} reads
\[
 D_{a,n}(p_a)=c_t^{-m_n}M(\mathbf p)D_{b,n}(p_b)M(\mathbf p)^*+o_{L^2}(1).
\]
Write $\tr_d=d^{-1}\tr$ for the normalised trace. The means
$z_{i,n}=\int\tr_d D_{i,n}\,d\mu$ are independent of $t$ and have
modulus at least $1-\epsilon-o(1)$. Taking traces and conditional means
over the components gives
$\|z_{a,n}-c_t^{-m_n}z_{b,n}\|_{L^2(t)}=o(1)$ on this event.
Thus $c_t^{-m_n}$ is within $o(1)$ in $L^2$ of the phase of
$z_{a,n}/z_{b,n}$. Absorb this constant into $D_{b,n}$ separately
for each occurrence of a partner. For $n,r\to\infty$ the functions
$f_i=\tr_d(D_{i,n}D_{i,r}^*)$ are
asymptotically invariant, and $f_a(p_a)-f_b(p_b)\to0$ on the event of
each partner. Applying Lemma~\ref{lem:linear} to the full list of
partners with the original marked law gives $\|f_a-\int f_a\|_2\to0$.
As in Section~\ref{sec:descent}, the distinguished fields are then
precompact. Every limit is a $V_{a,1}$-invariant unitary field and
hence a constant scalar. The conjugation relation implies that each
partner also approaches the scalars on its event, whose marginal is
$\mu$. This contradicts the choice of $m_n$.
\end{proof}

By \eqref{eq:L7} all moments $\ip{V_{i,g}^mI}{I}$ have modulus $1-o(1)$
uniformly in $m$. The Ces\`aro mean of their squared moduli is the sum
of the squares of the atomic masses of the spectral measure of $I$.
Consequently this measure has an atom of mass $1-o(1)$. Projecting $I$
onto the corresponding eigenspace gives an eigenfield $F$ within $o(1)$
of $I$. The identity $V_{i,g}F=zF$ implies that $F^*F$ is invariant
under the conjugation cocycle of $A_i$. Its trace is constant
by ergodicity, so $F^*F$ is bounded. Hence $F^*F$ is a positive multiple of
the identity. Normalisation yields a unitary field $B$ satisfying
\[
 B(Up)A_i(p)=z^{-1}C_i(Ugp)A_i(gp)B(p).
\]
Thus $x=(g,B)$ satisfies $[x,\widetilde U_i]=z^{-1}l_i\in L_{i,j+1}$.

\subsection{The Lie group structure of the lifts}
Fix a cocycle, suppress its index in the lift groups, write
$T=\widetilde U_i$ and put
\[
 C_j=\{x:\pi(x)\in W_j,\ [T,x]\in L_{j+1}\}.
\]
The set $C_j$ is closed. By the orbit estimate its projection contains
a neighbourhood of the identity. Our induction hypothesis also
asserts that at each previously constructed level $\kappa\le s$ the
identity component of $C_\kappa\cap\pi^{-1}(W_{\kappa+1})$ is
$L_{\kappa+1}$.

For $x\in C_j$ we prove that $[x,L_\kappa]\subseteq L_{\kappa+1}$ and
that $x$ normalises $L_\kappa$ by descending induction on
$\kappa\ge j+1$, starting with the central circle. Suppose that $x$
normalises $L_{\kappa+1}$. For $h\in L_\kappa$
put $u=TxT^{-1}x^{-1}\in L_{j+1}$ and $v=ThT^{-1}h^{-1}\in L_{\kappa+1}$.
Modulo $L_{\kappa+1}$,
\[
 T[x,h]T^{-1}=[ux,vh]=u[x,h]u^{-1},
\]
since $u$ commutes with $h$ modulo $L_{\kappa+1}$ by the induction
hypothesis. As $u^{-1}T=xTx^{-1}$, the element $x^{-1}[x,h]x$ commutes
with $T$ modulo $L_{\kappa+1}$ and projects into $W_{\kappa+1}$.
It therefore belongs to $C_\kappa\cap\pi^{-1}(W_{\kappa+1})$. By
connectedness of $L_\kappa$ and continuity in $h$, it belongs to
$L_{\kappa+1}$. Hence $[x,h]\in L_{\kappa+1}$ and
$xL_\kappa x^{-1}=L_\kappa$. In particular, every $x\in C_j$ normalises
$L_{j+1}$. The commutator identities now imply that $C_j$ is a subgroup
normalised by $T$, with projection equal to the connected group $W_j$.

The kernel of $C_j\to W_j$ consists of unitary eigenfields of $V_{i,1}$,
since $L_{j+1}$ has scalar kernel. Two eigenfields for the same
eigenvalue differ by a constant scalar by the conjugation hypothesis
applied to their quotient. Eigenfields corresponding to distinct
eigenvalues are orthogonal. Thus the kernel modulo the scalar circle is
discrete. The projection is open by the open mapping theorem for
Polish groups \cite{Kechris}. In $C_j/(\T I)$ choose an open
identity neighbourhood $O$ such that $O^{-1}O$ meets the discrete kernel
only at the identity. The translates of $O$ by the kernel give disjoint
sheets above the image of $O$, so $C_j/(\T I)\to W_j$ is a covering
homomorphism. Since $W_j$ is
simply connected, the identity sheet maps homeomorphically onto $W_j$.
The quotient map by the scalar circle admits local continuous sections.
Near the identity one may require the normalised trace of the mean of
the field to be positive. Hence $C_j$ is locally Euclidean and therefore
a Lie group by the Gleason--Montgomery--Zippin theorem \cite{Gleason,MZ}.
Since the fibres are connected, the identity component $L_j$ is the
preimage of the identity sheet and is a central extension of $W_j$ by
the circle. The connected group $L_{j+1}$ lies in $L_j$ and is the full
preimage of $W_{j+1}$ there. This proves the identity-component property
and the inclusion $[L_j,L_j]\subseteq L_{j+1}$. Together with the
normalisation argument, this establishes \eqref{eq:L2} at level $j$.

\subsection{The tensor identity at the new level}
Fix an equation. For almost every $t$ on its event the group
$\mathcal H_{t,j}$ is connected. Indeed, $H_t\cap W_j^I$ is connected
by exponential coordinates, and the lift has connected kernel and
local sections. For $x=((h_i,B_i))_i\in\mathcal H_{t,j}$ put
\[
 M_x(\mathbf p)=\rho\bigl((B_i(p_i))_i\bigr)^{-1}M(\mathbf h\mathbf p).
\]
The commutators $([x_i,\widetilde U_i])_i$ lie in $\mathcal H_{t,j+1}$, so
\eqref{eq:L3} at level $j+1$ and \eqref{eq:L1} give
\[
 M_x(U^\Delta\mathbf p)=c(x)\,\rho\bigl((A_i(p_i))_i\bigr)M_x(\mathbf p).
\]
Thus all the $M_x$ are unit eigenvectors of the same unitary operator
$F\mapsto\rho((A_i(p_i))_i)^{-1}F(U^\Delta\mathbf p)$ on $L^2(\lambda_t)$.
Since the map $x\mapsto M_x$ is norm continuous and distinct eigenspaces
are orthogonal, connectedness implies that all the $M_x$ lie in the
eigenspace of $M$, with eigenvalue one. In the scalar case $M_x/M$ is constant by
ergodicity. In the matrix case $M_xM^*$ is an invariant conjugation field
in the pullback of slot $a$ to $(P^I,\lambda_t)$, hence a constant
scalar. This proves \eqref{eq:L3} at level $j$ for all equations and
completes the proof of Proposition~\ref{prop:lifts}. \qed

\begin{remark}\label{rem:componentwise}
In our application the scalar-commutant hypothesis holds on almost
every relevant component. For an ergodic compact group extension with
pro-nilfactor $P$, the pullback of the extension to the pro-nil system
$(P^I,\lambda_t)$ over the selected slot is ergodic by Lemma~\ref{lem:J}.
Conjugating the field by the inverse fibre representation and applying
Schur's lemma gives the assertion. The last paragraph of
Section~\ref{sec:descent} shows that the hypothesis persists after descent.
\end{remark}

\section{From a group of lifts to a nilsystem}\label{sec:model}

We now construct a continuous model for the skew product from the
measurable action of the group of lifts. Let $A$ be a cocycle obtained
by descent to the finite stage $B$, let $L$ be its connected group of
lifts of $N$, and let $\widetilde U$ denote the time map of the skew
product $(x,v)\mapsto(Ux,A(x)v)$ on $B\times\U(d)$. Throughout this
section the action on the matrix fibre is by left multiplication.
\begin{proposition}\label{prop:model}
Every ergodic realisation of the skew product over $B$ with cocycle $A$
and the given base marginal is measurably isomorphic to a nilsystem.
\end{proposition}

\begin{proof}
Put
\[
 G=L\rtimes_{\Ad\widetilde U}\Z ,
\]
a nilpotent Lie group by \eqref{eq:L2}. Its action on $B$ is transitive,
since $N$ acts transitively on each component and the time map permutes
the components cyclically. Write $B=G/H$ with $H$ a point stabiliser.
The stabilisers in $N$ and the time coordinate are discrete, so the
identity component of $H$ is the central scalar circle $S$ of $L$.

The fibre maps give a continuous homomorphism into the group of
measurable skew transformations. Choose a jointly Borel representative
$C(g,x)$ of the fibre map for each fixed $g$. For instance, one may take
the almost everywhere limit of approximations from a countable dense
family with errors at most $2^{-j}$ in $L^1$. Then for every pair
$g,h$ the cocycle identity holds for almost every $x$.

Put $b(g,r)=C(g,rH)$. The identity $b(gk,r)=b(g,kr)\,b(k,r)$ holds for
almost every triple. By Fubini's theorem we may choose $r_0$ such
that, on setting $F(r)=b(rr_0^{-1},r_0)$, we have
$b(g,r)=F(gr)F(r)^{-1}$ for almost every pair. The set of $g$ for
which this identity holds for almost every $r$ is a conull subgroup
and hence equals $G$. For $h\in H$, the class of $F(r)^{-1}F(rh)$ is
invariant under all left translations and therefore equals a constant
$\phi(h)$ almost everywhere. This defines a measurable, hence
continuous, homomorphism $\phi:H\to\U(d)$.

Take a Borel section $s:B\to G$. Fubini gives $F(s(x)h)=D(x)\phi(h)$ for
almost every $(x,h)$, so for every $g$ and almost every $x$
\[
 C(g,x)=D(gx)\,\phi\bigl(s(gx)^{-1}gs(x)\bigr)\,D(x)^{-1}.
\]
Change the fibre coordinate by $D(x)^{-1}$ and put
$K_0=\overline{\phi(H)}$, a compact nilpotent Lie group. The coset $K_0v$
is invariant, and the restriction to this coset has the model
\[
 (G\times K_0)/\Delta_\phi H,\qquad\Delta_\phi H=\{(h,\phi(h)):h\in H\},
\]
where $[s(x),w]$ corresponds to $(x,w^{-1}v)$ and the time generator
acts by left translation. Since $S$ is central in $G$, $\phi(S)$
commutes with $\overline{\phi(H)}$. Thus $\Delta_\phi S$ is central.
The graph $\Delta_\phi H$ is closed and has identity component
$\Delta_\phi S$. The quotient space is compact, being a bundle over
$G/H$ with compact fibre $K_0$. Quotienting both the ambient group and
the graph by $\Delta_\phi S$ therefore yields a nilpotent Lie group and
a discrete cocompact subgroup. For every ergodic invariant probability
with the prescribed base marginal, the coset is almost surely fixed.
By \ref{N:orbit} the corresponding probability in this model is Haar
measure on an orbit subnilmanifold. The coordinate changes are valid
modulo null sets since the time equation holds for Haar-almost every
base point.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:obstruction}]
Let $X=\pro(X)\times_\sigma H$ be as in Section~\ref{sec:tensor} and suppose
that \eqref{eq:A} fails. Sections~\ref{sec:tensor} and~\ref{sec:groups}
yield a nontrivial distinguished representation $\theta$ and the colour
equations. Proposition~\ref{prop:descent} gives a change of frame $B$
satisfying \eqref{eq:T3} on a finite stage $\pro(X)_l$.
By \eqref{eq:T3} the map $(p,h)\mapsto(p_l,B(p)^*\theta(h))$
intertwines the time maps. Its image law is therefore ergodic with
the required base marginal. Proposition~\ref{prop:lifts} supplies the
group of lifts, since Remark~\ref{rem:componentwise} verifies the
componentwise hypothesis. Proposition~\ref{prop:model} now identifies
this realisation with a nilsystem.
\end{proof}

\section{Isolation of a phase under finitely many alternative equations}\label{sec:isolation}
At the first time at which the target phase reaches a small fixed
distance from the constants, the product relations imply approximate
cancellation by the phases in the other slots on invariant events.
The following lemma rules out such a first crossing. Its threshold
must be uniform in the system, since the comparison in
Section~\ref{sec:descent} involves components that vary with the stage.

Fix $I=\{0,\dots,k\}$, a target slot $i\in I$ and a finite set of $r\ge1$
colours. The ergodic pro-nilsystem $(P,U,\mu)$, the marked law
$d\tau(w)\,d\rho_w(\mathbf p)$ and the functions below may vary along
a sequence. We suppress the sequence index. Each $\rho_w$ is an
off-diagonal limit, and the diagonal time map fixes the mark.

Let $E_c$ be disjoint diagonal-invariant events, one for each colour
$c$, with
\begin{equation}\label{eq:V1}
 \sum_c\rho_w(E_c)\ge b>0\qquad\text{for almost every }w .
\end{equation}
Invariant densities in $[0,1]$ with sum at most one may replace the
indicators. Let $G_{a,c}$ be one-slot unit phases with a common target
$G_{i,c}=G$ in all colours, and assume
\begin{equation}\label{eq:V2}
 \|G\circ U-G\|_2\to0,\qquad
 \sum_c\iint_{E_c}\Bigl|\prod_{a\in I}G_{a,c}(p_a)-C_c(w,\mathbf p)\Bigr|^2
 d\rho_w\,d\tau(w)\to0,
\end{equation}
where each $C_c$ is an invariant unit phase on $E_c$. We do not assume
that the partners are invariant or close to constants.

Let $\eta$ be the law of the Kronecker increment under $\tau$ before
conditioning. At each finite split stage used below, let $K$ denote
the horizontal rotation group with generator $\alpha$. Suppose there
exist a finite set $D\subset\T$ containing $0$ and a constant
$\theta<1$ such that for every stage and every system
\begin{equation}\label{eq:V3}
 \Bigl|\int\chi(\delta)\,d\eta(\delta)\Bigr|\le\theta
 \qquad\bigl(\chi\in\widehat K,\ \chi(\alpha)=e(\xi),\ \xi\notin D\bigr).
\end{equation}
When passing to a split cover we impose \eqref{eq:V3} on the lifted
marks. It suffices to choose at each stage a marked lift satisfying
\eqref{eq:V3} and projecting to the original marked law.
The estimate is required only for the distribution of increments,
with no separate bound for individual colours or off-diagonal limits.

\begin{lemma}[Isolation]\label{lem:isolation}
Under these assumptions there is $d_0>0$, depending only on
$k,r,D,\theta$, such that
\[
 \limsup\inf_{|z|=1}\|G-z\|_2<d_0
 \quad\Longrightarrow\quad
 \inf_{|z|=1}\|G-z\|_2\to0 .
\]
The same holds if \eqref{eq:V1} is only assumed outside a set of marks
of probability $o(1)$.
\end{lemma}

The product relation is assumed only on an invariant event, whereas
the conclusion concerns the target phase on the entire base. We first
eliminate $C_c$ and then use vertical differences to approximate the
phases by eigenfunctions on the horizontal fibres. This permits us to
extend the relation from the event to the whole graph and subsequently
to compare independent rows.

\subsection{Removing the invariant target}
Suppose that the lemma holds with threshold $d_*$ when all $C_c=1$.
Apply this case to $(G_{a,c}\circ U^l)\overline{G_{a,c}}$, allowing the
integer $l$ to vary along the sequence. By invariance the products
tend to one on the events. Both the invariance error of the new target
and its distance to the unit constants are at most twice the corresponding
quantities for the original target. Thus, if
$\limsup\inf_{|z|=1}\|G-z\|_2<\min(1/2,d_*/2)$, we obtain
\[
 \sup_{l\in\Z}\inf_{|z|=1}\|G\circ U^l-zG\|_2\to0 .
\]
Since the means of $G$ are bounded away from zero, integration shows
that the optimal constants tend to one uniformly in $l$. Averaging in
$l$ and applying the ergodic theorem proves the claim. We henceforth
assume that all $C_c=1$.

\subsection{Extending an approximate equation to the whole graph}
On a common finite split stage, approximate each phase by a unit phase
with error $o(1)$ in the one-slot $L^2$ norm, using the same approximation
to $G$ for all colours. Such approximations are obtained by taking
conditional expectations and normalising their moduli. The product errors
remain $o(1)$ by the one-slot marginal property. For each mark, project
the events to invariant densities $f_{w,c}$ of the same masses on the
finite-stage off-diagonal limit. We now work on this stage.

Suppose for a contradiction that the distance of the target phase to
the unit constants tends to a sufficiently small $d>0$. Pass to a
subsequence along which the mass of every colour converges, and retain
the colours of positive limiting mass. Write the split stage as
$(\Z/q\Z)\times N/\Gamma$ and put $V=[N\rtimes_u\Z,N\rtimes_u\Z]$.
The horizontal fibres are the orbits of $V$.

We use the following consequence of Section~\ref{sec:vertical}. Suppose
that the product of one-slot phases differs from one by $o(1)$ in the
weighted $L^2$ norm associated with an invariant density of mass bounded
away from zero. Then each phase admits an approximation with error
$o(1)$ in $L^2(\mu)$ by a phase that is a $V$-eigenfunction on each
horizontal fibre. The character may depend on the fibre. The bounds
are uniform in the split stage. We apply this approximation to each
retained colour, using a single approximation to the common target
phase.

Fix a colour and an off-diagonal limit. In the normalised coordinates
of Section~\ref{sec:geometry}, the orbit measure is the translate by a
tuple $g$ of Haar measure on $H/(H\cap\Gamma^I)$, and the horizontal
image of $H$ is diagonal. The lattice $H\cap\Gamma^I$ projects onto the
full diagonal horizontal lattice. Indeed, $H$ contains a graph subgroup
$\Ad_{\gamma_n}\Delta N$, and conjugation by each $\gamma_{n,a}$ preserves
the lattice and acts trivially modulo $V$. Thus two orbit points
with the same horizontal starting point can be adjusted by a lattice
element to have the same horizontal lift, and their quotient lies in
$H\cap V^I$, which is connected. Hence, given the horizontal point $x$
(including the cyclic start), the conditional law is a single Haar orbit
of the connected group $g(H\cap V^I)g^{-1}$.

On this fibre the product $\Phi_c=\prod_aG_{a,c}(p_a)$ transforms by
a continuous character of the acting group. Conditional on $x$, it is
therefore either constant or Haar distributed on the circle. By
invariance and ergodicity of the horizontal rotation, the conditional
mean of $f_{w,c}$ at each $x$ equals its total mass $m_{w,c}$.

At each mark choose a retained colour $c(w)$ of maximal mass. Outside
a set of marks of probability $o(1)$ we have
$m_{w,c(w)}\ge b/(2r)=:\gamma$. Fix such a mark and write $c=c(w)$.
On a fibre where $\Phi_c$ is constant, the conditional mean of
$|\Phi_c-1|^2$ is its $f_{w,c}$-weighted mean divided by $m_{w,c}$.
Choose $t=t(\gamma)>0$ so that the arc $\{|z-1|<t\}$ has Haar measure
at most $\gamma/2$. On a fibre where $\Phi_c$ is Haar distributed, the
weighted mean is at least $\gamma t^2/2$ and the unweighted mean is two.
Thus the unweighted error is bounded by a fixed multiple of the weighted
error outside the exceptional set of marks, and by four on that set.
Consequently
\begin{equation}\label{eq:V4}
 \int\Bigl\|\prod_aG_{a,c(w)}(p_a)-1\Bigr\|^2_{L^2(\rho_w)}d\tau(w)=o(1).
\end{equation}
The selected colour now depends on the mark alone, and the distribution
of increments is unchanged.

\subsection{Independent rows of integer translates}\label{sec:rows-actual}
Fix the system, the stage and the phases. To construct a prescribed
number $L_0$ of independent rows, sample independent marks $w_l$ with
law $\tau$. Assign to the $l$th row the colour $c(w_l)$ and choose an
integer $n_l$ measurably as a function of $w_l$. For a given tolerance
$\zeta>0$ we require that
\begin{equation}\label{eq:V5}
 \Bigl\|\prod_aU^{an_l}G_{a,c(w_l)}-1\Bigr\|_2^2
 \le\Bigl\|\prod_aG_{a,c(w_l)}(p_a)-1\Bigr\|^2_{L^2(\rho_{w_l})}+\zeta,
 \qquad\|n_l\alpha-\delta(w_l)\|<\zeta ,
\end{equation}
where $U^nF=F\circ U^n$ and the distance on $K$ is any compatible
translation-invariant metric. By the graph-limit property both
requirements hold simultaneously for arbitrarily large $|n_l|$.
The increment is determined by slots $0$ and $1$.

For fixed $M,R>0$ we may also require that
\begin{equation}\label{eq:V6}
 \Bigl|\sum_l b_l n_l\Bigr|>R
 \qquad\text{for all }\mathbf b\in\Z^{L_0}\setminus\{0\}
 \text{ with }\|\mathbf b\|_\infty\le M,
\end{equation}
outside an event of probability at most $L_0\zeta$. Proceed inductively,
with deterministic bounds $N_a$ already chosen for $a<l$. In a fixed
enumeration take the first integer satisfying \eqref{eq:V5} whose
absolute value exceeds $R+M\sum_{a<l}N_a$. Choose a deterministic bound
$N_l$ for $|n_l|$ that fails with probability at most $\zeta$. When all
bounds hold, let $l$ be the largest index with $b_l\ne0$. Since
$|b_l|\ge1$, we have
$|\sum_a b_a n_a|\ge |n_l|-M\sum_{a<l}N_a>R$.

For bounded $F,H$ on the stage, as $|m|\to\infty$,
\[
 \int\overline F\,U^mH\,d\mu-\int_K\overline{\E(F\mid K)(x)}\,\E(H\mid K)(x+m\alpha)\,dm_K(x)\to0
\]
by \ref{N:RL}. The last integral is continuous in $m\alpha$. Consider
any prescribed finite list of such pairings evaluated at nonzero
formal combinations in \eqref{eq:V6}. Taking first $R$ sufficiently
large and then $\zeta$ sufficiently small, we may replace these
pairings by the horizontal ones at $\sum_lb_l\delta(w_l)$ with
arbitrarily small mean error. For formal zero combinations we retain
the full inner product. We use this approximation only for bounded
phases, their centred versions, their distances from one and the squares
of those distances. The rate need not be uniform in the nilsystem.

\subsection{Determinants and concentration}
Set $h=rk+1$. We regard the unit phases as a multiplicative module
over the integral group ring of the commuting translations
$X_l=U^{n_l}$. The polynomial $\sum_b t_b X^b$ acts on $F$ by
$\prod_b(U^{\sum_l b_ln_l}F)^{t_b}$. The $L^2$ distance of the resulting
phase from one is at most $\sum_b|t_b|$ times the corresponding distance
for $F$. By \eqref{eq:V4} and \eqref{eq:V5}, applying the row
$(1,X_l,\dots,X_l^k)$ to the list of phases of its colour gives a phase
within $o(1)$ of one in joint $L^2$. Among any $h$ rows, some $k+1$
have a common colour. The adjugate identity for these rows implies that
their Vandermonde determinant applied to $G$ is within $o(1)$ of one.
The estimate holds in joint norm even though the selection depends on
the colours, since translation preserves the one-slot norm of each row
error and the number of choices is bounded in terms of $h$. The full
$h$-variable Vandermonde determinant is divisible over the integers by
this subdeterminant. Hence
\begin{equation}\label{eq:V7}
 \det(X_l^a)_{1\le l\le h,\,0\le a<h}\,G=1+o_{L^2}(1)
\end{equation}
for any $h$ independent rows. The same holds for every fixed integral
polynomial combination of such determinants, and constants are
annihilated by each determinant.

\begin{lemma}\label{lem:vandermonde}
An integral polynomial in any number of variables that vanishes whenever
the variables take at most $h-1$ distinct rational values lies in the
ideal generated by the $h$-variable Vandermonde determinants.
\end{lemma}

\begin{proof}
We argue by induction on the number of variables, allowing $h$ to vary.
For $h=1$ the ideal is the whole ring, and if there are fewer than $h$
variables the polynomial vanishes identically. Suppose that the degree
$b$ in the last variable is at least $h-1$. The leading coefficient
vanishes whenever the other variables take at most $h-2$ values. By
induction it is an integral polynomial combination of $(h-1)$-variable
Vandermonde determinants. Appending the last variable to each determinant
and multiplying by the $(b-h+1)$st power of that variable gives a
combination that cancels the leading term. Repeat this reduction until
the degree is less than $h-1$. Each assignment of exactly $h-1$ distinct
rational values to the other variables then gives $h-1$ roots. If fewer
values occur, the last variable is unrestricted. Thus all coefficients
belong to the ideal by induction.
\end{proof}

For an integer $s$ take $B=1+\binom{s+h-2}{h-2}$ disjoint blocks of $s$
variables and let $M_0,\dots,M_{B-1}$ be their products. The determinant
$\det(M_a^b)_{0\le a,b<B}$ vanishes on assignments of at most $h-1$
rational values, since there are then at most $B-1$ distinct block
products. By Lemma~\ref{lem:vandermonde}, \eqref{eq:V7} applies to it.

Normalise $G$ by its nearest unit constant to obtain $F$. Put
$L_0=|F-1|$ and $u=\|L_0\|_4^2$, so that $\|L_0\|_2\to d$. Dividing the
block determinant by its diagonal monomial gives
\[
 L_0\le\sum_{\pi\ne\id}U^{\sum_a(\pi(a)-a)n_a^*}L_0+|e'|,\qquad\|e'\|_2=o(1),
\]
where $n_a^*$ is the sum of the row integers in block $a$ and $\pi$
ranges over the permutations of $\{0,\dots,B-1\}$. Multiply by $2L_0^2$,
integrate and use $L_0^4\le2L_0^3$. Each nonidentity permutation gives a
nonzero formal combination. By Section~\ref{sec:rows-actual} we may
therefore evaluate the corresponding pairing on the horizontal projections
of $L_0^2$ and $L_0$ with independent increments of law $\eta$. If $\pi$
moves $l$ indices, its multiplier has modulus at most $\theta^{sl}$
outside the finite set
\[
 D_B=\bigcup_{1\le|c|<B}\{\xi\in\T:c\xi\in D\},
\]
since each nonzero block coefficient involves $s$ independent rows. On
$D_B$ the $L^1$ bounds give a contribution of at most $(d+o(1))^3$ per
frequency. Off $D_B$ the contribution is at most $\theta^{sl}u(d+o(1))$
by Parseval and contractivity of conditional expectation. Bounding the
number of permutations moving $l$ indices by $B^l$ gives
\begin{equation}\label{eq:V8}
 u^2\le2B!\,|D_B|\,d^3+2ud\sum_{l=2}^B(B\theta^s)^l+o(1).
\end{equation}
As $B$ grows polynomially in $s$, for every $\epsilon>0$ we may take $s$
large and then $d$ small to obtain $\limsup u\le\epsilon d$.

\subsection{Linearising at the distinguished slot}
Apply \eqref{eq:V7} to $F$ with $h$ independent rows. The additive
first variation is
\[
 \det(X_l^a)_{1\le l\le h,\,0\le a<h}\,f,\qquad f=F-\int F\,d\mu ,
\]
since $\overline F-1=-(F-1)-|F-1|^2$ and the additive determinant
annihilates constants. By H\"older's inequality and $|F-1|\le2$, all
higher-order terms and conjugation errors have $L^2$ norm at most $C_hu$.
Hence the additive determinant has joint $L^2$ norm at most $C_hu+o(1)$.

Expanding both determinants and applying \eqref{eq:V6} shows that the
squared norm is
\begin{equation}\label{eq:V9}
 h!\,\|f-\E(f\mid K)\|_2^2
 +\sum_{\chi\in\widehat K}\bigl|\widehat{\E(f\mid K)}(\chi)\bigr|^2\,
 h!\det\Bigl(\int v_h(\chi(\delta))v_h(\chi(\delta))^*\,d\eta(\delta)\Bigr)+o(1),
\end{equation}
where $v_h(z)=(1,z,\dots,z^{h-1})^{\mathsf t}$. Only equal permutations
produce formal zero combinations and hence retain the contribution from
the orthogonal complement of $K$. The horizontal term follows from
Parseval's identity and the expansion of the mean square of a
Vandermonde determinant in independent increments.

We need a lower bound uniform in the sequence under consideration. For fixed $h,\theta$ there exist an
integer $L$ and a constant $a>0$ such that every probability measure
$\beta$ on the circle with $|\int z^j\,d\beta|\le\theta$ for
$1\le j\le L$ satisfies
\[
 \int v_h(z)v_h(z)^*\,d\beta(z)\ \ge\ a I_h .
\]
Otherwise a weak limit as $L\to\infty$ and $a\downarrow0$ would
satisfy all the moment bounds and be supported on the roots of a
nonzero polynomial of degree at most $h-1$. By simultaneous
approximation one can map this finite set arbitrarily close to one by
a positive power, contradicting the moment bound. Apply the estimate to
the law of $\chi(\delta)$.
Condition~\eqref{eq:V3} supplies the required moments outside the
finite set $\bigcup_{1\le j\le L}\{\xi:j\xi\in D\}$, where
$\chi(\alpha)=e(\xi)$. At each nonzero
exceptional angle $\xi$ the coefficient is at most
$\|F\circ U-F\|_2/|e(\xi)-1|=o(1)$, and the zero coefficient vanishes by
centring. Since $\|f\|_2^2=1-|\int F|^2\ge\|F-1\|_2^2/2$, the quantity
\eqref{eq:V9} is bounded below by a fixed multiple of $d^2$ in the limit.
For $\epsilon$ small this contradicts \eqref{eq:V8} and the upper bound,
proving Lemma~\ref{lem:isolation}. \qed

\section{Vertical differences after invariant conditioning}\label{sec:vertical}
We now establish the vertical estimates used in
Section~\ref{sec:isolation}. Conditioning on a diagonal-invariant event
changes the joint law of the slots. We identify the translations in a
single slot available after conditioning and use the corresponding
differences to control a phase whose product with the phases in the
other slots is close to one.

The estimates apply to any mixture of off-diagonal limits on
pro-nilsystems. Given a positive lower bound on the mass of the invariant
event, they are uniform in the event, the nilpotency class, the
dimensions of the groups and the distribution of the off-diagonal limits.

\subsection{Geometry of a single off-diagonal limit}\label{sec:geometry}
Let $P=(\Z/q\Z)\times N/\Gamma$ be a finite split stage with
$U(r,x)=(r+1,b\,u(x))$. Put $a=(b,1)\in N\rtimes_u\Z$,
$V=[N\rtimes_u\Z,N\rtimes_u\Z]$ and $K=(\Z/q\Z)\times N/(V\Gamma)$.
The group $V$ is connected and rational. The quotient $K$ carries the
horizontal rotation with generator $\alpha$ described in~\ref{N:split}.

Let $\rho$ be an off-diagonal limit of the laws of
$p\mapsto(U^{in}p)_{i\in I}$ as $|n|\to\infty$. Pass to a subsequence
on which $n$ is fixed modulo $q$ and $n\alpha\to\delta$. For each $i$
write $a^{in}=g_{n,i}\gamma_{n,i}$ with $g_{n,i}\in N$ in a bounded
fundamental domain and $\gamma_{n,i}\in\Gamma\rtimes_u\Z$. Passing to a
further subsequence, assume that $g_n\to g$. After translation by
$g_n^{-1}$, the connected part of the graph carries Haar measure on the
orbit of the origin under the connected rational subgroup
\[
 H_n=\Ad_{\gamma_n}\Delta N\le N^I ,
\]
since the map from $N$ is simultaneous conjugation and sends $\Gamma$
onto the intersection with $\Gamma^I$. Ziegler \cite{Ziegler05} and
Leibman \cite{LeibDiag} described such orbits of the diagonal.

\begin{lemma}\label{lem:stabiliser-ideal}
In a strongly continuous unitary representation of a connected simply
connected nilpotent Lie group $L$, the Lie algebra of the stabiliser
of any vector $f$ is an ideal of $\mathfrak l=\Lie(L)$.
\end{lemma}

\begin{proof}
Let $\mathfrak s$ be the Lie algebra of the stabiliser of $f$, let
$\mathfrak n_1$ be the normaliser of $\mathfrak s$ in $\mathfrak l$ and
$\mathfrak n_2$ the normaliser of $\mathfrak n_1$. For $X\in\mathfrak s$
and $Y\in\mathfrak n_2$ the elements
\[
 b_t=\exp(tY)\exp(X/t)\exp(-tY)\in\exp\mathfrak n_1
\]
send $f$ to vectors converging to $f$ as $t\to0$, by unitarity and
$\exp(X/t)f=f$. The expansion of $t^{-1}\Ad_{\exp(tY)}X$ shows that
modulo the normal subgroup $\exp\mathfrak s$ of $\exp\mathfrak n_1$
these elements converge to $\exp([Y,X])$. The orbit map of $f$ is
continuous on this quotient. Hence $\exp([Y,X])$ fixes $f$, and scaling
$X$ gives $[Y,X]\in\mathfrak s$. Thus $\mathfrak n_2=\mathfrak n_1$.
Every proper subalgebra of a nilpotent Lie algebra has a strictly larger
normaliser, so $\mathfrak n_1=\mathfrak l$ and $\mathfrak s$ is an ideal.
\end{proof}

\begin{lemma}\label{lem:orbit-limit}
Let $H$ be a connected rational subgroup of least dimension containing
infinitely many $H_n$, and pass to that subsequence. Then the Haar
measures on the orbits of the $H_n$ converge to Haar measure on
$H/(H\cap\Gamma^I)$.
\end{lemma}

\begin{proof}
We prove the following assertion by induction on $\dim H$. Let
$\Delta=H\cap\Gamma^I$. If no proper connected rational subgroup of $H$
contains infinitely many of the connected rational subgroups $H_n$,
the Haar probabilities on $H_n\Delta/\Delta$ converge to Haar measure
$m$ on $H/\Delta$. Here rationality means that the intersection with
the lattice is cocompact. The minimality assumption in the lemma gives
the required hypothesis. The assertion is immediate in dimension zero.

Let $\zeta$ be a subsequential weak limit. For any nontrivial connected
rational central subgroup $C$, the projection of $\zeta$ to $H/(C\Delta)$
is Haar by induction. Indeed, the projected orbit measures are Haar on
the orbits of the projected subgroups. A proper connected rational
subgroup of $H/C$ containing infinitely many of these projections would
pull back to such a subgroup of $H$. The image lattice in $H/C$ is
discrete by compactness of $C/(C\cap\Delta)$. Rationality of the
preimage follows by lifting a compact fundamental set and adjoining
one in $C$.

Write $Z$ for the centre of $H$. It is connected and rational, since its
Lie algebra is defined by rational bracket equations in the rational
structure from $\Delta$. The central torus $Z/(Z\cap\Delta)$ acts on
$H/\Delta$. If $\zeta\ne m$, Fourier approximation in this torus gives
a continuous $F$ and a nontrivial torus character $\chi$ with
\[
 F(zx)=\chi(z)F(x),\qquad \int F\,d\zeta\ne0.
\]
Indeed, the invariant term has the same integral under both measures by
projection to $H/(Z\Delta)$. For every such $\chi$-equivariant test $A$,
\[
 \left|\int A\,d\zeta\right|^2\le\int|A|^2\,d\zeta=\int|A|^2\,dm.
\]
Thus integration against $\zeta$ is represented on the closure of this
space in $L^2(m)$ by a nonzero vector $f$. Since left translations
preserve the character space, every element stabilising $\zeta$ fixes $f$.

All but finitely many $H_n$ have positive dimension. Choose unit vectors
$X_n\in\Lie(H_n)$ tending along a further subsequence to $X$. For every
real $t$, the invariance of the approximating measures under
$\exp(tX_n)$ implies the invariance of $\zeta$ under $\exp(tX)$. Hence
the stabiliser Lie algebra of $f$ is a nonzero ideal by
Lemma~\ref{lem:stabiliser-ideal}. Its intersection with $\Lie(Z)$
contains the last nonzero term obtained by successively bracketing
the ideal with $\Lie(H)$, starting with the ideal itself. The closure
in the central torus of the corresponding one-parameter group is a
positive-dimensional subtorus fixing $f$. Thus $\chi$ is trivial on
this subtorus. The identity component $C$ of its preimage in $Z$ is a
nontrivial connected rational central subgroup.
Now $F$ descends to $H/(C\Delta)$, on which the projection of $\zeta$ is
Haar. This forces $\int F\,d\zeta=\int F\,dm=0$, a contradiction.
\end{proof}

By Lemma~\ref{lem:orbit-limit}, the identity component $\mathcal S$ of
the stabiliser of $\rho$ in $N^I$ contains $gHg^{-1}$ and acts
transitively on the connected orbit at each cyclic starting position.
The diagonal time map normalises $\mathcal S$ and acts unipotently on
its Lie algebra. Since the horizontal support is $\{(x+i\delta)_i\}$,
the horizontal projection of $\mathcal S$ is diagonal.

For $i\ne l$ the pair marginal of $\rho$ is the independent product of
the vertical fibre measures over $x+i\delta$ and $x+l\delta$, averaged
over $x$ with respect to Haar measure. Indeed, \ref{N:RL} applies to the
pair with time difference $(i-l)n$, and the horizontal terms pass to the
limit by continuity of translations. This description applies to the
full off-diagonal limit before conditioning.

On each connected component the projection onto the support of this
pair marginal is a homogeneous submersion. Its differential has constant
rank by equivariance and full rank by surjectivity. Since point
stabilisers for the action of $N$ on $N/\Gamma$ are discrete, every
vertical Lie algebra vector in slot $i$ together with the zero vector in
slot $l$ is realised by an element of $\Lie(\mathcal S)$ with these
two projections. All its other projections are vertical because the
horizontal projection is diagonal. It follows that
\begin{equation}\label{eq:Bil}
 B_{i,l}=\bigl(\mathcal S\cap V^I\cap\{h:h_l=1\}\bigr)^0
\end{equation}
is a connected subgroup projecting onto $V$ at slot $i$.

\subsection{Invariance of all translates}

\begin{lemma}[Mautner phenomenon \cite{Mautner,Moore}]\label{lem:mautner}
Let $L$ be a connected, simply connected nilpotent Lie group acting
strongly continuously and unitarily on a Hilbert space, and let $T$ be a
unitary normalising $L$ whose conjugation acts unipotently on $\mathfrak
l=\Lie(L)$. If $Tf=f$, then $T(hf)=hf$ for every $h\in L$.
\end{lemma}

\begin{proof}
Write $\mathfrak s$ for the Lie algebra of the stabiliser of $f$.
It is an ideal by Lemma~\ref{lem:stabiliser-ideal}.
Conjugation by $T$ preserves $\mathfrak s$. Let $A$ be the induced
unipotent operator on $\mathfrak l/\mathfrak s$. If $A\ne1$, choose $Y$
modulo $\mathfrak s$ with $(A-1)^2Y=0\ne(A-1)Y$ and a lift $\widetilde
Y$. The elements $T^m\exp(\widetilde Y/m)T^{-m}$ send $f$ to vectors
tending to $f$, and modulo $\exp\mathfrak s$ they converge to
$\exp((A-1)Y)$. Scaling yields a nonzero infinitesimal stabiliser in the
quotient, a contradiction. Thus $A=1$, so $ThT^{-1}$ and $h$ agree
modulo $\exp\mathfrak s$, and $T(hf)=hf$.
\end{proof}

Lemma~\ref{lem:mautner} applies to the groups of
Section~\ref{sec:geometry}. Indeed, connected subgroups of simply
connected nilpotent groups are simply connected, and strong continuity
on the orbit follows by approximation with continuous functions.
In particular, if $F$ is a diagonal-invariant event, all its
$\mathcal S$-translates and their finite intersections are
diagonal-invariant. By ergodicity, conditioning on any such intersection
of positive measure preserves the one-slot marginals.

\subsection{A uniform bound on the number of returns}

\begin{lemma}\label{lem:returns}
Let $B$ be a connected subgroup of $\mathcal S$ and $\rho(F)=b>0$. The
symmetric open neighbourhood
\[
 R=\{h\in B:\rho(F\cap h^{-1}F)>b^2/2\}
\]
generates $B$ in words of length at most $2\lceil2/b\rceil+1$.
\end{lemma}

\begin{proof}
Starting with $h_1=1$, construct a maximal family by successively
choosing elements such that $h_a^{-1}h_c\notin R$ for distinct indices.
For a family of size $m$, the Cauchy--Schwarz inequality applied to the
sum of the indicators of the $h_aF$ gives
$m^2b^2\le mb+m(m-1)b^2/2$, whence $m\le2/b$. By maximality, the
translates $h_aR$ cover $B$. Their intersection graph is connected by
connectedness of $B$, and adjacent vertices satisfy
$h_a^{-1}h_c\in R^2$. A path from the vertex corresponding to the
identity gives the stated bound.
\end{proof}

\subsection{Differencing on successive intersections}

\begin{lemma}\label{lem:M1}
Fix a slot $i$. Let $G_a$ be unit phases on $P$ and $F$ an invariant
event with $\rho(F)\ge b>0$ and
\[
 \Bigl\|1_F\Bigl(\prod_aG_a(p_a)-1\Bigr)\Bigr\|_{L^2(\rho)}\le\varepsilon .
\]
Then
\begin{equation}\label{eq:M1}
 \sup_{v_1,\dots,v_k\in V}
 \|\Delta_{v_k}\cdots\Delta_{v_1}G_i-1\|_{L^2(\mu)}\le C(k,b)\varepsilon .
\end{equation}
\end{lemma}

\begin{proof}
We argue by induction on the number of slots other than $i$ remaining
in the product. If only slot $i$ remains, the marginal after
conditioning on $F$ is unchanged, which gives $C(0,b)=b^{-1/2}$.
Otherwise fix another slot $l$. Differencing by a return $h\in R$ for
$B_{i,l}$ in \eqref{eq:Bil} eliminates slot $l$. The resulting product
differs from one by at most $2\varepsilon$ in unnormalised $L^2$ on
$F\cap h^{-1}F$, an invariant event of mass at least $b^2/2$.
The induction hypothesis gives the bound for the first increment $h_i$
and arbitrary remaining increments. For a general first increment $v_1$,
choose a lift to $B_{i,l}$ and express the lift as a word of bounded
length in returns by Lemma~\ref{lem:returns}. Telescoping expresses
$\Delta_{v_1}G_i$ as a product of translates of the differences for
individual returns. Applying the remaining differences to a translate
replaces their increments by conjugates in $V$, which are again
arbitrary. The one-slot Haar probability is invariant under each
translation, so the triangle inequality gives \eqref{eq:M1}, for example
with $C(r,b)=2(2\lceil2/b\rceil+1)\,C(r-1,b^2/2)$.
\end{proof}

\subsection{Passing the supremum inside the fibre integral}
For a horizontal fibre $x$ put
\[
 d_x(v_1,\dots,v_k)=\|\Delta_{v_k}\cdots\Delta_{v_1}G_i-1\|_{L^2(\mu_x)} .
\]
Fix an initial segment of the increments and let $w$ be the next
increment. Write $D_x(w)$ for the supremum of $d_x$ over the remaining
increments. Strong continuity of translations on each fibre allows
us to take the suprema over countable dense sets, which proves
measurability. Telescoping $\Delta_{uv}$ and conjugating the remaining
increments gives $D_x(uv)\le D_x(u)+D_x(v)$ and
$D_x(u^{-1})=D_x(u)$. Consequently
\[
 \int_K\sup_wD_x(w)\,dm_K(x)\le2\sup_w\int_KD_x(w)\,dm_K(x).
\]
Indeed, choose a finite-valued measurable $w(x)$ that nearly attains
the integral of the supremum. Average the inequality
$D_x(w(x))\le D_x(uw(x))+D_x(u)$ over a right F\o lner sequence in the
nilpotent group $V$. Since $D_x\le2$ and $w$ takes finitely many
values, translating the averaging set by $w(x)$ changes the averages by
$o(1)$ uniformly in $x$. Iterating the resulting estimate from the
first increment to the last and applying Cauchy--Schwarz and
\eqref{eq:M1} for fixed increments gives
\begin{equation}\label{eq:sup-inside}
 \int_K\sup_{v_1,\dots,v_k}d_x(v_1,\dots,v_k)\,dm_K(x)\le2^kC(k,b)\varepsilon .
\end{equation}

For connected compact abelian groups, the next lemma follows from \cite[Theorem~1.1]{EisnerTao} and the fact that polynomial phases
on such groups are affine. We extend it to transitive actions of
connected, possibly nonabelian, groups on compact homogeneous spaces.

\begin{lemma}[Eigenphases]\label{lem:eigenphase}
Let a connected group act transitively, with strongly continuous Koopman
representation, on a compact homogeneous probability space. If a unit
phase $f$ has all order-$k$ differences within $\eta$ of one in $L^2$,
then $f$ is within $\epsilon_k(\eta)$ of a unit eigenfunction, where
$\epsilon_k(\eta)\to0$ as $\eta\to0$ independently of the group and the
space.
\end{lemma}

\begin{proof}
For $k=1$ the claim follows by projection onto the constants. For the
induction step, the induction hypothesis places each $\Delta_vf$
uniformly close to an eigenline. Distinct eigenlines are orthogonal by
ergodicity. Once the error is sufficiently small, connectedness and
continuity of $v\mapsto\Delta_vf$ imply that all these differences are
close to a single eigenline. Evaluation at the identity identifies this
line as the constants. Thus all translates of $f$ are uniformly close
to unit multiples of $f$.

In the Hilbert space of Hilbert--Schmidt operators, the conjugates of
the rank-one projection onto $f$ are therefore uniformly close to that
projection. Their closed convex hull has a unique element of minimal
norm. This element commutes with the group and is a positive compact
operator close to the projection in operator norm. For sufficiently
small errors its largest eigenvalue is simple and the corresponding
eigenline is close to $f$. This line is invariant, and a normalised
eigenvector has modulus one by transitivity.
\end{proof}

Applying Lemma~\ref{lem:eigenphase} on each fibre and using
\eqref{eq:sup-inside}, we may replace $G_i$ by an exact $V$-eigenphase
on each horizontal fibre, with one-slot error tending to zero as
$\varepsilon\to0$. To make the choices measurable, use a measurable
horizontal section to identify each fibre with $V/(V\cap\Gamma)$,
conjugating the action by the section. The eigenlines then correspond
to the characters of $V$ trivial on $V\cap\Gamma$. Indeed, an eigenphase
lifts to a function on $V$ whose quotient by its character is left
invariant and hence constant. Enumerate this countable family and
choose the first line whose distance is within a prescribed vanishing
tolerance of the infimum, together with its nearest unit multiple.

\subsection{Uniformity for projected events and marks}\label{sec:uniform-marks}
For a mixture of off-diagonal limits or a limit on an inverse system,
retain the invariant mark specifying the individual limit. At a finite
split stage the projection of the event is an invariant density
$0\le f\le1$ relative to the off-diagonal limit. Suppose that the event
has total probability at least $b>0$ and that the product error on the
event tends to zero in $L^2$. By Markov's inequality there is a mark
at which the projected density has integral at least $b/2$ and the
squared error weighted by this density is at most $4/b$ times the
total squared error. For this mark put $F=\{f\ge b/4\}$. This invariant
event has measure at least $b/4$ and product error at most $4/b$ times
the original error. A single mark suffices for the one-slot eigenphase
approximation, since both the functions and the one-slot marginals are
independent of the choice of mark. The horizontal estimates in
Section~\ref{sec:isolation} use the full conditioned law.

In particular, the bound is uniform over auxiliary ergodic components
of $P\times_{P_q}P$ whenever the event is pulled back from the first
tuple with the same mass. Each finite projection of an off-diagonal
limit on such a system is again an off-diagonal limit at that stage.
For split covers one takes a further limit. Finitely many colours may
be treated separately when their masses are bounded below. The argument
requires neither pair ergodicity on components nor a Fourier gap after
a change of measure.

\section{A linear estimate with finitely many partners}\label{sec:linear}
For the matrix comparisons in Sections~\ref{sec:descent}
and~\ref{sec:lifting}, we estimate the mean-zero component of a function
in the target slot that agrees approximately with one of finitely many
partners. The fixed increment law controls the projection onto the
Kronecker factor. On its orthogonal complement we use a strict
contraction estimate.

Let $(P,U,\mu)$ be an ergodic inverse limit of nilsystems with
Kronecker factor $(K,z\mapsto z+\alpha)$ and conditional measures
$\mu_z$. Let $\tau$ be a distribution of diagonal-invariant joinings
$\rho$ of $P^I$, where $I$ is a finite set of distinct integers, with
increment $\delta=\delta(\rho)\in K$ fixed on each joining. Assume that
for $i\ne j$ the two-slot law is
\begin{equation}\label{eq:P}
 \zeta_{(j-i)\delta}=\int_K\mu_z\otimes\mu_{z+(j-i)\delta}\,dm_K(z).
\end{equation}
This identity holds for off-diagonal limits on a pro-nilsystem. On a
finite nilsystem, the component of either function orthogonal to the
Kronecker factor contributes $o(1)$ by \ref{N:RL}. For an inverse limit
we approximate by conditional expectations on finite stages. The mean
ergodic theorem at each eigenfrequency shows that the Kronecker
projection on a stage is the restriction of the full projection.
Let $\eta$ be the law of $\delta$ under $\tau$. We assume only that
\begin{equation}\label{eq:Ggap}
 \limsup_{\chi\to\infty\text{ in }\widehat K}\Bigl|\int\chi(\delta)\,d\eta(\delta)\Bigr|<1 .
\end{equation}

\begin{lemma}[Linear estimate]\label{lem:linear}
Fix $i$ and a nonempty finite index set $J$ disjoint from $I$. To each
$j\in J$ assign a partner slot $a(j)\in I\setminus\{i\}$, allowing
repetitions. Let $E_j$, $j\in J$, be disjoint invariant events of the
marked joining $d\tau(\rho)\,d\rho(\mathbf p)$, depending measurably
on the mark, with $\sum_j\rho(E_j)\ge e>0$ almost surely. Let
$g_{a,r}\in L^2(P)$, $a\in\{i\}\cup J$, be bounded in norm, with
$g_{i,r}$ asymptotically $U$-invariant. If
\begin{equation}\label{eq:D}
 \sum_{j\in J}\iint_{E_j}|g_{i,r}(p_i)-g_{j,r}(p_{a(j)})|^2\,d\rho\,d\tau(\rho)\to0,
\end{equation}
then $\|g_{i,r}-\int g_{i,r}\,d\mu\|_2\to0$.
\end{lemma}

\subsection{No finite extensions over the Kronecker factor}

\begin{lemma}\label{lem:no-finite}
A measurable label $\ell:P\to\{1,\dots,d\}$ with $\ell(Up)=\pi(z)\ell(p)$
for a permutation cocycle $\pi$ on $K$ is $K$-measurable.
\end{lemma}

\begin{proof}
By \ref{N:split} we may pass to a split cover. Indeed, pull the label
and its permutation rule back to the cover and take the full Kronecker
factor of the cover as base. If the lifted label is measurable over this
factor, each label indicator descends to a Kronecker-measurable function
on $P$, since conditional expectation maps eigenfunctions to
eigenfunctions or zero.

We may therefore use increasing split stages $P_m$ generating $P$. The
time map permutes the conditional probabilities of the labels given
$K\vee P_m$, so their maximum is almost surely constant. These maxima
converge to one in mean by martingale convergence. For large $m$ the
maximum exceeds $1/2$, and the unique maximising label is an equivariant
$K\vee P_m$-measurable choice. The event on which this choice agrees
with $\ell$ is invariant and has positive measure. By ergodicity,
$\ell$ is $K\vee P_m$-measurable.

Let $K_m$ be the Kronecker factor of $P_m$. The joint law of $K$ and
$P_m$ is relatively independent over $K_m$, since the projection of a
stage function onto $K$ is its $K_m$-projection. On the split stage
use the connected filtration $W_1=N$,
$\mathfrak w_{j+1}=[\mathfrak n,\mathfrak w_j]+(du-I)\mathfrak w_j$.
It terminates by nilpotence of the suspension. All these subgroups
are rational since $u$ preserves the lattice, and quotienting by
$W_2$ gives $K_m$. If $s\ge2$ is the last nonzero degree, $W_s$ is
central in $N$ and fixed pointwise by $u$. Thus each $v\in W_s$ acts
on $K\vee P_m$ by a transformation that fixes $K$, commutes with the
time map and preserves the joint law. The event $\{\ell(vp)=\ell(p)\}$
is invariant. Its probability takes values in $\{0,1\}$ and varies
continuously with $v$ by strong continuity. Since $W_s$ is connected,
this probability is identically one. Averaging over the central torus
$W_s/(W_s\cap\Gamma)$ shows that $\ell$ factors through $K$ and the
quotient of the stage by $W_s$. Iterating until the stage reduces to
$K_m$ proves the claim.
\end{proof}

\subsection{Strict contraction off the Kronecker factor}
Fix $h\in K$ and let $\xi$ be an invariant two-slot probability with
marginals $\mu$ and $\xi\le C\zeta_h$. Let $R$ denote the conditional
expectation of a function of the second coordinate given the first.
It acts on the fibres by contractions
$R_z:L^2(\mu_{z+h})\to L^2(\mu_z)$ of Hilbert--Schmidt norm at most
$C$. Both the operators and their adjoints preserve constants. The time
map intertwines the operators, so their norm on functions of mean
zero on each fibre is almost surely a constant $\kappa(\xi)$.

\begin{lemma}\label{lem:kappa}
$\kappa(\xi)<1$.
\end{lemma}

\begin{proof}
Suppose that $\kappa(\xi)=1$. Then the $1$-eigenspaces of $R_zR_z^*$
contain nonconstant functions and have a common finite dimension
$d\ge2$. Under the conditional joining, they consist precisely of the
functions of the first coordinate that are also functions of the
second. Indeed, equality in the contraction estimate for conditional
expectation forces a function to coincide with its conditional
expectation. These eigenspaces are therefore the finite-dimensional
$L^2$ spaces of the common $\sigma$-fields, each spanned by the
indicators of a partition into $d$ atoms of positive mass.

The atoms admit a measurable enumeration since the projections are
strong limits of $(R_zR_z^*)^n$. Project a countable dense family of
bounded real functions and choose the first $d$ linearly independent
projections on each fibre. Select the first rational combination with
$d$ distinct essential values and order the values by size. The time
map carries each partition to the next, so the labels transform by a
measurable permutation cocycle on $K$, contradicting
Lemma~\ref{lem:no-finite}.
\end{proof}

\subsection{Proof of Lemma~\ref{lem:linear}}
For a mark with $w_j(\rho)=\rho(E_j)>0$, the pair marginal of the
normalised restriction is an invariant joining $\xi_{\rho,j}\le
w_j(\rho)^{-1}\zeta_{(a(j)-i)\delta}$ with marginals $\mu$. Put
$b_{a,r}=\E(g_{a,r}\mid K)$ and $u_{a,r}=g_{a,r}-b_{a,r}$. The
conditional squared difference in \eqref{eq:D}, divided by $w_j(\rho)$,
is at least
\[
 \int_K|b_{i,r}(z)-b_{j,r}(z+(a(j)-i)\delta)|^2\,dm_K(z)
 +\bigl(1-\kappa(\xi_{\rho,j})^2\bigr)\|u_{i,r}\|_2^2 ,
\]
by orthogonality of the base and centred terms and minimisation over the
centred partner using the adjoint contraction. The integral of
$\sum_jw_j(\rho)(1-\kappa(\xi_{\rho,j})^2)$ is positive by
Lemma~\ref{lem:kappa}.
Measurability follows by testing on a countable dense family. Since
the events and the marked law are fixed as $r$ varies, we conclude
that $\|u_{i,r}\|_2\to0$.

For $\chi\in\widehat K$ put
\[
 L_\chi=\inf_{(v_j)\in\C^J}\int\sum_{j\in J}w_j(\rho)
 \bigl|1-v_j\chi((a(j)-i)\delta)\bigr|^2\,d\tau(\rho).
\]
By radial projection we may restrict to $|v_j|\le1$. We claim that
$L_\chi\ge a$ for some $a>0$ outside a finite set of characters.
Otherwise choose distinct $\chi_l$ with $L_{\chi_l}\to0$ and pass to a
subsequence along which the coefficient vectors converge and the laws
of $\chi_l(\delta)$ converge weakly. Since $\sum_jw_j\ge e$, the minimum
of the limiting squared differences, viewed as a continuous function of
the phase, has integral zero with respect to the limiting law. The
support of this law is therefore contained in the finite union of the
root sets of $v_jz^{a(j)-i}=1$. A fixed positive power maps all these roots
sufficiently close to one to contradict \eqref{eq:Ggap}, since
$\chi\mapsto\chi^m$ is finite-to-one on the dual of a monothetic group.
By Parseval, $\sum_\chi L_\chi|\widehat b_{i,r}(\chi)|^2$ is bounded
by the left-hand side of \eqref{eq:D}. The finitely many nontrivial
exceptional coefficients tend to zero by asymptotic invariance. \qed

\part{The relative mixing case}\label{part:relative}
Suppose that a relatively centred correlation fails to vanish along a Wiener
test. After reducing to the case of zero entropy, we extract a nonconstant
unimodular function on the fibres, defined up to multiplication by a scalar of
modulus one on each fibre. We call the line spanned by this function a
\emph{label}. A finite invariant family of nonzero labels would generate a
finite-rank module, contrary to relative weak mixing. The second alternative
is that there exist a label and a constant $M\ge1$ such that, on almost
every fibre and for every $N\ge1$, the first $N$ translates of this label
contain a dissociated subfamily of cardinality at least $N/M$.
This would imply positive entropy. The principal step is to show that one
of these alternatives must hold for the labels arising from such a failure.

We construct the labels by adapting the conditional expectation
and operator arguments of \cite[Sections~3 and~4]{OAI}. We then group the
labels into finite blocks and prove that the induced maps on these blocks
commute. The algebraic alternative of Section~\ref{sec:bounded-rounding} then
applies.
In this part we allow correlations with an arbitrary finite set $J$ of distinct
integer slopes. From Section~\ref{sec:relative} onwards, $k$ denotes the number
$|J|$ of slots in a minimal counterexample.

\section{Reduction of Theorem~\ref{thm:relative} to zero entropy}\label{sec:pinsker}
We deduce the full relative mixing assertion from the following special case,
which we prove in Sections~\ref{sec:relative}--\ref{sec:completion}.
\begin{theorem}[The zero-entropy case]\label{thm:zero-entropy}
Let $Y\to U$ be a relatively weakly mixing extension of ergodic zero-entropy
systems. Let $J$ be a finite set of distinct integer slopes and let $f_i$,
$i\in J$, be bounded functions on $Y$. If some $f_i$ has zero conditional
expectation on $U$, then
\begin{equation}\label{eq:relative-seq}
 n\longmapsto
  \left\|\E\left(\prod_{i\in J}T^{in} f_i\ \middle|\ U\right)\right\|_2^2
 \quad\text{belongs to }\Js.
\end{equation}
\end{theorem}

\subsection{Projecting a scalar correlation to the Pinsker factor}
In this section $\mcs{X,f}$ may denote a correlation with any finite set of
distinct integer slopes. Let $\Pi$ be the Pinsker factor \cite{Pinsker},
generated by the finite partitions of entropy rate zero. We claim that
\begin{equation}\label{eq:pinsker}
 \mcs{X,f}(d)-m_{\mathrm X,\E(\mathbf f\mid\Pi)}(d)\longrightarrow0
 \qquad(|d|\to\infty).
\end{equation}
For each sign of $d$, order the slots by increasing time $id$. The distance
between distinct times is at least $|d|$. Consider first a finite-alphabet
process with inputs depending only on the present symbol. The Rokhlin--Sinai
tail theorem \cite{RokhlinSinai} identifies the Pinsker factor with the remote
past of the finite generating partition. Starting with the latest input and
proceeding in reverse chronological order, replace each input by its
conditional expectation on the tail algebra. After shifting the current input
to time zero, all earlier inputs are measurable with respect to the past up to
time $-|d|$, and all previously projected inputs are tail measurable. For
one-bounded functions the error at each step is at most
\[
 \|\E(f_i\mid\text{past up to }-|d|)-\E(f_i\mid\Pi)\|_1,
\]
which tends to zero by reverse martingale convergence.

For a general standard system, choose an increasing sequence of finite
partitions generating the full $\sigma$-algebra, successively incorporating a
countable family of generators of $\Pi$. The Pinsker algebra of the factor
generated by the names of each partition is the intersection of that factor
with $\Pi$, since pulling back a partition preserves its entropy. These
intersections increase to $\Pi$. Approximate the inputs by their conditional
expectations on the finite partitions. Martingale convergence also gives
convergence of the corresponding Pinsker projections. By telescoping and
boundedness, the resulting errors in the correlations are uniform in $d$. This
proves \eqref{eq:pinsker}.

\paragraph{The tail identity.}
We give a direct proof of the tail identity used above. Denote by
$\alpha_{[a,b)}$ the join of the observations of a partition
$\alpha$ at integer times in $[a,b)$, by $\mathcal P_-$ the strict
past of $\alpha$, and by $\mathcal B_\beta$ the factor of all names
of a partition $\beta$. For finite $\alpha,\beta$ the chain rule gives
\begin{equation}\label{weak:entropy-rate}
 h(T,\alpha\vee\beta)-h(T,\beta)
   =H(\alpha\mid\mathcal P_-\vee\mathcal B_\beta).
\end{equation}
Indeed, the difference on the left is the limit of
$N^{-1}H(\alpha_{[0,N)}\mid\beta_{[0,N)})$. Before averaging, the $j$th term in
the chain rule expansion is
$H(\alpha\mid\alpha_{[-j,0)}\vee\beta_{[-j,N-j)})$.
For $L\le j\le N-L$ this lies between the right side of
\eqref{weak:entropy-rate} and
$H(\alpha\mid\alpha_{[-L,0)}\vee\beta_{[-L,L)})$.
First let $N$ and then $L$ tend to infinity.

If $\alpha$ is generating, interchanging $\alpha$ and $\beta$ in
\eqref{weak:entropy-rate} gives $h(T,\alpha\vee\beta)=h(T,\alpha)$.
Taking the trivial partition for $\beta$ also gives
$h(T,\alpha)=H(\alpha\mid\mathcal P_-)$. Hence a finite partition
measurable in the remote past has zero entropy rate, since all its
names belong to $\mathcal P_-$. Conversely, if $h(T,\beta)=0$,
then conditioning on $\mathcal B_\beta$ in addition to $\mathcal P_-$
does not change the conditional distribution of $\alpha$, by strict
concavity of entropy. Applying the same equality at successive times
and using the chain rule shows that every finite future block starting
at zero is independent of $\mathcal B_\beta$ given $\mathcal P_-$.
The past and the future together generate the full algebra. Thus each $\mathcal
B_\beta$-measurable indicator equals its conditional expectation given
$\mathcal P_-$. By invariance it is measurable with respect to every earlier
past. This proves the tail identity. For background on conditional entropy, see
\cite{Walters}.

Applying \eqref{eq:W} to the atomless measures $e(-n_0t)\,dt$ shows that each
Wiener test assigns asymptotically zero mass to every fixed finite set. Thus
the error in \eqref{eq:pinsker} tends to zero in absolute mean along every
Wiener test. We shall apply this scalar estimate to a relative square.

\subsection{Entropy of compact towers}\label{sec:compact-entropy}
We recall the entropy properties needed below. For a finite partition $\alpha$,
the conditional Shannon entropy $H(\alpha\mid\mathcal B)$ is the integral of
$-\sum_i p_i\log p_i$, where the $p_i$ are the conditional probabilities of the
atoms of $\alpha$ and $0\log 0=0$. By subadditivity the entropy rate
$h(T,\alpha)$ is the limit of
$N^{-1}H(\bigvee_{j=0}^{N-1}T^{-j}\alpha)$.
A system has zero entropy if every finite partition has rate zero.
Finite joinings of zero-entropy systems have zero entropy by
subadditivity on coordinate partitions and approximation.
The same holds for increasing joins, since
$h(T,\alpha)\le h(T,\beta)+H(\alpha\mid\beta)$.

\begin{lemma}\label{foundation:entropy}
An ergodic compact extension of a zero-entropy base has zero entropy.
In particular, every ergodic measure-distal system has zero entropy
(cf.~\cite{Parry68}).
\end{lemma}

\begin{proof}
Write $\mathcal B$ for the base. Given a finite partition $\alpha$ and a block
length $l$, condition the $\alpha$-names on the observations of a finite base
partition $\beta$ at all times. Divide the names into consecutive blocks of
length $l$ and retain in each block only the initial base observation. The
chain rule gives
\[
 h(T,\alpha)\le h(T,\beta)
   +l^{-1}H\left(\bigvee_{j=0}^{l-1}T^{-j}\alpha\ \middle|\ \beta\right).
\]
Let $\beta$ range over an increasing sequence of finite partitions generating
$\mathcal B$. The first term vanishes, and the conditional entropy converges to
the entropy conditioned on $\mathcal B$.

By approximation it suffices to consider $\alpha$ obtained by
partitioning the joint frame vector of a finite list of invariant
modules, together with a finite base partition. The frame vector takes values
in a compact product of spheres. The dynamics act by isometries on this
product, since each frame is transported by a unitary matrix depending only on
the base point.
We may use finite partitions whose boundaries have measure zero under the law
of the vector. Such partitions generate the Borel algebra, since for each
centre only countably many radii give spheres of positive measure. Given the
entire base and a nearest point to the initial vector in a finite
$\epsilon$-net, we can predict the vector at every time to within $\epsilon$.
At each time the probability of misidentifying the atom is at most the measure
$p_\epsilon$ of the $\epsilon$-neighbourhood of the partition boundaries. By
stationarity and the choice of boundaries, this bound tends to zero. One may
also bound the error using the union of the thin shells around the defining
spheres. For sufficiently small $\epsilon$, encoding the error indicator and,
in the event of an error, the true atom contributes at most
$H_2(p_\epsilon)+p_\epsilon\log|\alpha|$ to the entropy per time step, where
$H_2$ denotes binary entropy. Encoding the net point contributes at most the
logarithm of the cardinality of the net per block. Dividing by $l$ and letting
first $l$ tend to infinity and then $\epsilon$ tend to zero proves the first
assertion. Induction along the distal tower gives the second.
\end{proof}

\subsection{Relative disjointness}
To apply the scalar estimate to the relative square, we first identify the
relevant distal factor. We recall the relative mixing properties needed for
this purpose, allowing the base to be nonergodic. For a factor map $Y\to U$,
write $\eta_u$ for the conditional measure over $u$. The relatively independent
square has law $\int\eta_u\otimes\eta_u\,d\mu(u)$. Relative weak mixing means
that every invariant function on this square is measurable with respect to the
invariant algebra of $U$. Equivalently, for bounded $f,g$ with
$\E(f\mid U)=0$,
\begin{equation}\label{weak:criterion}
 \lim_{N\to\infty}\frac1N\sum_{n=1}^N
 \|\E(g\,T^n f\mid U)\|_2^2=0.
\end{equation}
Indeed, apply the mean ergodic theorem on the square to
$f\otimes\bar f$ and test against $g\otimes\bar g$. Conversely, the criterion
with $g=\bar f$ implies that the invariant projection of $f\otimes\bar f$
vanishes. Polarisation gives the same conclusion for tensors with both entries
centred. Since any nonzero centred invariant vector in $Y$ would violate the
criterion, tensors with exactly one centred entry also have zero invariant
projection. Truncation and centring extend the argument to invariant vectors in
$L^2$.

The criterion is preserved under relatively independent base change. It is also
preserved under conditionally independent products of such extensions over a
joining of their bases. For products of bounded functions, expand the centred
input into terms with at least one centred coordinate. Each conditional pair
integral then factors. Its squared modulus is bounded by a constant times the
squared modulus of the factor corresponding to a centred coordinate.
Approximation gives the assertion for all bounded inputs.

By the relative Furstenberg--Zimmer theorem (Lemma~\ref{foundation:tower}),
there is a largest relatively distal intermediate factor over which the
extension is relatively weakly mixing. This factor contains the invariant
algebra, since each invariant function generates a module of rank at most one.
Adjoining additional base data to a distal tower preserves relative distality
over the enlarged base. Indeed, the generating sections of each module satisfy
the same finite system of transformation equations. Their fibre spans remain
invariant, although their ranks may decrease.

\begin{lemma}[Relative disjointness]\label{lem:rel-disjoint}
Every joining of a relatively weakly mixing extension and a relatively
distal extension over a common base is relatively independent over
that base.
\end{lemma}

\begin{proof}
For a single compact extension, conditional expectation from the compact
extension to the relatively weakly mixing extension is a base-linear
intertwiner. The images of finite-rank
modules, after subtracting their base means, span invariant fields
of bounded finite rank in the centred spaces. If such a field were nonzero, it
would admit a measurable orthonormal frame $v_1,\ldots,v_r$ on an invariant set
of positive measure and constant positive rank. The square kernel
$\sum_jv_j\otimes\bar v_j$ on this set, extended by zero elsewhere, would be
nonzero and invariant, contradicting relative weak mixing. Thus the conditional
expectations coincide with the base means. For a tower, relative independence
at a given stage identifies the joining at that stage with a base change of the
relatively weakly mixing extension. The same argument therefore applies at the
next stage. Density gives the assertion at limit stages.
\end{proof}

\subsection{Removal of the entropy restriction}
We first derive a scalar estimate for arbitrary entropy and then
apply it on a relative square. Recall that $\Js$ consists of bounded
sequences whose absolute means tend to zero along every Wiener
test. In particular it contains $c_0(\Z)$.

\begin{corollary}\label{cor:distal-seq}
Let $D$ be the maximal distal factor of an ergodic system $X$.
For any finite list $I$ of distinct integer slopes and bounded inputs,
write $a_{\mathbf f}(n)=\int\prod_{i\in I}T^{in}f_i\,d\mu$. Then
\begin{equation}\label{eq:dist-seq}
 a_{\mathbf f}-a_{\E(\mathbf f\mid D)}\in\Js .
\end{equation}
\end{corollary}

\begin{proof}
By \eqref{eq:pinsker}, projection onto the Pinsker factor changes the
correlation by a sequence in $c_0(\Z)$. Every distal factor has zero entropy by
Lemma~\ref{foundation:entropy}. Thus $D$ is also the maximal distal factor of
the Pinsker system, and the extension of $D$ to the Pinsker system is
relatively weakly mixing by Furstenberg--Zimmer. Decompose each projected
function as the sum of its conditional expectation on $D$ and a centred part.
For each term with a centred input, the absolute value of the scalar integral
is bounded by the $L^2$ norm of the conditional expectation of the product on
$D$. The assertion follows from Theorem~\ref{thm:zero-entropy} and
Cauchy--Schwarz with respect to the sampling measure.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:relative}]
Let $Y/U$ be as in the theorem, with no entropy assumption.
The relatively independent square $Z=Y\times_U Y$ is ergodic and
$Z/U$ is relatively weakly mixing. Put
$F_i=f_i\otimes\overline{f_i}$. By relative independence,
\[
 b(n)=\int_Z\prod_{i\in J}T^{in}F_i .
\]
If $\E(f_i\mid U)=0$, then $\E(F_i\mid U)=0$. Now $D(Z)\vee U$
is relatively distal over $U$ by base change. Since it is an
intermediate factor of a relatively weakly mixing extension,
Lemma~\ref{lem:rel-disjoint} gives $D(Z)\vee U=U$. In particular, the
projection of $F_i$ onto $D(Z)$ vanishes. Applying
Corollary~\ref{cor:distal-seq} to the displayed correlation yields $b\in\Js$,
as required in \eqref{eq:main-mixing}.

For the absolute assertion, take the one-point base and expand each function
about its mean. The constant term is the product of the means. Every other term
has a centred entry, so the asserted convergence follows from
\eqref{eq:main-mixing} and Cauchy--Schwarz with respect to $p_m$.
\end{proof}

\section{A minimal failure of relative mixing along Wiener tests}\label{sec:relative}
We prove Theorem~\ref{thm:zero-entropy} by contradiction. Minimality of the
number of slots in a counterexample forces independence on proper subtuples. To
compare distinct completions of a proper subtuple, we require certain
conditional expectations to be preserved under extensions. The saturation
argument at the end of this section ensures this stability.

We outline the role of the labels associated with the resulting witness.
Proposition~\ref{prop:deterministic-blocks} yields a nonempty family of finite
blocks of nonzero labels. The commutation relations of
Proposition~\ref{prop:commute} allow us to apply
Proposition~\ref{prop:block-spectral}, which describes the action of time on
the block indices by integer powers with bounded rounding errors. By
Corollary~\ref{cor:no-rounded-labels}, the group generated by each resulting
invariant family is trivial. We give the final deduction in
Section~\ref{sec:completion}.

In Sections~\ref{sec:relative}--\ref{sec:bounded-rounding}, $P$ denotes a
relatively distal factor of a joining. This differs from the use of $P$ for the
pro-nilfactor in the distal argument.

Recall the definition \eqref{eq:W} of a Wiener test and the ideal
$\Js$ from Section~\ref{sec:intro} and
Lemma~\ref{lem:Js-basic}. By decomposing a measure into its real and imaginary
parts and then into positive and negative parts, we may restrict \eqref{eq:W}
to atomless probabilities. For bounded sequences, the absolute first and second
moments give equivalent definitions of $\Js$.

To compare the sampled pairs, we first isolate the frequencies at which the
Fourier transforms of the test may fail to tend to zero. Countability of the
exceptional set ensures that the associated rotation is metrizable.

\subsection{Extracting a countable exceptional spectrum}
\begin{lemma}\label{lem:countable}
Every Wiener test has a subsequence for which
\[
 B_m(t)=\sum_{n\in\Z} p_m(n)e(nt)\longrightarrow B(t)
 \quad\text{at every }t\in\T,\qquad
 \{t:B(t)\ne0\}\ \text{is countable}.
\]
Conversely, pointwise convergence to zero outside a countable set suffices for
\eqref{eq:W}.
\end{lemma}
\begin{proof}
Integrating $B_m(s-t)$ against $\sigma\otimes\bar\sigma$ proves the converse.
For the forward implication, we first observe that
\begin{equation}\label{eq:weak-nonatomic}
 \int B_m(t)\,d\sigma(t)\longrightarrow 0
 \qquad(\sigma\text{ finite atomless}),
\end{equation}
by \eqref{eq:W} and Cauchy--Schwarz. To extract the subsequence, we use the
Ramsey-theoretic argument underlying Rosenthal's $\ell^1$ theorem
\cite{Rosenthal}.

Let $g_m$ be the real or imaginary part of $B_m$. Suppose that $(g_m)$ has no
pointwise convergent subsequence. Then there exist rational $a<b$ and an
infinite index set $M$ such that every infinite subset of $M$ admits a point at
which the values are at most $a$ infinitely often and at least $b$ infinitely
often. Otherwise one could successively pass to subsequences excluding this
oscillation for each rational pair. Boundedness would then imply pointwise
convergence along a diagonal subsequence.

Consider the family $\mathcal C$ of infinite increasing subsequences
of $M$ admitting a point of $\T$ at which the values at odd positions
are at most $a$ and those at even positions are at least $b$. By compactness of
$\T$, this family is closed in the topology of agreement on finite initial
segments. Every infinite subset of $M$ contains a member of $\mathcal C$. Thus
the closed case of the Galvin--Prikry theorem \cite{GP} gives an infinite
$M'\subset M$ all of whose infinite subsets belong to $\mathcal C$.

For completeness, let $\mathcal A$ be the family of finite initial
segments that preclude membership in $\mathcal C$. An infinite tail
$L$ after a finite segment $s$ \emph{accepts} $s$ if for every
infinite $L'\subset L$ the concatenation $s,L'$ has a prefix in
$\mathcal A$. It \emph{rejects} $s$ if no infinite subset accepts
$s$. Both properties are inherited by infinite subsets, and every infinite tail
has an infinite subset that either accepts or rejects $s$. First decide the
empty segment. Then select elements recursively, restricting the remaining tail
at each step to decide every subset of the elements selected so far. For each
finite subset of the resulting infinite set, the tail following that subset
decides it. The empty segment is rejected because every infinite set contains a
member of
$\mathcal C$. For any rejected $s$, all but finitely many possible
next elements give rejected extensions. Otherwise the infinite set
of accepting choices would accept $s$, by considering the first
element of each infinite subset. Choose a further subsequence
recursively so that every finite subset is rejected. None can belong
to $\mathcal A$, so closedness gives the required $M'$.

Retain every second element of $M'$. Every assignment of the two inequalities
to the retained indices is realised at a single point. Indeed, one may
prescribe the parities of their positions by inserting or omitting an unused
index before the first retained index and in each subsequent gap.

At least one of the two inequalities fixes the sign and bounds the absolute
value away from zero. Impose this inequality on every even term of the retained
sequence. The resulting compact set is uncountable, since all binary
assignments to the odd terms are possible and distinct assignments give
disjoint sets. By the perfect set theorem \cite{Kechris}, this set supports an
atomless probability, contradicting \eqref{eq:weak-nonatomic} along the even
terms.
Applying this argument successively to the real and imaginary parts yields a
pointwise limit. The limit is Borel and integrates to zero against every
atomless probability by bounded convergence. Its nonzero set must be countable,
since otherwise a signed real or imaginary part would be bounded below by a
positive constant on an uncountable Borel set.
\end{proof}

If a Wiener test witnesses a failure of \eqref{eq:relative-seq}, choose
$\epsilon>0$ and first pass to a subsequence on which
$\sum_n p_m(n)b(n)\ge\epsilon$ for every $m$, with $b$ as in
\eqref{eq:main-mixing}. Apply Lemma~\ref{lem:countable} to this
subsequence and relabel the resulting test as $(p_m)$.
Let $\Delta\subseteq\T$ be the
countable subgroup generated by the exceptional frequencies and $\Q/\Z$,
enlarged to contain all division preimages. Equivalently, take the inverse
image of the rational span of the exceptional frequencies in $\T/(\Q/\Z)$.
Throughout the relative argument we write
\[
 R=\widehat{\Delta_{\rm disc}},\qquad
  \langle \xi,\omega\rangle=e(\xi)\quad(\xi\in\Delta).
\]
The element $\omega$ generates a dense subgroup of $R$. By convergence of their
Fourier coefficients, the laws of $n\omega$ under $p_m$ converge weakly to a
probability $\nu$. Rescaling the sample by a nonzero integer preserves these
conclusions with the same $\Delta$ and the corresponding pushforward of $\nu$.
Such a dilation preserves \eqref{eq:W}, since the induced map on $\T$ is
finite-to-one.

\subsection{Saturation of a minimal counterexample}

\paragraph{The class of systems.}
Write $T$ and $S$ for the transformations on $Y$ and $U$, respectively, $\mu$
for the law on $U$ and $\eta_u$ for the fibre law on $Y$. We may assume that
$U$ contains the rotation $z\mapsto z+\omega$ on $R$ from the preceding
subsection. Indeed, take an ergodic component of the product of $U$ with this
rotation and pull back the extension by relative independence. The resulting
extension remains relatively weakly mixing and has zero entropy. This
construction preserves all single-system integrals and pulls back the
conditional expectation of the product to the enlarged base.

\paragraph{Minimality.}
Fix any free ultrafilter $\mathfrak u$ on the indices of this test.
Thus $\lim_{m\to\mathfrak u}\sum_n p_m(n)b(n)\ge\epsilon$ for the
original witness.
For a finite slope set $I$ and a system $Y$ of law $\rho$ define
\[
 m_I(Y)=\lim_{m\to\mathfrak u}\sum_{n\in\Z} p_m(n)
       \big(y\mapsto(T^{in}y)_{i\in I}\big)_*\rho.
\]
We take weak limits in compact metric models. Since the marginals are fixed,
approximation in $L^1$ by uniformly bounded continuous functions gives the
corresponding limit for every bounded product test. These limits determine the
measure, imply invariance under the diagonal action and ensure that the
construction commutes with measurable factor maps. We use the same ultrafilter
for all systems and their extensions.

For the minimality argument, set
\[
 Q_I(Y/U;h)=\lim_{m\to\mathfrak u}\sum_{n\in\Z} p_m(n)
      \left\|\E\left(\prod_{i\in I}T^{in}h_i\mid U\right)\right\|_2^2.
\]
On $Y^{[2]}=Y\times_UY$, relative independence gives
\[
 Q_I(Y/U;h)=\int\prod_{i\in I}
    (h_i\otimes\overline{h_i})(z_i)\,dm_I(Y^{[2]})(\mathbf z).
\]
The extension $Y^{[2]}/U$ belongs to our class, and each tensor in the
integrand is centred over $U$ whenever $h_i$ is. Expanding the original
functions into their base and centred parts yields a nonempty list $I$ of
centred entries with $Q_I>0$. Indeed, the sampled conditional $L^2$ norm of
each term with centred entries indexed by $I$ is bounded in the limit by a
constant times $Q_I^{1/2}$, since the remaining multipliers are bounded and
base measurable. The term without centred entries vanishes identically, so the
assertion follows from the triangle inequality in $L^2(p_m\otimes\mu)$.

Choose $k=|J|$ minimal among all systems in the class and all slope sets $J$
for which some product of bounded functions centred over $U$ has nonzero
integral under $m_J(Y)$. In particular, $Q_I=0$ for every shorter nonempty
centred list in every system in the class. A single centred function has zero
integral. For two slots, the integral is an average of a matrix coefficient
evaluated at a nonzero multiple of $n$. Its spectral measure is atomless, since
relative weak mixing excludes eigenfunctions orthogonal to the base. Thus
\eqref{eq:W} and Cauchy--Schwarz after dilation imply that the integral
vanishes. Hence $k\ge3$.

Translate the slopes so that they include zero, then divide them by the
positive greatest common divisor $g$ of their differences and push $p_m$
forward under $n\mapsto gn$. Translation preserves the integral, and
multiplying the slopes by $g$ would convert any shorter witness after dilation
into a shorter witness before dilation. We retain the notation $J,p_m,\nu$ for
the normalised data and write $m(Y)=m_J(Y)$.

For any such $Y/U$ and any $D\subsetneq J$, the coordinates in $D$
under $m(Y)$ have conditional law $\bigotimes_{i\in D}\eta_{u_i}$
given the full base tuple $\mathbf u$. Indeed, test against a product
of bounded functions of the $u_j$ and expand the functions in $D$
as before. The integral of a term with nonempty centred list
$I\subseteq D$ has modulus at most a constant times $Q_I^{1/2}=0$.
Only the product of base expectations remains. Write
\[
 P=P(Y)=\text{the maximal relatively distal factor of }m(Y)\text{ over }U^J .
\]
By Lemma~\ref{lem:rel-disjoint} and base change, the same product formula holds
conditionally on $P$. Let $\pi$ denote the law of $p\in P$ and $\lambda_p$ the
conditional law of the tuple given $p$. Write $s=s(p)\in\Omega$ for the ergodic
component index, with law $\tau$. The corresponding disintegrations are
\[
 \pi=\int\pi_t\,d\tau(t),\qquad
 m(Y)=\int \lambda^t\,d\tau(t),\qquad
 \lambda^t=\int\lambda_p\,d\pi_t(p).
\]
By ergodicity, each marginal of $\lambda^t$ agrees with the original law for
almost every $t$. The extension of the restricted parameter factor $P_t$ in
$\lambda^t$ is relatively weakly mixing. Indeed, disintegrate the relative
square over $P$ with respect to the common component index. Its invariant
functions are $P$-measurable and hence depend only on this index. The
conditional measures, which are precisely the relative squares over $P_t$, are
therefore ergodic almost surely.

\paragraph{Saturation.}
Call a factor map $Y'/U'\to Y/U$ within this class admissible if it
respects the maps to the bases and the conditional law of $Y$ given
$U'$ is $\eta_u$. The tower property of conditional expectation gives closure
under composition. For each system $Y/U$, consider the following choices of a
factor $\mathcal F(Y/U)$ of $m(Y)$,
\[
 P,\qquad O_D=\sigma(y_i:i\in D),\qquad P\vee O_D
 \qquad (D\subsetneq J).
\]
Their pullbacks lie in the corresponding factors of every admissible
extension. For $P$ this follows by adjoining the new base tuple to
the pulled-back relatively distal tower. We claim that one can choose a witness
such that, for every admissible extension and each choice of factor,
\begin{equation}\label{eq:saturation}
 \E_{m(Y')}[F\mid\mathcal F(Y'/U')]
    =\E_{m(Y)}[F\mid\mathcal F(Y/U)]
 \qquad(F\in L^2(m(Y))).
\end{equation}
Here and below we identify functions on a factor with their pullbacks. In
particular, the assertion for $O_D$ involves no conditioning on $P$.

First consider an inverse sequence of admissible maps. Its countable
inverse limit $Y_\infty/U_\infty$ is ergodic and has zero entropy.
For a bounded $f$ from stage $j$ its projection onto any later base
is $\E(f\mid U_j)$, and hence so is its projection onto $U_\infty$
by martingale convergence. This proves admissibility of all the
limit maps. Applied to products $gT^n f$ from a single stage it also
gives the ordinary relative weak mixing criterion at the limit by
density. The coordinate maps carry $m(Y_\infty)$ to each $m(Y_j)$,
and the union of their pulled-back $L^2$ spaces is dense because the
stage tuples generate the limit tuple.

Starting from the witness, choose at each stage a countable dense set of
bounded tests in the $L^2$ space of the tuple. By a diagonal enumeration,
consider each pair consisting of a test and a choice of $\mathcal F$ infinitely
often at subsequent stages. At step $n$, for the pair $(F,\mathcal F)$ under
consideration, choose an admissible extension $Y_{n+1}/U_{n+1}$ of the current
system such that
\[
 e_{n+1}\ge \sup_{Z/V\to Y_n/U_n}
     \|\E_{m(Z)}(F\mid\mathcal F(Z/V))\|_2^2 -2^{-n},
 \quad
 e_j=\|\E_{m(Y_j)}(F\mid\mathcal F(Y_j/U_j))\|_2^2 ,
\]
where the supremum is over admissible maps. This maximisation of
conditional expectation norms adapts the energy argument of
\cite[Section~3]{OAI}. For an admissible
extension of the limit with corresponding energy $e'$, inclusion
of factors and composition give
\[
  0\le e'-e_\infty\le e'-e_{n+1}\le 2^{-n}
\]
at each step corresponding to this pair. Thus $e'=e_\infty$, and the
Pythagorean identity gives equality of the two projections. Density yields
\eqref{eq:saturation} at the limit. By admissibility the original functions
remain centred, and by functoriality their product integral is unchanged. We
take this limit as our witness.

\section{Ergodicity of the pair measures over the Kronecker factor}
\label{sec:pair-ergodicity}
The conditional square argument takes place on individual ergodic components of
a limiting joining. A formula for a pair marginal of the joining need not hold
on its ergodic components. We show that the pair law conditioned on the
Kronecker increment is ergodic for almost every sampled increment.

Let \((U,S,\mu)\) be an ergodic standard probability system with
Kronecker factor \((K,k\mapsto k+\alpha,m_K)\).
Write \(\mu=\int_K\mu_k\,dm_K(k)\) for its disintegration.
For \(h\in K\) set
\[
 \zeta_h=\int_K\mu_k\otimes\mu_{k+h}\,dm_K(k).
\]
These measures are invariant under \(S\times S\).
The distribution of the shifts for which we require ergodicity may be singular.

\begin{lemma}\label{lem:K-gap}
Let \(\tau_K\) be any weak subsequential limit of the laws of \(n\alpha\) under a Wiener test
\(p_m\) on the integers. For every probability \(\eta\ll\tau_K\) and every nonzero integer
\(c\),
\[
 \limsup_{\chi\to\infty\text{ in }\widehat K}
 \left|\int_K\chi(c\delta)\,d\eta(\delta)\right|<1.
 \tag{K}\label{eq:K-gap}
\]
\end{lemma}
\begin{proof}
Evaluation at $\alpha$ embeds $\widehat K$ into the circle, so multiplication
by $c$ has finite kernel. It therefore suffices to consider $c=1$. If the
assertion fails, one can extract a sequence of distinct characters converging
to a common phase in $L^2(\eta)$ and whose values at $\alpha$ converge in the
circle. Taking pairwise quotients and inverting them if necessary gives
nontrivial characters $\psi$ with $\|\psi-1\|_{L^2(\eta)}$ arbitrarily small
and $\psi(\alpha)=e(x)$ for arbitrarily small positive $x$.

Choose such $\psi_h$ and positive $x_h$ successively, with $x_1<1/4$ and $x_{h+1}<x_h/4$, making $\sum_h\|\psi_h-1\|_{L^1(\eta)}<1/32$. For every $h$ the open set
\[
 O_h=\{\delta:\ \sum_{i\le h}|\psi_i(\delta)-1|<1/8\}
\]
has $\eta$-measure at least $3/4$. By absolute continuity its $\tau_K$-measure
is bounded below by a fixed $\epsilon>0$. Once $\psi_h$ has been chosen, weak
convergence allows us to select a sufficiently large index $m_h$ along the
subsequence with $p_{m_h}\{n:n\alpha\in O_h\}>\epsilon/2$. Require each
subsequent $x_i$ to satisfy $|e(nx_i)-1|<2^{-i-4}$ on all previously selected
finite supports. For independent Bernoulli variables $B_h$ of parameter $1/2$,
the law $\sigma$ of $\sum_h B_h x_h$ is atomless by the geometric decrease of
the coefficients. For every $n$ in the support of $p_{m_h}$ with $n\alpha\in
O_h$, telescoping shows that each subsum phase differs from one by less than
$1/4$. Hence $|\widehat\sigma(n)|\ge3/4$ on this event for all $h$,
contradicting \eqref{eq:W}.
\end{proof}

\begin{proposition}\label{prop:pair-ergodicity}
Suppose \(\tau_K\) satisfies \eqref{eq:K-gap}. For any nonzero integer
\(c\), the system \((U^2,S\times S,\zeta_{c\delta})\) is ergodic for
\(\tau_K\)-almost every \(\delta\).
\end{proposition}

\begin{proof}
Put \(\mathcal H_k=L^2(\mu_k)\ominus\C 1\). We use the unitary
transport from \(\mathcal H_k\) to \(\mathcal H_{k+\alpha}\) given
by composition with \(S^{-1}\). A finite-rank invariant subbundle
has a measurable orthonormal frame in which this transport has
matrix \(A(k)\). Its rank is constant by ergodicity. Write
\(A_n(k)=A(k-\alpha)\cdots A(k-n\alpha)\) for the transport
ending at \(k\), for \(n\ge 1\).

We first reduce the problem to matrix cocycles. If \(\zeta_h\) is nonergodic,
choose a nonzero invariant function of mean zero. Its conditional expectations
onto the two coordinates vanish by ergodicity of \(\mu\). Since either
coordinate determines the base point \(k\), the fibre kernels of this function
define an invariant field of
Hilbert--Schmidt operators from \(\mathcal H_{k+h}\) to
\(\mathcal H_k\). One may identify the second tensor factor with
the conjugate Hilbert space by complex conjugation.
The largest singular value is constant and positive almost everywhere.
Its finite-dimensional singular spaces are measurable invariant
subbundles, and the normalised operator identifies them unitarily.
Taking a nonzero invariant subbundle of least rank on one side and
its image on the other gives equivalent irreducible bundles.
Here irreducibility means absence of proper nonzero measurable
invariant subbundles.

Only countably many equivalence classes of such irreducible bundles
occur in \(\mathcal H\). Indeed, the projection of one bundle onto another is
an intertwiner. By polar decomposition and irreducibility, any nonzero such
intertwiner induces an equivalence. Inequivalent bundles therefore yield
mutually orthogonal nonzero spaces of sections in a separable Hilbert space.
Choose a representative and a frame in each class. Translating the bundle at
\(k+h\) back by \(h\) gives a bundle from the same list up to equivalence.

Consequently, if the assertion fails, there exist fixed representatives \(A,B\)
of equal rank \(d\) such that, for a set of \(\delta\) of positive measure,
there are unitary intertwiners \(C_\delta(k)\) satisfying
\[
 A(k) C_\delta(k)=C_\delta(k+\alpha)B(k+c\delta).
 \tag{P}\label{eq:pair-int}
\]
The set of parameters admitting such an intertwiner is measurable, and the
intertwiners admit a measurable choice. Indeed, on the separable space of
square-integrable matrix fields the unitary defined by
\[
 (V_\delta F)(k+\alpha)=A(k)F(k)B(k+c\delta)^*
\]
has measurable matrix coefficients in \(\delta\). Its invariant
projection is a strong limit of Ces\`aro averages. Project a countable
dense list and take the first nonzero projection wherever one exists.
Its polar part is unitary by irreducibility, giving the required
measurable field. Denote by \(\eta\) the normalised restriction of
\(\tau_K\) to this positive-measure set.

Use the normalised matrix inner product
\(\langle D,E\rangle=d^{-1}\operatorname{tr}(DE^*)\).
Define
\[
 g^A_{n,m}(k)=\langle A_n(k),A_m(k)\rangle,
 \qquad g^B_{n,m}(k)=\langle B_n(k),B_m(k)\rangle .
\]
As both \(n\alpha,m\alpha\) tend to zero,
\begin{align}
 \|g^A_{n,m}(k)-g^B_{n,m}(k+c\delta)\|_{L^2(m_K\otimes\eta)}
   &\longrightarrow 0, \label{eq:pair-gram}\\
 \|g^A_{n,m}(k+\alpha)-g^A_{n,m}(k)\|_{L^2(m_K)}
   &\longrightarrow 0 . \label{eq:pair-almost}
\end{align}
Indeed, the identities
\[
 A_n(k)=C_\delta(k) B_n(k+c\delta) C_\delta(k-n\alpha)^*,
 \qquad
 A_n(k+\alpha)=A(k)A_n(k)A(k-n\alpha)^*
\]
follow by iteration and cancellation. In the first identity replace
the final factor by \(C_\delta(k)^*\), and in the second by
\(A(k)^*\). Translation is strongly continuous in the indicated
\(L^2\) spaces, so the errors tend to zero for both \(n,m\).
The common left and right unitary factors preserve the inner product.

For any \(f,g\in L^2(K)\), Parseval and minimisation over the
Fourier coefficients of \(g\) give
\[
 \int |f(k)-g(k+c\delta)|^2\,dm_K(k)\,d\eta(\delta)
 \ \ge\ \sum_{\chi\in\widehat K}|\widehat f(\chi)|^2
 \left(1-\left|\int\chi(c\delta)\,d\eta(\delta)\right|^2\right).
\]
By \eqref{eq:K-gap} and \eqref{eq:pair-gram}, the total squared Fourier mass of
\(g^A_{n,m}\) outside a fixed finite set tends to zero. Each remaining
nontrivial Fourier coefficient tends to zero by \eqref{eq:pair-almost}, since
\(\chi(\alpha)\ne1\). Thus
\[
 \left\|g^A_{n,m}-\int g^A_{n,m}\,dm_K\right\|_2\longrightarrow0
 \qquad (n\alpha,m\alpha\to0).
 \tag{G}\label{eq:pair-flat}
\]

For the chosen frame \(e_1,\ldots,e_d\), considered as functions on
\(U\), the entries of \(A_n(k)\) compare the transported frame at
\(k-n\alpha\) with the frame at \(k\). Thus the mean of \(g_{n,m}^A\) is
\[
 d^{-1}\sum_{j=1}^d
 \langle e_j\circ S^{-n},e_j\circ S^{-m}\rangle_{L^2(\mu)}
\]
with the same inner product convention. Each \(e_j\) is orthogonal
to the Kronecker factor, so by Wiener's lemma \cite{Katznelson} the squared modulus
of this mean tends to zero in Ces\`aro average as a function of \(n-m\).

Fix \(L>d^2\). By unique ergodicity of the rotation, the positive return times
to any neighbourhood of zero in \(K\) have positive lower density. Choose
return times \(n_1,\ldots,n_L\) successively so that all off-diagonal means are
arbitrarily small. For each fixed positive tolerance, each previously chosen
time excludes only a set of density zero. As the neighbourhood shrinks to zero
and the tolerance tends to zero, \eqref{eq:pair-flat} implies that all
off-diagonal inner products of the endpoint matrices tend to zero in
\(L^2(m_K)\). For each \(k\), however, the Gram matrix of these \(L\) unit
vectors has trace \(L\) and rank at most \(d^2\). By Cauchy--Schwarz applied to
its nonzero eigenvalues, the sum of the squared moduli of its entries is at
least \(L^2/d^2>L\), contradicting the integrated limit \(L\).
\end{proof}

\begin{corollary}\label{cor:component-pairs}
Let \(J\subset\Z\) be finite with \(0\in J\) and \(\gcd(J)=1\).
For a Wiener test \((p_m)\), let \(\lambda\) be any subsequential limit,
against products of bounded measurable functions, of the laws of
\((S^{jn}x)_{j\in J}\), where \(x\sim\mu\) and \(n\sim p_m\) are independent.
Write \(\lambda=\int\lambda^t\,d\tau(t)\) for its ergodic decomposition
under the diagonal action. Let \(\delta_t\) be the Kronecker increment
on the component indexed by \(t\), and let \(\tau_K\) be its distribution.
For distinct \(a,b\in J\), the \((a,b)\)-marginal of \(\lambda^t\) is
\(\zeta_{(b-a)\delta_t}\) for almost every \(t\).
\end{corollary}

\begin{proof}
By B\'ezout's identity, an integral linear combination of the Kronecker
coordinate differences from slot zero recovers \(n\alpha\) in each
sampled law. This combination is invariant under the diagonal action
and has value \(\delta_t\) on almost every component of \(\lambda\).
Thus the laws of \(n\alpha\) converge weakly to \(\tau_K\) along the
chosen subsequence. For \(c=b-a\), the conditional law of the pair
under \(\lambda\) given the increment \(\delta\) is \(\zeta_{c\delta}\).
Indeed, replacing either
function in the pair integral by its Kronecker projection incurs an error
tending to zero in absolute mean. For the orthogonal part, the spectral theorem
expresses the correlation as a Fourier coefficient of an atomless measure, so
the estimate follows from \eqref{eq:W} and Cauchy--Schwarz. For the projected
functions we use strong continuity of translations on \(L^2(K)\). The argument
remains valid with any bounded continuous weight depending on the increment,
proving the claimed conditional law. By Proposition~\ref{prop:pair-ergodicity}
this law is ergodic almost surely. Its disintegration with respect to the finer
component index is therefore almost surely constant.
\end{proof}

\section{The conditional square and its character lines}\label{sec:rows}
We now analyse the dependence that can persist in a full tuple on a fixed
ergodic component when every proper subtuple is relatively independent. The
conditional square construction yields lines of unimodular functions on the
fibres. At least one nonconstant line must occur, since otherwise the centred
product integral would vanish.

Consider the saturated counterexample. For this fixed system $Y$, the
ultrafilter limit $m_J(Y)$ is a subsequential limit by compact
metrizability of the space of joinings. We may therefore apply
Corollary~\ref{cor:component-pairs} to $Y$. By relative weak mixing,
$U$ and $Y$ have the same Kronecker group $K$. The tuple determines
both the increment $\delta_t$ on $K$ and its image $\theta_t$ in
$R=\widehat{\Delta_{\rm disc}}$. Projection from $\lambda^t$ gives
the corresponding pair marginal in $\pi_t$.

We shall also use an unconditional description of the sampled pair law on any
ergodic system containing the rotation $R$. At distinct slopes $i,j$, the two
$R$-coordinates have the form $z,z+(j-i)\theta$, where $z$ has Haar law and
$\theta$ is independent of $z$ with law $\nu$. Conditional on these
coordinates, the original points are independent with their respective
conditional laws. Indeed, the spectral measure of a function orthogonal to $R$
gives no mass to $\Delta$, since simplicity of the eigenvalues implies that all
corresponding eigenfunctions belong to $R$. For each $\xi\notin\Delta$ we have
$(j-i)\xi\notin\Delta$. The averaged matrix coefficient therefore vanishes by
pointwise convergence outside $\Delta$ and dominated convergence. For functions
on $R$, the assertion follows by approximation by continuous functions. Here
$\nu$ denotes the limiting law for the sample after any rescaling.

\subsection{Conditioning on a column component}
Fix a typical ergodic component $t$ of $m(Y)$. Take $(Y^J,\lambda^t)$ with the
diagonal action as the one-column system. It is ergodic and has zero entropy,
since it is a joining of finitely many copies of $Y$. For a sample time $n$,
let $(y_a)_{a\in J}\sim\lambda^t$ and form the array
\[
                 Y_{aj}=T^{jn}y_a,\qquad a,j\in J.
\]
Average its law with respect to $p_m$ and take the same ultrafilter limit as in
the definition of $m(Y)$. We call the resulting law the sampled square. Each
column has law $\lambda^t$ by invariance, and each row has law $m(Y)$ by
functoriality. Write $p_a$ for the $P$-parameter of row
$a$ and $q_j$ for the $P_t$-parameter of column $j$. Thus the base
coordinate of their common cell is
$u_{aj}=u_j(p_a)=u_a(q_j)$.

Let $\mathcal H$ be the maximal relatively distal factor of the
square over $(q_j)_{j\in J}$. Adjoining the column parameters to the relatively
distal tower of each row over its $U^J$-coordinates shows that $\mathcal H$
contains every $p_a$. The argument for proper subtuples applies to
$\lambda^t/P_t$, since this extension is relatively weakly mixing and its base
contains $R$ via any coordinate. Thus, conditionally on $\mathcal H$, every
proper family of columns is independent, with respective laws $\lambda_{q_j}$.

For $A\subset J$ with $|A|\le k-2$ and $a\notin A$, let $B_A$
be the factor of the one-column system $(Y^J,\lambda^t)$ generated
by $P_t$ and the coordinates in $A$, and let $V_A$ be its maximal
relatively distal extension inside that system. The projection to
coordinate $a$ defines an admissible map
\[
   (Y^J,\lambda^t)/V_A\longrightarrow Y/U.
\]
Indeed the base contains $u_a$. The conditional law at $a$ given
$B_A$ is $\eta_{u_a}$, by proper independence for $A\cup\{a\}$
over $P_t$. Thus adjoining coordinate $a$ to $B_A$ gives a relatively
weakly mixing extension by base change from $Y/U$. Relative
disjointness from $V_A/B_A$ shows that the conditional law remains
$\eta_{u_a}$ given $V_A$. The extension over $V_A$ is relatively
weakly mixing by construction. These bases also contain the required
rotation via $u_a$.

In the sampled square write $Y_{A,D}=(Y_{bi})_{b\in A,i\in D}$.
For the one-column base $V_A$, the corresponding tuple factor of type $P$
contains the rows in $A$ as base data. Adjoining the enlarged tuple base to the
relatively distal tower over $(q_j)_{j\in J}$ shows that this factor also
contains $\mathcal H$. The row parameter $p_a$ is already $\mathcal
H$-measurable. Apply \eqref{eq:saturation} first to $P$ and then to $P\vee
O_D$. In the second application, the enlarged factor includes the full columns
indexed by $D$, whereas the original factor is generated by $(p_a,Y_{a,D})$.
Conditioning on the corresponding intermediate factors gives
\begin{align}
 \Law(Y_{a,J}\mid\mathcal H,Y_{A,J})&=\lambda_{p_a},\label{eq:row-all}\\
 \Law(Y_{a,D^c}\mid\mathcal H,Y_{A,J},Y_{J,D})
 &=\lambda_{p_a}(dY_{a,D^c}\mid Y_{a,D})\qquad(D\subsetneq J).
 \label{eq:row-missing}
\end{align}
Here $Y_{a,D}$ denotes $Y_{\{a\},D}$. The first formula gives
independence of every proper family of rows given $\mathcal H$ by
successive conditioning.

More generally for $B,D\subsetneq J$, order the rows in $B$ and
apply \eqref{eq:row-missing} with $A$ the preceding rows in this
order. At most $k-2$ rows precede any given row. The chain rule gives
\begin{equation}\label{eq:rectangle-kernel}
 \Law(Y_{B,D^c}\mid\mathcal H,Y_{J,D})
  =\bigotimes_{a\in B}\lambda_{p_a}(dY_{a,D^c}\mid Y_{a,D}).
\end{equation}
In particular $Y_{B,D^c}$ and $Y_{B^c,D}$ are conditionally
independent given $\mathcal H,Y_{B,D}$. By symmetry of this
conditional independence and proper independence of the columns,
\[
 \Law(Y_{B^c,D}\mid\mathcal H,Y_{B,J})
 =\bigotimes_{j\in D}\lambda_{q_j}(dY_{B^c,j}\mid Y_{B,j}).
\]
These equalities hold simultaneously for all the indicated subsets
by standard disintegration. In particular, for a partition of the
rows into three nonempty groups $P',A',B'$ and of the columns into
three nonempty groups $r,s,w$, use $B=P'\cup A'$, $D=r\cup s$ in
\eqref{eq:rectangle-kernel} and condition further on $Y_{P',w}$.
The resulting kernel on $Y_{A',w}$ is the product of the individual
row kernels given their respective $r\cup s$ entries. The pairwise
independence of the three grouped cells in each grouped row or
column follows from the proper product marginals.

\paragraph{The parameter law at two columns.}
For $i\ne j$, conditionally on $p_a$ the two parameters $q_i,q_j$
are independent, each with its $\pi_t$ law conditioned only on the
corresponding base cell. Explicitly, for bounded $F,G$,
\begin{equation}\label{weak:pair-parameter}
 \E[F(q_i)G(q_j)\mid p_a]
   =\E_{\pi_t}[F\mid u_a](u_{ai})\,
    \E_{\pi_t}[G\mid u_a](u_{aj}).
\end{equation}
Indeed, apply \eqref{eq:saturation} to $O_{\{i,j\}}$ with $A=\varnothing$.
Here $\{i,j\}$ is proper since $k\ge3$. In particular the original
conditioning factor is generated by the two shared states alone. The
conditional law of the row given the two full columns depends only on the two
shared states. By symmetry of conditional independence, the same dependence
holds for the conditional law of the columns given the row. The unconditional
pair formula on $R$ applied to the column system gives independence of the
columns given their $R$-coordinates. The shared states determine these
coordinates through the copy of $R$ in position $a$. Conditional on the shared
states, the columns therefore have the product of their respective conditional
laws. Under $\lambda^t$ the conditional law of $q$ given the state in position
$a$ depends only on its $U$-coordinate, since the conditional law of that state
given $q$ is $\eta_{u_a(q)}$. Conditioning further on the smaller factor
generated by $p_a$ proves \eqref{weak:pair-parameter}.

The increments $\delta_{s(p_a)}$ agree across all rows. Indeed at
each sampled time the Kronecker coordinates are $x_a+jn\alpha$,
where $x_a$ is the Kronecker coordinate of $y_a$. All the differences
between columns are independent of $a$, and these closed relations
pass to the limit. The same B\'ezout combination recovers the
increment in every row.

We construct the square separately for each fixed typical $t$. We require no
measurability in $t$ of the ultrafilter limit of the squares. The only
quantities integrated with respect to $t$ are the displayed marginal kernels,
which are measurable by disintegration, and expressions involving the operators
they define.

\subsection{Measurable exact lines}
Write $H_u=L^2(\eta_u)$. By a \emph{line} in a fibre we mean
the span of a function of modulus one. Its unimodular representative
is determined up to a constant phase. We use addition for the
abelian group operation on lines induced by multiplication of
representatives, with the constant line denoted by $0$.
For the conditional tuple law $\lambda_p$, the \emph{active subspace} in slot
$i$ is the closed span in $H_{u_i}$ of the conditional expectations of bounded
functions of the remaining entries given the $i$th coordinate. We refer to
these conditional expectations as predictions and denote the orthogonal
projection onto the active subspace by $\Pi_i(p)$.

A tuple of lines is \emph{exact} if the product of its representatives
is constant $\lambda_p$-almost surely. A line in slot $i$ is exact
if it occurs in such a tuple. Exact tuples form a group. Projection
to any slot is injective since a product of functions of the other
$k-1$ independent variables can be a nonzero constant only if all
factors are constant. For an exact tuple with representatives $\chi_i$,
put $a_i=|\int\chi_i\,d\eta_{u_i}|$. Solving the product relation for one slot
and using independence of the remaining slots gives $a_i=\prod_{j\ne i}a_j$. If
one of these means vanishes, all vanish. Otherwise $\prod_i a_i=(\prod_i
a_i)^{k-1}$. Since $k\ge3$, it follows that $a_i=1$ for every $i$, so the tuple
is trivial. Applying this argument to quotients proves orthogonality of
distinct exact lines in each slot. Every exact line belongs to the active
subspace, since its representative is determined by the remaining coordinates.

We now give the operator argument for a fixed value of $\mathcal H$. The
argument using a square of conditional expectation operators and their polar
decompositions is adapted from \cite[Section~4]{OAI}. Our proof uses
conditional independence of opposite rectangles and a compact group argument to
establish the spanning assertion.

\begin{proposition}\label{prop:exact-square}
Consider a $k\times k$ array of random variables taking values in standard
probability spaces, where $k\ge3$. Suppose that every proper family of rows is
independent, as is every proper family of columns. For every proper row set $I$
and proper column set $D$, suppose also that the entries in the rectangles
$I\times D^c$ and $I^c\times D$ are conditionally independent given the entries
in $I\times D$.

At each cell the projections onto the row and column active subspaces commute.
The intersection of their ranges is the closed linear span of the lines exact
in both directions. If one partner of an exact row tuple belongs to its column
active subspace, then each partner belongs to its respective column active
subspace. The same conclusion holds with rows and columns interchanged.
\end{proposition}

\begin{proof}
\emph{Reduction to operators on four cells.}
Partition the rows and the columns separately into three nonempty groups.
Denote the resulting array of random vectors by
\[
 \begin{pmatrix}
 z & c & d\\
 x & u & v\\
 y & w & b
 \end{pmatrix}.
\]
All assumptions pass to this array by taking unions of groups.
In particular, any two entries of one row or column are independent.
The pairs $(x,y)$ and $(c,d)$ are independent given $z$, and the law
of each of the four entries given $z$ is its marginal law. Any three
of $x,y,c,d$ are independent, by independence of two whole columns
or two whole rows and pairwise independence within each.

Write $H_e$ for the $L^2$ space of the marginal of $e$. For example,
the conditional law of $(u,v)$ given $x$ gives the contraction
$F_x\colon H_v\to H_u$, with
$(F_x f)(u)=\E(f(v)\mid u,x)$. Define $G_y\colon H_b\to H_w$,
$K_c\colon H_w\to H_u$ and $N_d\colon H_b\to H_v$ in the same way.
By disintegration, the operator corresponding to the reversed arrow is the
adjoint. All these operators are measurable on vectors. Separability and the
contraction bounds allow us to use countable dense sets of tests throughout.

Let $\mathcal C=\sigma(z,x,y,c,d)$. The conditional law of $(u,v)$
over $\mathcal C$ is its law given $x$. Indeed, conditional on
$(z,x)$, the last two entries of the first two rows are independent
of $y$ by the rectangle hypothesis. Independence of the first two rows gives
the claim. The same argument applies to all four edges. Moreover,
\[
 \E(f(b)\mid\mathcal C,u,w)=(G_y f)(w).
\]
Indeed, by the rectangle hypothesis with rows $1,3$ and columns $1,2$, the
conditional law of $(d,b)$ given $(z,c,y,w)$ is unchanged by further
conditioning on $(x,u)$. By independence of rows $1,3$, the conditional law of
$b$ given $(z,c,d,y,w)$ depends only on $(y,w)$. The same calculation applies
in either direction along each edge. Evaluating
$\E(\overline{g(u)}f(b)\mid\mathcal C)$ by conditioning on $(u,w)$ or on
$(v,b)$ gives the matrix coefficients of $K_cG_y$ or $F_xN_d$, respectively.
Interchanging the last two columns yields the second of the following
identities.
\begin{equation}\label{eq:two-paths}
 F_xN_d=K_cG_y,\qquad F_x^*K_c=N_dG_y^* .
\end{equation}

\emph{The common subspaces.}
Let $R_e,S_e$ denote the active projections of the grouped row and column at
$e$. The smallest closed subspace containing the ranges of $F_x$ for almost
every $x$ is $R_uH_u$. Indeed, a vector is orthogonal to this subspace if and
only if it is orthogonal to every integral $\int g(x)F_x f\,d\mu_x(x)$, where
$\mu_x$ denotes the law of $x$.
These integrals are the predictions of product tests on $(x,v)$.
The same assertion holds for any edge, with its appropriate direction
and projection.

Since $K_cG_y$ takes values in $R_uH_u$ and $c,y$ are independent,
$K_c$ maps $R_wH_w$ into $R_uH_u$ almost surely. Applying the same
argument to the adjoint relation $K_c^*F_x=G_yN_d^*$ gives
$R_uK_c=K_cR_w$. Interchanging the axes gives $S_uF_x=F_xS_v$. The argument is
invariant under permutations of the rows and columns. In particular, $R_u$
preserves $S_uH_u$, the closed span of the ranges of $K_c$. Since $R_u$ is
self-adjoint, it commutes with $S_u$.

Set $P_e=R_e S_e$ and $D_e=P_eH_e$. Both active spaces and hence
$D_e$ are stable under conjugation, since conditional expectation
commutes with conjugation. The operators in both directions of each edge
intertwine the $P_e$. Indeed, they intertwine the transverse projections and
vanish on the orthogonal complement of the active space in their own direction.
Projecting the ranges therefore shows that the restricted operators still span
their target spaces in the preceding almost sure sense. For any grouped row or
column with entries $i,j,l$, set $C_i(g,h)=\E(g(j)h(l)\mid i)$. Then
\begin{equation}\label{eq:project-triple}
 P_i C_i(g,h)=C_i(P_jg,P_lh).
\end{equation}
Indeed, disintegration over $j$ and the intertwining relation transfer $P_i$ to
$h$. Applying $P_i$ again and disintegrating over $l$ transfers the projection
to $g$. Independence of $j,l$ gives $\|C_i(g,h)\|_2\le\|g\|_2\|h\|_2$, so the
identity extends by approximation to $L^2$ inputs. The right-hand sides of
\eqref{eq:project-triple} span a dense subspace of $D_i$, since products have
dense span in the space on $(j,l)$.

\emph{Removing the positive factors.}
Restrict the operators in \eqref{eq:two-paths} to the $D_e$ and omit
their subscripts temporarily. The two identities imply
\[
 KK^*F=FNN^*,\qquad K^*KG=GN^*N,\qquad
 F^*FN=NG^*G,\qquad FF^*K=KGG^* .
\]
In each identity the three parameters have product law. In the first identity,
for instance, take two independent copies of $c$ while keeping $x,d$ fixed. By
Fubini's theorem, the difference of the two operators $K_cK_c^*$ annihilates
the range of $F_x$ for almost every $x$. Thus $K_cK_c^*$ is almost surely
constant. The adjoint identity gives the same conclusion for $N_dN_d^*$. The
other identities yield the corresponding conclusion for all remaining left and
right squares. Each of these fixed squares has trivial kernel, since a vector
in its kernel is orthogonal to the ranges of almost all operators in the
corresponding direction.

The polar parts $A_x,B_y,C_c,E_d$ of $F_x,G_y,K_c,N_d$ are therefore
unitaries between their respective spaces, measurable by strong
approximation, for example by $F_x(F_x^*F_x+\epsilon\id)^{-1/2}$.
Functional calculus gives $|F|N=N|G|$. Substitution into $FN=KG$
and cancellation on the dense range of $|G|$ give $A_x N_d=K_c B_y$.
Taking polar parts yields
\begin{equation}\label{eq:polar-paths}
 A_x E_d=C_c B_y .
\end{equation}

\emph{A compact abelian group.}
Equip the unitary group with the strong topology, in which multiplication and
passage to the adjoint are continuous. Fix a typical value $z_0$ of $z$. By
conditional independence and continuity, \eqref{eq:polar-paths} holds on the
product of the conditional supports of $(A_x,B_y)$ and $(C_c,E_d)$ at $z_0$.
Choose $(A_*,B_*)$ and $(C_*,E_*)$ from these supports.
Identify $D_b$ with $D_i$ by the unitaries
\[
 V_b=\id,\quad V_v=E_*,\quad V_w=B_*,
 \quad V_u=A_*E_*=C_*B_* .
\]
Replacing each operator $J:D_i\to D_j$ by $V_j^*JV_i$ preserves
\eqref{eq:polar-paths}. Both supports now contain $(\id,\id)$. Fixing either
pair at this value forces equality of the two members of the other pair
throughout its conditional support.

Since the individual laws at $z_0$ are the unconditional ones,
$A_x,B_y$ have a common law $\rho$ and $C_c,E_d$ have a common law
$\rho'$. Write $S=\supp\rho$ and $T=\supp\rho'$. The preceding
conditional supports are the diagonals of $S$ and $T$. Consequently
each member of $S$ commutes with each member of $T$. We deduce
\[
 A_x B_y^{-1}=C_c E_d^{-1}=h(z)
\]
for a measurable $h$. Indeed, the first equality follows from commutation of
$E_d$ and $B_y$. The two equal random variables are conditionally independent
given $z$, so their conditional laws are point masses.

Under the unconditional law, $A_x,B_y$ are independent, as are $C_c,E_d$. Hence
the support of the law of $h$ is both $\overline{SS^{-1}}$ and
$\overline{TT^{-1}}$. In particular, the elements of $S$ commute pairwise,
since $S\subseteq\overline{TT^{-1}}$. Moreover, by independence the conditional
law of $A_xB_y^{-1}$ given $B_y=b_0$ is $\rho b_0^{-1}$. This law is
independent of $b_0$ because $h(z)$ and $B_y$ are independent. Continuity
extends the identity to every $b_0\in S$. Taking $b_0=\id$ shows that $h$ has
law $\rho$ and that $\rho b_0^{-1}=\rho$ for all $b_0\in S$.
Consequently $S b_0^{-1}=S$, so $S$ is an abelian group. Since
$\id\in T$, also $T\subseteq S$. To see compactness, choose compact
$K_0\subseteq S$ with $\rho(K_0)>1/2$, using tightness on the Polish
unitary group. Every translate of $K_0$ intersects $K_0$, whence
$S=K_0^{-1}K_0$. The probability $\rho$ is Haar measure on $S$.

\emph{Recovering the lines.}
By \eqref{eq:project-triple}, $D_x$ is the closed span of the conditional
expectations given $x$ of products of functions in $D_u$ and $D_v$. Each such
expectation is a matrix coefficient of $F_x=A_x|F|$ and hence depends only on
$A_x$. Similarly, $D_y\subseteq L^2(\sigma(B_y))$. Applying
\eqref{eq:project-triple} to the first column, we see that the conditional
expectations of products of these functions given $z$ have dense span in $D_z$.
By Fourier theory on compact abelian groups we may approximate the functions in
$L^2(\rho)$ by finite character sums on $S$. For characters $\chi,\psi$ the
resulting conditional expectation is
\[
 \E\big(\chi(A_x)\psi(B_y)\mid z\big)
    =\chi(h(z))\int_S\chi(g)\psi(g)\,d\rho(g).
\]
Each $\chi(h(z))$ is exact in both directions by its two representations as a
quotient of character values. Thus the common exact lines have dense span in
$D_z$. By permutation the same conclusion holds at every grouped cell.

\emph{Passage to the original array.}
Isolate the row and column of the given cell as singleton groups.
The two active spaces there do not depend on how the remaining rows
and columns are partitioned. If the row partition is fixed and the column
partition varies, all resulting sets of common exact lines are subsets of the
same orthogonal family, namely the exact lines of the fixed grouped column.
Since their closed spans agree, these subsets coincide. Interchanging the roles
of the two partitions shows that the same lines occur for every partition.

For such a line take a unimodular representative $f$. In its row,
$\bar f$ agrees almost surely with a function of the other $k-1$
coordinates under their product marginal. Each split isolating one
of these coordinates expresses that same function as a unimodular
factor in that coordinate times a function of the rest. The
orthogonal projections onto these individual one-dimensional factors
act on different tensor coordinates and therefore commute. Their
product fixes the function and has one-dimensional range, proving
the full product representation. The column argument is identical.

Finally, isolate a single row and two singleton columns, grouping
the remaining columns together. The row operator between the two
chosen cells, given the other entries, sends one exact partner to
a phase times the conjugate of the other, by the constant product
relation. It intertwines the column active projections, which commute with
complex conjugation. Thus membership in the respective column active subspaces
is equivalent for any two partners. The same argument applies to a column.
\end{proof}

For the square above, the hypotheses hold for almost every
conditional law given $\mathcal H$ by proper independence and
\eqref{eq:rectangle-kernel}. All partitions are finite in number,
and all conditional identities can be tested on countable generating
algebras. Thus the proposition applies simultaneously at every cell
on one conull set. The auxiliary identifications in its proof need
not be chosen measurably across that set.

\subsection{From the square to a countable family of lines}
\paragraph{Measurable choices.}
Orthogonalising a countable family of bounded tests dense in each fibre gives
measurable coordinates on $H_u$. One may take rational simple functions from a
countable generating algebra of the underlying standard Borel space.
Predictions of products from a countable family of these tests have dense span
in the active subspace. Their coordinates are measurable by disintegration, and
projections onto increasing finite spans establish measurability of $\Pi_i(p)$.
Represent each line by the unit vector whose first
nonzero coordinate is positive real. The condition of modulus one
is Borel, since $v\mapsto\||v|-1\|_2$ is continuous on each fibre.
Exactness is the Borel condition that the product integral have
modulus one. To verify measurability, approximate the representatives by finite
sums in the chosen coordinates and project the values onto the closed unit
disc. The error in the integral is bounded by the sum
of the marginal $L^1$ errors. We restrict the relation to the Borel
conull set of parameters $p$ on which all proper marginals have the
prescribed product laws, using only the trivial tuple elsewhere.
These marginal conditions can be tested on countable generating algebras.
All sections of the resulting Borel relation are countable by
orthogonality. The countable-section theorem
(Lusin--Novikov \cite[Theorem~18.10]{Kechris}) therefore enumerates the exact tuples measurably.
Measurability of the unique partner maps, equality of lines and addition of
lines follows as well.

\paragraph{Spanning in a single tuple.}
Write $\pi_i^u=\pi(\,\cdot\mid u_i=u)$ and
$\pi_{t,a}^u=\pi_t(\,\cdot\mid u_a=u)$. The one-column marginal of
\eqref{weak:pair-parameter}, averaged over $t$, gives the law
\begin{equation}\label{weak:cross-law}
  \int \pi_i^u(dp)\,\pi_a^u(dq)\,d\mu(u)
\end{equation}
for the two parameters at cell $(a,i)$. Indeed, the $u_a$-marginal of $\pi_t$
is $\mu$ for almost every $t$, so $\int\pi_{t,a}^u\,d\tau(t)=\pi_a^u$ almost
everywhere. The averaging involves only these measurable marginal laws. By
Proposition~\ref{prop:exact-square}, under \eqref{weak:cross-law} the
projections $\Pi_i(p),\Pi_a(q)$ commute, and the intersection of their ranges
is the closed span of the common exact lines.

Take $a=i$ and fix a typical $u$. On $H_u$ form the positive
contraction $B=\int\Pi_i(q)\,d\pi_i^u(q)$. For $v\in\ker B$ we
have $\int\|\Pi_i(q)v\|^2\,d\pi_i^u(q)=0$. By separability, almost
every $\Pi_i(p)$ annihilates the entire kernel. For such $p$, integration of
the products $\Pi_i(p)\Pi_i(q)$ shows that the range of $\Pi_i(p)B$ lies in the
closed span of the exact lines of $p$ in this slot. Since
$\overline{\operatorname{ran}B}=(\ker B)^\perp$, this range is dense in
$\Pi_i(p)H_u$. Thus in each slot the exact lines have dense span in the active
subspace of almost every tuple.

\paragraph{Countability of the exact lines.}
Under \eqref{weak:cross-law}, exact lines in the two roles are either equal or
orthogonal. Indeed, the range of the product projection is the closed span of a
subset of each orthogonal family. The second projection annihilates each line
of the first family outside this subset. In particular, for almost every $p$
under $\pi_i^u$, every exact line $l$ in role $i$ with unit representative $v$
satisfies
\[
 \pi_i^u\{q:l\text{ is exact in slot }i\text{ of }q\}
   =\int\|\Pi_i(q)v\|^2\,d\pi_i^u(q)=\langle Bv,v\rangle>0.
\]
Positivity follows because $\Pi_i(p)$ annihilates $\ker B$. Hence, up to null
sets, only countably many lines occur. To obtain a measurable enumeration, form
a mixture of the laws of the enumerated lines with positive summable weights,
using the constant line for any missing entry. The point masses of the
resulting kernel are measurable, so Lusin--Novikov again provides an
enumeration of its atoms. Let $L(u)$ be the union of the resulting lists over
all roles. Distinct lines of $L(u)$ are orthogonal by the preceding
dichotomy and the independence in \eqref{weak:cross-law}.

\paragraph{Activity in an ergodic component.}
For $l\in L(u)$ and $a\in J$ put
\[
 d_a(t,u,l)=\pi_{t,a}^u\{q:l\text{ is exact in slot }a\text{ of }q\},
 \qquad \beta_a(u,l)=\{t:d_a(t,u,l)=1\}.
\]
We claim that for almost every $(t,u)$ all these probabilities are
zero or one. Fix a typical column component $t$, row $a$, and
a measurably chosen exact tuple $(l_j)_j$ of $p_a$. For each $j$
consider the indicator that $l_j$ is exact in slot $a$ of column
$q_j$. This is equivalent to membership in that column's active
space, since the common space is spanned by common exact lines and
$l_j$ is already exact in the row. The last assertion of
Proposition~\ref{prop:exact-square} implies that all the indicators agree. By
\eqref{weak:pair-parameter}, any two of them are conditionally independent
given $p_a$. Their common conditional variance is therefore zero. In
particular, the numbers $d_a(t,u_{aj},l_j)$ coincide and belong to $\{0,1\}$.

This conclusion holds for every tuple in the countable enumeration and involves
only $t,p_a$, whose joint law is $\tau\otimes\pi$. Each listed line has
positive probability of occurring in at least one role. Disintegration over
$u_j$ therefore gives the claim simultaneously for all lines in $L(u)$. The
same argument shows that the full profile $(\beta_a)_{a\in J}$ is preserved
across each exact tuple modulo $\tau$-null sets. Each entry has positive
measure. Indeed, the partner in slot $a$ has positive probability of occurring
in role $a$, and this probability equals the measure of its $\beta_a$. Since
the profiles agree, the assertion holds for almost every tuple and hence, by
positive occurrence, for every listed line for almost every $u$.

Consequently, in component $t$ the labels active at $(u,a)$, namely those for
which $t\in\beta_a(u,l)$, coincide almost surely with the exact lines in that
slot. They form a subgroup, and unique completion gives isomorphisms between
the corresponding subgroups. Time acts by $[v]\mapsto[v\circ T^{-1}]$ from
$L(u)$ to $L(Su)$. Equivariance of the kernels and invariance of the component
index imply preservation of the profiles and matching maps. Finally,
nonconstant labels occur with positive probability. Otherwise every active
subspace would consist only of constants, and a single slot would be
independent of the remaining slots under $\lambda_p$. Since the latter already
have their product law, this would contradict the nonzero centred product
integral.

\section{Countability of the activity profiles}\label{sec:profiles}
The set of ergodic components on which a given line is active may depend on the
line and on the fibre. We need a single countable family of sets, modulo null
sets, containing all such activity sets on almost every fibre. Countability of
the lines in each individual fibre does not by itself imply this uniform
conclusion.

Let \((\Omega,\tau)\) be a standard probability space with a measurable
map \(t\mapsto\theta_t\) to the rotation group \(R=\widehat{\Delta_{\rm disc}}\), and write \(m_R\) for Haar probability. In this section we
use the following consequence of the Fourier gap. For every probability
\(\eta\ll(\theta_\bullet)_*\tau\) one has
\begin{equation}\label{eq:prof-gap}
 \limsup_{\chi\to\infty,\ \chi\in\widehat R}
 \left|\int_R \chi(w)\,d\eta(w)\right|<1 .
\end{equation}
Here \(\widehat R=\Delta\subseteq\T\), and the limit superior is taken as the
character leaves every finite subset of the dual.

\begin{lemma}[A Fourier estimate with a fixed multiplier]\label{lm:masked-prof}
Fix \(c\in\mathbb Z\setminus\{0\}\) and \(A\in L^\infty(m_R\otimes\tau)\).
Let \(g_n\) be uniformly bounded in \(L^\infty(R)\) and weakly null
in \(L^2(R)\). Suppose
\[
 F'_n(z,t)=A(z+c\theta_t,t)g_n(z+c\theta_t)
\]
is uniformly approximable by functions of finite rank in \(t\). That is,
for each \(\epsilon>0\) there is a finite-dimensional
\(V\subset L^2(\tau)\) such that the distances of all \(F'_n\) to
\(L^2(m_R)\otimes V\) are at most \(\epsilon\).
Then \(\|F'_n\|_2\to0\).
\end{lemma}
\begin{proof}
Set \(F_n(z,t)=A(z,t)g_n(z)\). Approximating \(A\) by finite sums of elementary
tensors gives the same approximation property for this family. The Fourier
coefficients of \(F_n,F'_n\) in \(z\) are respectively
\[
 a_{n,\chi}(t)=\int_R A(z,t)g_n(z)\overline{\chi(z)}\,dm_R(z),
 \qquad a'_{n,\chi}(t)=\chi(c\theta_t)a_{n,\chi}(t).
\]
The two \(L^2(\tau)\) norms agree for every \(n,\chi\). For each fixed \(\chi\)
they tend to zero by weak convergence and bounded convergence.

Suppose on a subsequence the total squared mass
\(\sum_\chi\|a_{n,\chi}\|_2^2\) is at least \(\delta>0\).
By Parseval and both approximation properties, for each \(h\ge1\)
there is a finite-rank orthogonal projection \(P_h\) on \(L^2(\tau)\)
such that for all \(n\)
\[
 \sum_\chi\big(\|(1-P_h)a_{n,\chi}\|_2^2+
               \|(1-P_h)a'_{n,\chi}\|_2^2\big)
 <\delta\,2^{-3h-2}.
\]
Discard the zero rows and those for which either projection error exceeds
\(2^{-h}\|a_{n,\chi}\|_2\) for some \(h\). The total squared mass of the
discarded rows is at most \(\delta\sum_{h\ge1}2^{-h-2}<\delta/2\). Since the
mass of each finite set of frequencies tends to zero, we can select a sequence
of the remaining rows with distinct frequencies \(\chi_j\) and increasing
indices \(n_j\). The finite-dimensional approximations imply that both
sequences of normalised rows are precompact. Passing to a subsequence
gives \(b_j=a_{n_j,\chi_j}/\|a_{n_j,\chi_j}\|_2\to b\) and
\(\chi_j(c\theta_\bullet)b_j\to b'\) in \(L^2(\tau)\), with
\(\|b\|_2=\|b'\|_2=1\). Thus \(\chi_j(c\theta_\bullet)b\to b'\)
as well. Taking inner products for pairs of large indices gives
\[
 \int_R (\chi_j\overline{\chi_k})(cw)\,d\eta(w)\longrightarrow 1,
 \qquad \eta=(\theta_\bullet)_*(|b|^2\tau).
\]
One can take \(j,k\to\infty\) so that \(c(\chi_j-\chi_k)\) escapes
every finite subset of the dual, since multiplication by \(c\) is
finite-to-one. This contradicts \eqref{eq:prof-gap}.
\end{proof}

\begin{corollary}\label{cor:prof-atoms}
Let \((U,\mu)\) be a standard probability space with a factor \(z\)
of law \(m_R\), and write \(\mu_w\) for the conditional laws over \(z=w\).
Consider the pair law
\[
 \int_{\Omega}\int_R
 \mu_w\otimes\mu_{w+c\theta_t}\,dm_R(w)\,d\tau(t)
 \qquad (c\ne0).
\]
For measurable maps \(p,q\) from \(U\) to a standard Borel space, almost every
coincidence \(p(u)=q(v)\) under this law occurs at a common atom of \(p_*\mu\)
and \(q_*\mu\).
\end{corollary}
\begin{proof}
First take \(U=R\) and \(z\) the identity. Let \(D\) be the complement
of the union of the two sets of atoms. If the coincidence event in \(D\)
has positive probability, the sum of the two laws restricted to \(D\),
normalised to a probability, is nonatomic. Choose a measurable map
\(h\) carrying this probability to uniform measure on \([0,1]\).
For \(n\ge1\) set \(b_n(x)=1_D(x)\exp(2\pi\mathrm i n h(x))\),
taking value zero off \(D\). Then \(b_n\circ q\) is weakly null in
\(L^2(R)\). Indeed, pairing it with any test function gives a Fourier
coefficient of an absolutely continuous finite measure on \([0,1]\).
Writing
\[
 B(w,t)=1_{\{p(w)=q(w+c\theta_t)\in D\}},
\]
we have
\[
 B(w,t)b_n(q(w+c\theta_t))=B(w,t)b_n(p(w)).
\]
Approximating \(B\) by finite sums of elementary tensors gives the uniform
finite-rank approximation property in \(t\) for the right-hand side. Applying
Lemma~\ref{lm:masked-prof} to the left-hand side with
\(A(w,t)=B(w-c\theta_t,t)\) and \(g_n=b_n\circ q\) shows that its norm tends to
zero, contradicting the fact that its squared norm is a fixed positive
constant. Each value that is an atom of only one marginal has zero coincidence
probability by the other marginal, and there are only countably many such
values.

In general, conditional on \(w,t\) the two values are independent, so
coincidences can occur only at common atoms of the conditional laws.
Enumerate the atoms of \(p_*\mu_w\) and \(q_*\mu_w\) by partial
measurable maps of \(w\). Such enumerations follow from the
countable-section theorem applied to the Borel relation of positive
point mass, or by listing atoms above successive positive thresholds.
Apply the preceding case to each pair of these maps, extending them by distinct
auxiliary values outside their domains. An atom of the law of a listed value on
its domain is an atom of the corresponding original law, since the conditional
mass there is strictly positive. Taking the countable union proves the
assertion.
\end{proof}

\begin{proposition}\label{prop:profiles}
Suppose \(S\) is ergodic on \(U\), and \(L(u)\) is a measurable bundle
of countable sets of labels with time bijections
\(L(u)\to L(Su)\). Let \(J\) be a finite set of at least two distinct
integer slots. Suppose the probability laws \(\lambda_t\) on \(U^J\)
have marginals \(\mu\) for almost every \(t\), and their average over
\(t\) has the pair law of Corollary~\ref{cor:prof-atoms} in slots
\(a,b\), with \(c=b-a\), whenever \(a\ne b\).

For a label \(l\in L(u)\) let its profile be the tuple
\((\beta_a(u,l))_{a\in J}\) of measurable subsets of \(\Omega\)
on which it is active in each slot, taken modulo null sets. Assume
joint measurability, positive measure of activity in each slot, and
preservation of the entire profile by time. In each fibre the labels
are elements of an ambient abelian group, with measurable equality
and additive relations. The active sets are subgroups for almost
every \((u,t)\), and time maps them isomorphically to the
corresponding active subgroups. Assume that for \(d\tau(t)\,
d\lambda_t(\mathbf u)\)-almost every tuple the active subgroups in the
different slots are matched by isomorphisms preserving the entire profile.

Then there is a countable family \(\mathcal E\) of positive-measure
sets modulo null sets such that for almost every \(u\) the profiles
realised in \(L(u)\) are precisely \((E)_{a\in J}\), \(E\in\mathcal E\).
Writing \(\beta(u,l)\) for the common activity set, put
\[
 L_E(u)=\{l\in L(u):\ \tau(E\setminus\beta(u,l))=0\},
 \qquad
 B_E(u)=\{l\in L(u):\ \tau(E\mathbin{\triangle}\beta(u,l))=0\}.
\]
Then \(L_E\) is a measurable time-invariant subgroup bundle and \(B_E\)
is its time-invariant stratum of labels with exact profile \(E\).
For almost every \(t\in E\), the matching isomorphisms restrict
almost surely to isomorphisms of these subgroups carrying the exact
strata onto one another.
\end{proposition}
\begin{proof}
Profiles take values in a standard Borel space, since the measure
algebra of \(\tau\) with the symmetric difference metric is Polish.
Enumerate the labels by measurable sections, using the identity for missing
entries. The union of the sets of atoms of the profile laws of these sections
is countable. Fix one section and distinct slots \(a,b\). Whenever
the section at \(u_a\) is active in slot \(a\), its profile coincides
with that of some section at \(u_b\). By Corollary~\ref{cor:prof-atoms} and
countability of the enumeration, the common profile belongs to this countable
set for almost every such coincidence. Since \((u_a,t)\) has law
\(\mu\otimes\tau\) and activity has positive \(\tau\)-measure, the profile of
the chosen section belongs to this set almost surely. This holds simultaneously
for all sections.

For each profile in that set the event that some label realises it is
invariant under \(S\) and has positive probability, hence has full
measure. For a fixed profile \(p=(E_a)_{a\in J}\) choose a measurable
section realising it almost surely. For almost every \(t\in E_a\) it
is active at \(u_a\), so there is an active label of profile \(p\)
at \(u_b\). For almost every \(t\notin E_b\) no such label can exist,
by the countable enumeration and the fixed one-slot marginals.
Therefore \(E_a\subseteq E_b\) modulo null sets. Interchanging the
slots gives equality.

Finally, \(L_E(u)\) consists of the labels belonging to the active subgroup for
almost every \(t\in E\) and is therefore a subgroup. Measurability and time
invariance follow from the profile description. Since the labels and
the resulting profile family are countable, Fubini's theorem and the
fixed marginals show that for almost every \(t\in E\) all labels in
these subgroups are active almost surely in their respective slots.
The matching maps and their inverses preserve the profiles, giving
the stated restrictions.
\end{proof}

\subsection{Completing a matched square}
Apply Proposition~\ref{prop:profiles} to the projections of $\pi_t$ onto $U^J$.
The matching isomorphisms may be defined on the larger space carrying $p$,
since the proof uses only coincidences under the prescribed marginals. The pair
hypothesis follows from the pair formula on $R$, and the gap hypothesis follows
from Lemma~\ref{lem:K-gap} applied to $R$. Choose an activity set $E$ realised
by a nonzero line with positive probability and hence almost surely by
ergodicity. Choose representatives of the countably many activity sets so that
all inclusions modulo null sets hold outside a single null set of component
indices.

Fix a typical column component $t\in E$. Suppose that $s(p_a)\in E$ for some
row $a$. Choose any line of exact profile $E$ in that row and complete its row
tuple. All lines of this tuple have the same profile, so each is exact in the
corresponding column. Complete each column tuple through its specified line in
row $a$. The product along each column is constant given $\mathcal H$, as is
the product along row $a$. Hence the product of the remaining $k-1$ row
products is constant. Conditional independence of these rows given $\mathcal H$
implies that each of their products is constant. Thus their tuples are exact,
and every line still has exact profile $E$. In particular, $s(p_b)\in E$ for
every $b$.
On this common event, repeat the construction with any initial line in $L_E$.
Its profile contains $E$, so all the required column completions exist.
Uniqueness of completion gives the commutative square of isomorphisms below.
These conclusions hold simultaneously by countability of the lines in each
fibre.

\section{Finite blocks over the Kronecker factor}
\label{sec:deterministic-blocks}
Fix an activity set \(E\) of positive measure as in
Proposition~\ref{prop:profiles}. Even for fixed \(E\), the individual
labels may depend on the point in the fibre over the Kronecker
factor. We partition the labels into finite blocks so that the
induced maps on blocks depend only on the rotation coordinate.
The partition retains the finite additive relations required to
recover the label group.

Throughout this section, \(B_E(u)\) denotes the exact stratum with the
zero label removed. We assume that \(B_E(u)\) is nonempty on a set
of positive measure and hence, by ergodicity, almost everywhere.
Write \(x(u)\in K\) for the Kronecker coordinate of \(u\in U\), so
\(x(Su)=x(u)+\alpha\), and \(\mu_x\) for the corresponding conditional
probabilities. Let \(\eta=\tau(\,\cdot\,\mid E)\) be the conditional
law of the component index given \(E\). We reserve \(\eta_u\) for
the conditional law on the original fibre of \(Y\to U\).
As in Section~\ref{sec:relative}, \(k=|J|\) denotes the number
of slots.

We recall the properties of the parameter laws used in the proof.
Each parameter \(p\in P\) determines slots \(u_a(p)\in U\), \(a\in J\),
and a component \(s(p)\). The parameter law disintegrates as
\(\pi=\int\pi_t\,d\tau(t)\), where \(s(p)=t\) almost surely under
\(\pi_t\). Under \(\pi_t\), the law of the pair of slots indexed by
\(a\ne b\) is
\begin{equation}\label{eq:block-pair}
 \int_K\mu_x\otimes\mu_{x+(b-a)\delta_t}\,dm_K(x).
\end{equation}
For \(\eta\)-almost every \(t\) and \(\pi_t\)-almost every \(p\) write
\[
 A^{ab}(p):L_E(u_a(p))\longrightarrow L_E(u_b(p))
\]
for the matching isomorphism. Its inverse is \(A^{ba}(p)\), and it
maps the exact stratum in the first slot onto that in the second.
The laws are invariant under the diagonal time action, which fixes
the component index. The isomorphisms intertwine the time maps on
labels. More precisely, if \(\chi\) represents \(l\) on the fibre
over \(u\), its forward image \(V_m^u l\) is the line spanned by
\(\chi\circ T^{-m}\) on the fibre over \(S^m u\). Thus
\[
 V_m^{u_b(p)} A^{ab}(p) = A^{ab}(T^m p) V_m^{u_a(p)}
 \qquad(m\in\Z),
\]
where \(T\) denotes the diagonal time action on \(P\). By countability
these identities hold simultaneously for all integers \(m\).

For each such \(t\), consider the square with row parameters
\(p_a\) of law \(\pi\) and column parameters \(q_j\) of law
\(\pi_t\), where \(u_{aj}=u_j(p_a)=u_a(q_j)\).
The increments \(\delta_{s(p_a)}\) agree across all rows, and the
events \(s(p_a)\in E\) agree as well. Given \(p_a\), any two distinct
columns \(q_i,q_j\) are independent, with laws \(\pi_t\) conditioned
on the respective \(a\)th slots \(u_{ai},u_{aj}\).
On the common event of row activity in \(E\), the completed squares
satisfy
\begin{equation}\label{eq:block-square}
 A^{ij}(p_b) A^{ab}(q_i)
    = A^{ab}(q_j) A^{ij}(p_a)
 \qquad\text{on }L_E(u_{ai}).
\end{equation}

\begin{proposition}\label{prop:deterministic-blocks}
There is a measurable partition of \(B_E(u)\) into finite nonempty
blocks, indexed by a measurable countable set \(I_{x(u)}\).
Time and the matchings induce measurable bijections
\[
 V(x):I_x\longrightarrow I_{x+\alpha},\qquad
 D_t^{ab}(x):I_x\longrightarrow I_{x+(b-a)\delta_t}.
\]
The first formula holds for almost every \(u\) with \(x=x(u)\),
and the second for almost every \((t,p)\) under
\(d\eta(t)\,d\pi_t(p)\), with \(x=x(u_a(p))\).
These bijections preserve the block sizes and all the additive
relation data specified below. The data depend only on \(x\).
The time map commutes almost everywhere with each of the indicated
transports.
\end{proposition}

\begin{proof}
Equip \(Z=\{(u,l):l\in B_E(u)\}\) with the measure \(\xi\) obtained
by integrating counting measure against \(\mu\), and set
\(H=L^2(Z,\xi)\). For \(a\ne b\) define
\[
 (M_t^{ab} f)(u,l)=
 \int f(u_b(p),A^{ab}(p)l)\,d\pi_t(p\mid u_a(p)=u).
\]
Conditional Jensen's inequality and the bijections of the strata
imply that these operators are contractions. Changing the summation
variable shows that their adjoints are \(M_t^{ba}\). Disintegration on standard
Borel spaces provides jointly measurable kernels. By equivariance
the operators commute with the unitary time action on \(H\).

Let \(\omega\) be the law of \(\delta_s\) under \(s\sim\eta\).
For \(i\ne j\) define the averaged contraction
\[
 B^{ij,\delta}
   =\int M_s^{ij}\,d\eta(s\mid\delta_s=\delta).
\]
This is the conditional row operator given row activity and the
increment. For \(M=M_t^{ab}\) and \(B=B^{ij,\delta}\) we claim that
\begin{equation}\label{eq:block-contractions}
 B=M^* B M=M B M^*
 \quad\text{for }(\eta\otimes\omega)\text{-almost every }(t,\delta).
\end{equation}
To prove the first identity, pair \(f\) at slot \(j\) with \(g\)
at slot \(i\) along matched labels in row \(b\), summing over
\(B_E(u_{bi})\). Conditional expectation given the common event of
row activity and the common increment \(\delta\) yields
\(\langle Bf,g\rangle\). Use \(A^{ab}(q_i)\) to reindex the sum by
\(l\in B_E(u_{ai})\).
By \eqref{eq:block-square} the label at \(u_{bj}\) becomes
\(A^{ab}(q_j)A^{ij}(p_a)l\). Both conditioning variables are
measurable with respect to \(p_a\), so the two columns retain their
conditional product law given \(p_a\). Integrating over the columns
yields \(\langle B M f,M g\rangle\). Interchanging \(a,b\) proves
the second identity.

We first apply this argument to a countable dense family of bounded
test functions with finite support on each fibre. The Cauchy--Schwarz
inequality gives integrability for general pairings, and separability
gives a common conull set. Only measurable pairings of the displayed
kernels enter these integrals. The argument uses the square separately
for each fixed \(t\).

\paragraph{The subspace on which the transports are unitary.}
Let \(H_*\subset H\) be the essential closed span of the ranges of
\(B^{ij,\delta}\) for all \(i\ne j\). Equivalently it is the closed
span of
\(\int_F B^{ij,\delta} f\,d\omega(\delta)\) over measurable \(F\)
and \(f\in H\). Indeed, testing against countable dense subsets
of \(H\) and of the orthogonal complement of this closed span
shows that the span contains the ranges for almost every \(\delta\).
Reversing the pair of indices shows that it also contains the
adjoint ranges. The subspace reduces the unitary time action.

For fixed \(M\) as above, substituting the identities in
\eqref{eq:block-contractions} gives \(B=PBP\) for both
\(P=M^*M\) and \(P=MM^*\). Iterating and taking strong limits of
the powers of these positive contractions gives
\(B=P_1 B P_1\), where \(P_1\) is the projection onto the fixed
space of the corresponding \(P\). Hence both contractions are the
identity on \(H_*\). Moreover \(MB=BM\) follows by multiplying
\(B=M^* B M\) on the left by \(M\), since \(MM^*B=B\).
The same argument applies to \(M^*\). Integrating in \(\delta\)
shows that \(M\) and \(M^*\) preserve \(H_*\). Thus \(M\) restricts
to a unitary on \(H_*\) for almost every \(t\), simultaneously for
all \(a\ne b\). In particular, for every \(f\in H_*\) the conditional
variance in the definition of \(M_t^{ab}\) vanishes, so
\begin{equation}\label{eq:block-code-transport}
 f(u_b(p),A^{ab}(p)l)=(M_t^{ab} f)(u_a(p),l)
\end{equation}
for almost every \((t,p)\) and every \(l\in B_E(u_a(p))\).
Indeed, the integral of the squared difference, summed over the
labels, equals \(\|f\|_2^2-\|M_t^{ab}f\|_2^2\).

\paragraph{Codes and their finite fibres.}
Choose a dense sequence \(f_n\) in \(H_*\) with measurable
representatives, including a strictly positive function.
To obtain such a function, apply
\(\int B^{ij,\delta}\,d\omega(\delta)\) to a strictly positive
element of \(H\). The operator preserves strict positivity since
its kernels are probability measures on the matched labels.
A measurable enumeration of the countable fibres supplies the
initial positive function. Define
\[
 C(u,l)=(f_n(u,l))_{n\ge1}\in\mathbb C^{\mathbb N}.
\]
Two labels are in the same block if their codes agree.
Almost surely every code is nonzero and each block is finite,
since each coordinate is square summable over the labels of that
fibre and one of them is strictly positive.

There are maps \(d_t^{ab}\), jointly measurable in the parameter
and the code, such that for almost every \(t\)
\[
 C(u_b(p),A^{ab}(p)l)=d_t^{ab}(C(u_a(p),l)).
\]
Indeed, for each \(n\), the map \(t\mapsto M_t^{ab}f_n\) is measurable
with values in \(H_*\). Approximate it by terms of the dense sequence,
choosing the indices measurably with errors at most \(2^{-h}\) at
stage \(h\). The approximants are coordinates of the code with indices
depending only on \(t\). Their pointwise limits exist almost
everywhere for \(d\eta(t)\,d\xi\) by the summable squared errors.
Taking the limits where they exist gives the asserted map by
\eqref{eq:block-code-transport}. The reverse matching gives its
inverse on the realised codes almost surely. Applying the same
argument to the time unitary and its inverse yields an invertible
time map on the realised codes. Hence each transformation maps
blocks bijectively onto blocks.

\paragraph{Descent to \(K\).}
For each \(u\), record the countable set of realised codes and the
size of each block. For each finite tuple of codes and each finite
list of integral linear equations and inequations, record whether
the corresponding blocks admit simultaneous enumerations satisfying
the prescribed conditions. Use a single
enumeration for each distinct block, even when a code occurs more
than once. Countable enumeration and finite searches ensure
measurability. Equivalently, these data determine all complete lists
of relations arising from simultaneous enumerations. Indeed, the
space of enumerations of all blocks in a fibre is a compact product
of finite discrete spaces.
An infinite specification is therefore realised precisely when each
finite part is realised. To compare blocks transported through
different integer times, apply the inverse time maps to return
their elements to a common fibre. The time maps on codes determine
the resulting codes, and additivity reduces these comparisons to
the same collection of tests.

Fix \(a\ne b\) and \(t\) for which the transport and its inverse
have all these properties. Given \(x=x(u_a)\), the
two parameters \(u_a,u_b\) are independent with respective laws
\(\mu_x,\mu_{x+(b-a)\delta_t}\) by \eqref{eq:block-pair}.
Since the matching is a group isomorphism on \(L_E\), applying
\(d_t^{ba}\) to the codes at \(u_b\) recovers precisely the data
at \(u_a\). Coupling two independent samples from \(\mu_x\) with
the same independent sample from the second fibre shows that
their data agree almost surely.

To verify measurability of equality of the data, it suffices to
check mutual inclusion of the two enumerated lists and compare
the countably many finite tests. This avoids passing to a quotient
space of unordered countable sets. To select representatives,
realise \(\mu_x\) as the law of a jointly measurable function of
\(x\) and a uniform random variable on \([0,1]\). By Fubini's
theorem, a fixed value of this variable yields representatives
agreeing almost surely with the original data. Write \(I_x\) for
the resulting set of codes. Removing repetitions from its measurable
enumeration gives a measurable countable field.

Restricting the code maps to these sets gives the asserted \(V(x)\)
and \(D_t^{ab}(x)\), jointly measurable in the indicated variables.
For \(a=b\) take the identity. The original maps preserve every
relation, so the induced maps preserve the data. Commutation with
time follows from the time equivariance of the original matchings
and the one-slot marginals.
\end{proof}

\section{Commutation from the relations at the sampled times}
\label{sec:commutation}
The commutative square obtained above allows the two rows to have different
component indices. The spectral argument requires the \emph{same two} block
maps to commute. Even when the Kronecker increments of the rows coincide,
the row components may differ.

\begin{proposition}\label{prop:commute}
For the maps of Proposition~\ref{prop:deterministic-blocks}, as transformations of the block bundle over $K$,
\[
 D_s^{ij}D_t^{ab}=D_t^{ab}D_s^{ij}
 \quad\text{for almost every independent }s,t\text{ of law }\eta=\tau(\cdot\mid E).
\]
\end{proposition}

To compare the component maps with the relations at the sampled integers,
we recover relations among labels from the relatively distal factor using
Lemma~\ref{lem:coset-distal}, proved in Section~\ref{sec:cosets}.
\begin{proof}
Let $G(u)=\langle B_E(u)\rangle\le L_E(u)$ be the subgroup generated by
the nonzero exact stratum. Denote time transport from $u$ to $S^m u$ by
$V_m^u$ on these groups and by $V_m(x)$ on block indices at $x=x(u)$.
The former is a group isomorphism and the latter a bijection.
Distinct lines of $G(u)$ are orthogonal. Indeed, every word in the
generators belongs to $L_E(u)$, and for typical $t\in E$ all these
lines occur in the same slot of a typical tuple conditional on $u$.
Fix measurable representatives of all these lines.

\paragraph{Relations at a fixed integer time.}
For an integer $r$ and an initial point $u$, consider the subgroup
\begin{equation}\label{eq:actual-table}
 D_r(u)=\left\{(l_i)\in\bigoplus_{i\in J}G(S^{ir}u):
       \sum_{i\in J}(V_{ir}^u)^{-1} l_i=0\text{ in }G(u)\right\}.
\end{equation}
In $D_r(u)$ the subscript denotes the integer time $r$, whereas in the
block maps $D_t^{ab}$ it denotes a component index. We describe this
subgroup intrinsically up to permutations within blocks. In each slot
choose finitely many block indices using measurable sections of the
index field fixed in advance. Prescribe the block sizes and finitely
many equations and inequations among the enumerated elements within
each slot. Also prescribe finitely many conditions of membership or
nonmembership in \eqref{eq:actual-table} for integral words in these
elements. Use one enumeration per distinct block in each slot, with
independent choices across slots. A \emph{finite test} determines
whether simultaneous enumerations satisfying all these conditions exist.

For fixed $r$, the outcome depends only on $x=x(u)$. Indeed, pull each
block back to time zero using the inverse of $V_{ir}^u$. The action on
indices is determined by $x$. The conditions now concern additive
relations among blocks at $u$, determined by
Proposition~\ref{prop:deterministic-blocks}. If two blocks coincide
after transport to time zero, it suffices to consider the finitely many
relative permutations of their enumerations. Write $F_r(x)$ for the
indicator of a fixed test. A countable family of tests covers all finite
choices, since we can take the sections from a measurable enumeration
of the nonempty block fields, allowing repetitions if necessary.

\paragraph{Precompactness of the test functions.}
The family $(F_r)_{r\in\Z}$ is precompact in $L^2(K)$. To prove this,
fix $a\ne b$ and put $c=b-a$. For almost every $t\in E$, consider under
$\pi_t$ the matching $A^{ab}(p)$
between the slots. This matching at all translates of $p$ intertwines the time transports. Thus
$F_r(x+c\delta_t)$ equals the test at $x$ after replacing each chosen section $j(y)\in I_y$ by
\[
 y\longmapsto (D_t^{ab}(y))^{-1}j(y+c\delta_t).
\]
The one-slot marginal gives this equality for almost every $x$.
Number the indices measurably and endow the space of sections with
the metric given by the probability of disagreement. This space is
separable, and the transformed list $\mathbf j_t$ depends measurably
on $t$. Denote by $F_r^{\mathbf h}$ the same test with a list
$\mathbf h$ of sections. For every $\epsilon>0$, choose a finite
measurable partition $(E_d)_d$ of $E$ and fixed lists $\mathbf h_d$
such that
\[
 \sum_d\int_{E_d}\sum_\ell
   m_K\{y:j_{t,\ell}(y)\ne h_{d,\ell}(y)\}\,d\eta(t)<\epsilon^2 .
\]
Such an approximation in mean by simple maps exists because the
metric is bounded and the space is separable. The outcome of a test
can change only if a selected block changes. Each $x+ir\alpha$ has
Haar distribution and the tests are indicators, whence
\[
 \left\|F_r(x+c\delta_t)-\sum_d1_{E_d}(t) F_r^{\mathbf h_d}(x)
 \right\|_{L^2(m_K\otimes\eta)}<\epsilon
 \qquad(r\in\Z).
\]
This gives a finite-rank approximation in the parameter, uniform in $r$.

From any weakly convergent subsequence of $(F_r)$ subtract its weak
limit. The translates of the resulting sequence retain the approximation
property, since a single additional function admits approximation by
finite sums. Apply Lemma~\ref{lm:masked-prof} with multiplier one,
$K$ in place of $R$ and $\delta_t$ in place of $\theta_t$. The weak
limit of the indicators lies in the unit ball of $L^\infty$, and the
pushforward of $\eta$ under $t\mapsto\delta_t$ is absolutely continuous
with respect to $\tau_K$. Hence the proof of the lemma applies by
\eqref{eq:K-gap} and yields strong convergence to zero. Translation
invariance of Haar measure gives strong convergence of the original
subsequence to its weak limit. Precompactness now follows from weak
sequential compactness of the unit ball.

\paragraph{The marked limit.}
Associate to each sample time $r$ the point
\[
 \rho_r=\big(r\alpha,(F_r^{\,h})_{h\ge1}\big)
\]
in the compact metric product of $K$ and the strong $L^2$ closures
corresponding to the countably many tests $h$. This mark is independent
of the starting point. We also encode the table $D_r(u)$ by the
membership indicators of all tuples of labels in measurable enumerations
of $G(S^{ir}u)$. Include the indicators for every integer translate
$S^m u$ of $u$. Denote the resulting array by $d_r(u)$ and the base
projection by $u=u(y)$. With $\mu_Y$ the original law on $Y$, form
the marked joining
\[
 \lim_{m\to\mathfrak u}\sum_r p_m(r)
  \big(y\mapsto ((T^{ir}y)_{i\in J},\rho_r,d_r(u(y)))\big)_*\mu_Y .
\]
Denote the resulting system by $W$ and its factor generated by the $U$
slots and all marks by $B$. Time fixes $\rho$ and shifts the arrays of
table entries. The $Y^J$ marginal of $W$ is $m(Y)$.

We detail the passage to the limit. The additional marks take values
in compact metric spaces. Since the single-slot marginals are fixed,
in any weak model we may test against bounded measurable functions of
individual slots and continuous functions of the marks. Identities
involving finitely many countable-valued choices, each made in a single
slot, pass to the limit by truncating each list on a set of
arbitrarily small marginal measure. This applies to group operations
on specified labels, their time transports, the indices of finitely
many blocks and the lists of their elements. We truncate the indices
and block sizes, keeping the sample time unrestricted. For the subgroup and
equivariance identities, each truncated test is a finite sum of products of one-slot functions and indicators
of clopen cylinders in the table array. Consequently the limiting
time-zero indicators define a subgroup $D$ of the direct sum of the
slot groups, equivariant under time transport.

For each finite test, the indicator computed from $D$ and the slots
equals almost surely the value at $x=x(u_0)$ of the corresponding
$L^2$ entry of $\rho$. Indeed, after truncation the test involves only
the preceding operations and finitely many indicators. Moreover, $x$
has Haar distribution and is independent of $\rho_r$ before the limit
and of $\rho$ afterwards. To justify pointwise evaluation, let
$\mathcal C$ be the compact closure of one entry in $L^2(K)$. There
exist continuous functions $\Phi_h$ on $\mathcal C\times K$ such that
\[
 \sup_{F\in\mathcal C}\|\Phi_h(F,\cdot)-F\|_2\le 2^{-h}.
\]
To construct them, use a finite net, continuous approximations on $K$
and a continuous partition of unity on $\mathcal C$. Truncation ensures
$0\le\Phi_h\le1$. Since the squared errors are summable, the pointwise
limit, defined to be zero where it fails to exist, represents each $F$
almost everywhere. At finite sample times the expected squared difference
between the test indicator and $\Phi_h$ evaluated at the marked entry
and $x$ is at most $4^{-h}$. The preceding truncations allow this bound
to pass to the joining. Independence of $x$ and $\rho$ identifies the
limiting indicator with the representative just constructed. The
Kronecker coordinates in the slots are $x+i\delta$, where $\delta$ is
the first entry of $\rho$.

We verify the two hypotheses of Lemma~\ref{lem:coset-distal} for $D$.
For \eqref{eq:coset-start}, at each integer time the integral of a
monomial against $\eta_u$ vanishes off $D_r(u)$ by orthogonality and
\eqref{eq:actual-table}. Multiply by the corresponding nonmembership
indicator, products of base functions and continuous functions of the
marks. Given $r,u$, these multipliers are fixed. Passage to the
limit and a monotone class argument yield the assertion for each
enumerated tuple and hence for every $B$-measurable choice. For
\eqref{eq:coset-proper}, take one nonempty proper set of slots, choose nonzero label sections
in these slots and zero elsewhere. At each integer time the squared
modulus of the conditional integral of the product equals the membership
indicator. Its sampled mean tends to zero by minimality applied to the
centred functions $\chi_i\otimes\overline{\chi_i}$ on $Y\times_U Y$.
The nonempty stratum provides nonzero choices on every fibre, and
countably many such choices cover all tuples of proper nonempty support.

The factor $B\vee P$ of $W$ is relatively distal over $B$. To see this, pull back the tower of
$P$ over the $U$ slots and adjoin $B$ at every stage. A finite family generating an invariant
module at a compact step still generates an invariant module of at most the same rank over the
enlarged base. The generating property passes to the join by multiplication by bounded
functions of $B$, and limits commute with the join. Thus by Lemma~\ref{lem:coset-distal}, on
the event $s(p)\in E$, every matched tuple through a label of $B_E$
belongs to $D_\infty$. Indeed, its product is constant conditional
on $P$ and hence on $B\vee P$. The phase may be measurable only on
the larger distal factor, so this conditional identity alone does
not imply membership in $D$.

\paragraph{The three-slot case.}
For $J=\{0,1,2\}$ the table at time $r$ records all relations
\[
 l_0+(V_r^u)^{-1}l_1+(V_{2r}^u)^{-1}l_2=0.
\]
At each fixed $r$, a given $l_0$ may admit several completions.
In the limiting table, a nonzero difference of two completions would
give a two-slot relation, which the relative square estimate excludes.
By Lemma~\ref{lem:coset-distal}, adjoining the relations required to
account for the distal phases preserves uniqueness. To apply this
uniqueness, we must identify the limiting tables associated with a
common mark, since the mark omits the order of the labels within each
finite block.

\paragraph{Identification of the maps for a fixed mark.}
Consider two conditionally independent copies of $W$ over $(\rho,x)$.
Their joining is invariant because the common factor evolves as
$(\rho,x+\alpha)$. The slot groups in the two copies have the same
block indices, and the evaluation identity gives the same outcomes
for all finite tests. Hence there are block-preserving isomorphisms
in each slot identifying the two subgroups $D$. Indeed, consider the
product of the finite sets of bijections between corresponding blocks.
Impose preservation in both directions of all within-slot equations and
all table entries on integral words. Each finite set of constraints is
satisfiable. Choose an enumeration in the first copy and prescribe the
values of the corresponding finite tests simultaneously in the second.
By compactness all constraints can be satisfied simultaneously. The
equations ensure that the bijections extend to isomorphisms of the
groups generated by the blocks.

There is a canonical invariant extension carrying such isomorphisms.
To see this, write $w$ for a point of the joining and $\mathcal I_w$
for the nonempty compact set of choices just constructed. A coordinate
of a choice is a bijection between the two copies of one block in one
slot. For each finite list $F$ of coordinates let $\mathcal I_w[F]$
be the set of restrictions to $F$ that extend to a member of
$\mathcal I_w$. This finite set is measurable. Indeed, number
the blocks and their elements measurably and assign a singleton
to each absent coordinate. By compactness a restriction extends
if and only if every finite subsystem admits a solution with the
prescribed values on $F$. Each condition is a finite test.

Equip $\mathcal I_w[F]$ with the uniform probability. These measures
are consistent under restriction. Indeed, any two full isomorphisms
differ by postcomposition with an automorphism of the second copy
preserving each block and its table of relations. Thus, for
$F\subseteq F'$, any two fibres of the restriction
$\mathcal I_w[F']\to\mathcal I_w[F]$ are in bijection by such a
postcomposition, using full extensions of the two prescribed values
on $F$. The consistent finite laws define a measurable probability
kernel supported on $\mathcal I_w$, since the latter is closed.
Conjugation by time transports this kernel to the corresponding
kernel at the next base point. Indeed it permutes the block
coordinates and carries each finite set of extendible restrictions
bijectively to its counterpart. Integrating the kernel over the
joining gives the required invariant extension.

Part~3 of Lemma~\ref{lem:coset-distal} identifies the two $D_\infty$
fields on this extension. Suppose both component indices belong to $E$.
Fix a nonzero label of $B_E$ in one slot of the first copy and consider
its image in the second. Under the identification, their matched tuples
belong to the same $D_\infty$ and agree at the chosen slot. By part~1,
they agree at every slot. Hence the block maps $D_s^{ij}$ at the starting
coordinates $x+i\delta$ coincide in the two copies.

Write $\kappa_\rho$ for the conditional distribution of $s$ given
$\rho$. The pair $(\rho,s)$ is invariant, and $x$ evolves by the
ergodic rotation $x\mapsto x+\alpha$. Hence the joint law of
$(\rho,s,x)$ is
\[
 d\operatorname{Law}(\rho)\,d\kappa_\rho(s)\,dm_K(x),
\]
by uniqueness of invariant probability for this rotation. In the
relatively independent joining over $(\rho,x)$, the two component
indices therefore have conditional law $\kappa_\rho\otimes\kappa_\rho$
independent of $x$ given $\rho$. Their common increment $\delta$
is the first coordinate of $\rho$, so $x+i\delta$ has Haar distribution
conditional on $\rho$ and both indices. By the preceding comparison,
for almost every $\rho$ with $\kappa_\rho(E)>0$, two independent
samples from $\kappa_\rho(\cdot\mid E)$ induce identical block maps
modulo Haar null sets almost surely. To obtain a simultaneous assertion,
encode each map by the images of the countably many enumerated blocks
as functions in $L^0(K,\N)$, using a distinguished index for absent
blocks. This countable product is standard Borel. A law on this space
whose independent square is concentrated on the diagonal is a point
mass. Its supporting point depends measurably on $\rho$ by the Borel
inverse of the Dirac embedding. Thus on $s\in E$ the entire collection
of block maps modulo Haar null sets is determined by $\rho$.

\paragraph{Returning to the square.}
Fix a typical $t\in E$ and form the square of Section~\ref{sec:rows}
using the same ultrafilter. Attach the common mark $\rho_r$ to the
horizontal sample time and the arrays of table entries separately
to each row. Each marked row has law $W$ because every one-slot
marginal of $\lambda^t$ is the original law of $Y$. The unmarked
square retains its original law. On the common event of row activity
in $E$, the preceding argument identifies the row block maps modulo
Haar null sets. Condition only on the common invariant mark $\rho$
and the row component indices. Under this conditioning, invariance
gives Haar distribution for $x_{00}=x(u_{00})$, and the Kronecker
coordinate of cell $(a,i)$ is $x_{00}+a\delta_t+i\delta$. We may
therefore evaluate the maps at these coordinates. In particular,
\eqref{eq:block-square} on the blocks becomes
\[
 D_{s(p_b)}^{ij}D_t^{ab}(x_{ai},l)
   =D_t^{ab}D_{s(p_a)}^{ij}(x_{ai},l)
   \qquad (l\in I_{x_{ai}}),
\]
where $x_{ai}=x(u_{ai})$ and each map includes its base translation.
Replacing the first row map by the common one and using conditional
Haar measure once more gives
\[
 D_{s(p_a)}^{ij}D_t^{ab}=D_t^{ab}D_{s(p_a)}^{ij}
\]
as maps modulo Haar null sets. Conditional on row activity in $E$,
$s(p_a)$ has law $\eta$ for each such $t$. Measurability of the
identity in the pair of component indices proves the proposition.
\end{proof}

\section{Recovering label relations from a relative distal factor}
\label{sec:cosets}
We now prove the assertion used in Section~\ref{sec:commutation}.
Changing the representatives on the fibres may multiply their
product by a phase. Our aim is to recover the relation among the
corresponding lines independently of this choice.

Let $Y\to U$ be a relatively weakly mixing extension of ergodic
systems. Let $B$ be an invariant extension of a joining of copies of
$U$ indexed by a finite set $J$. Write $u_i(b)$ for the $i$th
coordinate and $T$ for the time transformation on each system.
Suppose that over $u_i$ there is a measurable countable abelian
group $G_i(u_i)$ of lines of unimodular functions on the conditional
$Y$-fibre.
Multiplication of lines is induced by pointwise multiplication,
the identity is the constant line, and distinct lines are orthogonal
in the conditional $L^2$ space. Time transports each group by
composition with $T^{-1}$. Write
\[
 G(b)=\bigoplus_{i\in J} G_i(u_i(b)),\qquad
 G_A(b)=\bigoplus_{i\in A} G_i(u_i(b))\quad(A\subseteq J)
\]
and denote the induced time isomorphisms by $\tau_b$.

Let $W$ be an extension of $B$ carrying $Y$-coordinates $y_i$
with their original marginals and projecting to $u_i$.
For a measurable section $l$ of $G$ write
\[
 X_l=\prod_{i\in J}\chi_{i,u_i,l_i}(y_i),
\]
where $\chi$ denotes measurable unimodular representatives of the
lines. The representative for the identity is chosen to be $1$.
All formulas for multiplication, conjugation and time transport of
these functions hold up to unimodular $B$-measurable factors. Indeed,
all the requisite fibre identities hold simultaneously on conull sets
in the individual $Y$-coordinates by countability. In particular,
the identities still hold for labels selected using the entire base
point $b$.

Suppose a measurable time-invariant subgroup field $D\leq G$
satisfies, almost everywhere,
\begin{align}
 D(b)\cap G_A(b)&=\{0\}\qquad(A\subsetneq J),
 \label{eq:coset-proper}\\
 \E(X_l\mid B)(b)&=0\qquad\text{on }\{b:l(b)\notin D(b)\}
 \label{eq:coset-start}
\end{align}
for every measurable section $l$. The argument requires only
the stated vanishing of conditional means, with no lower bound on
the coefficients inside $D$.

\begin{lemma}\label{lem:coset-distal}
There is a canonical measurable invariant subgroup field
$D_\infty\supseteq D$ with the following properties.
\begin{enumerate}
\item $D_\infty\cap G_A=\{0\}$ for every $A\subsetneq J$.
In particular two tuples in $D_\infty(b)$ agreeing at any one slot
are equal.
\item For any relatively distal intermediate factor $P$ of $W/B$,
\[
 \E(X_l\mid P)=0\quad\text{on }\{b:l(b)\notin D_\infty(b)\}.
\]
In particular, if a tuple chosen measurably with respect to $P$
has constant product on the conditional $W$-fibres over $P$, then
it belongs to $D_\infty(b)$ almost surely.
\item The construction commutes with pullback of the data $(G,D)$
to an invariant extension of $B$ and with measurable time-equivariant
isomorphisms of the data. These assertions concern the subgroup field
itself and impose no condition on a joining over the new base.
\end{enumerate}
\end{lemma}

\begin{proof}
For a measurable countable group bundle $Q$ with time isomorphisms,
let $F(Q)$ be the essential union of all invariant measurable fields
of finite subsets of uniformly bounded cardinality. The bound may
depend on the field. Integration of counting measure on the fibres
against the base probability gives a $\sigma$-finite measure, so
countably many such fields represent the essential union. Taking
successive finite unions yields an increasing sequence of fields.
Since pointwise addition and negation preserve the class of finite
invariant fields, $F(Q)$ is an invariant subgroup. Almost sure
finiteness also suffices, by restriction to invariant sets on which
the cardinality is bounded.

Starting with $D_0=D$, define $D_{\alpha+1}$ to be the inverse image
of $F(G/D_\alpha)$ in $G$. At a countable limit ordinal take the
union of the preceding fields. Enumerating the countable fibres
and selecting the first representatives establishes measurability
of the quotient bundles and of these operations. The construction
stabilises modulo null sets at a countable ordinal. Otherwise the
successive differences would form an uncountable family of pairwise
disjoint sets of positive measure in a $\sigma$-finite space.
Denote the stable field by $D_\infty$.

To verify compatibility with extensions, let $B'\to B$ be an
invariant extension and $Q'$ the pullback of $Q$. Given an invariant
field of uniformly bounded cardinality in $Q'$, disintegrate over $B$
to obtain the conditional inclusion probability of each label of $Q$.
Time transports these probabilities equivariantly, and their sum is
bounded by the cardinality bound. For each $n\geq1$, the labels with
probability at least $1/n$ form a finite invariant field in $Q$.
Thus the original field in $Q'$ is almost surely contained in the
pullback of $F(Q)$. The reverse inclusion for the essential unions
follows by pulling back the finite fields themselves. This proves
compatibility for $F$ and hence at every stage of the transfinite
construction. Equivariant isomorphisms preserve finite invariant
fields in both directions, proving the remaining assertion of part~3.

For each $G_i$ over $U$, a finite invariant field contains a nonzero
label only on a null set. Indeed, omit the identity and sum
the kernels
$\chi_{i,u,l}(y)\overline{\chi_{i,u,l}(y')}$ over the remaining
labels of a field of uniformly bounded cardinality. This gives an invariant function
on $Y\times_U Y$, orthogonal to the base and with squared norm equal
to the expected number of remaining labels. Relative weak mixing
forces that norm to be zero. The extension argument just given
applies to $B\to U$ in each slot. Projecting a finite field in $G_A$
to its coordinates therefore gives $F(G_A)=\{0\}$.
If $D_\alpha\cap G_A=\{0\}$, the quotient map into $G/D_\alpha$
is injective on $G_A$. Intersect each finite invariant field in that
quotient with the invariant image of $G_A$ and pull it back along
this injection. Its preimage in $G_A$ can contain only zero almost
surely. This proves the intersection assertion at the successor
stage. The initial case is \eqref{eq:coset-proper}, and the assertion
passes to increasing unions at limit ordinals. This proves part~1.

Finally, let $(P_\alpha)$ be a relative distal tower from $B$ to $P$.
Set $D_\alpha=D_\infty$ at all stages after stabilisation.
We prove by induction that
\begin{equation}\label{eq:coset-induction}
 \E(X_l\mid P_\alpha)=0
 \quad\text{on }\{b:l(b)\notin D_\alpha(b)\}.
\end{equation}
The initial case is \eqref{eq:coset-start}. At a limit ordinal,
the martingale convergence theorem gives the assertion on the
complement of the union. At a successor stage, let $V$ be an
invariant $P_\alpha$-module in $L^2(P_{\alpha+1})$ of rank at most $d$.
Write $p$ for a point of $P_\alpha$ above $b$, and $V_p$ for the
corresponding subspace of the conditional $L^2$ space of $W$.
For each coset $q\in G(b)/D_\alpha(b)$ put
\[
 v_q(p)=\sup_{l\in q}
       \|\operatorname{proj}_{V_p}X_l\|_{L^2(W\mid p)}^2,
 \qquad
 w_q(b)=\E(v_q\mid B)(b),
\]
using disintegration on the base fibre and a countable enumeration
of cosets and labels. The conditional inner products of monomials
from distinct cosets vanish by \eqref{eq:coset-induction} applied
to their differences. By countability this holds simultaneously for
all pairs at almost every $p$. Choosing one representative in each
of finitely many cosets and applying Bessel's inequality gives
$\sum_q v_q(p)\leq d$, since the representatives can approach their
respective suprema independently. Hence $\sum_q w_q(b)\leq d$.
The projected norms are unchanged by the unimodular factors in
time transport, so $w$ is invariant under transport of cosets.
For every positive integer $n$ the cosets with $w_q\geq 1/n$
form an invariant field of cardinality at most $nd$.

Thus a monomial has zero projection onto $V$ wherever its label
lies outside $D_{\alpha+1}$. Such modules span the compact extension,
with truncation on invariant rank levels if necessary. This proves
\eqref{eq:coset-induction} at the successor stage. Since the probability
spaces are countably generated, we may take the increasing tower
to have countable length. For the last assertion of part~2,
enumerate the $B$-measurable label sections and partition $P$ according
to the selected section. On each piece the selected monomial has
conditional mean of modulus one. The assertion for the corresponding
fixed section therefore gives the claim.
\end{proof}

\section{Commuting permutations of finite blocks over a rotation}
\label{sec:block-spectral}
The preceding sections give commuting maps on a bundle of finite
blocks. To apply the algebraic argument of Section~\ref{sec:bounded-rounding},
we express the time action on these blocks in terms of integer powers
of finitely many commuting maps. It suffices to determine the exponents
up to bounded errors. We retain the additive relations on the blocks
to obtain the final contradiction in the label group.

Let \(K\) be a compact metrizable abelian group generated topologically
by \(\alpha\), with Haar probability \(m_K\). Consider a measurable
field of countable index sets \(I_u\), \(u\in K\), indexing finite
blocks of labels. We allow countably many measurable relations on
finite tuples of indices in a common fibre. In particular, for given
block sizes and finitely many integral linear equations and inequations,
these relations may specify whether the indicated blocks admit
enumerations satisfying all the conditions in the abelian label
group. We include the individual block sizes and allow repeated
indices. We assume that these data depend only on \(u\), even if
the label groups realising them depend on additional parameters.

Let \(t\) have probability law \(\eta\) on \(E\), a normalised
restriction of the parameter law, and assume that the law of
\(\delta_t\) is absolutely continuous with respect to the
increment law in \eqref{eq:K-gap}. Fix an integer \(c\ne0\).
We consider measurable bijections of the index sets
\[
 V(u):I_u\longrightarrow I_{u+\alpha},\qquad
 D_t(u):I_u\longrightarrow I_{u+c\delta_t}.
\]
Assume that these bijections preserve the relations. As transformations
of the entire bundle, \(V\) and \(D_t\) commute almost surely, and
\(D_t,D_{t'}\) commute for almost every independent pair. All assertions
about fibre maps hold modulo null sets for the indicated parameters.
Measurable enumerations identify a countable field with a field of
measurable subsets of a fixed countable set.

\begin{proposition}\label{prop:block-spectral}
Up to null sets the indices split into countably many invariant
subfields. On each nonempty subfield there is a measurable
identification with a fixed countable index set \(I\), preserving
all the relations. There are a finitely generated discrete abelian
group \(\Gamma_0\), an action \(\Pi\) of \(\Gamma_0\) on \(I\)
preserving the relations, and a measurable cocycle \(\gamma_n(u)\)
with values in \(\Gamma_0\) such that the time-\(n\) bijection in
these coordinates is \(\Pi(\gamma_n(u))\). In coordinates
\(\Gamma_0=\mathbb Z^r\oplus F\), with \(F\) finite, there is a
vector \(\beta\in\mathbb R^r\) such that
\[
 \gamma_n(u)=(\lfloor n\beta\rfloor,0)+b_n(u),
 \qquad n\in\mathbb Z,
 \tag{S}\label{eq:block-floor}
\]
where the \(b_n(u)\) all belong to a fixed finite subset of
\(\Gamma_0\) and the integer part is taken coordinatewise.

For the additive relations above, fix a realisation of the
selected blocks \(B_j\), \(j\in I\), and put
\(L=\langle\bigcup_{j\in I} B_j\rangle\). For any other realisation
with the same relations, there is an isomorphism of the generated
subgroups preserving the block indices. The group
\[
 \left\{(g,A)\in\Gamma_0\times\operatorname{Aut}(L):
        A B_j=B_{\Pi(g)j}\ \text{for every }j\in I\right\}
\]
projects onto \(\Gamma_0\) with compact kernel in the topology of
pointwise convergence on the discrete group \(L\).
\end{proposition}

Throughout the rest of this section \(u\) denotes a point of \(K\).
The operators in the construction of the blocks were averages of
pullbacks of functions on labels. We now represent each bijection
by forward transport of basis vectors on
\[
 \mathcal H=\int_K^\oplus \ell^2(I_u)\,dm_K(u).
\]
Thus for a section \(f\) we have \((Vf)(u+\alpha)=V(u)f(u)\),
with the analogous convention for \(D_t\). We use multiplicative
notation for the Polish abelian group
\[
 \mathcal P=L^2(E,\eta;S^1)\times S^1,
\]
where \(S^1=\{z\in\C:|z|=1\}\) and the first factor denotes
measurable functions of modulus one modulo almost-everywhere equality
with the \(L^2\) metric. Define
\[
 \lambda_\chi=\bigl(t\mapsto\overline{\chi(c\delta_t)},
                     \overline{\chi(\alpha)}\bigr),
 \qquad \Lambda=\{\lambda_\chi:\chi\in\widehat K\},
 \qquad Q=\mathcal P/\Lambda.
\]
The signs reflect the convention of forward transport. Since
\(\alpha\) generates a dense subgroup, \(\chi(\alpha)\) determines
\(\chi\). Moreover,
\[
 \|\overline{\chi(c\delta_\bullet)}-1\|_{L^2(\eta)}^2
    =2-2\Re\int_E\chi(c\delta_t)\,d\eta(t).
\]
By \eqref{eq:K-gap} this quantity is bounded away from zero outside
a finite set of characters. The second coordinate separates each
nontrivial exceptional character from the identity. Hence the
translation-invariant product metric on \(\mathcal P\) uniformly
separates distinct elements of \(\Lambda\). In particular,
\(\Lambda\) is discrete and closed, and \(Q\) is Polish.

\begin{lemma}\label{lem:compact-profile}
There is a unitary identification
\(\mathcal H=L^2(K;\mathcal H_0)\) respecting multiplication
by base functions, in which \(V,D_t\) act by the indicated
translations and fixed commuting unitaries on \(\mathcal H_0\).
There is a spectral resolution on \(\mathcal H_0\) with values
in \(Q\). In this resolution almost every individual label-block
basis vector in each fibre has spectral probability equal to
Haar probability on a compact subgroup of \(Q\).
Only countably many such subgroups occur, and the subgroup
attached to a vector is unchanged by the bijections.
\end{lemma}

\begin{proof}
By continuity of the commutator in the strong unitary topology and
the almost-everywhere commutation assumptions, the unitaries in the
essential range of \(t\mapsto D_t\) commute with one another and
with \(V\). Diagonalise the abelian von Neumann algebra they generate
together with \(V\). In a spectral model with a finite measure of
maximal spectral type, \(V\) acts by multiplication by a phase
\(p_*(\omega)\), and \(D_t\) by phases \(p_t(\omega)\) jointly
measurable in \((t,\omega)\). Indeed, the multiplication operators
define a measurable map into the separable space of phase functions
of \(\omega\) equipped with the \(L^2\) metric. Approximation by simple
maps gives a jointly measurable representative.
We use the spectral variable
\[
 p(\omega)=\bigl([t\mapsto p_t(\omega)],p_*(\omega)\bigr)
 \in\mathcal P.
\]
The spectral projections in this variable can be constructed from
\(V\) and the weak integrals \(\int a(t)D_t\,d\eta(t)\), for a
countable dense set of \(a\) in \(L^2(\eta)\). Indeed, these integrals
give scalar coordinates of the first component of \(p\) that generate
its Borel \(\sigma\)-algebra. Conversely, for almost every \(t\) the
transport is a spectral multiplier in \(p\). To see this, choose a jointly
measurable representative \(a_0(z,t)\) for each first component
\(z\in L^2(E,\eta;S^1)\) by approximating \(z\) with a countable dense
list to errors \(2^{-h}\) and taking the pointwise limit where it
exists. Fubini then identifies \(p_t(\omega)\) with the evaluation
of this representative for almost every \((t,\omega)\).
Suppose a bounded operator intertwines \(V\) and also intertwines \(D_t\)
for \(\eta\)-almost every \(t\). It then intertwines the weak integrals
above and hence the joint spectral projections. For ordinary
tensor products with a common parameter \(t\), the product spectral
model and Fubini's theorem show that the spectral variables multiply.

Commuting multiplication by \(\chi(u)\) with the transports shows
that this multiplication translates spectral sets by \(\lambda_\chi\).
Choose a Borel transversal \(W\) for \(\Lambda\) in \(\mathcal P\).
For instance, cover \(\mathcal P\) by countably many open sets of
diameter less than the separation of \(\Lambda\). In each coset
select the unique representative in the first open set meeting it.
Let \(\mathcal H_0\) be the spectral subspace of \(W\).
Then
\[
 \mathcal H=\bigoplus_{\chi\in\widehat K}\chi\mathcal H_0 .
\]
The pointwise inner product of any two sections in \(\mathcal H_0\)
has vanishing Fourier coefficients at all nontrivial characters.
Hence an orthonormal basis of \(\mathcal H_0\) evaluates almost
everywhere to an orthonormal family, which is complete by the direct
sum decomposition. These frames give the asserted identification.
The constant unitaries are the restrictions of the transports to
\(\mathcal H_0\), and projection of \(W\) to \(Q\) gives the spectral
resolution on \(\mathcal H_0\).

The corresponding model for the fibrewise tensor square is
\(L^2(K;\mathcal H_0\otimes\mathcal H_0)\), with each transport
acting by translation and the tensor square of the constant unitary.
In both models the spectral projections in \(Q\) act pointwise in
\(u\). Indeed, a base Fourier mode multiplies the full spectral variable
by an element of \(\Lambda\), and the constant sections have the spectral
descriptions given above. The spectral measure in \(Q\) of a pure
tensor is the convolution of the two spectral measures.

In the original label-block bases there is a fibrewise linear
isometry \(e_j\mapsto e_j\otimes e_j\) into the fibrewise tensor
square. It intertwines \(V\) and the \(D_t\) with their respective
transports on the tensor square, since each acts by permuting the bases.
Let \(\sigma_u\) be the spectral probability of a measurable basis
section in the pointwise frame. Multiply the section by the indicator
of an arbitrary measurable base set and apply the intertwining
identity for the \(Q\)-projections. The resulting identity equates
the integrals of the two spectral probabilities over that set.
A countable determining family on \(Q\) therefore gives
\(\sigma_u=\sigma_u*\sigma_u\) almost everywhere. Measurable
enumerations give this identity for all indices at almost every \(u\).

For completeness, let \(\sigma\) be such an idempotent probability
on a Polish abelian group. The operator
\(Pf(x)=\int f(xy)\,d\sigma(y)\) satisfies \(P^2=P\), and
\(\sigma\) is stationary. For \(g=Pf\) with \(f\) bounded and
continuous, equality in the integrated square-norm inequality
gives \(g(xy)=g(x)\) for \(\sigma\otimes\sigma\)-almost every
\((x,y)\). Taking a countable determining family of \(f\) gives
invariance of \(\sigma\) under translation by almost every \(y\).
Thus the closed subgroup generated by the support of \(\sigma\)
preserves \(\sigma\). A compact set of mass greater than \(1/2\) meets
each of its translates by this subgroup. The subgroup is therefore
compact, and \(\sigma\) is its Haar probability.

All pointwise spectral probabilities are absolutely continuous with
respect to a single finite measure of maximal spectral type on
\(\mathcal H_0\). The Haar probabilities of two distinct compact
subgroups have total variation distance at least \(1/2\). Indeed,
one subgroup meets the other in a proper subgroup of the latter,
so testing on the former gives the stated bound. Separability of
\(L^1\) implies that only countably many possibilities occur.
The transports preserve the spectral probabilities since the
constant unitaries commute with the spectral resolution.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:block-spectral}]
Partition the indices by the subgroup found in
Lemma~\ref{lem:compact-profile}. We discard null subfields. Each
remaining subfield is nonempty almost everywhere by ergodicity
of the base rotation. Fix one subgroup \(B\le Q\) in this
partition and restrict the Hilbert bundle to the corresponding
indices. The full spectral measure of this invariant subspace
is supported on
\[
 A=\{p\in\mathcal P:p\Lambda\in B\}.
\]
Indeed, the quotient spectral measure of each basis section is
supported on \(B\), and multiplication by base functions preserves
this property. The group \(A\) is locally compact and second
countable. To see this, observe that the quotient map by \(\Lambda\)
is injective and open on every sufficiently small open ball.
Intersecting the ball with \(A\) gives a neighbourhood homeomorphic
to an open subset of the compact subgroup \(B\).

\paragraph{Extension to the dual group.}
Put \({\mathcal D}=\widehat A\), with additive notation. By Pontryagin duality \cite{Rudin},
restriction to \(\Lambda\) gives a continuous open surjection
\(\pi:{\mathcal D}\to K\), with signs chosen so that
\[
 j(\lambda_\chi)=\overline{\chi(\pi(j))}.
\]
Its kernel \(\Gamma=\widehat B\) is discrete. Spectral calculus
defines a strongly continuous unitary representation \(W_j\) of
\({\mathcal D}\) by the multipliers \(p\mapsto j(p)\) on the restricted
space. For multiplication \(M_\chi\) by a character, spectral covariance gives
\[
 W_j M_\chi=j(\lambda_\chi) M_\chi W_j
            =\overline{\chi(\pi(j))}\,M_\chi W_j .
\]
Thus \(W_j\) covers translation by \(\pi(j)\), since the characters
generate the base algebra. Time \(V\) is
\(W_v\) for the character \(v(p)=p_*\), so \(\pi(v)=\alpha\).

The corresponding assertion for \(D_t\) requires some care because
pointwise evaluation is undefined on \(L^2\) classes. Let \(a(p,t)\)
be the jointly measurable representative of the first component of
\(p\in A\) constructed in the proof of Lemma~\ref{lem:compact-profile}.
By Fubini's theorem, for almost every \(t\) this representative is
multiplicative for Haar-almost every pair in \(A^2\). Fix a nonnegative
integrable function \(\varphi\) of Haar integral one on \(A\).
For such \(t\) define
\[
 j_t(p)=\int_A a(px,t)\overline{a(x,t)}\varphi(x)\,dx .
\]
Continuity of translations in \(L^1(A)\) gives continuity in \(p\).
The function \(j_t(p)\) agrees with \(a(p,t)\) for Haar-almost every
\(p\), so continuity and full support of Haar measure imply that
\(j_t\) is a character. Moreover, for \emph{each fixed} \(p\),
\(a(px,t)=a(p,t)a(x,t)\) holds for almost every \((x,t)\), whence
\(j_t(p)=a(p,t)\) for almost every \(t\). Applying Fubini's theorem
with the spectral measure, which may be singular with respect to Haar
measure, gives \(D_t=W_{j_t}\) almost surely. Applying the same identity
to the countably many \(\lambda_\chi\) gives
\(\pi(j_t)=c\delta_t\) almost surely. Evaluation on a countable dense
subset of \(A\) establishes measurability of \(t\mapsto j_t\).
The subgroup generated by \(v\) and the \(j_t\) for \(t\) in any
conull set is dense in \({\mathcal D}\). Indeed, any \(p\in A\) in the
annihilator satisfies \(p_*=1\) and has first component equal to \(1\)
in \(L^2(\eta)\). The annihilator is therefore trivial, which proves
density by duality.

\paragraph{Recovering the permutations.}
Each \(W_j\) acts by fibrewise unitaries over the base translation
\(\pi(j)\). Indeed, composing with the inverse translation gives
an operator commuting with base multiplication. Equivalently, one
can evaluate the operator on a measurable orthonormal frame.
We claim that \(W_j\) permutes the original bases and preserves all
the relations. Choose a sequence of products of the given transports
and their inverses converging strongly to \(W_j\), with base
translations converging to \(\pi(j)\). Measurably enumerate the
selected indices, whose cardinality is constant almost everywhere
by ergodicity. After composition with the inverse base translations,
the fibre unitaries converge in \(L^2\) on each constant basis vector.
A common subsequence converges pointwise almost everywhere on all
such vectors. The limits are basis vectors, and unitarity gives a
bijection.

Each relation on a fixed tuple is preserved in the limit. For a fixed
target tuple, the corresponding indicator converges in measure under
the converging base translations by continuity of translations in
\(L^1\). Passing to a common subsequence for the countably many tuples
and relations gives the assertion, since the image indices eventually
agree pointwise with their limits.

Write \(P(j,u)\) for these permutations from the fibre at \(u\)
to that at \(u+\pi(j)\). They may be chosen jointly measurable,
by taking measurable representatives of the images of the enumerated
basis sections as functions of \(j\) with values in \(L^2\).
For each fixed \(j,k\) the identity
\[
 P(j+k,u)=P(j,u+\pi(k))P(k,u)
\]
holds almost everywhere in \(u\).

\paragraph{The discrete action.}
Choose a Borel section \(s:K\to {\mathcal D}\) of \(\pi\) with
relatively compact range. Discreteness of the kernel allows such a
choice using finitely many relatively compact local charts. For Haar
distributed \(u\), the law of \(s(u)\) is absolutely continuous with
respect to Haar measure on \({\mathcal D}\). Indeed, the formula
\[
 \int_{\mathcal D} f(j)\,dj =
  \int_K \sum_{g\in\Gamma}f(s(u)+g)\,dm_K(u)
\]
holds for nonnegative Borel functions after normalisation of Haar
measure on \({\mathcal D}\). The right-hand side defines a nonzero
translation-invariant measure, finite on compact sets by the relative
compactness of the range of \(s\) and the discreteness of the closed
kernel. Choose \(x\in K\) such that \(P(j,x)\) is a relation-preserving
permutation for Haar-almost every \(j\) and for every \(j\in\Gamma\),
the action identities at \(x\) hold on \(\Gamma\), and the identities
\[
 P(v+j,x)=P(v,x+\pi(j))P(j,x),\qquad
 P(j+g,x)=P(j,x)P(g,x)
\]
hold for Haar-almost every \(j\) and every \(g\in\Gamma\).
Such points have full measure by Fubini and countability of
\(\Gamma\). Identify the fibre at \(u\) with that at \(x\) via
\(P(s(u-x),x)\). In these coordinates time acts by
\(\Pi(\gamma_1(u))\), where
\[
 \Pi(g)=P(g,x),\qquad
 \gamma_n(u)=nv+s(u-x)-s(u+n\alpha-x)\ \in\Gamma .
\]
Indeed, the two identities above apply to the two section values
because each has an absolutely continuous distribution. The cocycle
identity extends the formula to all integer times.

The range of \(\gamma_1\) is finite by discreteness and relative
compactness. Let \(\Gamma_0\le\Gamma\) be the group it generates.
Write \(\Gamma_0=\mathbb Z^r\oplus F\) with \(F\) finite and
denote projection to the free part by \(p_0\). All differences
\(\gamma_n(u)-\gamma_n(u')\), for arbitrary times and base
points, lie in a fixed finite set by the section formula.
Thus \(p_0(\gamma_n(u))\) differs by a uniformly bounded vector
from its integral, which by the cocycle identity is
\(n\beta\) with \(\beta=\int p_0(\gamma_1(u))\,dm_K(u)\).
This proves \eqref{eq:block-floor}.

\paragraph{Realisations by group automorphisms.}
Fix a bijection of index sets preserving the additive relations and
consider the product of the finite sets of bijections between
corresponding blocks. Require each integral relation on finitely
many specified elements of the blocks to be preserved in both
directions. Each requirement is closed. The agreement of the
enumeration data ensures that every finite list is satisfiable,
using the source enumerations to prescribe the equations and
inequations. Compactness yields simultaneous preservation of all
relations and hence an isomorphism of the generated groups.
This applies in particular to each \(\Pi(g)\). The kernel of the
resulting group extension is compact, being a closed subgroup of
the product of the finite symmetric groups of the blocks.
\end{proof}

\section{Label orbits with bounded rounding errors}
\label{sec:bounded-rounding}
We return to the two alternatives stated at the beginning of
this part. We first analyse commuting automorphisms of an abelian
group. The passage from blocks to individual labels introduces an
ambiguity arising from permutations within each finite block.
Proposition~\ref{prop:compact-ambiguity} accounts for these
permutations. Corollary~\ref{cor:no-rounded-labels} then uses
relative weak mixing and zero entropy to exclude both alternatives.

We separate the algebraic argument from the entropy argument.
A finite list in an abelian group is \emph{dissociated} if no
nonempty signed sum of entries with distinct indices vanishes.
In particular, a repetition precludes dissociation.

\begin{lemma}\label{lem:laurent-alt}
Let \(A_1,\ldots,A_d\) be commuting automorphisms of an abelian
group and \(v\ne0\). Write \(A^m=\prod_i A_i^{m_i}\).
Let \(b\in\mathbb R^d\) have coordinates linearly independent over
\(\mathbb Q\). At least one of the following holds.
\begin{enumerate}
\item The group generated by \(A^m v\), \(m\in\mathbb Z^d\), contains
a nonzero vector with finite orbit under these automorphisms.
\item For every \(D<\infty\) there is \(p\ge1\) such that, whenever
\(\|m_n-nb\|\le D\), the vectors \(A^{m_n}v\) are dissociated on
each residue class of times modulo \(p\). The time set may be
any subset of the integers.
\end{enumerate}
\end{lemma}
\begin{proof}
The case \(d=0\) is immediate. Identify the additive group of the
cyclic module with
\[
 B=\mathbb Z[X_1^{\pm1},\ldots,X_d^{\pm1}]/\operatorname{Ann}(v),
 \qquad v\longleftrightarrow 1 .
\]
The nonzero Noetherian ring \(B\) has finitely many minimal primes.
If each \(X_i\) is a root of unity modulo each minimal prime, there
is a common exponent \(q\) such that each \(X_i^q\) equals one
modulo every minimal prime. The ideal \(J\) generated by the
\(X_i^q-1\) is nilpotent since its finitely many generators lie in
the nilradical. Any nonzero element of the last nonzero power of
\(J\), starting with \(J^0=B\), is fixed by every \(X_i^q\).

Otherwise choose a minimal prime modulo which some variable has
infinite multiplicative order. Pass to the fraction field of the
quotient and denote the images of the variables by \(x_i\). We
claim that this field admits an absolute value for which
\[
 \lambda=\sum_i b_i\log |x_i|\ne0 .
\]
We recall the argument extending a discrete valuation to a
rational-valued valuation on a finite extension, a special case
of Chevalley's extension theorem \cite{EnglerPrestel}. Let \(R\)
be the valuation ring. In the extension field choose a local
subring \(H\) maximal among those dominating \(R\), ordered by
domination. Here domination means inclusion with the maximal
ideal contracting to the given maximal ideal. Unions of chains
provide the upper bounds required by Zorn's lemma. Write
\(\mathfrak m\) for the maximal ideal of \(H\).
If \(z\notin H\) then \(\mathfrak m H[z]=H[z]\), since otherwise
localisation at a maximal ideal containing \(\mathfrak m H[z]\)
would enlarge \(H\). Writing \(1=\sum_{i=0}^h a_i z^i\) with
\(a_i\in\mathfrak m\) and dividing by \(z^h\) shows that \(z^{-1}\)
is integral over \(H\), since \(1-a_0\) is a unit. Thus
\(H[z^{-1}]\) is a finite \(H\)-module and its reduction modulo
\(\mathfrak m\) is nonzero by Nakayama's lemma. The same localisation
argument forces \(z^{-1}\in H\). Hence \(H\) is a valuation ring,
and domination ensures that its restriction is the original valuation
ring. For any nonzero element, a polynomial relation over the ground
field has at least two terms of least value in the ordered value
group. Comparing these terms shows that an integer multiple of the
element's value belongs to the original value group \(\Z\). This
identifies the extended value group with a subgroup of \(\Q\).

If a variable is transcendental over the prime field, include it in
a transcendence basis and take the valuation at its zero on the
rational function field. Extend this valuation to the finite
extension by the preceding argument. Its values on the \(x_i\) are
rational, and at least one is nonzero. By rational independence of
the \(b_i\), the absolute value \(|x|=\exp(-\operatorname{val}(x))\)
has the required property.

If all variables are algebraic, the field is a number field, as
an algebraic extension of a finite field has torsion multiplicative
group. If some \(x_i\) is not an algebraic unit, one of \(x_i,x_i^{-1}\)
has a monic minimal polynomial over \(\Q\) with a coefficient of
negative \(p\)-adic valuation for some prime \(p\). Extend the
valuation to a normal closure. At least one root has negative
valuation by the elementary symmetric formulas for the coefficients.
Conjugation and restriction give a valuation nonzero on \(x_i\),
so the preceding argument applies.

If all the \(x_i\) are units, consider the vectors of logarithms
of their absolute values at all archimedean embeddings. The image
of the unit group under this map is discrete and its kernel is
torsion, as in Kronecker's theorem \cite{Kronecker} and Dirichlet's
unit theorem \cite[Chapter~I, \S7]{Neukirch}. Indeed, bounded
logarithms bound all conjugates and hence the integral coefficients
of the minimal polynomials. Only finitely many units lie in any such
box. A discrete subgroup of a finite-dimensional real vector space
has a basis over \(\mathbb Z\) which is linearly independent over
\(\mathbb R\). Expanding the logarithmic vectors in this basis shows
that their linear combination with coefficients \(b_i\) cannot
vanish, since at least one vector is nonzero. Thus one of the
embeddings gives the required absolute value.

We have \(\log |x^{m_n}|=n\lambda+O_D(1)\) uniformly. For a
sufficiently large modulus, the absolute values along each residue
class increase by a factor greater than two at each step, in forward
or reverse order according to the sign of \(\lambda\). In any
nonempty finite signed sum the largest absolute value exceeds the
sum of all the others. This excludes a relation in the field and
hence in the original module.
\end{proof}

\begin{proposition}\label{prop:compact-ambiguity}
Let \(L\ne0\) be a countable discrete abelian group generated by
pairwise disjoint finite blocks \(B_j\). Suppose
\(\Gamma_0=\mathbb Z^r\oplus F\), with \(F\) finite, acts on the
block indices by permutations \(\Pi\), each of which can be lifted
to a group automorphism of \(L\).
Let \(\beta\in\mathbb R^r\) and let \(D<\infty\).
Write \(q\) for projection to \(\mathbb Z^r\).
Then some \(v\in L\setminus\{0\}\) satisfies one of the following
alternatives, uniformly over sequences of choices
\[
 \gamma_n\in\Gamma_0,\qquad \|q(\gamma_n)-n\beta\|\le D,\qquad
 U_n\in\operatorname{Aut}(L)\ \text{lifting }\Pi(\gamma_n).
\]
\begin{enumerate}
\item All \(U_n v\) lie in a fixed finite subset of \(L\setminus\{0\}\).
\item The indices can be partitioned into a bounded number of classes
on each of which the vectors \(U_n v\) are dissociated.
\end{enumerate}
The number of classes is independent of the choices and the
length of the list.
\end{proposition}

\begin{proof}
Let \(\mathcal G\) be the group of pairs \((\gamma,U)\) with \(U\)
lifting \(\Pi(\gamma)\). The projection onto \(\Gamma_0\) has
kernel \(C\) acting within the blocks. By the last assertion of
Proposition~\ref{prop:block-spectral}, this kernel is compact in
the topology of pointwise convergence. In particular each
\(C\)-orbit in \(L\) is finite.

Let \(W\) be the least rational subspace of \(\mathbb R^r\)
containing \(\beta\), and put
\(\Lambda=(W\cap\mathbb Z^r)\oplus\{0\}\).
The admissible \(\gamma_n\) lie in finitely many cosets of
\(\Lambda\), since the projection of the integer lattice modulo
a rational subspace is discrete. Fix coset representatives and
lifts of these representatives. Partitioning the list by cosets
and multiplying on the left by the inverse lifts reduces the
problem to the preimage \(\mathcal G_1\) of \(\Lambda\).
In a lattice basis of \(\Lambda\), the projected exponents are
\(nb+O(1)\) with a uniform error, and the coordinates of \(b\)
are linearly independent over \(\mathbb Q\). A finite orbit of
a nonzero vector under \(\mathcal G_1\) therefore suffices for the
first alternative. This includes the case \(W=0\).

To analyse the compact kernel, if \(L\) has torsion, choose a prime
\(p\) such that \(V=L[p]\) is a nonzero vector space over
\(\mathbb F_p\). Otherwise let \(V=L\otimes_{\mathbb Z}\mathbb Q\)
and identify \(L\) with its image. In either case each \(C\)-orbit
in \(V\) is finite. In the span of a nonzero orbit choose a
\(C\)-invariant subspace \(S_0\) of least positive dimension.
Then \(S_0\) is a simple \(C\)-module. Choose
\(0\ne v\in S_0\cap L\), clearing denominators if necessary.

The translates of \(S_0\) under \(\mathcal G_1\) are again simple
\(C\)-modules. Their isomorphism classes are an orbit of
\(\Lambda\), since inner conjugation by \(C\) does not change the
class. If this orbit is infinite, the stabiliser has rank strictly
smaller than \(\operatorname{rank}\Lambda\). A nonzero integer
linear functional vanishes on that stabiliser and is nonzero on
\(b\). Hence exponents \(nb+O(1)\) at sufficiently separated
times give distinct classes. Simple submodules of pairwise distinct
types form a direct sum. Indeed, if one such submodule intersected
a finite direct sum of the others nontrivially, it would embed in
that sum and project nontrivially onto a different simple type.
This proves dissociation on each of finitely many residue classes
without assuming complete reducibility in positive characteristic.

Suppose instead that the orbit of the type is finite. On the span
\(V_0\) of all the translates, \(C\) then acts through a finite
group \(C_0\). Indeed, each type has finite image since the orbit
of each basis vector is finite and the basis is finite. The kernel
is the same for isomorphic modules, so it suffices to intersect
the kernels of the finitely many types. Choose lifts of a basis
of \(\Lambda\) acting on \(V_0\). Since the automorphism group of
\(C_0\) is finite, a common positive power of the lifts centralises
\(C_0\). The pairwise commutators of these powers lie in \(C_0\)
and commute with the powers themselves. A further common power
therefore gives commuting automorphisms \(A_1,\ldots,A_d\) on
\(V_0\) preserving \(V_0\cap L\).

The subgroup generated by these lifts on \(V_0\) has finite index
in the image of \(\mathcal G_1\), since their projected exponents
generate a finite-index sublattice and the kernel has finite image.
Choose finitely many left coset representatives, first by
projected residues and then by elements of \(C_0\). Partition
the times accordingly and multiply on the left by the inverses
of the representatives. The resulting vectors have the form
\(A^{m_n}v\) with \(m_n=n b/q_0+O(1)\) for a common integer
\(q_0>0\). Lemma~\ref{lem:laurent-alt} gives either the required
dissociation or a nonzero vector of \(V_0\cap L\) with finite
orbit under the commuting lifts. In the latter case its orbit
under \(\mathcal G_1\) is also finite.
\end{proof}

\begin{corollary}\label{cor:no-rounded-labels}
Suppose \(Y\to U\) is a relatively weakly mixing extension of
zero-entropy standard systems. Denote by \(\eta_u\) the fibre law
over \(u\in U\). Suppose a measurable family of label groups admits
a measurable identification with \(L\) as in
Proposition~\ref{prop:compact-ambiguity}. Assume the unimodular
representatives \(\chi_{u,l}\) are orthonormal in \(L^2(\eta_u)\),
represent the identity by \(1\), and carry addition to multiplication
modulo constants on each fibre. Suppose the time transport of labels
from \(u\) to \(S^n u\) lifts \(\Pi(\gamma_n(u))\) with the stated
uniform bounded-error estimate. Then \(L\) is trivial.
\end{corollary}
\begin{proof}
Suppose \(L\ne0\). We first describe the measurable identifications
in the setting of Proposition~\ref{prop:block-spectral}. Enumerate
the blocks measurably. At each stage choose the lexicographically
first permutation admitting a completion. This condition is
measurable since compactness reduces it to solvability of every
finite list of relations and inequations. Enumerating the integral
expressions in the generators extends the choice measurably to the
generated group.

Write \(T\) for the transformation on \(Y\) and \(f(y)=\chi_{u,v}(y)\).
The restriction of \(f\circ T^n\) to the fibre over \(u\) involves
the inverse of the forward transport. Apply the proposition to these
inverse maps with drift \(-\beta\), choosing \(v\) for this sign.
If the resulting labels lie in a fixed finite set, the sum of
\[
 \left|\mathbb E\big((f\circ T^n)\overline{\chi_{\cdot,l}}\mid U\big)
       \right|^2
\]
over this set equals one almost surely. Since \(f\) has conditional
mean zero, relative weak mixing implies that the integrals of the
individual terms tend to zero in Ces\`aro mean, a contradiction.

In the second case, for each \(u\) and each interval \(0\le n<N\)
the functions \(f\circ T^n\) on the fibre split into at most \(M\)
classes of dissociated labels, with \(M\) fixed. The following
entropy estimate accommodates arbitrary fibrewise scalar phases.
For any \(|w_n|\le1\), any class \(J\), and \(0<s\le1\),
\[
 \int \exp\left(s\sum_{n\in J}\Re(w_n f(T^ny))\right)d\eta_u(y)
 \le (1+2s^2)^{|J|}.
\]
Indeed, apply \(e^t\le1+t+2t^2\) for \(|t|\le1\), bound the
quadratic term by \(2s^2\), and expand the product. Dissociation
and the character identities imply that every term containing a
nonempty set of linear factors integrates to zero.

Choose a finite-valued function \(g\) of \(f\) such that
\(|g|\le1\) and \(|g-f|\le1/4\). For a prescribed word
\((g(T^ny))_{n<N}\), let \(w_n\) be the conjugate of the
corresponding letter. On the event described by the word the real
parts are at least \(3/4\), since \(\Re(\bar g f)\ge1-|g-f|\).
For a class \(J\) of maximal size, the exponential Markov inequality
with \(s=1/8\) gives
\[
 \eta_u\{\text{prescribed word}\}
 \le \exp\bigl((2s^2-3s/4)|J|\bigr)
 \le \exp\bigl(-N/(16M)\bigr).
\]
This bound holds on each fibre without a measurable choice of
the partition and thus also holds unconditionally. The entropy
of the word, computed with natural logarithms, is at least
\(N/(16M)\), contradicting zero entropy.
\end{proof}

\subsection{Completion of the zero-entropy argument}\label{sec:completion}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:zero-entropy}]
Fix $a\ne b$ and put $c=b-a$. Apply Proposition~\ref{prop:block-spectral}
to the nonempty block bundle of Proposition~\ref{prop:deterministic-blocks}
with $D_t=D_t^{ab}$ and all finite additive tests.
Proposition~\ref{prop:commute} supplies the commutation hypothesis.
Choose a nonempty invariant subfield of the resulting countable
partition. In $G(u)$ consider the subgroup generated by its blocks.
The finite enumeration argument of Corollary~\ref{cor:no-rounded-labels},
applied over $u$ with block indices given by $x(u)$, identifies this
subgroup measurably with a fixed group $L$. Time transport on these
groups lifts the block permutation of \eqref{eq:block-floor}, and
the line representatives are orthonormal on almost every fibre.
Corollary~\ref{cor:no-rounded-labels} therefore implies $L=0$,
contradicting the presence of nonzero labels in each block. This
excludes the minimal failure.
\end{proof}

\part*{Appendices}
\appendix

\section{Selected results on nilsystems and Lie theory}\label{sec:nilfacts}

We collect the facts about nilsystems, nilpotent Lie groups and
Host--Kra factors used in Section~\ref{sec:pronil}. We include proofs
when the precise formulation required here is difficult to locate in the
literature.

\subsection{Lattices and affine return maps}\label{split:lattices}

Let $N$ be a connected, simply connected nilpotent Lie group and
$\Lambda$ a discrete cocompact subgroup. We work in exponential
coordinates, in which the Baker--Campbell--Hausdorff formula is finite.
Put
$\mathfrak n_{\Q}=\Span_{\Q}\log\Lambda$. A Lie subalgebra is
\emph{rational} if it admits a real basis in $\mathfrak n_{\Q}$. We also
call the corresponding connected subgroup rational.

\begin{lemma}\label{split:rational}
The space $\mathfrak n_{\Q}$ is a rational form of $\mathfrak n=\Lie(N)$.
A connected subgroup $D$ is rational if and only if $D\cap\Lambda$
is cocompact in $D$. If $D$ is rational and normal, the image of
$\Lambda$ in $N/D$ is a lattice. The intersection of finitely many
lattices defining the same rational form has finite index in each of
them.
\end{lemma}

These assertions are due to Mal'cev \cite{Malcev}. See also \cite{CG}
and \cite[Chapter~II]{Raghunathan}.

Let $T$ be translation by $a$ on $G/\Gamma$, with $G$ a nilpotent Lie
group of class at most $s$ and $\Gamma$ a discrete cocompact subgroup.
The nilmanifold has finitely many connected components. Let $q$ denote
the period of the component containing $1\Gamma$ and write $a^q=c\gamma$
with $c\in G^\circ$ and $\gamma\in\Gamma$. Let $N\to G^\circ$ be the
simply connected covering group and $\Lambda$ the inverse image of
$\Gamma\cap G^\circ$. Identifying the component of the identity coset
with $N/\Lambda$, we obtain the return map
\begin{equation}\label{split:return}
 A_0(x)=c_0\Phi(x),
\end{equation}
where $c_0$ is a lift of $c$ and $\Phi$ is the lift of conjugation by
$\gamma$ preserving $\Lambda$. The semidirect product $N\rtimes_\Phi\Z$
is nilpotent of class at most $s$. In particular, $d\Phi$ is unipotent.
This is the standard reduction to the identity component
\cite{LeibPolyPt}, \cite{HKbook}. The horizontal torus of this
return map is $N/(W_2\Lambda)$, where $W_2$ is the inverse image in
$N$ of the image of $d\Phi-I$ on the vector group $N/[N,N]$.
Since $\Phi$ preserves $\Lambda$, Lemma~\ref{split:rational} implies
that this subgroup is rational. The induced map on the horizontal torus
is a translation. Parry \cite{Parry69,Parry70} proved that an affine map
of a connected nilmanifold is ergodic whenever the induced map on its
maximal torus factor is ergodic. In the present unipotent setting
ergodicity on this torus follows from ergodicity of the horizontal
rotation. Indeed, on $N/([N,N]\Lambda)$ the Fourier coefficients
of an invariant $L^2$ function have constant modulus along each orbit
of the dual automorphism. Only finite orbits can contribute, and
unipotence makes every periodic character fixed. These characters
annihilate the image of $d\Phi-I$ on the abelianisation, so the
function factors through $N/(W_2\Lambda)$.

\subsection{Decay away from the horizontal rotation}\label{nm:sec}

For translations of connected nilmanifolds, the ergodicity criterion and
the description of the spectrum are due to Green \cite{Green61} and
Auslander, Green and Hahn \cite{AGH}. Parry \cite{Parry69,Parry70}
established the corresponding results for affine maps. We state the form
needed here. In the notation for split stages, write $\mathfrak
n=\Lie(N)$ and set $W_j=\exp\mathfrak w_j$, where
\[
 \mathfrak w_1=\mathfrak n,\qquad
 \mathfrak w_{j+1}=[\mathfrak n,\mathfrak w_j]+(du-I)\mathfrak w_j .
\]
From the second term onwards, these groups are the connected subgroups
in the lower central series of the affine suspension $N\rtimes_u\Z$. In
particular, $[\mathfrak w_i,\mathfrak w_j]\subseteq\mathfrak w_{i+j}$.
Each group is rational with respect to the structure defined by
$\Gamma$, since $du$ preserves this structure.

\begin{lemma}\label{lem:horizontal}
Suppose that the horizontal rotation is ergodic. Then Haar probability
is ergodic and is the unique invariant probability on the split stage.
Moreover, every weak limit along $|m|\to\infty$ of $U^mH$, for $H\in
L^2$, is measurable with respect to the rotation
\[
 K=(\Z/q\Z)\times N/(W_2\Gamma).
\]
\end{lemma}

The first assertion follows from Parry's criterion
\cite{Parry69,Parry70}. See also \cite{LeibPolyPt}. The second assertion
states that $K$ is the Kronecker factor and that matrix coefficients on
its orthogonal complement tend to zero at infinity. It follows from the
spectral description in \cite{Green61,AGH,Parry69} and is stated in
\cite[Theorem~1.8]{Shalom}.

\subsection{Orbit closures and ergodic joinings}\label{split:orbits}

Property~\ref{N:orbit} is due to Lesigne \cite{Lesigne91} and Leibman
\cite{LeibPolyPt}. For connected groups see also \cite{AGH,Parry69}.
Property~\ref{N:join} follows from \cite[Proposition~4.1]{VJ}. Indeed,
an ergodic joining of finitely many nilsystems is Haar measure on a
closed orbit of a closed subgroup of the product group containing the
time element. Its nilpotency class is at most the largest class of the
factors. For pro-nilsystems, apply this assertion to an increasing
sequence of finite-stage projections. The projected joinings are ergodic
and generate the full joining.

\begin{remark}[Connected stabilisers]\label{split:stabiliser}
In a product of split stages, the identity component of the ambient
group is the product of the connected groups $N_i$. Consider the closed
subgroup in~\ref{N:join} whose orbit supports the ergodic joining. Its
identity component acts transitively on each connected component of the
orbit, since discreteness of the point stabilisers makes each of its
orbits open. It preserves Haar probability on the entire orbit and hence
lies in the identity component of the measure stabiliser in $\prod_i
N_i$.
Suppose that, in a fixed cyclic class, the horizontal projection of the
orbit is a translate of a connected subtorus. The connected stabiliser
then projects onto all tangent directions of this subtorus. Indeed, the
finitely many connected components in that class project to translates
of the image of a single connected group. This image is compact, and
finitely many translates of a proper lower-dimensional subtorus cannot
cover the given translate. In particular, the assertion applies to the
diagonal horizontal torus used in Section~\ref{sec:lifting}.
\end{remark}

\subsection{Split covers and their compatibility}\label{split:covers}

Suppose that the original system is ergodic. Its components form a
single cycle, and the return map \eqref{split:return} is ergodic on the
component of the identity coset. To construct an affine $q$-th root, set
\[
 d\Phi^t=\sum_{j\ge0}\binom tj(d\Phi-I)^j,\qquad t\in\R .
\]
The sum is finite. The bracket and group identities hold for integral
parameters and extend by polynomiality to all real parameters. We thus
obtain a one-parameter group of Lie algebra automorphisms, which
integrates to a group of automorphisms of $N$. The connected, simply
connected group $N\rtimes_{\Phi^t}\R$ has class at most $s$. Indeed, the
commutator identities of length $s+1$ are polynomial in the time
variables in exponential coordinates on $N$ and hold for integral times.
Using the exponential diffeomorphism, define
\[
 (b,1/q)=(c_0,1)^{1/q},\qquad
 u=\Phi^{1/q},\qquad
 \Lambda'=\bigcap_{j=0}^{q-1} u^j\Lambda .
\]
Rationality of $du$ follows from the polynomial expression above and the
identity $\Phi\Lambda=\Lambda$. Hence $\Lambda'$ has finite index in
$\Lambda$ by Lemma~\ref{split:rational}, and $u\Lambda'=\Lambda'$.

On $N/\Lambda'$ define $A(x)=b\,u(x)$ and let $\pi:N/\Lambda'\to
N/\Lambda$ be the finite projection onto the initial component. Then
$\pi A^q=A_0\pi$. To prove ergodicity of $A^q$, observe that its
horizontal torus is a finite cover of the horizontal torus of $A_0$. Any
nontrivial invariant character on the cover would have a positive power
descending to an invariant character on the base. Connectedness of the
covering torus ensures that this power is nontrivial, contradicting
ergodicity on the base. Lemma~\ref{lem:horizontal} now gives ergodicity
of $A^q$. It follows that
\[
 U(r,x)=(r+1,Ax),\qquad
 (r,x)\longmapsto T^r\pi(A^{-r}x)\quad(0\le r<q)
\]
defines an ergodic split cover of the original system. The factor map
preserves the probability measures by construction. At the transition
from $q-1$ to $0$, the intertwining relation follows from the return
identity. The split system is the nilsystem on
$(N\rtimes_u\Z)/(\Lambda'\rtimes_u q\Z)$ by $(b,1)$, of class at most
$s$. The coset of $(x,j)$ corresponds to $(j\bmod q,x\Lambda')$.

Finally, let $P=\varprojlim P_m$ be an ergodic pro-nilsystem with
increasing finite-dimensional nilsystem factors. Choose a split cover
$Q_1$ of $P_1$. Given $Q_m\to P_m$, form the relatively independent
joining of $Q_m$ and $P_{m+1}$ over $P_m$. By ergodicity of the
marginals, almost every ergodic component has the prescribed marginals
and is supported on the set where the two maps to $P_m$ agree. Choose
such a component, which is a nilsystem by~\ref{N:join}, and let
$Q_{m+1}$ be its split cover. The two maps to $P_m$ still agree.
Consequently, the maps $Q_{m+1}\to Q_m$ define an inverse system and the
maps $Q_m\to P_m$ induce a factor map from its limit onto $P$.
Approximation by functions on finite stages gives ergodicity of the
limit. This proves~\ref{N:split} and preserves any common step bound on
the original stages.

To complete the proof of~\ref{N:RL}, consider first an inverse limit of
split stages. A function orthogonal to the Kronecker factor projects at
each stage to a function orthogonal to the Kronecker factor of that
stage. Approximation in $L^2$ therefore gives the same decay on the
inverse limit. Moreover, the pullback of such a function to any
extension remains orthogonal to every eigenfunction. Indeed, the
conditional expectation of an eigenfunction onto the original system is
either an eigenfunction or zero. The general assertion now follows
from~\ref{N:split}.

\subsection{The pro-nilfactor and its behaviour under joinings}\label{sec:joinproof}

We use the Host--Kra factors $Z_s$ \cite{HK,Ziegler,HKbook}. For ergodic
$X$, one has $\E(f\mid Z_s)=0$ if and only if $\|f\|_{U^{s+1}}=0$. The
seminorm of a function on a factor agrees with that of its pullback to
the original system. Moreover, $Z_s(X)$ is an inverse limit of
nilsystems of step at most $s$ and contains every factor of $X$
admitting such a presentation \cite{HK,HKbook}.

The factor $\pro(X)=\bigvee_sZ_s(X)$ is an ergodic pro-nilsystem.
Indeed, the factor generated by finitely many nilsystem factors of an
ergodic system is an ergodic joining of these factors and hence a
nilsystem by~\ref{N:join}. We may therefore combine the countably many
finite stages of the factors $Z_s(X)$ into an increasing sequence of
nilsystem factors generating $\pro(X)$. Conversely, if $Q$ is a
pro-nilsystem factor of $X$, each of its finite stages is a nilsystem of
some step $s$ and lies in $Z_s(X)$. Thus $\pro(X)$ contains every
pro-nilsystem factor of $X$.

\begin{lemma}\label{lem:J}
Let $\XX$ be ergodic, and let $W$ be an ergodic joining of $\XX$ with a
pro-nilsystem $Q$. Then
\begin{equation}\label{eq:J}
 \E_W\bigl(f(x)\bigm| \pro(X)\vee Q\bigr)=\E_X(f\mid \pro(X))(p).
\end{equation}
If $Q\to\pro(X)$ is an extension and $Q$ is an ergodic pro-nilsystem,
then $X\times_{\pro(X)}Q$ is ergodic and its pro-nilfactor is $Q$.
\end{lemma}

\begin{proof}
Since $\E(f\mid\pro(X))$ is measurable with respect to $\pro(X)\vee Q$,
we may subtract this conditional expectation and assume that $f$ is
bounded with $\E(f\mid\pro(X))=0$. Then $\E(f\mid Z_s(X))=0$, so
$\|f\|_{U^{s+1}}=0$ for every $s$. The corresponding seminorms of $f(x)$
in $W$ also vanish. Thus $f(x)$ is orthogonal to $Z_s(W)$ for every $s$
and hence to $\pro(W)$. Both $\pro(X)$ and $Q$ are pro-nilsystem factors
of $W$, so both lie in $\pro(W)$. This proves \eqref{eq:J}.

Almost every ergodic component of $X\times_{\pro(X)} Q$ has marginals
$X,Q$ and projects to the diagonal over $\pro(X)$. By \eqref{eq:J}, each
such component equals the relatively independent joining, which is
therefore ergodic. Its pro-nilfactor $R$ contains $Q$. Applying
\eqref{eq:J} to $X$ and $R$ gives $\E(f(x)h(q)\mid R)=\E(f\mid
\pro(X))(p)\,h(q)$ for bounded $f$ on $X$ and $h$ on $Q$. Since these
products span a dense subspace, $R=Q$.
\end{proof}

Lemma~\ref{lem:J} allows us to pass to the split extension of $\pro(X)$
provided by~\ref{N:split} and to lift $X$ by relative independence. The
pro-nilfactor of the lifted system is precisely the split base. The
conditional expectations of the original inputs are pullbacks from
$\pro(X)$, so the projected correlations remain unchanged. At each
integer the lifted graph joining projects to the original graph joining,
and this relation persists in the limit.

\section{Central quotients and translates of measures}\label{sec:nilproof}

In two of the examples below, a bound on the density of a projected
measure yields a bound on the limits of its translates. We establish the
common estimate here.
Let $M=(\Z/q\Z)\times N/\Gamma$ be an ergodic split stage with
transformation $U_b(r,x)=(r+1,b\,u(x))$ as in \ref{N:split}.
We use the filtration $W_j$ of Section~\ref{nm:sec} and denote the
horizontal rotation by $K$. Choose $s\ge1$ such that $W_{s+1}$ is
trivial. For $1\le r\le s$, set
\[
 M_r=(\Z/q\Z)\times N/(W_{r+1}\Gamma),
\]
with Haar probability $m_r$ and projections $\pi_r:M_r\to M_{r-1}$ for
$r\ge2$. Thus $M_s=M$ and $M_1=K$. The automorphism $du$ preserves every
$\mathfrak w_j$, and each $W_j$ is rational (Section~\ref{nm:sec}).
Lemma~\ref{split:rational} identifies $M_r$ as the split stage over
$N/W_{r+1}$ with lattice the image of $\Gamma$ and automorphism induced
by $u$. The translation induced by $U_b$ has the same ergodic horizontal
rotation $K$. For $2\le r\le s$, put
\[
 V_r=W_r/\bigl(W_{r+1}(W_r\cap\Gamma)\bigr).
\]
Since $[\mathfrak n,\mathfrak w_r]$ and $(du-I)\mathfrak w_r$ lie in
$\mathfrak w_{r+1}$, the group $W_r/W_{r+1}$ is a central vector group in
$N/W_{r+1}$, fixed by the induced automorphism. By
Lemma~\ref{split:rational}, applied inside $W_r$ to the lattice
$W_r\cap\Gamma$, the group $V_r$ is a possibly trivial torus. Its action
by left multiplication in the second coordinate of $M_r$ is free and
transitive on each fibre of $\pi_r$. For $v\in W_r$ we have
$b\,u(vx)=b\,u(v)b^{-1}\cdot b\,u(x)$ and $b\,u(v)b^{-1}\in vW_{r+1}$,
so the action commutes with $U_b$. Define
$P_rH(\xi)=\int_{V_r}H(v\xi)\,dv$ using Haar probability on $V_r$. This
operator is the conditional expectation onto $L^2(M_{r-1})$. Haar
probability on $M_r$ is $V_r$-invariant and projects to $m_{r-1}$.

\begin{lemma}\label{cx:decay}
Let $2\le r\le s$ and $H\in L^2(m_r)$ with $P_rH=0$. Then $H\circ U_b^n$
tends weakly to zero as $|n|\to\infty$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:horizontal} applied to the split stage $M_r$, every weak
limit of $H\circ U_b^n$ along $|n|\to\infty$ is measurable with respect to
$K$. Since $K$ is a factor of $M_{r-1}$, the hypothesis implies that $H$
is orthogonal to $L^2(K)$, which is invariant under $U_b$. Every such
limit is therefore orthogonal to $L^2(K)$ and hence zero. The assertion
follows by weak sequential compactness of bounded closed balls in
$L^2(m_r)$.
\end{proof}

The following estimate is related to Polo's equidistribution theorem for
probability measures whose projection onto the preceding quotient is
Haar measure \cite[Theorem~3.1]{PoloSingular}.

\begin{lemma}\label{cx:twist}
Let $2\le r\le s$ and let $\rho$ be a probability on $M_r$ with
$(\pi_r)_*\rho\le A\,m_{r-1}$. Then for every continuous $H\ge0$ on $M_r$,
\[
 \limsup_{|n|\to\infty}\int H\circ U_b^n\,d\rho\le A\int H\,dm_r .
\]
\end{lemma}

\begin{proof}
Let $\vartheta$ be a continuous probability density on $V_r$ and
$\rho_\vartheta=\int_{V_r}v_*\rho\,\vartheta(v)\,dv$. For continuous $J\ge0$,
\[
 \int J\,d\rho_\vartheta\le\|\vartheta\|_\infty\int P_rJ\,d\rho
 \le A\|\vartheta\|_\infty\int J\,dm_r ,
\]
so $\rho_\vartheta$ has a bounded density with respect to $m_r$. By
Lemma~\ref{cx:decay} applied to $H-P_rH$,
$\int(H-P_rH)\circ U_b^n\,d\rho_\vartheta\to0$. The function
$(P_rH)\circ U_b^n$ is $V_r$-invariant, so
\[
 \int(P_rH)\circ U_b^n\,d\rho_\vartheta=\int(P_rH)\circ U_b^n\,d\rho
 \le A\int(P_rH)\circ U_b^n\,dm_{r-1}=A\int H\,dm_r .
\]
Finally, since $U_b$ commutes with $V_r$,
\[
 \Bigl|\int H\circ U_b^n\,d\rho_\vartheta-\int H\circ U_b^n\,d\rho\Bigr|
 \le\sup\bigl\{|H(v\xi)-H(\xi)|:\ v\in\supp\vartheta,\ \xi\in M_r\bigr\}
\]
uniformly in $n$. Letting the support of $\vartheta$ shrink to the
identity yields the desired bound.
\end{proof}

\section{The necessity of integration}\label{sec:nonerg}

By Theorem~\ref{thm:general}, every correlation of a non-ergodic system
belongs to $\mathcal I^{\mathrm{gen}}_k+\Js$, in the notation of
Section~\ref{subsec:genint}. The following example shows that
integration is essential in this decomposition.

\begin{theorem}\label{ne:both}
There exists an atomless probability measure $\sigma$ on $\T$ for which
$a(n)=\widehat\sigma(n^2)$ is a three-term correlation of an invertible
non-ergodic system on a standard probability space, $\|a\|_\infty=1$ and
\begin{equation}\label{ne:distance}
 a\in\mathcal I_2,\qquad
 \dist_\infty(a,\GenN+\Js)=1 .
\end{equation}
Adding constant inputs gives the same example for every $k\ge2$.
\end{theorem}

Leibman \cite{Leibman2} obtained the decomposition into a nilsequence
and a null sequence for general systems by integrating over the ergodic
components. Theorem~\ref{ne:both} shows that the integral is
indispensable when the error is required to lie in $\Js$.

\subsection{Two Wiener tests with the same limiting distribution on a nilsystem}

To prove Theorem~\ref{ne:both}, we construct an atomless probability
measure $\sigma$ on $\T$ such that
\[
                    a(n)=\widehat\sigma(n^2)
\]
satisfies \eqref{ne:distance}. For each ergodic nilsystem $(Y,R)$ and
each point $y$, we construct two Wiener tests under which the laws of
$R^n y$ both converge to Haar probability, but the means of $a(n)$
converge to $1$ and $-1$, respectively. We choose $\sigma$ independently
of $Y$. The tests may depend on $Y,R,y$, since every element of $\Js$
has vanishing mean along every Wiener test.

We first establish an approximation property of finite-dimensional
nilsystems. For a sequence $b$, write $\|b\|_{[N]}=\max_{1\le n\le
N}|b(n)|$.

\begin{lemma}\label{ne:models}
There exist countably many families of orbits $x_\xi(n)$ with the
following properties. Within each family the orbits lie in a fixed
compact metric space $M$ and the parameter $\xi$ ranges over a compact
set.
\begin{enumerate}[label=(\roman*)]
\item Every orbit of an ergodic nilsystem is the image of one of these
orbits under a continuous factor map. The covering orbit may be chosen
equidistributed with respect to Haar probability on a split nilsystem.
\item For each family there is an integer $D$ such that, for every
$L<\infty$ and $\eta>0$, the sequences
\[
 n\longmapsto F(x_\xi(n)),\qquad
 \|F\|_\infty\le1,\quad \operatorname{Lip}(F)\le L
\]
admit an $\eta$-net in $\|\cdot\|_{[N]}$ of cardinality at most
$C_{L,\eta}N^D$. The exponent depends only on the family, and the
sequences in the net may be chosen bounded by one.
\end{enumerate}
\end{lemma}

\begin{proof}
By Section~\ref{split:covers}, we may use split models $M=(\Z/q\Z)\times
H/\Lambda$ with transformation $(r,x)\mapsto(r+1,b\,u(x))$. Up to
isomorphism there are countably many pairs $(H,\Lambda)$. Indeed, the
rational structure constants in a rational basis and the rational
coordinates of finitely many lattice generators determine the pair via
the exponential diffeomorphism and the product formula
(Lemma~\ref{split:rational}). An automorphism preserving $\Lambda$ is
determined by the images of these generators, so there are countably
many choices for $u$. Fix $q,H,\Lambda,u$ with nilpotent suspension.
Restrict $b$ to a compact set in a countable exhaustion of $H$, and take
$\xi$ to consist of $b$ and the initial point. The finite-dimensional
split cover constructed above is continuous and surjective, which gives
(i).

Equip $H$ with a right-invariant Riemannian metric, $H/\Lambda$ with the
quotient metric and the finite coordinate with the discrete metric. In
right-invariant frames the derivative of $x\mapsto b\,u(x)$ is
$M_b=\Ad_b\,du$, which is unipotent by nilpotence of the suspension. For
$d=\dim H>0$, its $m$th power
has norm at most $C(1+m)^{d-1}$ uniformly for $b$ in the compact
set by the binomial expansion. By right invariance, replacing $b$ by
$b'$ changes the image of each point by at most $d_H(b,b')$. For
parameters with the same initial cyclic coordinate, telescoping the
iterates gives
\[
 \max_{1\le n\le N}d_M(x_\xi(n),x_{\xi'}(n))
 \le C(1+N)^d\bigl(d_H(b,b')+d_M(x_\xi(0),x_{\xi'}(0))\bigr).
\]
Every compact subset of a $2d$-dimensional smooth manifold admits a net
of mesh $\epsilon\le1$ with at most $C'\epsilon^{-2d}$ points, as
follows by using finitely many coordinate charts. Combine a parameter
net of mesh comparable to $\eta(1+L)^{-1}(1+N)^{-d}$ with a finite
uniform $\eta/2$-net in the Lipschitz ball, which exists by
Arzel\`a--Ascoli. This proves (ii) with $D=2d^2$. For $d=0$ the orbit is
finite, so we may take $D=0$.
\end{proof}

\subsection{Selection of frequencies}

For each $j\ge1$ let
\[
 m=2^j,\qquad \epsilon_j=(4j+4)^{-m},\qquad
 \mathcal B_j=\{-j-1,\ldots,j+1\}^{m}.
\]
The integer $m$ in this construction varies with $j$. For
$\alpha=(\alpha_1,\ldots,\alpha_m)\in\T^m$ and an integer $N$ define
\[
 C_N(b,v;\alpha)=\frac1N\sum_{n=1}^N b(n)e(n^2 v\cdot\alpha)
             \qquad(v\in\Z^m).
\]

\begin{lemma}\label{ne:stage}
Fix $m$ nonempty open arcs, one for each coordinate of $\alpha$. For
arbitrarily large $N$ there exists a choice of $\alpha$ in the
prescribed arcs satisfying the following two conditions.
\begin{enumerate}[label=(\roman*)]
\item For $0\ne v\in\mathcal B_j$,
\[
            \sup_{\xi\in\T}|C_N(e(n\xi),v;\alpha)|\le\epsilon_j .
\]
\item For each of the first $j$ families of Lemma~\ref{ne:models}
and every sequence $b(n)=F(x_\xi(n))$ in that family with
$\|F\|_\infty\le1$ and $\operatorname{Lip}(F)\le j$, the set
\[
            \{v\in\mathcal B_j: |C_N(b,v;\alpha)|>\epsilon_j\}
\]
has rational linear span of dimension at most the exponent $D$
of the family.
\end{enumerate}
\end{lemma}

\begin{proof}
Choose the coordinates independently and uniformly in their prescribed
arcs. At this stage the joint density with respect to Haar probability
is bounded by a constant $C$ independent of $N$. Almost surely, every
nonzero $v$ in the finite box satisfies the condition that
$v\cdot\alpha$ is irrational. For irrational $t$, Weyl's theorem
\cite{Weyl} in its form uniform in the linear twist gives
\begin{equation}\label{ne:quad}
 \sup_{\xi\in\T}\left|\frac1N\sum_{n=1}^N e(n^2t+n\xi)\right|
               \longrightarrow0 .
\end{equation}
Indeed, replacing the sum by the average of its first $H$ shifts
introduces an error of $O(H/N)$ after normalisation. Applying
Cauchy--Schwarz in $n$, expanding the square and grouping pairs of
shifts according to their difference bounds the squared supremum by
\[
 \frac1H+\frac2H\sum_{h=1}^{H-1}
       \left|\frac1N\sum_{n=1}^N e(2hnt)\right|+O(H/N).
\]
At each lag, the linear twist contributes only a constant phase. Letting
$N$ and then $H$ tend to infinity proves the estimate. Thus the
probability that (i) fails tends to zero.

For a fixed one-bounded sequence $b$,
\[
 \int_\T\left|\frac1N\sum_{n=1}^N b(n)e(n^2t)\right|^2dt\le N^{-1}
\]
since the positive squares are distinct. If $v_1,\ldots,v_r$ are
rationally independent vectors, the homomorphism
$\alpha\mapsto(v_l\cdot\alpha)_{l=1}^r$ maps Haar measure to Haar
measure on $\T^r$, by surjectivity of the corresponding real linear
map. The probability that all $r$ coefficients for this $b$ exceed
$\epsilon_j/2$ in modulus is at most
\[
                         C\left(\frac{4}{N\epsilon_j^2}\right)^r .
\]
Fix one family and take $r=D+1$. If (ii) fails for this family, the
event above occurs for some member of an $\epsilon_j/2$-net and some
independent $r$-tuple in the box. The union bound gives the estimate
\[
 C_{j,\epsilon_j/2} N^D\,|\mathcal B_j|^r\,
               C\left(\frac4{N\epsilon_j^2}\right)^r
\]
for the probability of failure. This bound tends to zero since $r>D$.
Only finitely many families occur at this stage. Hence, for every
sufficiently large $N$, some choice satisfies both conditions.
\end{proof}

Construct a binary tree of nested closed arcs, starting with a
nondegenerate proper arc. At level $j$, choose two open subarcs with
disjoint closures in the interior of each parent. Apply
Lemma~\ref{ne:stage} to the resulting $2^j$ arcs with $N_j>N_{j-1}$,
where $N_0=0$. Denote the chosen points by $\alpha_{j,l}$ and their
vector by $\alpha_j$. At level $j$, choose in each open subarc a closed
arc centred at the corresponding point with positive radius less than
$1/(j^2N_j^2)$. Let $\sigma$ be the law of the limit point of a random
branch obtained by independent equiprobable choices. This measure is
atomless, since the arcs at each level are disjoint and each has mass
$2^{-j}$. For $1\le n\le N_j$ we have
\begin{equation}\label{ne:approx}
 \left|\widehat\sigma(n^2)-\frac1m\sum_{l=1}^m
                         e(n^2\alpha_{j,l})\right|\le 2\pi/j^2 .
\end{equation}

\subsection{Elimination of exceptional coordinates}

Fix an orbit of an ergodic nilsystem. Choose a covering orbit as in
Lemma~\ref{ne:models} and fix its family with exponent $D$. Let
$F_1,F_2,\ldots$ be a countable family of Lipschitz functions uniformly
dense in the unit ball of continuous functions on the cover. Such a
family exists by metric approximation and compactness. For large $j$,
consider the first $l_j$ functions, where $l_j\le j$ is maximal subject
to their Lipschitz constants being at most $j$. Then $l_j\to\infty$. The
sum of the spans in Lemma~\ref{ne:stage}(ii) corresponding to these
functions has dimension at most $jD$. By selecting independent columns
of a basis matrix, we obtain a set $L_j$ of at most $jD$ coordinate
indices such that projection onto these coordinates is injective on this
sum. In particular, for $0\ne v\in\mathcal B_j$ vanishing on $L_j$,
\begin{equation}\label{ne:small}
  |C_{N_j}(F_i(x_\xi(n)),v;\alpha_j)|\le\epsilon_j
                         \qquad(1\le i\le l_j).
\end{equation}
The choice of an exponentially increasing number of frequencies ensures
that $|L_j|/m$ tends to zero.

For $\theta=0,1/2$ let
\[
 K_j(x)=\frac1{j+1}\left|\sum_{h=0}^j e(hx)\right|^2
 =\sum_{|h|\le j}\left(1-\frac{|h|}{j+1}\right)e(hx),
 \qquad
 w_{j,\theta}(n)=\prod_{l\notin L_j} K_j(n^2\alpha_{j,l}-\theta),
\]
where $1\le l\le m$. Denote the mean over $1\le n\le N_j$ by $\E_j$. In
the product expansion, the constant coefficient is one, the sum of the
absolute values of the coefficients is at most $(j+1)^m$, and each
frequency vector vanishes on $L_j$. Since $(j+1)^m\epsilon_j=4^{-m}$,
Lemma~\ref{ne:stage}(i) gives
\[
 \sup_{\xi'\in\T}
 \big|\E_j w_{j,\theta}(n)e(n\xi')-\E_j e(n\xi')\big|
 \le 4^{-m}.
\]
In particular, $\E_j w_{j,\theta}=1+O(4^{-m})$. Normalise these
nonnegative weights to obtain probabilities $p_{j,\theta}$ on $[1,N_j]$.
Their Fourier transforms tend to zero at every nonzero frequency.
Integration against $\sigma'\otimes\overline{\sigma'}$ for any atomless
$\sigma'$ therefore shows that these probabilities form Wiener tests. By
\eqref{ne:small}, for each fixed $i$ the weighted mean of $F_i$ differs
from its ordinary mean by $o(1)$. By density and unique ergodicity, both
tests induce convergence to Haar probability on the cover and hence on
the prescribed orbit closure.

For $l\notin L_j$, multiply the integrand in the weighted average by
$e(n^2\alpha_{j,l})$. The constant Fourier coefficient then arises from
frequency $-1$ in coordinate $l$ and zero elsewhere. The additional unit
in the definition of the box ensures that every other frequency vector
belongs to $\mathcal B_j\setminus\{0\}$. Lemma~\ref{ne:stage}(i) gives
\[
 \E_j w_{j,\theta}(n)e(n^2\alpha_{j,l})
            =\frac{j}{j+1}e(\theta)+O(4^{-m}).
\]
The omitted indices contribute at most $|L_j|/m$ to the normalised
weighted mean of the sum in \eqref{ne:approx}. It follows that
\begin{equation}\label{ne:opposite}
       \lim_j\sum_n p_{j,\theta}(n)\widehat\sigma(n^2)=e(\theta)
                              \qquad(\theta=0,1/2).
\end{equation}

\subsection{Realisation and separation}

\begin{proof}[Conclusion of the proof of Theorem~\ref{ne:both}]
On $\T^3$ with probability measure $\sigma(dt)\,dx\,dy$, consider the
invertible measure-preserving transformation
\[
            T(t,x,y)=(t,x+t,y+x).
\]
The invariance of $t$ implies that the transformation is non-ergodic.
Its $n$th iterate has last coordinate $y+nx+\binom n2t$. Thus for
$f_0=f_2=e(y)$ and $f_1=e(-2y)$ the integrand at $0,n,2n$ equals
$e(n^2t)$, giving the required correlation $a$. For irrational $t$, the
skew shift on $(x,y)$ is an ergodic two-step nilsystem by
Lemma~\ref{lem:horizontal}, as in Furstenberg's example
\cite{Furstenberg61}. Evaluating the character $e(x+2y)$ along the orbit
of the origin gives $e(n^2t)$. Rational $t$ yield periodic sequences.
Hence $a\in\mathcal I_2$.
The sequence is also uniformly null. Indeed, the mean of $|a|^2$ on an
interval of length $N$ is the integral of a quadratic exponential mean
with coefficient $t-t'$ against $\sigma\otimes\sigma$. Translating the
interval introduces a constant phase and a linear twist. Since $t-t'$ is
irrational almost surely, \eqref{ne:quad} and dominated convergence give
the assertion uniformly in the initial point.

Fix a basic generalized nilsequence $b(n)=F(R^ny)$ of arbitrary finite
step and $u\in\Js$. Under both tests constructed for this orbit, the
means of $b$ converge to $c=\int F\,dm_Y$ by Riemann integrability of
the symbol and weak convergence to Haar probability. The means of $u$
tend to zero under both tests. Equation~\eqref{ne:opposite} therefore
gives
\[
       \|a-b-u\|_\infty\ge\max\{|1-c|,|-1-c|\}\ge1 .
\]
By uniform approximation, the inequality holds for every $b\in\GenN$.
The zero sequence attains the bound since $\|a\|_\infty=a(0)=1$. This
proves \eqref{ne:distance}.
\end{proof}

The family $b_t(n)=e(n^2t)$ illustrates the role of coordinatewise
measurability in the definition of $\mathcal I_2$ in
Section~\ref{subsec:genint}. Each coordinate is continuous in $t$. One
has $\|b_t-b_s\|_\infty=2$ whenever $t-s$ is irrational, since
\eqref{ne:quad} applied to all nonzero integer multiples of $t-s$ gives
equidistribution of $n^2(t-s)$. Every set of full $\sigma$-measure meets
uncountably many classes modulo $\Q/\Z$, as each class is countable.
Thus the family has no essentially separable range in the uniform norm.
The integral defining $a$ is taken coordinatewise. The two tests
establish the stronger assertion that the sequence cannot be
approximated uniformly by finite sums of generalized nilsequences even
after allowing a sequential Wiener error.

\section{Sampling on connected nilmanifolds and random differences}\label{sec:flw}

We derive a limit formula for sampled correlations and apply it to
Conjecture~I of Frantzikinakis, Lesigne and Wierdl
\cite[Section~7.3]{FLW} and their conjecture on random differences
\cite[Conjecture~2.5]{FLW16}. The restriction to connected nilmanifolds
is significant. For example, equidistribution on every irrational circle
rotation leaves the distribution of the sampling times modulo two
undetermined.

Fix $k\ge1$. We say that $(r_j)_{j\ge1}$ samples connected nilsystems of
step at most $k$ if, for every such ergodic nilsystem $(M,R)$, every
$x\in M$ and every continuous $F$,
\begin{equation}\label{flw:connected}
 \frac1L\sum_{j=1}^L F(R^{r_j}x)\longrightarrow\int_M F\,dm_M .
\end{equation}
By conjugating the translation and changing the test function, it
suffices to consider the identity coset. Let
$\widehat{\Z}=\varprojlim_q\Z/q\Z$ denote the profinite completion, with
the positive integers directed by divisibility. We identify each integer
with its compatible system of residues.

\begin{theorem}\label{flw:profile}
For every $(k+1)$-term correlation $a$ on an invertible
probability-preserving system on a standard probability space, there
exists a continuous function $M_a:\widehat{\Z}\to\C$ given by
\begin{equation}\label{flw:profile-eq}
 M_a(x)=\lim_{h\to\infty}
    \lim_{L\to\infty}\frac1L\sum_{m=1}^L a(h!\,m+x_h),
 \qquad x_h\equiv x\pmod{h!}.
\end{equation}
The choice of integer representatives is immaterial, and the outer limit
is uniform in $x$. Whenever \eqref{flw:connected} holds,
\begin{equation}\label{flw:formula}
 \lim_{L\to\infty}\frac1L\sum_{j=1}^L
              \bigl(a(r_j)-M_a(r_j)\bigr)=0 .
\end{equation}
In particular, if the residue laws converge to $\nu$ on $\widehat{\Z}$,
the sampled mean converges to $\int M_a\,d\nu$.
\end{theorem}

\begin{lemma}\label{flw:twist}
Assume \eqref{flw:connected} and let $M,R,F,x$ be as in that condition.
Then for every periodic function $c$ on $\Z$,
\[
 \lim_{L\to\infty}\frac1L\sum_{j=1}^L c(r_j)
          \left(F(R^{r_j}x)-\int F\,dm_M\right)=0.
\]
\end{lemma}

\begin{proof}
We use the rational twisting argument of \cite[Lemma~7.6]{FLW}. By
Fourier expansion it suffices to consider $c(n)=e(n\theta)$ for rational
$\theta$. We use the connected affine presentation in
\eqref{split:return}, with component period one. For a one-step torus rotation it suffices
to test nonconstant characters, since adding $\theta$ to an irrational
frequency preserves irrationality. The assertion is immediate for a
one-point space. For higher step, expand $F$ in characters of the last
central torus. Convolution in that variable with products of Fej\'er
kernels yields finite sums converging uniformly to $F$. For the
invariant term, apply the induction hypothesis on the quotient. For a
nontrivial frequency $\chi$, choose a torsion point $z$ of the torus
with $\chi(z)=e(\theta)$. Such a point exists by expressing $\chi$ as a
nonzero integer vector and solving for one rational coordinate.
Translation by $z$ commutes with $R$. Its composition with $R$ is an
ergodic nilsystem of the same step, since the horizontal action is
unchanged. Applying \eqref{flw:connected} to this composition proves the
assertion, as the integral of $F$ is zero in this case and the orbit
values acquire precisely the weight $c(r_j)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{flw:profile}]
Assume first that the system is ergodic. Given a continuous basic
nilsequence of step at most $k$, restrict to the orbit closure and lift
the initial point to the step-preserving split cover of
Section~\ref{split:covers}. The sequence then has the form
\[
 b(n)=\sum_{r=0}^{q-1}1_{\{n\equiv r\bmod q\}}F_r(R^ny),
\]
where $R$ is an ergodic affine nilsystem on a connected nilmanifold.
Every nonzero power of this nilsystem is ergodic by the horizontal
torus criterion. Indeed, every nonzero power of a dense translation on a
connected torus is dense, and the horizontal quotient is unchanged
because $du^l-I$ and $du-I$ have the same image for $l\ne0$. Thus when
$q\mid h!$, the inner mean in \eqref{flw:profile-eq} equals $\int
F_{x\bmod q}\,dm_M$. For smaller $h$ the mean also exists, by
subdivision into residue classes. Formula~\eqref{flw:formula} now
follows from Lemma~\ref{flw:twist}. Since all these averaging operators
are contractions in the uniform norm, uniform approximation extends the
assertions to every $b\in\Nil_k$.

A basic null generalized nilsequence admits the same representation on
the split cover, with bounded Riemann integrable functions $F_r$
vanishing almost everywhere. Indeed, the preimage of the discontinuity
set is Haar-null, and each cyclic component has positive measure. Each
$|F_r|$ admits continuous majorants of arbitrarily small integral. To
see this, observe that the closure of $\{|F_r|\ge\epsilon\}$ lies in the
union of the discontinuity set and the set where the function is
nonzero, and hence is null. Choose a continuous cutoff equal to one on
this closure and supported in an open neighbourhood of small measure.
Multiplying the cutoff by a uniform bound and adding $\epsilon$ gives
the required majorant. By \eqref{flw:connected}, the sampled absolute
means therefore tend to zero without any assumption on residue
frequencies. The same conclusion holds for $\G_k$ by uniform
approximation and for $\Js$ by Lemma~\ref{lem:empirical}. Both classes
have vanishing absolute means on fixed arithmetic progressions by
\eqref{eq:uniform-null}. Theorem~\ref{cor:structure} now proves the
result in the ergodic case.

For a general system, let $a_t$ denote the correlation on the ergodic
component indexed by $t$. For each $h$ and each of the finitely many
residue classes, the inner means in \eqref{flw:profile-eq} for $a_t$ are
measurable, uniformly bounded functions of $t$. Their uniform limit
$M_{a_t}$ is measurable as a map into $C(\widehat{\Z})$ with its uniform
norm and is bounded by the product of the input norms. Applying
dominated convergence both to the inner means and to the uniform norms
of the errors in the outer limit yields $M_a=\int M_{a_t}\,d\tau(t)$ and
the asserted uniform convergence. Integrating \eqref{flw:formula} over
the ergodic components completes the proof.
\end{proof}

\subsection{Positivity at the zero residue}

We derive the required uniform recurrence estimate directly from the
compact tower, following the compact-extension argument in Furstenberg's
proof of multiple recurrence \cite{Furstenberg,FurstenbergBook}. For
other uniformity properties of multiple recurrence see \cite{BHMP}.

\begin{lemma}\label{flw:positive}
If $D$ is ergodic and measure-distal and $A\subseteq D$ has
positive measure, then for every $k\ge1$,
\[
 \liminf_{L\to\infty}\inf_{d\ge1}
   \frac1L\sum_{n=1}^L\mu\Bigl(\bigcap_{i=0}^k T^{-idn}A\Bigr)>0 .
\]
\end{lemma}

\begin{proof}
The successor step uses van der Waerden's theorem \cite{vdW}, for which
we recall a standard proof. For every $r$ and $l$, a sufficiently long
interval contains a monochromatic progression of length $l$ with
positive common difference under every $r$-colouring. The case $l=2$ is
immediate. Assume the assertion for length $l\ge2$ and every number of
colours. In the absence of a monochromatic progression of length $l+1$,
we show by induction that a sufficiently long interval contains $t$
monochromatic progressions of length $l$ in distinct colours, with a
common next point in the interval. For $t=0$ choose any point. Suppose
an interval of length $B$ suffices for $t$, and consider $2M$
consecutive blocks of length $B$. Among the first $M$ blocks, the
induction hypothesis for $r^B$ block patterns yields $l$ identically
coloured blocks whose indices form a progression of difference $a>0$,
provided $M$ is sufficiently large. The next index lies among the $2M$
blocks. Replicate the configuration from the first selected block in the
other selected blocks. For each of the $t$ progressions, take its $j$th
point in the $j$th selected block. The common difference increases by
$aB$, and the next point occupies the common position in the next block.
The original common points in the selected blocks form an additional
monochromatic progression with the same next point. Its colour differs
from the original $t$ colours, since otherwise one of the original
progressions would extend by one term. This completes the induction on
$t$. For $t=r$, the common next point necessarily completes a
monochromatic progression, a contradiction.

We now proceed by induction along the distal tower, proving the lemma
for all $k$ at each stage. The assertion is immediate for the one-point
system. Suppose that the system is a compact extension of a stage $B$
satisfying the induction hypothesis. Write $S$ for the transformation on
$B$ and $\mu_y$ for the fibre probabilities. Choose $\delta>0$ such that
$\mu_y(A)\ge\delta$ on a set of positive measure. Fix
$0<\epsilon<\delta/(8k)$. Approximate $1_A$ by a section $g$ of a single
invariant module of finite rank $b$ so that on a base set $C$ of
positive measure,
\[
 \mu_y(A)\ge\delta,\qquad \|1_A-g\|_{L^2(\mu_y)}<\epsilon .
\]
Such a section exists by integrated $L^2$ approximation in a finite span
of modules and Markov's inequality. On $C$ the fibre norm of $g$ is at
most two.

Choose an $\epsilon$-net of the ball of radius two in $\C^b$ with $r$
points. Let $M$ be large enough that every $r$-colouring of
$\{0,\ldots,M\}$ contains a monochromatic progression of length $k+1$.
If $S^{jm}y\in C$ for $0\le j\le M$, the functions $g\circ T^{jm}$ on
the fibre over $y$, expressed in a common orthonormal frame, all lie in
this ball. Colour each index according to the nearest point of the net.
For a monochromatic progression $j,j+l,\ldots,j+kl$, the corresponding
indicators $1_A\circ T^{(j+il)m}$ have pairwise distances at most
$4\epsilon$ in fibre $L^2$ and hence in $L^1$. The intersection of the
corresponding sets on that fibre has probability at least
$\delta-4k\epsilon\ge\delta/2$. Integrate over the base, sum over all
possible progressions and use invariance to translate their initial
positions to zero. Writing $a_A(n)=\mu(\bigcap_{i=0}^k T^{-in}A)$, we
obtain
\[
 \frac{\delta}{2}\,\mu_B\Bigl(\bigcap_{j=0}^M S^{-jm} C\Bigr)
 \le (M+1)\sum_{l=1}^M a_A(lm).
\]
Set $m=dn$ and sum over $1\le n\le\lfloor L/M\rfloor$. Each product $ln$
occurs at most $M$ times. The induction hypothesis on $B$ for length
$M+1$ therefore gives a positive lower bound uniform in $d$.

At a limit stage, choose an earlier factor $B$ for which $C=\{\E(1_A\mid
B)>1-1/(2k+2)\}$ has positive measure. Such a factor exists by $L^1$
approximation. Over a progression in $C$, the union bound gives a
conditional probability of at least $1/2$ for the intersection. The
induction hypothesis on the earlier factor gives the assertion.
\end{proof}

\begin{corollary}[Multiple recurrence]\label{flw:rec}
Suppose $(r_j)_{j\in\N}$ consists of positive integers satisfying
\eqref{flw:connected} and
\[
 \limsup_{L\to\infty}\frac1L
         |\{1\le j\le L:d\mid r_j\}|>0\qquad(d\ge1).
\]
For every measurable $A$ of positive measure,
\[
 \limsup_{L\to\infty}\frac1L\sum_{j=1}^L
     \mu(A\cap T^{-r_j}A\cap\cdots\cap T^{-kr_j}A)>0 .
\]
In particular, the set of sampled times is a set of $k$-recurrence.
\end{corollary}

\begin{proof}
Let $a(n)$ denote the intersection measure. We first show that $M_a\ge0$
and $M_a(0)>0$. Nonnegativity follows from \eqref{flw:profile-eq}.
Suppose first that the system is ergodic, and let $f=\E(1_A\mid D)$ be
the projection onto the maximal distal factor. By
Corollary~\ref{cor:distal-seq}, replacing $1_A$ by $f$ in every
coordinate leaves the limiting mean along each fixed progression $d\N$
unchanged, since \eqref{eq:uniform-null} implies that the error has
vanishing mean on this progression. Choose $c>0$ with $\mu\{f\ge c\}>0$.
The projected correlation dominates $c^{k+1}$ times the intersection
measure for this level set. Lemma~\ref{flw:positive} therefore provides
a common positive lower bound for the inner means at zero in
\eqref{flw:profile-eq}. For a general system, integrate the profiles of
the ergodic components as in Theorem~\ref{flw:profile}. The components
on which $A$ has positive measure have positive total mass, so the value
at zero remains positive.

By continuity, $M_a$ has a positive lower bound on $d\widehat{\Z}$ for
some $d$. The conclusion follows from the divisibility hypothesis for
this $d$ and \eqref{flw:formula}. For a non-invertible transformation,
the conclusion follows by passing to the natural extension, which
preserves all the intersection measures.
\end{proof}

\subsection{Random differences}\label{flw:random-sec}

Let $(u_n)_{n\ge1}$ be a non-increasing sequence in $[0,1]$ with
$\sum_nu_n=\infty$, and let $(\xi_n)_{n\ge1}$ be independent random
variables with $\mathbb P(\xi_n=1)=u_n$ and $\mathbb P(\xi_n=0)=1-u_n$.
Let $S=\{n\ge1:\xi_n=1\}$, enumerated as $r_1<r_2<\cdots$, and put
$W_Q=\sum_{n\le Q}u_n$. Frantzikinakis, Lesigne and Wierdl
\cite[Conjecture~2.5]{FLW16} conjectured that if $nu_n\to\infty$, then
almost surely, for every $\ell\ge1$, every set of positive upper density
contains a progression $a,a+r,\dots,a+\ell r$ with $r\in S$. They
established this conclusion under the hypothesis
$u_nn^{1/(\ell+1)}\to\infty$. The case $\ell=1$ is due to Boshernitzan
\cite{Boshernitzan83}. A positive lower bound on $nu_n$ alone does
not suffice. For $u_n=1/n$ the conclusion fails even for $\ell=1$,
as reported in \cite{FLW16}.

\begin{lemma}\label{flw:random}
Suppose that $nu_n\to\infty$. Almost surely the sequence $(r_j)_{j\in\N}$
satisfies \eqref{flw:connected} for every $k\ge1$, and for all integers
$d\ge1$ and $b$,
\begin{equation}\label{flw:random-res}
 \lim_{L\to\infty}\frac1L\,\bigl|\{1\le j\le L:\ r_j\equiv b\pmod d\}\bigr|
 =\frac1d .
\end{equation}
\end{lemma}

\begin{proof}
For each $C>0$ we have $u_n\ge C/n$ for all sufficiently large $n$,
whence $W_Q/\log Q\to\infty$. Since $\sum_{n\le r_L}\xi_n=L$, averages
over $j\le L$ coincide with averages over $n\le r_L$ weighted by
$\xi_n$.

\emph{Concentration.} Let $0<\epsilon\le1$ and let $c_1,\dots,c_Q$ be
complex numbers of modulus at most one. The centred variables
$(\xi_n-u_n)c_n$ are independent, bounded by one, and their variances sum
to at most $W_Q$. Bernstein's inequality \cite{BLM}, applied to the real
and imaginary parts, gives
\begin{equation}\label{flw:bernstein}
 \mathbb P\Bigl(\Bigl|\sum_{n\le Q}(\xi_n-u_n)c_n\Bigr|>\epsilon W_Q\Bigr)
 \le4\exp(-\epsilon^2W_Q/5).
\end{equation}
Since $W_Q/\log Q\to\infty$, the right-hand side multiplied by $Q^C$
remains summable in $Q$ for any fixed $C$. By the Borel--Cantelli lemma,
if for each $Q$ we specify at most $CQ^C$ such coefficient vectors
$(c_n)_{n\le Q}$, then almost surely all the corresponding sums have
modulus at most $\epsilon W_Q$ for all sufficiently large $Q$.

\emph{Counting and residue classes.} Taking $c_n=1$ gives
$\sum_{n\le Q}\xi_n=W_Q+o(W_Q)$ almost surely. For $\theta\in\T$ with
$\theta\ne0$, summation by parts and monotonicity give
$|\sum_{n\le Q}u_ne(n\theta)|\le2u_1/|e(\theta)-1|$, which is
$o(W_Q)$. With $c_n=e(n\theta)$ for rational $\theta\notin\Z$ we obtain
$\sum_{n\le Q}\xi_ne(n\theta)=o(W_Q)$ almost surely. Since
$1_{\{n\equiv b\bmod d\}}=\frac1d\sum_{a=0}^{d-1}e(a(n-b)/d)$, taking
$Q=r_L$ gives \eqref{flw:random-res}.

\emph{Weighted averages.} If $b$ is bounded and
$\frac1Q\sum_{n\le Q}b(n)\to\beta$, then
$\frac1{W_Q}\sum_{n\le Q}u_nb(n)\to\beta$. Indeed, with
$B_n=\sum_{m\le n}b(m)$, summation by parts gives
$\sum_{n\le Q}u_nb(n)=u_QB_Q+\sum_{n<Q}(u_n-u_{n+1})B_n$. Applying the
same identity to $b=1$ expresses $W_Q$ as a linear combination of the
integers $n$ with nonnegative weights $u_Q$ and $u_n-u_{n+1}$. The
conclusion follows from $B_n=\beta n+o(n)$ and $W_Q\to\infty$.

\emph{Orbits on nilmanifolds.} Let $(M,R)$ be an ergodic nilsystem with
$M$ connected. By the identification preceding \eqref{split:return} with
$q=1$, there exist a connected, simply connected nilpotent Lie group
$N$, a uniform lattice $\Lambda$, an automorphism $\Phi$ of $N$ with
$\Phi(\Lambda)=\Lambda$ and $d\Phi$ unipotent, and an element $c\in N$
such that $(M,R)$ is conjugate to $N/\Lambda$ with transformation
$A_c(x)=c\Phi(x)$. Up to isomorphism the pairs $(N,\Lambda)$ form a
countable family, since $N$ is determined by the finitely generated
group $\Lambda$ \cite{Malcev}. For each pair there are countably many
choices of $\Phi$, since $\Phi$ is determined by its restriction to
$\Lambda$.

For each triple $(N,\Lambda,\Phi)$ fix a compact set $K\subseteq N$
projecting onto $N/\Lambda$. For each positive integer $\rho$, let
$N_\rho$ consist of the elements $c\in
N$ whose exponential coordinates have norm at most $\rho$. Equip
$N/\Lambda$ with the quotient metric $\operatorname{dist}$ induced by a
right-invariant Riemannian metric on $N$. Since $d\Phi$ is unipotent,
$\Phi=\exp(\delta)$ for a nilpotent derivation $\delta$ of the Lie
algebra of $N$. As $\delta$ preserves the lower central series, the
group $H=N\rtimes\R$, with $t$ acting by $\exp(t\delta)$, is a connected
simply connected nilpotent Lie group. For $c\in N$ and $y\in K$ the
point $A_c^n(y\Lambda)$ is the image of the $N$-component of
$(c,1)^n(y,0)$, and $(c,1)^n=\exp(n\log(c,1))$ in $H$. In exponential
coordinates these operations are polynomial. On the ball of radius $r$,
the coordinate map into $N$ with its right-invariant metric has
Lipschitz constant bounded by a polynomial in $r$. Hence there are
constants $C$ and $D$ such that, in exponential coordinates,
\[
 \operatorname{dist}\bigl(A_c^n(y\Lambda),A_{c'}^n(y'\Lambda)\bigr)
 \le Cn^D\bigl(|c-c'|+|y-y'|\bigr)\qquad(n\ge1)
\]
for $c,c'\in N_\rho$ and $y,y'\in K$.

Choose a countable family $\mathcal F$ of Lipschitz functions in the
closed unit ball of $C(N/\Lambda)$ that is uniformly dense in that
ball. Fix $F\in\mathcal F$ and
$\epsilon\in(0,1]$. For each $Q$ choose a $Q^{-D-1}$-net $P_Q$ of
$N_\rho\times K$ in exponential coordinates with at most
$C'Q^{2m(D+1)}$ points, where $m=\dim N$. The concentration estimate
gives, almost surely,
\[
 \max_{(c,y)\in P_Q}\Bigl|\sum_{n\le Q}(\xi_n-u_n)F(A_c^n(y\Lambda))\Bigr|
 \le\epsilon W_Q
\]
for all sufficiently large $Q$. Comparing $(c,y)\in N_\rho\times K$ with
a nearest point of $P_Q$, we find that the corresponding summands for
$n\le Q$ differ by at most $\operatorname{Lip}(F)CQ^{-1}$. The sums
therefore differ by at most $2\operatorname{Lip}(F)C$. Intersecting the
events over the countably many choices of $(N,\Lambda,\Phi)$, $F$,
$\rho$ and rational $\epsilon$, we obtain almost surely
\begin{equation}\label{flw:random-nil}
 \sup_{c\in N_\rho,\ y\in K}\frac1{W_Q}
 \Bigl|\sum_{n\le Q}(\xi_n-u_n)F(A_c^n(y\Lambda))\Bigr|\longrightarrow0
\end{equation}
for all these choices.

Fix an outcome in the intersection of these events. Let $(M,R)$, $x\in
M$ and $F\in C(M)$ be as in \eqref{flw:connected}. Identify the system
with $(N/\Lambda,A_c)$ and choose $\rho$ with $c\in N_\rho$ and $y\in K$
with $x=y\Lambda$. Unique ergodicity of the translation by~\ref{N:orbit}
gives $\frac1Q\sum_{n\le Q}F(R^nx)\to\int F\,dm_M$. The weighted
convergence proved above yields $\frac1{W_Q}\sum_{n\le
Q}u_nF(R^nx)\to\int F\,dm_M$. By the counting estimate,
$W_Q^{-1}\sum_{n\le Q}|\xi_n-u_n|\le 2+o(1)$. Thus
\eqref{flw:random-nil} extends by uniform approximation to the closed
unit ball and by scaling to every continuous $F$. Combining these
estimates gives
\[
 \Bigl(\sum_{n\le Q}\xi_n\Bigr)^{-1}\sum_{n\le Q}\xi_nF(R^nx)
 \longrightarrow\int F\,dm_M .
\]
Taking $Q=r_L$ gives \eqref{flw:connected}.
\end{proof}

\begin{corollary}[Random differences]\label{flw:random-rec}
Suppose that $nu_n\to\infty$. Almost surely, for every $k\ge1$, every
invertible probability-preserving system $(X,\mu,T)$ and every
measurable $A$ with $\mu(A)>0$, the limit
\[
 \lim_{L\to\infty}\frac1L\sum_{j=1}^L
 \mu\bigl(A\cap T^{-r_j}A\cap\cdots\cap T^{-kr_j}A\bigr)
\]
exists, equals the limit of the Ces\`aro averages of
$\mu(A\cap T^{-n}A\cap\cdots\cap T^{-kn}A)$, and is positive.
Consequently, almost surely every set of positive upper density contains
arbitrarily long arithmetic progressions with common difference in $S$.
This proves \cite[Conjecture~2.5]{FLW16}.
\end{corollary}

\begin{proof}
Fix an outcome in the event of Lemma~\ref{flw:random}, and let $a(n)$
denote the intersection measure. The sequence $(r_j)_{j\in\N}$ satisfies
\eqref{flw:connected} by the lemma. By \eqref{flw:random-res}, its
residue laws converge to Haar probability $m$ on $\widehat\Z$. Thus
Theorem~\ref{flw:profile} gives convergence of the sampled means to
$\int M_a\,dm$. The sequence $r_j=j$ also satisfies
\eqref{flw:connected} by~\ref{N:orbit}, and its residue laws converge to
$m$. Hence the Ces\`aro means have the same limit. As shown in the proof
of Corollary~\ref{flw:rec}, $M_a$ is nonnegative and $M_a(0)>0$.
Continuity of $M_a$ and the fact that $m$ gives positive measure to
every neighbourhood of $0$ imply strict positivity of the limit. The
last assertion follows from Furstenberg's correspondence principle
\cite{Furstenberg,FurstenbergBook}.
\end{proof}

\begin{remark}\label{flw:random-norm}
Applying Theorem~\ref{flw:profile} with an arbitrary bounded $f_0$
shows that, almost surely, the averages
$\frac1L\sum_{j\le L}\prod_{i=1}^kT^{ir_j}f_i$ converge weakly in
$L^2(\mu)$ to the limit of the corresponding Ces\`aro averages. The norm
convergence conjectured in \cite[Conjecture~2.7]{FLW16} does not follow
from our results, since the norm involves pairs of sampling times and
Wiener tests average over individual times.
\end{remark}

\subsection{Multiple recurrence along Wiener tests}\label{flw:wiener-rec}

For $s\ge1$, we call a set $B\subseteq\Z$ a \emph{nil-Bohr neighbourhood
of zero of step at most $s$} if it contains $\{n\in\Z:R^ny\in V\}$ for
some minimal nilsystem $(Y,R)$ of step at most $s$, some $y\in Y$ and
some open neighbourhood $V$ of $y$. For a measurable set $A$ in a
probability-preserving system $\XX$ and $k\ge1$, write
\[
 a_{A,k}(n)=\mu\left(\bigcap_{i=0}^k T^{-in}A\right).
\]

\begin{corollary}\label{flw:nilbohr}
Let $\XX$ be ergodic, $\mu(A)>0$ and $k\ge1$. There exist $c>0$,
a nil-Bohr neighbourhood $B$ of zero of finite step and a set
$E\subseteq\Z$ with $1_E\in\Js$ such that
\[
 a_{A,k}(n)>c\qquad(n\in B\setminus E).
\]
\end{corollary}

\begin{proof}
Set $P=\pro(X)$, $g=\E(1_A\mid P)$ and $b(n)=\int_X\prod_{i=0}^k
T^{in}g\,d\mu$. Theorem~\ref{cor:joining} in the form
\eqref{eq:main-seq} gives $a_{A,k}-b\in\Js$. Choose $t>0$ such that
$D=\{g\ge t\}$ has positive measure. Since $P$ is an inverse limit of
nilsystems, Farhangi's result \cite[Proposition~11]{Farhangi} applied to
$D$ on $P$ at times $n,2n,\dots,kn$ yields a nil-Bohr neighbourhood $B$
of zero of finite step and $c>0$ such that
\[
 b(n)\ge t^{k+1}a_{D,k}(n)\ge 2c\qquad(n\in B).
\]
For $E=\{n:|a_{A,k}(n)-b(n)|\ge c\}$, we have $1_E\le c^{-1}|a_{A,k}-b|$
and hence $1_E\in\Js$. On $B\setminus E$ this gives $a_{A,k}(n)>c$.
\end{proof}

The preceding argument gives no bound on the step of $B$ in terms of
$k$. We therefore formulate the recurrence criterion simultaneously
for all progression lengths.

\begin{corollary}\label{flw:rec-criterion}
For a Wiener test $(p_m)$ the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\liminf_{m\to\infty}p_m(B)>0$ for every nil-Bohr neighbourhood
$B$ of zero of finite step.
\item For every invertible probability-preserving system $\XX$ on a
standard probability space, every measurable $A$ with $\mu(A)>0$ and
every $k\ge1$,
\[
 \liminf_{m\to\infty}\sum_{n\in\Z}p_m(n)a_{A,k}(n)>0.
\]
\end{enumerate}
\end{corollary}

\begin{proof}
Assume (i) and suppose first that $\XX$ is ergodic. For $B,E,c$ as in
Corollary~\ref{flw:nilbohr}, we have $p_m(E)\to0$ since $1_E\in\Js$.
Thus the lower limit in (ii) is at least $c\liminf_m p_m(B)>0$. In the
general case, the components on which $A$ has positive measure have
positive total mass. Fatou's lemma applied to the ergodic decomposition
gives (ii).

Conversely, assume (ii) and let $B$ be a neighbourhood as in (i) of step
at most $s$. By Huang, Shao and Ye \cite[Theorem~A(1)]{HSY}, there exist
a minimal $s$-step nilsystem $(Y,R)$ and a nonempty open set $V\subseteq
Y$ such that
\[
 \left\{n\in\Z:\bigcap_{i=0}^s R^{-in}V\ne\varnothing\right\}\subseteq B.
\]
Since Haar probability has full support, $V$ has positive measure.
The inclusion gives $a_{V,s}\le1_B$, so (ii) with $A=V$ and $k=s$
implies (i).
\end{proof}

\begin{question}\label{flw:step-question}
In Corollary~\ref{flw:nilbohr}, can $B$ always be chosen to have
step at most $k$?
\end{question}

\section{Necessity of the generalized nilsequence term}\label{sharp:section}

We construct a four-term correlation whose phase is a third finite
difference of a polynomial on matrices. The terms of degree at most two
cancel, and integration over the cubic coefficients imposes a rank
condition on the nearest integer matrix. The corresponding points of an
irrational orbit lie in a Haar-null set, although the rank condition
holds throughout the supports of a Wiener test.

Recall that $\Nil_\infty$ denotes the uniform closure of $\bigcup_{s\ge1}\Nil_s$.

\begin{theorem}\label{sharp:thm}
There is a compact connected four-step nilmanifold with Haar probability $\mu$
that admits an ergodic translation $T$ and smooth complex functions
$f_0,\ldots,f_3$ bounded in modulus by one such that
\[
 a(n)=\int f_0\, T^nf_1\,T^{2n}f_2\,T^{3n}f_3\,d\mu
 \quad\text{satisfies}\quad
 0\le a(n)\le a(0),\qquad a(0)>0.
\]
The sequence is supported on a set of zero upper Banach density and
\[
 \dist_\infty(a,\Js)=a(0),\qquad
 \dist_\infty(a,\Nil_\infty+\Js)=\tfrac12 a(0).
\]
In fact, $a$ is a basic null generalized one-step nilsequence and hence belongs to $\G_1$.
\end{theorem}

By adjoining constant functions, we obtain a correlation along
$0,n,\ldots,kn$ outside $\Nil_k+\Js$ for every $k\ge3$.

\subsection{The rank condition}
Let $\mathcal V=\R^{4\times4}$ and $\mathcal V_{\Z}=\Z^{4\times4}$. For
$X\in\mathcal V$ write
\[
 nX=q_n+t_n,\qquad q_n\in\mathcal V_{\Z},\qquad t_n\in[-1/2,1/2)^{4\times4}.
\]
For matrices, $\|\cdot\|_\infty$ denotes the maximum absolute entry. We prove the
following lemma in Sections~\ref{sharp:sampling}--\ref{sharp:limit}.

\begin{lemma}\label{sharp:arithmetic}
There exists a rank-one matrix $X$ with the following properties.
Its sixteen entries together with $1$ are rationally independent, and
for every $r>0$ there is a Wiener test supported on positive integers $n$
satisfying
\begin{equation}\label{sharp:target}
          \operatorname{rank} q_n\le 2,\qquad \|t_n\|_\infty<r .
\end{equation}
\end{lemma}

\subsection{A nilsystem on polynomials}

\begin{proof}[Proof of Theorem~\ref{sharp:thm} assuming Lemma~\ref{sharp:arithmetic}]
Fix $X$ as in the lemma and put $F(Y)=\det Y$. For $0\le d\le 3$,
let $\mathcal M_d$ be the span of the $d$-rowed minors of $Y$, with
$\mathcal M_0=\R\cdot 1$. These minors are linearly independent since
the row and column indices of each monomial determine the minor in
which it occurs. Set
\[
 \mathcal M=\bigoplus_{d=0}^3\mathcal M_d,\qquad
 \Delta=\text{the integer span of this basis},\qquad
 (E^vP)(Y)=P(Y+v).
\]
Expansion by complementary minors shows that $E^v$ preserves $\mathcal M$
for every $v$ and $\Delta$ for integral $v$. It also gives $E^vF-F\in\mathcal M$.
Define
\[
 G=\mathcal V\ltimes\mathcal M,\qquad
 (v,P)(u,R)=(v+u,P+E^vR),\qquad
 \Gamma=\mathcal V_{\Z}\ltimes\Delta .
\]
The action $v\mapsto E^v$ is unipotent since the difference $E^v-1$ lowers degree.
The group $G$ is connected and simply connected. In its Lie algebra the bracket of
$(v,0)$ and $(0,P)$ is $(0,D_vP)$, with $D_v$ the directional derivative. Each
differentiation lowers the degree by one. For $0\le d<3$, every $d$-rowed
minor is, up to sign, a coordinate derivative of a $(d+1)$-rowed minor.
Thus $G$ has step exactly four. A fundamental domain for the right cosets is
\[
 (u,E^u Z),\qquad u\in[-1/2,1/2)^{4\times4},\quad
 Z\in\mathcal M/\Delta
\]
where $Z$ is represented in the unit coefficient cube. Indeed, right
multiplication first reduces the horizontal coordinate and then $Z$.
This proves that $\Gamma$ is cocompact. Since $E^u$ has determinant one,
Haar probability is the product measure in these coordinates.

Choose $\beta$ so that $1$ and the entries of $X$ and $\beta X$ are jointly
rationally independent. This excludes only countably many values of
$\beta$. Let $T$ be left translation by the element $g$ given by
\[
       g=(X,\beta(E^X F-F)),\qquad
       g^m=(mX,\beta(E^{mX}F-F)).
\]
For $(u,P)\Gamma$ in the chart, introduce the affine polynomial coordinate
\begin{equation}\label{sharp:gauge}
       H=E^{-u}(P+\beta F)\pmod\Delta\ \in\ (\beta F+\mathcal M)/\Delta .
\end{equation}
Conditionally on $u$, the distribution of $H$ is Haar probability on
this affine torus. If $u+mX=u'+q$
with $u'$ in the chart and $q$ integral, then
\begin{equation}\label{sharp:carry}
       T^m(u,H)=(u',E^qH\bmod\Delta).
\end{equation}
Indeed, the unreduced second coordinate plus $\beta F$ is $E^{mX}(P+\beta F)$.
Reducing the horizontal coordinate on the right leaves this polynomial unchanged.
Applying $E^{-u'}$ gives \eqref{sharp:carry}.

\smallskip
\noindent\emph{Ergodicity.} In \eqref{sharp:gauge} write $H=\beta F+Z'$. A fibre
Fourier mode $e(\lambda(Z'))$ has index $\lambda\in\Delta^*$, an integral linear
form on $\mathcal M$. Suppose that the least degree on which $\lambda$
is nonzero is $d<3$. There exists a $(d+1)$-rowed minor $L$ such that
$\lambda(D_XL)\ne0$, where $D_X$ denotes the directional derivative.
Indeed, choose $L$ so that a coordinate derivative is, up to sign,
a minor on which $\lambda$ is nonzero.
The linear form $\lambda(D_XL)$ thus has integer coefficients, at least
one of which is nonzero, and the entries of $X$ are rationally independent.
By \eqref{sharp:carry}, the index of the pullback by $T^m$, evaluated
at $L$, is
\[
 \lambda(E^qL)=\lambda(L)+\lambda(D_qL)
               =m\lambda(D_XL)+O(1)
\]
uniformly in $u$. The absolute value tends to infinity. Consequently,
the translates of such a mode, multiplied by any bounded function of $u$,
are eventually orthogonal to each fixed fibre mode with bounded horizontal
multiplier. Since these test functions span a dense subspace, the translates
converge weakly to zero. Pairing with an invariant function shows that
its Fourier coefficients at all such indices vanish.
Every invariant function is thus measurable with respect to $u$ and the cubic part
$H_3$ of $H$. For a carry $q=u+mX-u'$, the degree-three part changes by
$\beta D_qF$. Thus in coordinates $(u,H_3+\beta D_u F)$ this factor is a torus
rotation by $(X,\beta D_XF)$. The sixteen cubic coefficients of $D_X F$ are the
entries of $X$ up to signs and permutation. By the choice of $\beta$, the Fourier criterion for ergodicity applies
to this rotation. Hence $T$ is ergodic.

\smallskip
\noindent\emph{Computing the correlation.} Fix $0<\delta<1/16$ and a nonzero smooth
function $0\le\varphi\le1$ compactly supported in $(-\delta,\delta)^{16}$. For
$c=(-1,3,-3,1)$ put
\[
 f_i(u,H)=\varphi(u)e\big(c_i H(0)\big),\qquad 0\le i\le3 .
\]
These functions are well defined since every element of $\Delta$ has
integral constant term. They extend smoothly by zero outside the chart.
If the first two factors in the correlation are nonzero, then
$\|t_n\|_\infty<2\delta$ and $u+i t_n$ lies in the chart for $0\le i\le3$, since
$7\delta<1/2$. The carries in \eqref{sharp:carry} are $iq_n$. Write
$H=\beta F+H_3+H_2+H_1+H_0$. The total phase modulo one is the third finite
difference
\begin{equation}\label{sharp:difference}
 \sum_{i=0}^3 c_i H(iq_n)=6H_3(q_n)+36\beta\det q_n .
\end{equation}
The integral of this character over the independent cubic coefficients
vanishes unless all $3$-rowed minors of $q_n$ are zero. In that case
the determinant also vanishes.
Extending $\varphi$ by zero on $\mathcal V$, we obtain the exact identity
\begin{equation}\label{sharp:rank}
 \boxed{\quad a(n)=\mathbf{1}_{\{\operatorname{rank} q_n\le2\}}\,R(t_n),\qquad
 R(t)=\int_{\mathcal V}\prod_{i=0}^3\varphi(u+it)\,du .\quad}
\end{equation}
When $\|t_n\|_\infty\ge 2\delta$ both sides are zero. The function $R$ is continuous, $R(0)=\int\varphi^4>0$, and H\"older's
inequality gives $0\le R(t)\le R(0)$.

\smallskip
\noindent\emph{Nullity and distance.} If $a(n)\ne0$ then
$\operatorname{rank}(t_n)\le\operatorname{rank}(nX)+\operatorname{rank}(q_n)\le3$.
Hence the orbit points corresponding to the support of $a$ lie in the image of the compact Lebesgue-null set
\[
       \{t\in[-2\delta,2\delta]^{16}:\det t=0\}.
\]
The determinant is a nonzero polynomial, so its zero set is null by induction on the
number of variables and Fubini's theorem. Applying unique ergodicity of
the rotation by $X$ on $\T^{16}$ to continuous majorants of the indicator
of this compact null set shows that the support of $a$ has zero upper
Banach density. Since the orbit is injective, we may define a symbol by
assigning $a(n)$ to the point $nX$ and zero elsewhere. This symbol is
Riemann integrable, as its discontinuities lie in the compact null set.

For any $\epsilon>0$, Lemma~\ref{sharp:arithmetic} and \eqref{sharp:rank} give a
Wiener test on whose supports $a(n)\ge a(0)-\epsilon$. Averaging with
respect to this test and passing to the limit yields $\|a-b\|_\infty\ge a(0)-\epsilon$ for
every $b\in\Js$, proving the first distance assertion.

For $b\in\Js$ the sequence $b-a$ satisfies \eqref{eq:uniform-null} by
Lemma~\ref{lem:Js-basic} and the support bound just proved. Lemma~\ref{lem:sup-norm}
extends to $\Nil_\infty$ by uniform approximation. Thus for $v\in\Nil_\infty$, writing
$D=\|a-b-v\|_\infty$, we have
\[
 \|v\|_\infty\le D,\qquad a(0)\le\|a-b\|_\infty\le D+\|v\|_\infty\le2D.
\]
The constant $a(0)/2$ with $b=0$ attains the bound.
\end{proof}

\subsection{A family of sampling densities}\label{sharp:sampling}
To prove Lemma~\ref{sharp:arithmetic}, we approximate $X$ by matrices
$uW^{\mathsf T}/Q$ with $W\in\Z^4$ primitive. We choose the sampling
densities so that the four rows of each rounded multiple lie in a common
plane containing $W$. Averaging over the planes ensures that the frequency
of each large Fourier coefficient is a bounded rational combination of
the entries of $W$.

\subsubsection*{Two elementary estimates}
We use Euclidean norms on vectors. Write $\|x\|_{\T}$ for distance to the nearest
integer. Constants implicit in $\ll$ are absolute unless a dependence is indicated.

\begin{lemma}\label{sharp:inverse}
Fix $0<\eta\le1$. Suppose at least $\eta N$ integers $1\le z\le N$ satisfy
$\|z\xi+y\|_{\T}\le\epsilon$. For $N$ sufficiently large and $\epsilon>0$
sufficiently small in terms of $\eta$, there is an integer
$1\le d\ll_\eta 1$ such that
$\|d\xi\|_{\T}\ll_\eta\epsilon/N$.
\end{lemma}
\begin{proof}
Two integers satisfying the hypothesis have a difference $1\le d\le 2/\eta$. Put
$h=\|d\xi\|_{\T}\le2\epsilon$. The conclusion is immediate if $h=0$. On each residue class
modulo $d$, lift the progression to the line with step $h$ or $-h$. It meets at
most $Nh/d+3$ intervals of radius $\epsilon$ about integers, each in at most
$2\epsilon/h+1$ points. Hence
\[
 \eta N\le d(Nh/d+3)(2\epsilon/h+1)
              \le 4N\epsilon+6d\epsilon/h+3d .
\]
The assertion follows by absorbing the first and last terms into the
left-hand side.
\end{proof}

Let $W\in\Z^4$ be primitive, $W\ne0$, and let $\Lambda=W^\perp\cap\Z^4$. We use a
basis $b_1,b_2,b_3$ of $\Lambda$ and its Euclidean dual basis $b_1^*,b_2^*,b_3^*$ in
$W^\perp$ such that
\begin{equation}\label{sharp:basis}
      |b_i|=\lambda_i,\qquad |b_i^*|\le C/\lambda_i .
\end{equation}
Such bases are classical in the geometry of numbers \cite{Cassels}.
Indeed, choose a shortest nonzero lattice vector, which is primitive, and project the
lattice onto the orthogonal complement of this vector in the real span of the
lattice. Each nonzero projected vector has length at least $\sqrt{3}/2$
times the length of the chosen vector. To see this, lift the projected
vector and reduce its parallel component to at most half the length of
the chosen vector. Apply induction to the projected lattice and lift
the resulting basis in the same way. The product of
basis lengths is at most a dimensional constant times the covolume, by the bound on
the lengths of the lifts. The cofactor formula gives \eqref{sharp:basis}. Since
$\Lambda$ is the kernel of $x\mapsto W\cdot x$ from $\Z^4$ onto $\Z$, each integral
functional on $\Lambda$ extends to $\Z^4$. In particular choose $a_i\in\Z^4$ and
$s_i\in\R$ with
\begin{equation}\label{sharp:lifts}
                  a_i=b_i^*+s_i W .
\end{equation}

\subsubsection*{Choosing four row parameters}
Fix $0<\rho<1/8$. For each $j$, choose any primitive $W$ for which
every nonzero vector in $\Lambda$ has length at least $j^3$. Define
\[
       A_i=\left\lfloor\frac{\rho\lambda_i}{12Cj}\right\rfloor ,
 \qquad z_i\in\{1,\ldots,A_i\},\qquad
       v_z=\sum_i z_i b_i^*,\quad s_z=\sum_i z_i s_i .
\]
Here $C$ is as in \eqref{sharp:basis}. Since $\lambda_i\ge j^3$, we have
$A_i\to\infty$ uniformly in $W$. Then $|v_z|\le\rho/(4j)$ and $v_z+s_z W\in\Z^4$.
Choose $z$ uniformly from this box. Conditionally on $z$, choose four independent parameters on
$\T$ by
\begin{equation}\label{sharp:parameters}
        x_h=m_h s_z + y_h/|W|\pmod1,\quad 1\le h\le4 ,
\end{equation}
where $m_h$ are independent uniform integers in $[1,j]$ and $y_h$ are independent of
these and of one another, with a fixed smooth probability density $\psi$ supported
in $(-\rho/4,\rho/4)$. Denote the resulting smooth probability density on $\T^4$ by
$B_j$.

Whenever $B_j(x)>0$, with any real representatives $x_h$, we have
\[
 x_h W=q_h+t_h,\qquad
 q_h=m_h(v_z+s_z W)+l_h W\in\Z^4,\quad
 t_h=y_h W/|W|-m_h v_z
\]
for some common $z$ and integers $l_h$. In particular $|t_h|<\rho/2$, and the four
$q_h$ belong to $\Span(W,v_z)$. This proves the required rank bound.

\subsubsection*{The large Fourier coefficients}
For $k\in\Z^4$, write
$\widehat B_j(k)=\int B_j(x)e(-k\cdot x)\,dx$. We claim that for each
$\eta>0$ and all sufficiently large $j$,
\begin{equation}\label{sharp:freq}
 |\widehat B_j(k)|\ge\eta\quad\Longrightarrow\quad
 k_h=r_h\cdot W\quad(1\le h\le4),
 \qquad r_h\in\mathcal F_{\eta,\rho}\subset\Q^4 ,
\end{equation}
where the finite set $\mathcal F_{\eta,\rho}$ is independent of $W$ and $j$.

Fix a row $h$ and put $l=k_h$. By conditional independence in
\eqref{sharp:parameters}, bounding the contributions of the other rows
by one gives
\[
 \eta\le |\widehat\psi(l/|W|)|\,
     \E_z\left|j^{-1}\sum_{m=1}^j e(mls_z)\right|.
\]
Here $\widehat\psi$ is the ordinary Fourier transform on the line. Its decay gives
$|l|\ll_{\eta,\rho}|W|$. The geometric sum bound shows that for a proportion at
least $\eta/2$ of $z$ we have
\[
        \left\|\sum_{i=1}^3 z_i l s_i\right\|_{\T}
                      \le 1/(\eta j).
\]
Indeed, the geometric average has modulus at most $\eta/2$ outside this set and at
most one on it.
For each $i$, fix the other coordinates so that the proportion along
the resulting coordinate line is at least $\eta/2$. Lemma~\ref{sharp:inverse} gives a rational number $d_i$ of
denominator bounded in terms of $\eta$ alone with
\[
          |l s_i-d_i|\ll_\eta 1/(jA_i)
                                  \ll_{\eta,\rho} 1/\lambda_i .
\]
Define
\[
         r=\frac{l}{|W|^2}W+\sum_{i=1}^3 (d_i-l s_i)b_i .
\]
Its norm is bounded in terms of $\eta,\rho$. By \eqref{sharp:lifts}, $r\cdot W=l$
and $r\cdot a_i=d_i$. The vectors $W,a_1,a_2,a_3$ form a basis of $\Z^4$. Indeed
the projection of any integer vector onto $W^\perp$ is an integral combination of
the $b_i^*$ and the residual integer vector parallel to $W$ is an integer multiple
of $W$. Therefore the denominators of the entries of $r$ are bounded as well. This
proves \eqref{sharp:freq}.

\subsection{Passing from the densities to one irrational rotation}\label{sharp:limit}
\begin{proof}[Completion of the proof of Lemma~\ref{sharp:arithmetic}]
Choose $u\in\R^4$ with $1,u_1,\ldots,u_4$ rationally independent. For $w\in\R^4$ put
$X(w)=u w^{\mathsf T}$. The numbers $1$ and the entries of $X(w)$ are rationally independent
outside a countable union of proper affine hyperplanes. Indeed, a
nontrivial relation would have the form $b+u^{\mathsf T}Aw=0$ with $A$ a nonzero integral
matrix and $b\in\Z$, and $u^{\mathsf T}A\ne0$.

Fix a sequence $\rho_j\in(0,1/8)$ in which each of $2^{-h}$, $h\ge4$, occurs
infinitely often, with $\rho_j j^2\to\infty$. For instance, take $h=4+v_2(j)$,
where $v_2(j)$ is the exponent of two dividing $j$. The estimates involving a fixed
$\rho$ apply along the subsequence on which $\rho_j=\rho$. We discard
the finitely many initial stages, if any, at which the boxes are empty.

We construct nested closed balls with nonempty interiors and radii tending to zero,
starting with any ball disjoint from the origin. At stage $j$ choose a rational
point $w_j=W_j/Q_j$ in the interior of the preceding ball, with $W_j$ primitive and $Q_j$ a
positive integer, avoiding the first $j$ exceptional hyperplanes and all the
hyperplanes $w\cdot b=0$ for nonzero $b\in\Z^4$ of length at most $j^3$. Such
points are dense. To check the primitivity requirement, take a nonzero rational
point in the remaining open set, written $a/b$ with $a\in\Z^4$, $b>0$. Choose
$U\in\operatorname{GL}_4(\Z)$ sending $a$ to $(d,0,0,0)$ by the Euclidean algorithm.
Then $W=U^{-1}(Ld,1,0,0)^{\mathsf T}$ is primitive, and $W/(Lb)$ tends to $a/b$ as
$L\to\infty$. This proves the density assertion.

Put $X_j=X(w_j)$ and $\theta_j=u/Q_j$. Apply the construction of Section~\ref{sharp:sampling} with
$W=W_j$, $\rho=\rho_j$. For a sufficiently long finite integer interval $I_j$
starting after $j$, set
\begin{equation}\label{sharp:finite}
 p_j(n)=\frac{\mathbf{1}_{I_j}(n) B_j(n\theta_j)}
                    {\sum_{m\in I_j} B_j(m\theta_j)} .
\end{equation}
The denominator divided by $|I_j|$ tends to one as the length increases, by
irrationality. The $h$th row of $nX_j$ is $(n\theta_{j,h})W_j^{\mathsf T}$. Thus
whenever $p_j(n)>0$, our choice of the four row parameters places $nX_j$ within
$\rho_j/2$ in maximum norm of an integral matrix of rank at most two.

We now choose the length of $I_j$ to control the large Fourier coefficients of $p_j$.
Truncate the absolutely convergent Fourier series of $B_j$ to a finite set $K_j$
containing zero with absolute tail at most $1/j$. The points
$-k\cdot\theta_j\pmod1$ for $k\in K_j$ are distinct. Take disjoint arcs of radii
$\tau_j<1/j$ around them. By the geometric sum bound, we can choose the length so that, for every
$t\in\T$, the terms of the truncated average of $B_j(n\theta_j)e(nt)$
whose arcs do not contain $t$ contribute at most $1/j$ in total modulus.
The estimate is uniform since each such geometric average is bounded by
$1/(2|I_j|\tau_j)$. The remaining term, if present, has magnitude at most
$|\widehat B_j(k)|$. Ensure also that the denominator in \eqref{sharp:finite} is at
least $|I_j|/2$.

Choose the next closed ball centred at $w_j$ in the interior of its predecessor,
avoiding the first $j$ exceptional hyperplanes and of radius at most $1/j$. Choose its
radius small enough that for every $w$ in the ball
\[
    \max_{n\in I_j}\|n(X(w)-X_j)\|_\infty<\rho_j/2 .
\]
Let $w$ be the unique point in the intersection of the balls and put
$X=X(w)$. Rounding $nX$ and $nX_j$ therefore gives the same integer
matrix on the support of the measure in \eqref{sharp:finite}.

Restrict to a subsequence on which $\rho_j=\rho$. If, for fixed $t$,
the modulus of $\sum_n p_j(n)e(nt)$ is at least $\eta>0$ infinitely
often, the preceding truncation
shows that for infinitely many such $j$ there is $k\in K_j$ with
\[
     \|t+k\cdot\theta_j\|_{\T}<1/j,\qquad
       |\widehat B_j(k)|\ge\eta/4 .
\]
By \eqref{sharp:freq}, after passage to a further subsequence,
$k\cdot\theta_j=\sum_{h=1}^4 u_h r_h\cdot w_j$ for fixed rational vectors $r_h$.
Since $w_j\to w$, it follows that $t$ belongs modulo one to the countable rational
span of the entries of $X$. Outside this set the transforms of $p_j$ converge to
zero. Integrating them at $s-t$ against $d\sigma(s)d\overline\sigma(t)$ proves
\eqref{eq:W} by bounded convergence, since each line $s-t=\xi$ has zero product
measure for atomless $\sigma$. Taking a recurring value $\rho<r$ proves
Lemma~\ref{sharp:arithmetic}.
\end{proof}

\section{Necessity of the sequential term}\label{cx:section}

By Theorem~\ref{cor:structure}, every $(k+1)$-term correlation of an
ergodic system lies in $\Nil_k+\G_k+\Js$. For a weakly mixing system
the pro-nilfactor is trivial, so the sum of the first two terms may be
taken to be the constant $\prod_i\int f_i$. We show that the term $\Js$ is
necessary even if we enlarge $\Nil_k+\G_k$ to include integrals of
generalized nilsequences of arbitrary finite step. The same construction
applies to a special case of Frantzikinakis' Problem~1
\cite[Section~4.1]{Fran}, which concerns sequences indexed by the
positive integers.

Throughout this appendix, $\mathbb I$ denotes $\Z$ or $\N=\{1,2,\dots\}$.
For a sequence $a$ defined at least on $\mathbb I$ and a set $\mathcal S$
of such sequences put
\[
 \dist_{\mathbb I}(a,\mathcal S)=\inf_{s\in\mathcal S}\ \sup_{n\in\mathbb I}|a(n)-s(n)| .
\]
For $\mathbb I=\Z$ this is $\dist_\infty$. A \emph{basic generalized
nilsequence on $\mathbb I$} is the restriction to $\mathbb I$ of a
sequence $F(R^ny)$ as in the definition of $\GenN_k$ in
Section~\ref{subsec:genint}. Thus $(Y,R)$ is an ergodic nilsystem, $y\in Y$,
and $F$ is bounded and Riemann integrable. Let $\GenN_k(\mathbb I)$
be the uniform closure in $\ell^\infty(\mathbb I)$ of the basic
generalized nilsequences of step at most $k$, and let $\GenN(\mathbb I)$
be the uniform closure of the union of these classes over $k$. Let $\mathcal I^{\mathrm{gen}}_k(\mathbb I)$ and $\mathcal I^{\mathrm{gen}}(\mathbb I)$
be the uniformly closed linear spans of the integrals
\[
 n\longmapsto\int b_t(n)\,d\tau(t),\qquad n\in\mathbb I,
\]
where all $b_t$ belong to $\GenN_k(\mathbb I)$ or to
$\GenN(\mathbb I)$, respectively. As in Section~\ref{subsec:genint},
$\tau$ is a probability on a standard probability space, $\sup_t\|b_t\|_\infty<\infty$, and each coordinate
$t\mapsto b_t(n)$ is measurable. Then $\mathcal I^{\mathrm{gen}}_k(\Z)=\mathcal I^{\mathrm{gen}}_k$,
and we write $\mathcal I^{\mathrm{gen}}=\mathcal I^{\mathrm{gen}}(\Z)$, which contains
every $\mathcal I^{\mathrm{gen}}_k$. Restriction to $\N$ maps each class on $\Z$
into the corresponding class on $\N$. It follows that any lower bound
for the distance on $\N$ also holds on $\Z$. A finite linear combination
of such integrals can be represented by a single integral over the
disjoint union of the parameter spaces, with the average of the
probabilities and suitably rescaled integrands. Each class is therefore
the uniform closure of the corresponding family of single integrals. As remarked in Section~\ref{subsec:genint}, finite complex
measures on compact metric spaces give the same classes.

Let $B(\Z)$ be the Fourier--Stieltjes algebra of the sequences
$\widehat\zeta(n)=\int_\T e(nt)\,d\zeta(t)$, where $\zeta$ ranges over the
finite complex Borel measures on $\T$.

\begin{theorem}\label{cx:thm}
There are an invertible weakly mixing system $(X,\nu,T)$ of zero entropy
on a standard probability space and a measurable $f:X\to\{-1,0,1\}$ with
$\int f\,d\nu=0$ such that the correlation
\[
 a(n)=\int_X f\,T^nf\,T^{2n}f\,d\nu
\]
belongs to $\Js$ and satisfies, for $\mathbb I\in\{\Z,\N\}$ and every
$k\ge1$,
\begin{equation}\label{cx:main}
 \dist_{\mathbb I}\bigl(a,\mathcal I^{\mathrm{gen}}_k(\mathbb I)\bigr)
 =\dist_{\mathbb I}\bigl(a,\mathcal I^{\mathrm{gen}}(\mathbb I)\bigr)
 =\dist_{\mathbb I}\bigl(a,B(\Z)\bigr)>\frac{13}{20}.
\end{equation}
\end{theorem}

By Section~\ref{subsec:genint} and the definitions above,
$\Nil_k+\G_k\subseteq\GenN_k\subseteq\mathcal I^{\mathrm{gen}}_k\subseteq\mathcal I^{\mathrm{gen}}$.
Thus the three-term correlation $a$ of this weakly mixing system belongs
to $\Js$ and has distance greater than $13/20$ from $\Nil_k+\G_k$ for
every $k\ge1$. In particular, $\Js$ is necessary in
Theorem~\ref{cor:structure} already for $k=2$, even if $\Nil_k+\G_k$ is
enlarged to $\mathcal I^{\mathrm{gen}}$. Under the conventions on
integral combinations specified below, \eqref{cx:main} with
$\mathbb I=\N$ and $k=2$ gives a negative answer to the corresponding
special case of Problem~1 in \cite[Section~4.1]{Fran}. The last equality
in \eqref{cx:main} shows that the optimal uniform approximation error
is the same for matrix coefficients of unitary operators.

\begin{remark}[The role of the conventions]\label{cx:conventions}
In \cite[Section~4.1]{Fran}, integral combinations are taken with
respect to a complex Borel measure on a compact metric space. The
boundedness condition there requires only that
$\omega\mapsto z_\omega(n)$ be essentially bounded for each $n$.
The classes above impose two further requirements, namely a common
bound on the integrands and Riemann integrability with respect to
Haar probability on an ergodic nilsystem. Both are essential.

First, without a common bound every bounded sequence $c$ on $\mathbb I$
is an integral combination of basic generalized one-step nilsequences.
Indeed, enumerate $\mathbb I=\{n_1,n_2,\dots\}$, fix an irrational $\alpha$,
and put mass $2^{-j}$ at the point $1/j$ of the compact set
$\{0\}\cup\{1/j:j\ge1\}$. At $1/j$ use the symbol
$2^jc(n_j)1_{\{n_j\alpha\}}$ along the orbit of $0$ under rotation by
$\alpha$ on $\T$. At $0$ use the zero sequence. Since the orbit of $0$
is injective, only the point $1/i$ can contribute at time $n_i$, and
the integral equals $c(n_i)$. Each symbol has at most one discontinuity,
whereas the integrands need not be uniformly bounded.

Second, Riemann integrability with respect to Haar probability on a
nonergodic nilsystem is insufficient. Under the rotation
$(x,y)\mapsto(x,y+\alpha)$ of $\T^2$ the orbit of $(0,0)$ stays in the
circle $\{0\}\times\T$. The symbol equal to $c(n)$ at $(0,n\alpha)$ and to
zero elsewhere has all its discontinuities in this Haar-null circle.
Theorem~\ref{cx:thm} concerns the uniformly bounded integrals of
Section~\ref{subsec:genint}, with Riemann integrability on ergodic
nilsystems, and hence on the orbit closures.
\end{remark}

We adapt the construction of Bri\"et and Green
\cite[Section~4]{BrietGreen}. They prescribe the signs of a three-term
correlation on a sparse set of sums of two place values and thereby
separate it from integral combinations of two-step nilsequences with
continuous symbols. As they observe in \cite[Appendix~A]{BrietGreen},
their correlation agrees on that set with a generalized one-step
nilsequence. Thus the prescribed signs alone do not distinguish the
correlation from sequences with Riemann integrable symbols.

We insert short gaps between the blocks in their construction. This
preserves the sign computation and makes the correlation approximately
invariant under the shifts in a set $B_c$ of small combinations of
place values. We choose averages of these shifts simultaneously for
a measurable family of orbits on ergodic nilsystems. Applying the
averages to point masses at the initial points yields, in the limit,
probability measures with bounded densities. This allows us to replace
an integral of generalized nilsequences by a matrix coefficient of a
unitary operator with an increase in the approximation error tending
to zero with $c$.

We construct the system in Section~\ref{cx:construction}. In
Section~\ref{cx:selection} the discontinuous symbols are replaced by
measurably chosen continuous envelopes. Sections~\ref{cx:kernels}
to~\ref{cx:vertical} construct the averages of shifts, first on the
horizontal rotation and then on the whole nilmanifold.
Section~\ref{cx:distance} proves the distance identity and
Theorem~\ref{cx:thm}.

\subsection{Construction of the weakly mixing system}\label{cx:construction}

Let $h_1=1$ and, for $j\ge1$,
\[
 M_j=3000(j+1)^2,\qquad g_j=1+v_2(j),\qquad h_{j+1}=M_jh_j+g_j ,
\]
where $v_2(j)$ is the exponent of the largest power of two dividing $j$.
Each positive integer equals $g_j$ for infinitely many $j$. In
\cite[Section~4]{BrietGreen} the digits have the place values
$M_1\cdots M_{j-1}$. With the place values $h_j$, each group of
$M_j$ consecutive blocks of length $h_j$ is followed by a gap of length
$g_j$. Let
\[
 \Xi=\{i\ge1:\ 3\mid h_i\},\qquad
 S=\{(h_i+h_j)/3:\ i<j,\ i,j\in\Xi\}\subseteq\N .
\]

\begin{lemma}\label{cx:heights}
\leavevmode
\begin{enumerate}[label=(\roman*)]
\item Every $i\equiv5\pmod8$ belongs to $\Xi$.
\item The sums $h_i+h_j$ over pairs $i<j$ are pairwise distinct.
\item $\log h_{L+1}=O(L\log(L+1))$.
\item $|S\cap[1,N]|/\log N\to\infty$ as $N\to\infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $3\mid M_j$, we have $h_{j+1}\equiv g_j\pmod3$. If $i\equiv5\pmod8$
then $v_2(i-1)=2$, so $h_i\equiv0\pmod3$. This proves (i). For (ii) note
that $h_{r+1}>2h_r$. If $i<j$, $i'<j'$ and $j'<j$, then
$h_{i'}+h_{j'}<2h_{j-1}<h_j$, so the two sums differ. Thus equality of the sums implies $j=j'$ and then $i=i'$. For (iii),
$g_j\le j$ gives $h_{j+1}\le3001(j+1)^2h_j$. Taking logarithms and
summing yields the stated bound. For (iv), choose $L$ with $h_L\le N<h_{L+1}$. By (i), $\Xi\cap[1,L]$ has at least
$L/8-1$ elements. Each pair of them gives an element of $S$ of size at
most $2h_L/3\le N$, and these elements are distinct by (ii). Thus
$|S\cap[1,N]|\gg L^2$, while $\log N\ll L\log(L+1)$ by (iii).
\end{proof}

\subsubsection*{Random signs}
Let $\eta:S\to\{1,-1/3\}$ have independent values, with
$\eta(d)=1$ and $\eta(d)=-1/3$ occurring with probabilities $1/4$
and $3/4$, respectively. Thus
$\E\eta(d)=0$, $\E|\eta(d)|=1/2$ and $\E\eta(d)^2=1/3$. For $N$ with
$S\cap[1,N]\ne\emptyset$ and a bounded sequence $c$ defined on $\N$, put
\[
 \Lambda_N(c)=\frac1{|S\cap[1,N]|}\sum_{d\in S\cap[1,N]}\eta(d)c(d),
 \qquad e_\theta(n)=e(n\theta).
\]

\begin{lemma}\label{cx:signs}
Almost surely $\sup_{\theta\in\T}|\Lambda_N(e_\theta)|\to0$, the norm of
$\Lambda_N$ on $\ell^\infty(\N)$ tends to $1/2$, and the mean of $\eta^2$
over $S\cap[1,N]$ tends to $1/3$.
\end{lemma}

\begin{proof}
Put $s_N=|S\cap[1,N]|$ and fix $\theta$ and $\epsilon>0$. The real parts
$\eta(d)\cos(2\pi d\theta)$ are independent, centred and bounded by one,
and so are the imaginary parts. For such a variable $Z$, convexity of the
exponential gives $\E e^{tZ}\le\cosh t\le e^{t^2/2}$. Multiplying over $d$
and applying Markov's inequality with $t=\epsilon/\sqrt2$ to both signs
of the real and imaginary parts gives
\[
 \mathbb P\{|\Lambda_N(e_\theta)|>\epsilon\}\le4\exp(-\epsilon^2s_N/4).
\]
Consider a grid of $N^2$ equally spaced points. A change of at most
$N^{-2}$ in $\theta$ changes $\Lambda_N(e_\theta)$ by at most $2\pi/N$,
since only $d\le N$ occur. By Lemma~\ref{cx:heights}(iv) the numbers
$N^2\exp(-\epsilon^2s_N/4)$ are summable. The Borel--Cantelli lemma,
applied for a sequence of $\epsilon$ tending to zero, proves the first
assertion. Let $p_N$ be the proportion of $d\in S\cap[1,N]$ with
$\eta(d)=1$. Taking $\theta=0$ gives $p_N-(1-p_N)/3\to0$, so $p_N\to1/4$.
The norm of $\Lambda_N$ is the mean of $|\eta|$, which is
$p_N+(1-p_N)/3\to1/2$, and the mean of $\eta^2$ is
$p_N+(1-p_N)/9\to1/3$.
\end{proof}

\subsubsection*{Finite words and invariant measures}
For $L\ge1$ let
\[
 \mathcal D_L=\prod_{\ell=1}^L\{0,\dots,M_\ell-1\},\qquad
 \beta_L(x)=\sum_{\ell=1}^Lx_\ell h_\ell .
\]
The map $\beta_L$ is injective with values in $[0,h_{L+1})$. Indeed, put
$\beta_0=0$. If $0\le\beta_{r-1}<h_r$, then
$\beta_r=x_rh_r+\beta_{r-1}<M_rh_r<h_{r+1}$, and division by $h_r$
recovers $x_r$ and $\beta_{r-1}$. Write $\mathbf e_i$ for the coordinate
vectors and
\[
 \Sigma_L=\{\mathbf e_i+\mathbf e_j:\ 1\le i<j\le L,\ i,j\in\Xi\}.
\]
Let $\Sigma_L^-$ consist of those $\mathbf e_i+\mathbf e_j\in\Sigma_L$ with
$\eta((h_i+h_j)/3)=-1/3$, and let $\Sigma_L^+$ be its complement in $\Sigma_L$. For
$z\in\Sigma_L$ put $\varsigma_z(x)=\sum_{\ell:z_\ell=0}x_\ell$. Let
$\psi:\Z\to\{\pm1\}$ have period three, with $\psi(0)=1$ and
$\psi(1)=\psi(2)=-1$. As in \cite[Section~4]{BrietGreen}, define
$f_L:\Z/h_{L+1}\Z\to\{-1,0,1\}$ by
\begin{equation}\label{cx:word}
 f_L(\beta_L(x))=\prod_{z\in\Sigma_L^-}\psi(\varsigma_z(x))
 \qquad(x\in\mathcal D_L),
\end{equation}
and $f_L=0$ off $\beta_L(\mathcal D_L)$. The empty product is one.

Let $X=\{-1,0,1\}^{\Z}$ with the shift $(Tx)(n)=x(n+1)$ and
$f(x)=x(0)$. For $u\in\Z/h_{L+1}\Z$ let $x^{(L,u)}(n)=f_L(u+3n)$, and let
$\mu_L$ be the law of $x^{(L,u)}$ for uniformly distributed $u$. Since
$Tx^{(L,u)}=x^{(L,u+3)}$, the probability $\mu_L$ is $T$-invariant. For an
invariant probability $\rho$ on $X$ write
\[
 a_\rho(n)=\int_Xx(0)x(n)x(2n)\,d\rho(x).
\]
Thus $a_{\mu_L}(d)$ is the mean of $f_L(u)f_L(u+3d)f_L(u+6d)$ over $u$.
Fix a weak-star limit $\mu$ of a subsequence of $(\mu_L)_{L\in\N}$. It is
$T$-invariant.

\begin{lemma}\label{cx:onS}
Let
$\gamma=\prod_{\ell\ge1}(1-3/M_\ell)\big/\bigl(1+g_\ell/(M_\ell h_\ell)\bigr)$.
Then $\gamma>0.99$ and $|a_\mu(d)-\gamma\eta(d)|\le1-\gamma$ for every
$d\in S$. If the conclusions of Lemma~\ref{cx:signs} hold, then
\begin{equation}\label{cx:lower}
 \liminf_{N\to\infty}\Lambda_N(a_\mu)\ge\frac\gamma3-\frac{1-\gamma}2>\frac{13}{40}.
\end{equation}
\end{lemma}

\begin{proof}
Fix $d\in S$ and write $3d=h_i+h_j$ with $i<j$ in $\Xi$. Let
$L\ge\max\{j,3\}$ and $y=\mathbf e_i+\mathbf e_j\in\Sigma_L$. We use the
box
\[
 \widetilde{\mathcal D}_L=\prod_{\ell=1}^L\{0,\dots,M_\ell-4\}
\]
of \cite[Lemma~4.1]{BrietGreen}. For $x\in\widetilde{\mathcal D}_L$ and
$t\in\{0,1,2\}$ we have $x+ty\in\mathcal D_L$, so
$\beta_L(x)+3td=\beta_L(x+ty)$ without reduction modulo $h_{L+1}$. Since
$\varsigma_z$ is linear, \eqref{cx:word} gives
\[
 \prod_{t=0}^2f_L(\beta_L(x)+3td)
 =\prod_{z\in\Sigma_L^-}\ \prod_{t=0}^2\psi\bigl(\varsigma_z(x)+t\varsigma_z(y)\bigr).
\]
If $z\ne y$, then $\varsigma_z(y)\in\{1,2\}$. The arguments of $\psi$
therefore run through all residues modulo three, and the product over
$t$ equals
$\psi(0)\psi(1)\psi(2)=1$. If $y\in\Sigma_L^+$, this accounts for every
factor. If $y\in\Sigma_L^-$, the factor for $z=y$ is
$\psi(\varsigma_y(x))^3=\psi(\varsigma_y(x))$. As $L\ge3$, some digit
$x_\ell$ with $\ell\notin\{i,j\}$ enters $\varsigma_y(x)$. It is
uniformly distributed modulo three on $\widetilde{\mathcal D}_L$, because
$3\mid M_\ell-3$. Hence the mean of this factor over
$\widetilde{\mathcal D}_L$ is $(\psi(0)+\psi(1)+\psi(2))/3=-1/3$. In both
cases the mean of the triple product over $\widetilde{\mathcal D}_L$ is
$\eta(d)$.

By injectivity of $\beta_L$ and the recursion for $h_\ell$, the proportion
of residues modulo $h_{L+1}$ in $\beta_L(\widetilde{\mathcal D}_L)$ is
\[
 \gamma_L=\frac{\prod_{\ell=1}^L(M_\ell-3)}{h_{L+1}}
 =\prod_{\ell=1}^L\frac{1-3/M_\ell}{1+g_\ell/(M_\ell h_\ell)} .
\]
These residues contribute $\gamma_L\eta(d)$ to $a_{\mu_L}(d)$, and each
other residue contributes at most $1/h_{L+1}$ in modulus. Thus
$|a_{\mu_L}(d)-\gamma_L\eta(d)|\le1-\gamma_L$. Since
$g_\ell\le\ell\le h_\ell$, every factor of $\gamma_L$ lies in
$[1-4/M_\ell,1]$. Hence $\gamma_L$ decreases to
$\gamma\ge1-\sum_\ell4/M_\ell>0.99$. The function $x\mapsto x(0)x(d)x(2d)$
is continuous, so the limit along the chosen subsequence gives
$|a_\mu(d)-\gamma\eta(d)|\le1-\gamma$. Consequently
$\eta(d)a_\mu(d)\ge\gamma\eta(d)^2-(1-\gamma)|\eta(d)|$. Averaging over
$S\cap[1,N]$ and using Lemma~\ref{cx:signs} gives \eqref{cx:lower}, since
$(5\gamma-3)/6>13/40$.
\end{proof}

\subsubsection*{Blocks and almost periods}
Put $D_j=M_jh_j=h_{j+1}-g_j$, which is divisible by three. For $x\in X$
and $w\ge0$ write $x|_{[-w,w]}=(x(i))_{|i|\le w}$.

\begin{lemma}\label{cx:windows}
Almost every ergodic component $\nu$ of $\mu$ satisfies
\begin{equation}\label{cx:window}
 \nu\bigl\{x:\ x|_{[-w,w]}\ne(T^{th_j}x)|_{[-w,w]}\bigr\}
 \le C\Bigl(\frac t{M_j}+\frac{w+1}{D_j}\Bigr),\qquad C=18,
\end{equation}
for all integers $j\ge1$, $w\ge0$ and $0\le t\le M_j/6$.
\end{lemma}

\begin{proof}
Let $L\ge j$ and lift $f_L$ to a function on $\Z$ of period $h_{L+1}$.
For fixed digits $x_{j+1},\dots,x_L$ put $c=\sum_{i=j+1}^Lx_ih_i$, and call
the translates of $[c,c+D_j)$ by $h_{L+1}\Z$ \emph{blocks}. The intervals
$[c,c+h_{j+1})$ for distinct upper digits are disjoint subsets of
$[0,h_{L+1})$ by the division argument above. The blocks are therefore
disjoint. Every valid address lies in the block determined by its upper digits,
since $\beta_j(x)<D_j$, and $f_L$ vanishes outside the blocks. If $u$ and
$u+3th_j$ lie in one block, their offsets from the left endpoint have
the same remainder modulo $h_j$. Either both addresses are invalid or
both are valid, in which case only the digit $x_j$ changes, by $3t$.
In the latter case every factor in \eqref{cx:word} is unchanged, since
$\varsigma_z$ changes by $0$ or $3t$. Hence
\begin{equation}\label{cx:block}
 f_L(u)=f_L(u+3th_j)\qquad\text{if $u$ and $u+3th_j$ lie in one block.}
\end{equation}

Let $u\in\Z$. If $x^{(L,u)}$ and $T^{th_j}x^{(L,u)}$ differ on $[-w,w]$,
then by \eqref{cx:block} the interval $[u-3w,u+3th_j+3w]$ contains an
endpoint $c'$ or $c'+D_j$ of some block $[c',c'+D_j)$. Put
$\ell=3th_j+6w+1$, and consider the shifts
$T^nx^{(L,u)}=x^{(L,u+3n)}$ for $0\le n<N$. The union of the
corresponding intervals has length at most $3N+\ell$. Left endpoints of
blocks are $D_j$-separated, and so are right endpoints. Hence the union
contains at most $2(1+(3N+\ell)/D_j)$ endpoints, and each endpoint lies
in at most $1+\ell/3$ of the intervals. If $\ell\le D_j$, the frequency of
disagreement among these $N$ shifts is therefore at most
\[
 \frac{2\ell+6}{D_j}+O_{j,t,w}\Bigl(\frac1N\Bigr)
 \le\frac{6t}{M_j}+\frac{18(w+1)}{D_j}+O_{j,t,w}\Bigl(\frac1N\Bigr).
\]
If $\ell>D_j$, then $6w+1>D_j/2$ because $3th_j\le D_j/2$. Thus
$18(w+1)/D_j>1$, which gives \eqref{cx:window} immediately.

For fixed $N,j,t,w$ a violation of the displayed frequency bound is a
clopen event in $X$. It is $\mu_L$-null for every $L\ge j$, hence
$\mu$-null. Applying the pointwise ergodic theorem on the ergodic components and
taking a countable intersection gives \eqref{cx:window}.
\end{proof}

\subsubsection*{Vanishing of the mean on ergodic components}
For $j\ge3$ split $\Xi\cap[1,j]$ into an initial segment $A$ and the
remaining set $B$, with sizes differing by at most one. For
$\tau\in\Z/3\Z$, $a\in(\Z/3\Z)^A$ and $b\in(\Z/3\Z)^B$ put
\[
 \Psi_\tau(a,b)=\prod\psi(\tau-a_i-b_l),
\]
where the product ranges over the pairs $i\in A$, $l\in B$ with
$\eta((h_i+h_l)/3)=-1/3$, and
\[
 \Box_{j,\tau}^4=\E_{a,a',b,b'}\,
 \Psi_\tau(a,b)\Psi_\tau(a',b)\Psi_\tau(a,b')\Psi_\tau(a',b'),
\]
with independent uniformly distributed $a,a',b,b'$. The right side is
nonnegative, since it equals
\[
 \E_{a,a'}\bigl(\E_b\Psi_\tau(a,b)\Psi_\tau(a',b)\bigr)^2 .
\]
For real functions $u,v$ bounded by one, two applications of
Cauchy--Schwarz give
\begin{equation}\label{cx:box}
 \bigl|\E_{a,b}\,u(a)v(b)\Psi_\tau(a,b)\bigr|\le\Box_{j,\tau}.
\end{equation}
Indeed the square of the left side is at most
$\E_{a,a'}u(a)u(a')\E_b\Psi_\tau(a,b)\Psi_\tau(a',b)$, whose square is at
most $\Box_{j,\tau}^4$.

\begin{lemma}\label{cx:mean}
Almost surely in the choice of $\eta$, for every weak-star limit $\mu$ as
above, almost every ergodic component $\nu$ of $\mu$ satisfies
$\int f\,d\nu=0$.
\end{lemma}

\begin{proof}
We first show that $\E_\eta\Box_{j,\tau}^4\le(23/27)^{\min(|A|,|B|)}$. By
Lemma~\ref{cx:heights}(ii) the values $\eta((h_i+h_l)/3)$ for $i\in A$,
$l\in B$ are independent. For fixed $a,a',b,b'$ the product of the four
factors belonging to one pair $(i,l)$ is a sign $\epsilon_{il}$. Averaging
over the inclusion of this pair replaces $\epsilon_{il}$ by $1$ if
$\epsilon_{il}=1$, and by $1/4-3/4=-1/2$ if $\epsilon_{il}=-1$. After taking absolute values, we obtain an upper bound by retaining
only the pairs of a matching of size $\min(|A|,|B|)$. For disjoint pairs the
signs $\epsilon_{il}$ are independent under the uniform law of
$a,a',b,b'$. For one pair, $\epsilon_{il}=1$ if $a_i=a'_i$. If $a_i\ne a'_i$, the product
$\psi(\tau-a_i-b_l)\psi(\tau-a'_i-b_l)$ takes the values $-1,-1,1$ as
$b_l$ runs through $\Z/3\Z$, so $\epsilon_{il}=-1$ with conditional
probability $4/9$. Thus $\epsilon_{il}=-1$ with probability $8/27$, and the expected weight
of a matched pair is $19/27+4/27=23/27$. Since $\min(|A|,|B|)\ge j/16-1$ by
Lemma~\ref{cx:heights}(i), the Borel--Cantelli lemma shows that almost
surely $\Box_j=\max_\tau\Box_{j,\tau}$ tends to zero.

Fix such a choice of $\eta$ and integers $L\ge j\ge3$. Within a fixed
block the digits above $j$ are constant. The valid addresses in the block correspond to the
vectors $(x_1,\dots,x_j)$, and under the uniform law their residues
modulo three are independent and uniform, since $3\mid M_\ell$. Let
$\tau$ be the sum of all $L$ digits modulo three. The address $\beta_L(x)$ modulo three and $\tau$ are affine functions of the residues of
$x_1,\dots,x_j$. The indices $1$ and $3$ lie outside $\Xi$, and the corresponding digits
enter these two functions through the matrix
$\bigl(\begin{smallmatrix}1&2\\1&1\end{smallmatrix}\bigr)$, which is
invertible modulo three, as $h_1=1$ and $h_3\equiv2\pmod3$. Hence,
conditionally on both values, the residues of the digits in $A\cup B$ are
still independent and uniform. For $z=\mathbf e_i+\mathbf e_l\in\Sigma_L^-$
the factor $\psi(\varsigma_z(x))$ equals $\psi(\tau-x_i-x_l)$. Given
$\tau$, a factor whose pair is not split between $A$ and $B$ depends on at
most one of the vectors $a=(x_i\bmod3)_{i\in A}$ and
$b=(x_l\bmod3)_{l\in B}$. Thus $f_L$ factors as $u(a)v(b)\Psi_\tau(a,b)$ for sign-valued
functions $u,v$, and its conditional mean has modulus at most $\Box_j$ by
\eqref{cx:box}. Averaging over $\tau$ and counting the invalid addresses
with value zero, we conclude that the sum of $f_L$ over the points of
the block in any fixed residue class modulo three has modulus at most
$\Box_jD_j/3$.

Evaluating $f$ at $T^nx^{(L,u)}$ for $0\le n<N$ amounts to evaluating
$f_L$ along $u,u+3,\dots,u+3(N-1)$. Each complete block contributes
the $D_j/3$ points of one such residue class. The gaps contribute
zero, and there are at most two partial blocks. Therefore
\[
 \Bigl|\frac1N\sum_{n=0}^{N-1}f(T^nx^{(L,u)})\Bigr|\le\Box_j+\frac{2D_j}N .
\]
For fixed $j$ and $N$ a violation of this bound is a clopen event, null
for every $\mu_L$ with $L\ge j$, hence $\mu$-null. By the ergodic theorem,
$|\int f\,d\nu|\le\Box_j$ for almost every ergodic component $\nu$ and all
$j\ge3$. Letting $j\to\infty$ proves the lemma.
\end{proof}

\subsubsection*{Choice of an ergodic component}
Fix $\eta$ satisfying the conclusions of Lemmas~\ref{cx:signs}
and~\ref{cx:mean}, and $\mu$ as above. Let $\mu=\int\nu\,d\kappa(\nu)$ be
the ergodic decomposition. Then
$\Lambda_N(a_\mu)=\int\Lambda_N(a_\nu)\,d\kappa(\nu)$, and the
real-valued integrands are bounded by $\|\Lambda_N\|\le1$. The reverse Fatou lemma and
\eqref{cx:lower} give
\[
 \int\limsup_{N\to\infty}\Lambda_N(a_\nu)\,d\kappa(\nu)
 \ge\limsup_{N\to\infty}\Lambda_N(a_\mu)>\frac{13}{40}.
\]
Choose an ergodic component $\nu$ which satisfies \eqref{cx:window} and
$\int f\,d\nu=0$, and for which
\begin{equation}\label{cx:gap}
 \Lambda^*=\limsup_{N\to\infty}\Lambda_N(a)>\frac{13}{40},\qquad a=a_\nu .
\end{equation}
We henceforth work with this component $(X,\nu,T)$ and its correlation
$a(n)=\int f\,T^nf\,T^{2n}f\,d\nu$. The transformation $T$ is invertible,
and $X$ is a compact metric space. For $c>0$ put
\[
 B_c=\Bigl\{\sum_jt_jh_j:\ t_j\in\Z,\ t_j=0\text{ for all large }j,\
 \sum_j\frac{|t_j|}{M_j}\le c\Bigr\},\qquad
 B_c^+=B_c\cap\{0,1,2,\dots\}.
\]
By definition, $B_c+B_e\subseteq B_{c+e}$.

\begin{lemma}\label{cx:almost}
For all $c>0$, $k\in B_c$ and $n\in\Z$ we have $|a(n+k)-a(n)|\le12Cc$.
\end{lemma}

\begin{proof}
The case $w=0$, $t=1$ of \eqref{cx:window} gives
$\|T^{h_j}f-f\|_{L^1(\nu)}\le2C(1/M_j+1/D_j)\le4C/M_j$. By invariance and
telescoping, $\|T^kf-f\|_1\le4Cc$ for $k\in B_c$. Since $|f|\le1$,
\[
 a(n+k)-a(n)=\int f\cdot T^n(T^kf-f)\cdot T^{2n+2k}f\,d\nu
 +\int f\cdot T^nf\cdot T^{2n}(T^{2k}f-f)\,d\nu
\]
has modulus at most $\|T^kf-f\|_1+\|T^{2k}f-f\|_1\le3\|T^kf-f\|_1$.
\end{proof}

\begin{lemma}\label{cx:wm}
The system $(X,\nu,T)$ is weakly mixing and has zero entropy.
\end{lemma}

\begin{proof}
Let $\phi$ be an eigenfunction with $\phi\circ T=\lambda\phi$ and
$|\lambda|=1$. By ergodicity we may normalise $\phi$ so that $|\phi|=1$. Fix $0<\delta<\min\{1/6,1/(4C)\}$, let $w\ge0$ and
let $h$ be a bounded function of $x|_{[-w,w]}$. By \eqref{cx:window}, for
all large $j$ and all $0\le t\le\delta M_j$ the event
$E=\{x|_{[-w,w]}=(T^{th_j}x)|_{[-w,w]}\}$ has measure at least $1/2$, and
$h\circ T^{th_j}=h$ on $E$. Since $|\lambda^{th_j}-1|=|\phi\circ T^{th_j}-\phi|$,
\[
 \tfrac12|\lambda^{th_j}-1|^2
 \le\int_E|\phi\circ T^{th_j}-\phi|^2\,d\nu
 \le2\|(\phi-h)\circ T^{th_j}\|_2^2+2\|h-\phi\|_2^2=4\|\phi-h\|_2^2 .
\]
Such functions $h$ are dense in $L^2(\nu)$, so
$\sup_{0\le t\le\delta M_j}|\lambda^{th_j}-1|\to0$. With $t=1$ this gives
$\lambda^{h_j}\to1$. Writing $M_j$ as a sum of at most
$\lceil2/\delta\rceil+1$ integers in $[0,\delta M_j]$ and telescoping gives
$\lambda^{M_jh_j}\to1$. For odd $j$ we have $g_j=1$, and
$\lambda=\lambda^{h_{j+1}}\lambda^{-M_jh_j}\to1$. Thus $\lambda=1$, and
$\phi$ is constant by ergodicity. The absence of nonconstant
eigenfunctions proves that $T$ is weakly mixing.

The same estimate with $t=1$ gives $\|h\circ T^{h_j}-h\|_2\to0$
for every bounded function $h$ of finitely many coordinates. By density
$T^{h_j}$ tends to the identity strongly on $L^2(\nu)$. Let $\mathcal Q$ be
a finite measurable partition. Since $T^{-h_j}\mathcal Q$ is coarser than
the past $\bigvee_{i\ge1}T^{-i}\mathcal Q$,
\[
 h_\nu(T,\mathcal Q)=H_\nu\Bigl(\mathcal Q\Bigm|\bigvee_{i\ge1}T^{-i}\mathcal Q\Bigr)
 \le H_\nu(\mathcal Q\mid T^{-h_j}\mathcal Q)
\]
\cite{Walters}. The joint law of the atoms of $\mathcal Q$ and
$T^{-h_j}\mathcal Q$ tends to the diagonal law, since
$\nu(A\cap T^{-h_j}A)\to\nu(A)$ for every atom $A$. The conditional
entropy is a continuous function of this finite joint law and vanishes at
the diagonal. Hence $h_\nu(T,\mathcal Q)=0$ for every finite partition.
\end{proof}

\subsection{Measurable selection of continuous envelopes}\label{cx:selection}

We first specify the presentations of the nilsystems. By Section~\ref{split:covers},
every ergodic nilsystem $(Y,R)$ of step at most $k$ has an ergodic split
cover of step at most $k$. Such a cover consists of a split stage as in
\ref{N:split} and a continuous surjection $\pi$ onto $Y$ intertwining
the two translations and preserving Haar probability. As in
the proof of Lemma~\ref{ne:models}(i), the data $(q,N,\Gamma,u)$ of these
stages can be taken from a fixed countable list, whose entries we index
by $\iota$. For an entry $\iota$ write
$M_\iota=(\Z/q_\iota\Z)\times N_\iota/\Gamma_\iota$, let $m_\iota$ be its
Haar probability, and for $b\in N_\iota$ put
\[
 U_b(\zeta,x)=(\zeta+1,\,b\,u_\iota(x)).
\]
The groups $W_j$ associated to $u_\iota$ in Section~\ref{nm:sec}
are independent of $b$. The horizontal factor
\[
 K_\iota=(\Z/q_\iota\Z)\times N_\iota/(W_2\Gamma_\iota)
\]
of Lemma~\ref{lem:horizontal} is a compact abelian Lie group,
isomorphic to the product of a finite group and a torus. On this
factor $U_b$ induces translation by
$\alpha_b=(1,\bar b)$, where $\bar b$ is the image of $b$. Since
ergodicity passes to factors, Lemma~\ref{lem:horizontal} implies that
$U_b$ is ergodic if and only if $\chi(\alpha_b)\ne1$ for every nontrivial
character $\chi$ of $K_\iota$. Hence the set $\mathcal E_\iota$ of such
$b$ is a $G_\delta$ subset of $N_\iota$, and therefore a Polish space.

Let $b_0(n)=F(R^ny)$, $n\in\mathbb I$, be a basic generalized nilsequence
of step at most $k$ with $\|b_0\|_\infty\le1$. Take a split cover
$\pi:M_\iota\to Y$ as above with $b\in\mathcal E_\iota$, and choose
$\tilde y\in M_\iota$ with $\pi(\tilde y)=y$. The discontinuities of
$F\circ\pi$ lie in the preimage of those of $F$, which is Haar-null.
Let $\varrho(z)=z/\max\{1,|z|\}$ be the nearest-point retraction of $\C$
onto the closed unit disc $\overline{\mathbb D}$. Then
$\tilde F=\varrho\circ F\circ\pi$ is Riemann integrable, and
\[
 b_0(n)=\tilde F(U_b^n\tilde y)\qquad(n\in\mathbb I).
\]

\begin{lemma}\label{cx:envelope}
Let $Y$ be a compact metric space with a Borel probability $m$, and let
$F:Y\to\overline{\mathbb D}$ have an $m$-null set of discontinuities. For
every $\epsilon>0$ there are continuous $H:Y\to\overline{\mathbb D}$ and
$\Phi:Y\to[0,2]$ with $|F-H|\le\Phi$ everywhere and $\int\Phi\,dm<\epsilon$.
\end{lemma}

\begin{proof}
Let $g$ be the real or the imaginary part of $F$, and for $l\ge1$ put
\[
 g_l^+(x)=\sup_{y\in Y}\bigl(g(y)-l\,d(x,y)\bigr),\qquad
 g_l^-(x)=\inf_{y\in Y}\bigl(g(y)+l\,d(x,y)\bigr).
\]
Both functions are $l$-Lipschitz and satisfy $g_l^-\le g\le g_l^+$.
At every continuity point $x$ of $g$ they converge to $g(x)$, since
for large $l$ only points near $x$ affect the extrema. By dominated convergence
$\int(g_l^+-g_l^-)\,dm\to0$. For large $l$ let $H_0$ be the complex
function whose real and imaginary parts are the midpoints
$(g_l^++g_l^-)/2$, and let $\Phi_0$ be the sum of the two half-differences
$(g_l^+-g_l^-)/2$. Then $|F-H_0|\le\Phi_0$. Put $H=\varrho\circ H_0$ and
$\Phi=\min\{\Phi_0,2\}$. Since $\varrho$ is the nearest-point map onto the
convex set $\overline{\mathbb D}$, which contains the values of $F$, we
have $|F-H|\le|F-H_0|$. The bound $|F-H|\le2$ follows from the
diameter of the disc.
\end{proof}

To choose these envelopes measurably, we use the following special
case of the Jankov--von Neumann uniformisation theorem
\cite[Theorem~18.1]{Kechris}. We include a proof.

\begin{lemma}\label{cx:uniformise}
Let $Z$ and $E$ be Polish spaces, $\mathcal C\subseteq Z\times E$ a closed
set with projection $\mathcal C_Z$ to $Z$, and $\lambda$ a Borel
probability on $Z$. There are a Borel set $Z_0$, a Borel map
$w:Z_0\to E$ with $(z,w(z))\in\mathcal C$ for all $z\in Z_0$, and a
$\lambda$-null Borel set $Z_1$ with $\mathcal C_Z\subseteq Z_0\cup Z_1$.
\end{lemma}

\begin{proof}
We may assume $E\ne\emptyset$, and we fix complete compatible metrics.
Put $E_\varnothing=E$. For each finite string $s$ of positive integers
for which $E_s$ is defined, cover $E_s$ by nonempty closed subsets
$E_{s1},E_{s2},\dots$ of diameter at most $2^{-|s|}$. For instance, take
the closures of the intersections of $E_s$ with small balls about a
countable dense subset of $E_s$. Let $A_s$ be the projection of
$\mathcal C\cap(Z\times E_s)$ to $Z$, and choose a Borel set $B_s\supseteq A_s$
with $\lambda(B_s)=\lambda^*(A_s)$, the outer measure. Intersecting with
$\overline{A_s}$ and with the set already chosen for the parent of $s$,
we may assume $B_s\subseteq\overline{A_s}$ and $B_{si}\subseteq B_s$.
Since $A_s=\bigcup_iA_{si}\subseteq\bigcup_iB_{si}\subseteq B_s$, the set
$B_s\setminus\bigcup_iB_{si}$ is null. Let $Z_1$ be the union of these
countably many null sets, and $Z_0=B_\varnothing\setminus Z_1$.

For $z\in Z_0$ choose successively the least $i$ with $z\in B_{si}$.
The chosen closed sets $E_s$ are nested and have diameters tending
to zero, so their intersection consists of a single point $w(z)$.
The choices of indices are Borel functions of $z$. Selecting one point
in each $E_s$ thus gives a sequence of Borel maps converging pointwise
to $w$, which is therefore Borel. Since $z\in\overline{A_s}$ at each
stage, we may choose points of $\mathcal C$ with first coordinates
tending to $z$ and second coordinates in the corresponding sets $E_s$.
The latter coordinates tend to $w(z)$. Since $\mathcal C$ is closed,
$(z,w(z))\in\mathcal C$. Finally
$\mathcal C_Z=A_\varnothing\subseteq B_\varnothing\subseteq Z_0\cup Z_1$.
\end{proof}

Let $\mathcal P$ be the disjoint union over all entries $\iota$ of the
Polish spaces
\[
 \mathcal E_\iota\times M_\iota\times C(M_\iota,\C)^{\N}\times C(M_\iota,\R)^{\N}.
\]
We write its points as $p=(\iota,b,y,(H_r)_{r\ge1},(\Phi_r)_{r\ge1})$.
Let $\mathcal A\subseteq\overline{\mathbb D}^{\,\mathbb I}\times\mathcal P$
consist of the pairs $(z,p)$ with
\begin{align}
 \|H_r\|_\infty\le1,\qquad 0\le\Phi_r\le2,\qquad
 \int\Phi_r\,dm_\iota&\le2^{-r},\label{cx:bounds}\\
 |z(n)-H_r(U_b^ny)|&\le\Phi_r(U_b^ny)\qquad(r\ge1,\ n\in\mathbb I).\label{cx:orbit}
\end{align}
Since $(b,y)\mapsto U_b^ny$ is continuous, $\mathcal A$ is closed. By the
discussion above and Lemma~\ref{cx:envelope} with $\epsilon=2^{-r}$, every
basic generalized nilsequence on $\mathbb I$ of finite step and norm
at most one belongs to the first projection of $\mathcal A$.

\begin{lemma}\label{cx:select}
Let $(\Omega,\tau)$ be a probability space and $(z_\omega)_{\omega\in\Omega}$
a family in $\GenN(\mathbb I)$ with $\|z_\omega\|_\infty\le1$
and measurable coordinates. For every $\epsilon>0$ there are measurable
maps $\omega\mapsto\tilde z_\omega\in\overline{\mathbb D}^{\,\mathbb I}$ and
$\omega\mapsto p_\omega\in\mathcal P$, defined outside a $\tau$-null set,
with $(\tilde z_\omega,p_\omega)\in\mathcal A$ and
$\|\tilde z_\omega-z_\omega\|_\infty\le\epsilon$.
\end{lemma}

\begin{proof}
The Borel sets of the compact metrizable space
$\overline{\mathbb D}^{\,\mathbb I}$ are generated by the coordinates, so
$\omega\mapsto z_\omega$ is measurable. Apply
Lemma~\ref{cx:uniformise} with $Z=\overline{\mathbb D}^{\,\mathbb I}$,
$E=\overline{\mathbb D}^{\,\mathbb I}\times\mathcal P$, the closed set of
pairs $(z,(\tilde z,p))$ with $(\tilde z,p)\in\mathcal A$ and
$\sup_n|z(n)-\tilde z(n)|\le\epsilon$, and the image $\lambda$ of $\tau$.
Every $z_\omega$ lies in the projection of this set. Indeed, there
exists a basic generalized nilsequence $b_0$ satisfying
$\|z_\omega-b_0\|_\infty\le\epsilon$. The sequence $\varrho\circ b_0$
is again basic, with symbol $\varrho\circ F$, and is bounded by one.
It satisfies the same approximation bound since $\varrho$ is a
$1$-Lipschitz retraction onto $\overline{\mathbb D}$. The desired maps
are obtained by composing the map $w$ of Lemma~\ref{cx:uniformise} with
$\omega\mapsto z_\omega$ outside the $\tau$-null preimage of $Z_1$.
\end{proof}

Now let $\varphi(n)=\int b_\omega(n)\,d\tau(\omega)$ be one of the
integrals defining $\mathcal I^{\mathrm{gen}}(\mathbb I)$, with
$\|b_\omega\|_\infty\le C_0$ for all $\omega$ and some $C_0>0$. Let $\epsilon>0$. Apply
Lemma~\ref{cx:select} to $z_\omega=b_\omega/C_0$. The index $\iota(\omega)$
of $p_\omega$ is a measurable function with countably many values.
Choose a finite set $\mathcal F$ of entries with
$\tau\{\iota(\omega)\notin\mathcal F\}\le\epsilon$ and let
$\Omega'=\{\iota(\omega)\in\mathcal F\}$. Then
\begin{equation}\label{cx:reduced}
 \varphi'(n)=C_0\int_{\Omega'}\tilde z_\omega(n)\,d\tau(\omega)
 \quad\text{satisfies}\quad \|\varphi-\varphi'\|_\infty\le2C_0\epsilon .
\end{equation}
Replacing $\tau$ on $\Omega'$ by its image under
$\omega\mapsto(\tilde z_\omega,p_\omega)$, we may assume that the parameter
space of $\varphi'$ is a Borel subset of a Polish space.

\subsection{Kernels and their translates}\label{cx:kernels}

In this section and the next two, fix a finite set $\mathcal F$ of
entries and a finite measure $\lambda$ on a Borel subset $\Omega'$ of
a Polish space. Fix a measurable partition
$\Omega'=\bigsqcup_{\iota\in\mathcal F}\Omega_\iota$ and measurable maps
$\omega\mapsto b_\omega\in\mathcal E_\iota$ on $\Omega_\iota$. Write $U_\omega=U_{b_\omega}$ and $\alpha_\omega=\alpha_{b_\omega}$.
Let
\[
 \mathcal L=\bigoplus_{\iota\in\mathcal F}L^1\bigl(\Omega_\iota,\lambda;C(M_\iota)\bigr),
\]
with the sum of the $L^1$ norms. It is a separable Banach space of
measurable sections $\omega\mapsto H_\omega\in C(M_{\iota(\omega)})$. A
\emph{kernel} $\rho=(\rho_\omega)$ assigns to each $\omega\in\Omega_\iota$
a probability $\rho_\omega$ on $M_\iota$ such that $\omega\mapsto\int H\,d\rho_\omega$
is measurable for every continuous $H$. It acts on $\mathcal L$ by
\[
 \ip{H}{\rho}=\int\!\!\int H_\omega\,d\rho_\omega\,d\lambda(\omega).
\]
Identifying kernels that agree almost everywhere, we obtain a weak-star
compact metrizable subset of the dual of $\mathcal L$. Indeed, each
kernel defines a positive functional satisfying
$\ip{u(\omega)1}{\rho}=\int u\,d\lambda$ for bounded measurable $u$.
These functionals form a weak-star closed subset of the unit ball.

Conversely, let $\rho$ be such a functional. For $H$ in a countable
dense $\Q$-linear subspace of $C(M_\iota,\R)$ containing the constant
function one, the signed measure $E\mapsto\ip{1_EH}{\rho}$ has a
density with respect to $\lambda$ bounded in modulus by $\|H\|_\infty$,
by positivity and normalisation. Off a common null set these densities
are $\Q$-linear, positive and normalised in $H$. By continuity and
complexification they extend to positive normalised functionals on
$C(M_\iota)$, and the Riesz representation theorem gives the
probabilities $\rho_\omega$.

For $k\in\Z$ put $(\mathcal T^k\rho)_\omega=(U_\omega^k)_*\rho_\omega$.
The map $\mathcal T^k$ is the restriction to kernels of the adjoint of
the bounded operator $H_\omega\mapsto H_\omega\circ U_\omega^k$ on
$\mathcal L$. This operator preserves measurability since
$(H,b)\mapsto H\circ U_b^k$ is continuous. Hence $\mathcal T^k$ is
weak-star continuous on kernels. Moreover the map
\begin{equation}\label{cx:tv}
 \rho\longmapsto\int\bigl\|(\mathcal T^k\rho)_\omega-\rho_\omega\bigr\|_{\mathrm{TV}}\,d\lambda(\omega)
\end{equation}
is weak-star lower semicontinuous. Indeed, the total variation norm is the
supremum of the pairings with real continuous functions of norm at most
one from a countable dense set. Choosing the indices measurably in
$\omega$ allows us to express \eqref{cx:tv} as a supremum of pairings with elements of
$\mathcal L$.

For $c>0$ let $\mathcal C_c(\rho)$ be the weak-star closed convex hull of
$\{\mathcal T^k\rho:k\in B_c^+\}$. The coefficients of the convex
combinations do not depend on $\omega$. Each $\mathcal T^k$ is affine and
continuous, and $B_c^++B_e^+\subseteq B_{c+e}^+$. Hence
$\sigma\in\mathcal C_c(\rho)$ implies
$\mathcal C_e(\sigma)\subseteq\mathcal C_{c+e}(\rho)$.

\subsection{Bounded densities on the horizontal rotation}\label{cx:horizontal}

For a kernel $\rho$ and $\omega\in\Omega_\iota$ let $\rho^{\mathrm h}_\omega$
be the image of $\rho_\omega$ on $K_\iota$. The image of
$(\mathcal T^k\rho)_\omega$ is the translate of $\rho^{\mathrm h}_\omega$ by
$k\alpha_\omega$. Let $d$ be the largest dimension of the groups $K_\iota$,
$\iota\in\mathcal F$.

\begin{lemma}\label{cx:horizontal-family}
Let $c>0$ and let $Q>3/c$ be an integer. For every kernel
$\rho$ the set $\mathcal C_{2c/3}(\rho)$ contains a kernel $\sigma$ with
$\sigma^{\mathrm h}_\omega\le Q^dm_{K_\iota}$ for almost every
$\omega\in\Omega_\iota$ and every $\iota\in\mathcal F$.
\end{lemma}

\begin{proof}
\emph{Approximate invariance.} Choose indices $j_1<j_2<\cdots$ with
$j_{\ell+1}\ge j_\ell+2$, such that every positive integer equals
$g_{j_\ell}$ for infinitely many $\ell$, and such that
\[
 \sum_\ell2^\ell\Bigl(\frac1{M_{j_\ell}}+\frac1{M_{j_\ell+1}}\Bigr)<\frac c3 .
\]
This is possible since $M_j\to\infty$ and every value of $g_j$ recurs. Let
$A_\ell$ and $A'_\ell$ be the averages of $\mathcal T^{th_{j_\ell}}$ and of
$\mathcal T^{th_{j_\ell+1}}$ over $0\le t\le2^\ell$. These operators commute,
and $A_1A'_1\cdots A_LA'_L\rho$ is a convex combination of kernels
$\mathcal T^k\rho$ with $k\in B_{c/3}^+$. Let $\rho'\in\mathcal C_{c/3}(\rho)$
be a weak-star limit of a subsequence of these kernels as $L\to\infty$.
For $L\ge\ell$, telescoping the average $A_\ell$ gives
\[
 \mathcal T^{h_{j_\ell}}A_\ell-A_\ell=(2^\ell+1)^{-1}\bigl(\mathcal T^{(2^\ell+1)h_{j_\ell}}-I\bigr).
\]
Since the factors commute, applying $\mathcal T^{h_{j_\ell}}$ changes
the product average by $(2^\ell+1)^{-1}$ times a difference of two
kernels. This difference has total variation at most $2$ in every
fibre. By the lower semicontinuity of
\eqref{cx:tv},
\[
 \int\bigl\|(\mathcal T^{h_{j_\ell}}\rho')_\omega-\rho'_\omega\bigr\|_{\mathrm{TV}}\,d\lambda(\omega)
 \le\frac{2\lambda(\Omega')}{2^\ell+1},
\]
and the same bound holds for $h_{j_\ell+1}$. Summability over $\ell$ implies that both total variation distances
tend to zero for almost every $\omega$.

\emph{Rigidity on a quotient.} For $\omega\in\Omega_\iota$ let
$\mathcal X_\omega$ be the subgroup of the dual group $\widehat K_\iota$
generated by the characters $\chi$ with $\widehat{\rho'^{\mathrm h}_\omega}(\chi)\ne0$.
Let $\Theta_\omega\le K_\iota$ be its annihilator and
$\bar K_\omega=K_\iota/\Theta_\omega$, whose dual is $\mathcal X_\omega$. By
uniqueness of Fourier coefficients, $\rho'^{\mathrm h}_\omega$ is
$\Theta_\omega$-invariant. Since
\[
 |\chi(k\alpha_\omega)-1|\,\bigl|\widehat{\rho'^{\mathrm h}_\omega}(\chi)\bigr|
 \le\bigl\|(\mathcal T^k\rho')_\omega-\rho'_\omega\bigr\|_{\mathrm{TV}},
\]
we obtain $\chi(h_{j_\ell}\alpha_\omega)\to1$ and $\chi(h_{j_\ell+1}\alpha_\omega)\to1$
for the characters with nonzero coefficient, and hence for all
$\chi\in\mathcal X_\omega$. Thus, for almost every $\omega$,
\begin{equation}\label{cx:rigid}
 h_{j_\ell}\alpha_\omega\to0,\qquad h_{j_\ell+1}\alpha_\omega\to0
 \qquad\text{in }\bar K_\omega .
\end{equation}
The dual $\widehat K_\iota$ is finitely generated, so it has countably many
subgroups, each finitely generated. Hence $\{\omega:\mathcal X_\omega=\mathcal X\}$
is measurable for each subgroup $\mathcal X$. We partition $\Omega'$ into
these countably many measurable parts, on each of which $\bar K_\omega$ is a
fixed group. For a character $\chi$ of the fixed quotient and a
measurable subset $E$ of the corresponding part, $1_E(\omega)\chi$ defines
an element of $\mathcal L$, by composition with the projections
$M_\iota\to K_\iota\to\bar K_\omega$.

\emph{Roots of the rotation.} Put
$u_\ell=\lfloor M_{j_\ell}/Q\rfloor h_{j_\ell}\in B_{1/Q}^+$. If
$g_{j_\ell}=g$, the recursion gives
\[
 Qu_\ell=h_{j_\ell+1}-g-r_\ell h_{j_\ell},\qquad
 0\le r_\ell=M_{j_\ell}-Q\lfloor M_{j_\ell}/Q\rfloor<Q .
\]
Consequently \eqref{cx:rigid} gives
$Qu_\ell\alpha_\omega\to-g\alpha_\omega$ in $\bar K_\omega$ along the
indices with $g_{j_\ell}=g$. Let $\rho^{(g)}$ be a weak-star limit of
$\mathcal T^{u_\ell}\rho'$ along a subsequence of these indices. Write $[Q]$ for
multiplication by $Q$ on $\bar K_\omega$, and $\dot\rho_\omega$ for the
image of a kernel on $\bar K_\omega$. The pairing of
$\mathcal T^{u_\ell}\rho'$ with $1_E\,\chi\circ[Q]$ is
$\int_E\chi(Qu_\ell\alpha_\omega)\int\chi\circ[Q]\,d\dot\rho'_\omega\,d\lambda$.
By dominated convergence and countability, for almost every $\omega$,
\begin{equation}\label{cx:root}
 [Q]_*\dot\rho^{(g)}_\omega=(R_{-g\alpha_\omega})_*[Q]_*\dot\rho'_\omega ,
\end{equation}
where $R_\beta$ denotes translation by $\beta$ on $\bar K_\omega$. Pairing
with $1_E\chi$ for $\chi\notin\mathcal X_\omega$ gives zero for every
$\ell$, so $\rho^{(g)\mathrm h}_\omega$ is $\Theta_\omega$-invariant.

\emph{Averaging.} Let $\sigma$ be a weak-star limit of a subsequence of
$S^{-1}\sum_{g=1}^S\rho^{(g)}$ as $S\to\infty$. Its images
$\sigma^{\mathrm h}_\omega$ are $\Theta_\omega$-invariant. The translation
by $\alpha_\omega$ is ergodic on $K_\iota$, hence on its quotient
$\bar K_\omega$, so $\chi(\alpha_\omega)\ne1$ for every nontrivial character
$\chi$ of $\bar K_\omega$. On a part with fixed quotient, let $E$
be any measurable subset of that part. Testing the weak-star limit
against $1_E\,\chi\circ[Q]$ and applying \eqref{cx:root} gives
\[
 \int_E\!\int \chi\,d([Q]_*\dot\sigma_\omega)\,d\lambda(\omega)
 =\lim_{S\to\infty}\int_E
 \left(\frac1S\sum_{g=1}^S\chi(-g\alpha_\omega)\right)
 \int \chi\,d([Q]_*\dot\rho'_\omega)\,d\lambda(\omega)=0 .
\]
The last limit holds along the full sequence by dominated convergence.
Since $E$ is arbitrary, this Fourier coefficient vanishes almost
everywhere. There are only countably many parts and characters,
so $[Q]_*\dot\sigma_\omega$ is the Haar probability of $\bar K_\omega$
for almost every $\omega$.

The image of $[Q]$ is closed and has full Haar measure, so $[Q]$ is
surjective. Write $\bar K_\omega$ as the product of a finite group and
a torus of dimension at most $d$. Surjectivity implies that $[Q]$ is
bijective on the finite factor. Its kernel therefore has at most $Q^d$
elements. Let
$\Delta\subseteq\bar K_\omega$ be compact. Since $[Q]$ carries Haar
probability $m$ to itself and $[Q]^{-1}[Q]\Delta$ is the union of the
translates of $\Delta$ by the kernel,
\[
 \dot\sigma_\omega(\Delta)\le\dot\sigma_\omega([Q]^{-1}[Q]\Delta)=m([Q]\Delta)
 =m([Q]^{-1}[Q]\Delta)\le Q^dm(\Delta).
\]
Inner regularity extends this to Borel sets. For continuous $\phi\ge0$ on
$K_\iota$ let $\bar\phi$ be its average over $\Theta_\omega$, a function on
$\bar K_\omega$. By $\Theta_\omega$-invariance,
$\int\phi\,d\sigma^{\mathrm h}_\omega=\int\bar\phi\,d\dot\sigma_\omega
\le Q^d\int\phi\,dm_{K_\iota}$. Finally $\mathcal T^{u_\ell}\rho'\in\mathcal C_{1/Q}(\rho')$,
so all kernels constructed after $\rho'$ lie in
$\mathcal C_{c/3+1/Q}(\rho)\subseteq\mathcal C_{2c/3}(\rho)$.
\end{proof}

\subsection{Bounded densities on the nilmanifold}\label{cx:vertical}

Fix an entry $\iota\in\mathcal F$ and $b\in\mathcal E_\iota$, and suppress
$\iota$ in the notation. Let $s\ge1$ be such that $W_{s+1}$ is trivial
for all entries in $\mathcal F$. We use the central quotients
$M_r$, their Haar measures $m_r$, and the projections $\pi_r$
from Appendix~\ref{sec:nilproof}.
\begin{proposition}\label{cx:simultaneous}
Let $c>0$ and let $Q>3/c$ be an integer. For every kernel $\rho$ the set
$\mathcal C_c(\rho)$ contains a kernel $\sigma$ with
$\sigma_\omega\le Q^dm_\iota$ for almost every $\omega\in\Omega_\iota$ and
every $\iota\in\mathcal F$.
\end{proposition}

\begin{proof}
Lemma~\ref{cx:horizontal-family} gives a kernel
$\rho^{[1]}\in\mathcal C_{2c/3}(\rho)$ whose images on $M_1=K$ are bounded
by $Q^dm_1$. This proves the assertion for $s=1$. Otherwise, put
$\delta=c/(3(s-1))$ and
suppose that $2\le r\le s$ and that the images of $\rho^{[r-1]}$ on
$M_{r-1}$ are bounded by $Q^dm_{r-1}$. For all large $j$ we have
$h_j\in B_\delta^+$. Let $\rho^{[r]}$ be a weak-star limit of
$\mathcal T^{h_j}\rho^{[r-1]}$ along a subsequence, so that
$\rho^{[r]}\in\mathcal C_\delta(\rho^{[r-1]})$.

Let $\omega\mapsto H_\omega$ be a nonnegative section of continuous functions
on $M_{\iota(\omega),r}$ with integrable supremum norm, and let $\beta_\omega$
be the image of $\rho^{[r-1]}_\omega$ on $M_{\iota(\omega),r}$.
Lemma~\ref{cx:twist} gives, for almost every $\omega$,
\[
 \limsup_{j\to\infty}\int H_\omega\circ U_\omega^{h_j}\,d\beta_\omega
 \le Q^d\int H_\omega\,dm_r .
\]
By the reverse Fatou lemma the same bound holds after integration in
$\omega$, and passing to the chosen limit gives
$\int\!\int H_\omega\,d\rho^{[r]}_\omega\,d\lambda\le Q^d\int\!\int H_\omega\,dm_r\,d\lambda$,
where $H_\omega$ is pulled back to $M_\iota$. By localising to measurable
sets of parameters and using a countable dense subset of the nonnegative
continuous functions on each $M_{\iota,r}$, we conclude that the images
of $\rho^{[r]}$ on $M_r$ are bounded by $Q^dm_r$ almost everywhere. After $s-1$ steps
$\rho^{[s]}\in\mathcal C_{2c/3+(s-1)\delta}(\rho)=\mathcal C_c(\rho)$, and its
image on $M_s=M$ is the kernel itself.
\end{proof}

\subsection{Distance to the Fourier--Stieltjes algebra}\label{cx:distance}

\begin{proposition}\label{cx:identity}
Let $v\in\ell^\infty(\mathbb I)$ and suppose that
\[
 \varpi_v(c)=\sup_{k\in B_c^+}\ \sup_{n\in\mathbb I}|v(n+k)-v(n)|
 \longrightarrow0\qquad(c\downarrow0).
\]
Then $\dist_{\mathbb I}(v,\mathcal I^{\mathrm{gen}}_k(\mathbb I))
=\dist_{\mathbb I}(v,\mathcal I^{\mathrm{gen}}(\mathbb I))
=\dist_{\mathbb I}(v,B(\Z))$ for every $k\ge1$.
\end{proposition}

Only shifts by $k\ge0$ occur, so every coordinate in the definition of
$\varpi_v$ lies in $\mathbb I$.

\begin{proof}
For every $t\in\T$, including rational $t$, rotation by $t$ on the
closed subgroup of $\T$ generated by $t$ is an ergodic nilsystem.
Evaluating the continuous function $e$ along the orbit of $0$ gives
$e_t$. For a finite complex measure
$\zeta\ne0$ with $d\zeta=\theta\,d|\zeta|$ and $|\theta|=1$, we have
$\widehat\zeta(n)=\int\|\zeta\|\theta(t)e(nt)\,d\tau(t)$ with
$\tau=|\zeta|/\|\zeta\|$. Hence
$B(\Z)\subseteq\mathcal I^{\mathrm{gen}}_1(\mathbb I)\subseteq\mathcal I^{\mathrm{gen}}_k(\mathbb I)\subseteq\mathcal I^{\mathrm{gen}}(\mathbb I)$
after restriction to $\mathbb I$, and it remains to prove
$\dist_{\mathbb I}(v,B(\Z))\le\dist_{\mathbb I}(v,\mathcal I^{\mathrm{gen}}(\mathbb I))$.

By Section~\ref{cx:selection}, every element of $\mathcal I^{\mathrm{gen}}(\mathbb I)$
is a uniform limit of integrals $\varphi'$ as in \eqref{cx:reduced}. It
therefore suffices to show $\dist_{\mathbb I}(v,B(\Z))\le\delta_0$ for such
a $\varphi'$, where $\delta_0=\sup_{n\in\mathbb I}|v(n)-\varphi'(n)|$. Let
$\lambda$ be the restriction of $\tau$ to $\Omega'$ and write
$p_\omega=(\iota(\omega),b_\omega,y_\omega,(H_{\omega,r}),(\Phi_{\omega,r}))$.
With the notation of Section~\ref{cx:kernels}, fix $c>0$ and an integer
$Q>3/c$. Applying Proposition~\ref{cx:simultaneous} to the kernel
$\rho_\omega=\delta_{y_\omega}$ gives $\sigma\in\mathcal C_c(\rho)$
with $\sigma_\omega\le Q^dm_\iota$. For fixed $c$ we use the same
kernel $\sigma$ for every index $r$ below.

For $r\ge1$ and $n\in\Z$ the sections
$H_{r,n}:\omega\mapsto H_{\omega,r}\circ U_\omega^n$ and
$\Phi_{r,n}:\omega\mapsto\Phi_{\omega,r}\circ U_\omega^n$ belong to $\mathcal L$.
Let $n\in\mathbb I$ and $k\in B_c^+$. Then $n+k\in\mathbb I$, and
\eqref{cx:orbit} at time $n+k$ gives
\[
 \bigl|v(n)-C_0\ip{H_{r,n}}{\mathcal T^k\rho}\bigr|
 \le\delta_0+\varpi_v(c)+C_0\ip{\Phi_{r,n}}{\mathcal T^k\rho}.
\]
The three error terms arise by replacing $v(n)$ successively by
$v(n+k)$ and $\varphi'(n+k)$, and then replacing each
$\tilde z_\omega(n+k)$ by $H_{\omega,r}(U_\omega^{n+k}y_\omega)$.
Since the set of kernels satisfying this inequality is convex and
weak-star closed, the inequality also holds with $\sigma$ in place
of $\mathcal T^k\rho$. Put
$u_r(n)=C_0\ip{H_{r,n}}{\sigma}$ for all $n\in\Z$. Since
$\sigma_\omega\le Q^dm_\iota$ and $m_\iota$ is $U_\omega$-invariant,
\eqref{cx:bounds} gives $\ip{\Phi_{r,n}}{\sigma}\le Q^d2^{-r}$. Hence
\begin{equation}\label{cx:fourier-approx}
 \sup_{n\in\mathbb I}|v(n)-u_r(n)|\le\delta_0+\varpi_v(c)+C_0Q^d2^{-r}.
\end{equation}

We show that $u_r\in B(\Z)$. On the disjoint union of the spaces
$\Omega_\iota\times M_\iota$ consider the finite measure
$dP(\omega,\xi)=d\lambda(\omega)\,dm_{\iota(\omega)}(\xi)$ and the invertible
measure-preserving map $(\omega,\xi)\mapsto(\omega,U_\omega\xi)$.
Composition with this map defines a unitary operator $V$ on $L^2(P)$. The measure
$d\lambda(\omega)\,d\sigma_\omega(\xi)$ is at most $Q^dP$, so it has a
density $0\le\varkappa\le Q^d$ with respect to $P$. Then
\[
 u_r(n)=\ip{V^nH_{r,0}}{C_0\varkappa}_{L^2(P)},
\]
and the spectral theorem for $V$ represents this coefficient as the Fourier
transform of a finite complex measure on $\T$. By \eqref{cx:fourier-approx},
$\dist_{\mathbb I}(v,B(\Z))\le\delta_0+\varpi_v(c)+C_0Q^d2^{-r}$. Let
$r\to\infty$ with $c$ fixed, and then let $c\downarrow0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{cx:thm}]
Let $(X,\nu,T)$, $f$ and $a$ be as in Section~\ref{cx:construction}.
By construction, the system is invertible on a standard probability
space and $\int f\,d\nu=0$. By Lemma~\ref{cx:wm}, it is weakly mixing
and has zero entropy. The last
assertion of Theorem~\ref{thm:relative}, applied with
$J=\{0,1,2\}$ and $f_0=f_1=f_2=f$, gives
\[
 \lim_{m\to\infty}\sum_{n\in\Z}p_m(n)\Bigl|a(n)-\Bigl(\int f\,d\nu\Bigr)^3\Bigr|=0
\]
for every Wiener test $(p_m)_{m\in\N}$. Since $\int f\,d\nu=0$, it follows that
$a\in\Js$.

Now fix $\mathbb I\in\{\Z,\N\}$ and let $v$ be the restriction of $a$ to
$\mathbb I$. By Lemma~\ref{cx:almost}, $\varpi_v(c)\le12Cc$. For a finite
complex measure $\zeta$, Lemma~\ref{cx:signs} and dominated convergence give
\[
 \Lambda_N(\widehat\zeta)=\int_\T\Lambda_N(e_t)\,d\zeta(t)\longrightarrow0 .
\]
All indices sampled by $\Lambda_N$ are positive, so
\[
 |\Lambda_N(a)-\Lambda_N(\widehat\zeta)|
 \le\|\Lambda_N\|\sup_{n\in\mathbb I}|a(n)-\widehat\zeta(n)| .
\]
Taking the upper limit and using \eqref{cx:gap} and
$\|\Lambda_N\|\to1/2$, we obtain
$\sup_{n\in\mathbb I}|a(n)-\widehat\zeta(n)|\ge2\Lambda^*>13/20$. Hence
$\dist_{\mathbb I}(a,B(\Z))\ge2\Lambda^*>13/20$, and
Proposition~\ref{cx:identity} gives \eqref{cx:main}.
\end{proof}

\section{Approximation by a single generalized pro-nilsequence}\label{one:section}

By Theorem~\ref{thm:exact}, every multiple correlation sequence is an
integral of generalized pro-nilsequences. We construct a weakly mixing
system on which even the uniform closure of the generalized
pro-nilsequences fails to contain all multiple correlations. Recall that
$\GenN^{\mathrm{pro}}_\infty$ denotes the generalized pro-nilsequences on all
pro-nil models, with no bound on the steps of the finite stages.

\begin{theorem}\label{one:thm}
There is an invertible weakly mixing system $(X,\mu,T)$ on a standard
probability space such that every multiple correlation sequence $a$ of
$X$ with bounded inputs satisfies
\[
 \dist_\infty\bigl(a,\GenN^{\mathrm{pro}}_\infty\bigr)
 =\inf_{c\in\C}\|a-c\|_\infty ,
\]
and the same identity holds for the uniform closure of
$\GenN^{\mathrm{pro}}_\infty$. Moreover, there exists $f:X\to\{1,e(1/3),e(2/3)\}$ such that
$a(n)=\int f\,T^nf\,T^{2n}f\,d\mu$ lies in $\Js$ and satisfies
$\dist_\infty(a,\GenN^{\mathrm{pro}}_\infty)\ge1/2$.
\end{theorem}

We use a theorem of Griesmer \cite[Theorem~2.1 and
Proposition~5.2]{Griesmer}, which gives a set $S\subseteq\Z$ that is
dense in the Bohr topology of $\Z$ and is a set of rigidity for a
nontrivial invertible weakly mixing system $X_0$. That is,
$\mu(D\triangle T^rD)\to0$ as $|r|\to\infty$ in $S$ for every measurable
$D$, and hence $\|T^rg-g\|_2\to0$ for every $g\in L^2$. Enumerate $S$
without repetitions as $r_1,r_2,\dots$. Every tail
$\{r_j:j\ge J\}$ remains dense in the Bohr topology, since nonempty
Bohr open sets are infinite and finite sets are Bohr closed. Rigidity
along $S$ and weak mixing pass to factors.

\begin{lemma}\label{one:rigid}
Let $a$ be a multiple correlation sequence of a factor of $X_0$ with
bounded inputs. Then $\sup_n|a(n+r_j)-a(n)|\to0$ as $j\to\infty$.
\end{lemma}

\begin{proof}
If $a(n)=\int\prod_{i=0}^kT^{in}f_i$, then
$a(n+r)=\int\prod_iT^{in}(T^{ir}f_i)$. Replacing $T^{ir}f_i$ by $f_i$
in the $i$th factor changes the integral by at most
$\|T^{ir}f_i-f_i\|_2$ times the product of the uniform norms of the
other factors, uniformly in $n$. The assertion follows by telescoping,
since $T^{ir_j}\to I$ strongly for every $i$.
\end{proof}

Let $Q$ be an ergodic split stage with transformation $U$. In the
notation of Appendix~\ref{sec:nilproof}, put $X_d=M_d$, so that
$X_s=Q$ and $X_1$ is the horizontal rotation.

\begin{lemma}\label{one:equi}
Let $2\le d\le s$, and let $\lambda$ be a Borel probability on $X_d$
whose image on $X_{d-1}$ is Haar measure. Then
$(U^h)_*\lambda\to m_{X_d}$ weakly as $|h|\to\infty$.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{cx:twist} with $A=1$ to a nonnegative
continuous $H$ and then to $\|H\|_\infty-H$. The resulting
upper and lower bounds give convergence of the integrals of all
nonnegative continuous functions, which determines weak convergence.
\end{proof}

\begin{lemma}\label{one:graph}
Let $a$ be a multiple correlation sequence of a factor of $X_0$ with
bounded inputs, let $(M,R)$ be a pro-nil model, and let $x\in M$. Then
\[
 \overline{\{(R^nx,a(n)):n\in\Z\}}=M\times\overline{a(\Z)} .
\]
\end{lemma}

\begin{proof}
Let $\Sigma$ denote the closure on the left. Every neighbourhood in
$M$ contains the preimage of a nonempty open set in a finite stage,
which is a minimal and hence ergodic nilsystem. By
Section~\ref{split:covers}, every ergodic nilsystem is the image of
a split stage under a continuous equivariant surjection. By compactness,
the image of the orbit graph closure under this projection is the
closure of the projected orbit graph. It therefore suffices to treat
a split stage $M=Q$ of step $s$ with the tower $X_1,\dots,X_s$ above.
Fix $n_0$ and consider the closed set
$C=\{z\in Q:(z,a(n_0))\in\Sigma\}$. We prove that $C=Q$.

First, $C$ maps onto $X_1$. Indeed, let $w\in X_1$ and let $W$ be an
open neighbourhood of $w$. The set of $r\in\Z$ for which the image of
$U^{n_0+r}x$ in $X_1$ lies in $W$ is a nonempty Bohr open set, since
$X_1$ is a minimal rotation of a compact abelian group. It therefore
contains $r_j$ with $j$ arbitrarily large. Lemma~\ref{one:rigid} gives
$a(n_0+r_j)\to a(n_0)$, so any limit point of $U^{n_0+r_j}x$ along these indices lies in
$C$ and maps into $\overline W$. Since $W$ was arbitrary and $C$ is
compact, its image contains $w$.

Second, if $\lambda$ is a probability supported on $C$, every weak
limit of $(U^{r_j})_*\lambda$ is supported on $C$. Put
$\delta(r)=\sup_n|a(n+r)-a(n)|$, and for $\varepsilon>0$ let
$C_\varepsilon$ be the set of $z$ with $(z,y)\in\Sigma$ for some $y$ with
$|y-a(n_0)|\le\varepsilon$. These sets are closed and decrease to $C$.
If $z\in C$ and $U^{n_i}x\to z$ with $a(n_i)\to a(n_0)$, then any limit
point of $(U^{n_i+r}x,a(n_i+r))$ lies in $\Sigma$ and has first
coordinate $U^rz$ and second coordinate within $\delta(r)$ of $a(n_0)$.
Thus $U^{r_j}C\subseteq C_{\delta(r_j)}$, and $\delta(r_j)\to0$ by
Lemma~\ref{one:rigid}.

Finally, approximate Haar measure on $X_1$ by finitely supported
probabilities, lift them to $C$, and take a weak limit $\lambda_1$
of the lifts. For $d=2,\dots,s$, let $\lambda_d$ be a weak limit of
$(U^{r_j})_*\lambda_{d-1}$. By the second step, $\lambda_d$ is supported
on $C$. By induction the image of $\lambda_{d-1}$ on $X_{d-1}$ is Haar
measure. Since $|r_j|\to\infty$, Lemma~\ref{one:equi} implies that the
image of $\lambda_d$ on $X_d$ is Haar measure.
Thus $\lambda_s=m_Q$ is supported on $C$, and $C=Q$ because Haar
measure has full support.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{one:thm}]
The system $X_0$ is nonatomic, since it is weakly mixing and
nontrivial. Choose $f$ with values $1,e(1/3),e(2/3)$ on three sets of
measure $1/3$, and let $X$ be the factor generated by the translates of
$f$, realised on a standard probability space. It is weakly mixing and
rigid along $S$. Let $a$ be a multiple correlation sequence of $X$ with
bounded inputs, and let $\psi(n)=F(R^nx)$ be a generalized
pro-nilsequence. The invariant probability of $M$ has full support, so
$F$ has a continuity point $z$. For $n_0\in\Z$, Lemma~\ref{one:graph}
gives integers $n_i$ with $R^{n_i}x\to z$ and $a(n_i)\to a(n_0)$, so
$\|a-\psi\|_\infty\ge|a(n_0)-F(z)|$. Hence
$\|a-\psi\|_\infty\ge\sup_n|a(n)-F(z)|\ge\inf_{c\in\C}\|a-c\|_\infty$.
Taking the infimum over $\psi$ gives the lower bound in the asserted
identity. The reverse inequality follows since constants belong to
$\GenN^{\mathrm{pro}}_\infty$. Passing to the uniform closure preserves
the distance.

For $a(n)=\int f\,T^nf\,T^{2n}f\,d\mu$ we have $a(0)=\int f^3\,d\mu=1$
and $\int f\,d\mu=0$. Furstenberg's theorem \cite{Furstenberg}, applied
on the weakly mixing system $X\times X$ to $f\otimes\bar f$, gives
$N^{-1}\sum_{n=1}^N|a(n)|^2\to|\int f\,d\mu|^6=0$. Thus both $0$ and $1$
lie in $\overline{a(\Z)}$, and $\inf_c\|a-c\|_\infty\ge1/2$. Finally
$a\in\Js$ by \eqref{eq:main-seq}, since the pro-nilfactor of a weakly
mixing system is trivial.
\end{proof}

By Theorem~\ref{wn:thm}, $a$ is an integral of null one-step
pro-nilsequences. Its uniform distance from every generalized
pro-nilsequence, regardless of the step, is at least $1/2$.

\end{document}